\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,booktabs,tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage[margin=1in,headheight=14pt,headsep=7mm,footskip=12mm]{geometry}
\definecolor{motion}{rgb}{0.02,0.32,0.37}
\definecolor{muted}{rgb}{0.38,0.40,0.42}
\definecolor{tint}{rgb}{0.95,0.97,0.97}
\usepackage[colorlinks=true,linkcolor=motion,citecolor=motion,urlcolor=motion]{hyperref}
\hypersetup{pdftitle={The canonical condensate fraction in the dilute Bose gas},
 pdfsubject={A uniform dilute limit at positive temperature},bookmarksnumbered=true}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\newenvironment{proof}[1][Proof]{\par\smallskip\noindent\textit{#1.}\enspace}
 {\unskip\nobreak\hfill\penalty50\hskip1em\hbox{}\nobreak\hfill$\square$\par\medskip}
\newenvironment{remark}[1][Remark]{\par\smallskip\noindent\textbf{#1.}\enspace}
 {\par\smallskip}
\newcommand{\partproof}[1]{\par\medskip\noindent\textbf{\textit{#1.}}\enspace}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\1}{\mathbf 1}
\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\id}{T_{\mathrm{id}}}
\newcommand{\F}{\mathcal F}
\newcommand{\N}{\mathcal N}
\newcommand{\K}{\mathcal K}
\newcommand{\U}{\mathcal U}
\newcommand{\D}{\mathcal D}
\newcommand{\A}{\mathcal A}
\newcommand{\thsup}{\limsup_{\mathrm{th}}}
\newcommand{\thinf}{\liminf_{\mathrm{th}}}
\newcommand{\eps}{\varepsilon}
\newcommand{\nn}{\mathrm n}
\newcommand{\sph}{\mathbb S}
\allowdisplaybreaks[2]
\makeatletter
\def\ps@paper{\def\@oddhead{\small\itshape The canonical condensate fraction in the dilute Bose gas\hfil\upshape\thepage}%
\let\@evenhead\@oddhead\def\@oddfoot{}\def\@evenfoot{}}
\makeatother
\title{The canonical condensate fraction\\in the dilute Bose gas}
\author{Liam Price}
\date{}
\begin{document}
\makeatletter
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\@title\par}
\ifx\@author\@empty\else\medskip{\large\@author\par}\fi
\end{center}
\makeatother
\begin{abstract}\normalsize
We prove that, for a three-dimensional dilute Bose gas in a periodic cube,
the fraction of particles occupying the constant (zero-momentum) orbital
approaches the ideal-gas Bose--Einstein condensate fraction
$[1-(T/\id)^{3/2}]_+$ in mean square, uniformly over all positive
temperatures $T>0$. We work in the canonical ensemble and take the
thermodynamic upper limit before sending the density $\rho$ to zero.
The same bound simultaneously controls the largest deviation over all
momentum balls centered at zero as the maximal radius tends to zero.
The interactions considered are hard spheres and bounded, nonnegative,
radial pair potentials of finite range.

The core of the proof is a lower bound on the off-diagonal one-particle
reduced density matrix averaged over distant boxes. Using the symmetrized
Feynman--Kac representation, we express this quantity through a comparison
of the probability laws obtained by deleting a marked particle at two
macroscopically separated sites. A local scattering estimate determines
the free energy and the limiting coherent-field structure, providing the
full condensate mass available for this comparison; a positive expansion
of the remaining arm interactions, combined with a multiscale random
routing scheme on good sites and a second-moment estimate for the
resulting change of measure, transports the deleted particle across
arbitrary distances without losing mass.
\end{abstract}

{\small\tableofcontents}

\section{Introduction and main result}\label{sec:intro}

\subsection{The physical problem and statement of the main theorem}
In a noninteracting three-dimensional Bose gas at density $\rho>0$ and
temperature $T>0$, Bose--Einstein condensation occurs below the critical
temperature
\[
 \id=4\pi\left(\frac{\rho}{\zeta(3/2)}\right)^{2/3}
\]
(in units $\hbar=2m=k_B=1$), with a macroscopic fraction
$F(T/\id)=[1-(T/\id)^{3/2}]_+$ of the particles occupying the single
constant orbital of momentum $q=0$. For bounded, nonnegative, radial
interactions of finite range, the leading interaction correction to the free energy per unit volume at
fixed $T/\id>0$ changes form at $\id$ in the dilute limit
$\rho a^3\downarrow 0$, where $a>0$ is the scattering length of the
interaction \cite{SeiringerF,YinF,BBCD}.

However, free-energy asymptotics alone do not identify the occupation of
a single prescribed orbital. A macroscopic density of particles lying in
momenta $|q|\to 0$ can, in principle, be distributed across a growing
number of mutually orthogonal low-momentum plane waves (for instance,
momenta $|q|\le L^{-1/2}$ in a box of side $L$), or into fragmented states.
Because the kinetic energy per particle of such modes is $O(L^{-1})$,
redistributing the condensate among low-lying orbitals can cost a
vanishing amount of free energy per unit volume in the thermodynamic limit.
Proving Bose--Einstein condensation in the canonical Gibbs state therefore
requires genuine off-diagonal long-range order: a lower bound on the
one-particle reduced density matrix $\gamma_N(x,y)$ at macroscopic
separations $|x-y|\asymp L$. We establish the full ideal-gas law for the
canonical occupation of the constant orbital in the dilute limit, uniformly
in positive temperature.

Let us state the model precisely. In units $\hbar=2m=k_B=1$, let
$\Lambda_L=(\R/L\Z)^3$ be the three-dimensional periodic cube of side
$L>0$ and volume $L^3$, and consider the $N$-particle Hamiltonian and
canonical Gibbs state
\[
 H_{N,L}=-\sum_{i=1}^N\Delta_i+\sum_{1\le i<j\le N}v_L(x_i-x_j),\qquad
 \Gamma_{N,L,T}=\frac{e^{-H_{N,L}/T}}{\tr e^{-H_{N,L}/T}},
\]
acting on the symmetric (bosonic) subspace $L^2_{\mathrm{sym}}(\Lambda_L^N)$
of $L^2(\Lambda_L^N)$. We treat two classes of repulsive pair interactions:
\begin{enumerate}
\item \emph{Bounded finite-range potentials:} $v_L$ is the $L$-periodization
of a fixed bounded, measurable, radial function $v:\R^3\to[0,\infty)$ of
finite range $R>0$ (meaning $v(x)=0$ for $|x|>R$), assumed nonzero on a set
of positive Lebesgue measure. Its $s$-wave scattering length $a\in(0,R]$ is
defined via the unique radial zero-energy scattering solution of
$(-2\Delta+v)f=0$ on $\R^3$ satisfying $f(x)=1-a/|x|$ for $|x|>R$.
\item \emph{Hard spheres:} particles have exclusion distance $a=R>0$. The
Hamiltonian $H_{N,L}$ is the Dirichlet kinetic operator
$-\sum_{i=1}^N\Delta_i$ on the open allowed domain
$\Omega_{N,L}=\{(x_1,\dots,x_N)\in\Lambda_L^N:\dist_{\Lambda_L}(x_i,x_j)>a
\text{ for all }i<j\}$, restricted to symmetric functions. We extend its
Gibbs state $\Gamma_{N,L,T}$ by zero on the orthogonal complement to obtain
a density matrix on the full bosonic space $L^2_{\mathrm{sym}}(\Lambda_L^N)$.
\end{enumerate}

Let $\nn_q=a_q^*a_q$, for $q\in(2\pi/L)\Z^3$, be the mutually commuting
plane-wave occupation number operators for the orthonormal basis
$L^{-3/2}e^{iq\cdot x}$ of $L^2(\Lambda_L)$; in the hard-sphere case, they
are measured jointly in the full bosonic space via the zero extension of
$\Gamma_{N,L,T}$. For $s\ge 0$, define the cumulative low-momentum
occupation fraction and the ideal-gas condensate curve by
\[
 Y_L(s)=\frac1N\sum_{|q|\le s}\nn_q,\qquad
 \id=4\pi\left(\frac{\rho}{\zeta(3/2)}\right)^{2/3},\qquad
 F(t)=[1-t^{3/2}]_+ .
\]
Note that $Y_L(0)=\nn_0/N$ is the random fraction of particles in the
constant orbital, while $Y_L(s)$ is nondecreasing in $s$ and satisfies
$0\le Y_L(s)\le 1$ almost surely because $\sum_q \nn_q=N$.

Throughout the paper, the subscript $\mathrm{th}$ designates the joint
thermodynamic limit $L\to\infty$ and $N/L^3\to\rho$ at fixed $\rho>0$,
$T>0$, and fixed interaction $v$ (or fixed hard-core radius $a$).
The upper and lower limits $\thsup$ and $\thinf$ range over all such
sequences $(N,L)$.

\begin{theorem}\label{th:main}
For either interaction (bounded finite-range repulsion or hard spheres),
the canonical occupation law satisfies
\begin{equation}\label{eq:main}
 \lim_{\rho\downarrow0}\ \sup_{T>0}\ \lim_{\kappa\downarrow0}\
 \thsup\ \E_{\Gamma_{N,L,T}}
 \left[\sup_{0\le s\le\kappa}
       |Y_L(s)-F(T/\id)|^2\right]=0 .
\end{equation}
\end{theorem}

Let us clarify the order of limits in \eqref{eq:main}. At fixed density
$\rho>0$ and temperature $T>0$, one first takes the thermodynamic upper
limit over all sequences $L\to\infty$ with $N/L^3\to\rho$, then shrinks the
momentum cutoff $\kappa\downarrow 0$, then takes the supremum over all
positive temperatures $T>0$ (simultaneously covering $T\ll \id$, the
critical neighborhood $T\approx \id$, and $T\gg \id$), and finally sends
$\rho\downarrow 0$. In particular, \eqref{eq:main} implies mean-square
convergence of $Y_L(0)=\nn_0/N$ and of $Y_L(s_L)$ to $F(T/\id)$ in these
successive limits for any sequence $s_L\downarrow 0$. Indeed, $s_L\le\kappa$
eventually for every fixed $\kappa>0$. The outer dilute limit is retained
in both assertions.

Write $n_0=\E_{\Gamma_{N,L,T}}\nn_0$ for the expected occupation of the
constant orbital, and define the lower and upper thermodynamic condensate
densities at fixed $(\rho,T)$ by
\[
 \rho_-=\thinf \frac{n_0}{L^3},\qquad \rho_+=\thsup \frac{n_0}{L^3}.
\]

\begin{cor}\label{cor:temp}
Given any $0<\eps<1$, for all sufficiently small fixed densities $\rho>0$
(depending on $\eps$ and the interaction),
\[
 \rho_->0\quad\text{for }0<T\le(1-\eps)\id,\qquad
 \rho_+=0\quad\text{for }T\ge(1+\eps)\id.
\]
Consequently, both transition endpoints
\[
 T_-(\rho)=\sup\{t>0:\rho_-(T)>0\ \text{for all }0<T<t\},\qquad
 T_+(\rho)=\sup\{T>0:\rho_+(T)>0\},
\]
divided by $\id$, tend to $1$ as $\rho\downarrow 0$.
\end{cor}

\begin{remark}[Scope of Corollary~\ref{cor:temp}]
The lower assertion $\rho_->0$ for $T\le(1-\eps)\id$ follows directly from
Theorem~\ref{th:main} at $s=0$, since $F(T/\id)\ge 1-(1-\eps)^{3/2}>0$.
By contrast, smallness of the mean-square deviation in \eqref{eq:main}
alone only implies $\rho_+/\rho\to 0$ as $\rho\downarrow 0$ for $T\ge\id$,
and cannot yield exact vanishing $\rho_+=0$ at a fixed small density. The
upper assertion of Corollary~\ref{cor:temp} therefore uses an additional
cycle estimate (Proposition~\ref{pr:normal}) establishing $n_0=O(1)$
uniformly in the volume above $(1+\eps)\id$. Note also that we do not
deduce $\rho_-=\rho_+$ at each fixed pair $(\rho,T)$, nor that the set of
temperatures with positive condensation at fixed $\rho$ is a single
interval.
\end{remark}

\subsection{Relation to earlier work}
At fixed $T/\id>0$, the leading interaction correction to the
ideal-gas specific free energy is
\[
 4\pi a\bigl(2\rho^2-[\rho-\rho_c(T)]_+^2\bigr),\qquad
 \rho_c(T)=\zeta(3/2)(T/4\pi)^{3/2}.
\]
Seiringer's lower bound \cite[Theorem~1]{SeiringerF} includes hard
spheres. Yin proved the matching upper bound for bounded, piecewise
continuous potentials of compact support \cite[Theorem~1]{YinF}.
Basti, Boccato, Cenatiempo and Deuchert \cite[Theorem~1.1]{BBCD}
obtained an explicit error bound for nonnegative, radial, compactly
supported $L^3$ potentials. Neither of these upper bounds covers a hard
core. For the variational characterization of the scattering length,
see \cite[Appendix~C]{LYbook}.

In the rescaled units below, the interaction coefficient for $d\ge b$
is $J_b(d)=2d^2-(d-b)^2$, where $b=(T/\id)^{3/2}$. We show in
Section~\ref{sec:sharp} that the excess of the limiting fourth moment
over $J_b(d)$ is the variance of the squared modulus of the
low-momentum amplitude. We require
not only the free-energy expansion itself, but also its local equality
case (identifying the local state on bounded cubes as a mixture of
coherent states) and a version valid on auxiliary tori whose side length
is comparable to the healing length $K=(a\rho^{1/3})^{-1/2}$.

In the three-dimensional grand-canonical gas, Seiringer and Ueltschi
\cite[Eq.~(3)]{SU} proved exponential decay of the one-particle
density matrix above $\id$ with a relative temperature margin of order
$(a\rho^{1/3})^{1/2}$. Nam, Nguyen, Stuhl and Suhov
\cite[Theorem~1.1]{NNSS} reduced the coefficient in this sufficient
condition from approximately $5.09$ to $3.524$ at the same order. For the
purposes of Theorem~\ref{th:main} and Corollary~\ref{cor:temp}, any fixed
relative margin $T\ge(1+\delta)\id$ suffices, and we give a self-contained
derivation directly in the canonical ensemble in Section~\ref{sec:normal}.

For bounded potentials as above, the preprint \cite{Soft} gives a
uniform positive lower bound on the constant-orbital fraction for
$0<T\le\rho^2$ in its units. For hard spheres, \cite{HS} gives a
positive lower bound at a volume-independent positive temperature for
each sufficiently small fixed density. The first comparison changes a
matching endpoint in a short time interval \cite[Sections~1.2 and~9--10]{Soft}.
The second compares the laws of the remaining particles after deleting
a tagged midpoint \cite[Section~9.2]{HS}. Both use randomized paths of
cells and second-moment bounds. To reach temperatures of order $\id$
and recover the limiting fraction $1-(T/\id)^{3/2}$ below $\id$, we
separate the contribution of short permutation cycles from that of long
cycles that can participate in macroscopic reconnections. We isolate
disjoint marked segments of long cycles, expand
their remaining mutual interactions into strictly positive weights so that
the open endpoints can be compared without losing mass, and transport the
deleted particle across arbitrary distances along a multiscale randomized
path of good cubes (Section~\ref{sec:routes}).

\subsection{Units, rescaled model, and notation summary}\label{sec:units}
To work at unit particle density and remove factors of $4\pi$ from the
free heat kernel, we adopt $\ell=\rho^{-1/3}$ as the unit of length and
$4\pi/\ell^2$ as the unit of energy. In rescaled spatial coordinates
$\tilde x=x/\ell$, the periodic box becomes $\Lambda_S=(\R/S\Z)^3$ with
side length $S=L/\ell$ and volume $V=S^3=\rho L^3$, so that $N/V\to 1$ in
the thermodynamic limit. We set
\begin{equation}\label{eq:units}
 c=(4\pi)^{-1},\quad u=a/\ell=a\rho^{1/3},\quad K=u^{-1/2},\quad
 \beta=\frac{4\pi}{\ell^2 T},\quad
 b=\zeta(3/2)\beta^{-3/2}=\left(\frac{T}{\id}\right)^{3/2}.
\end{equation}
Let us check the scaling of the operators and kernels under \eqref{eq:units}:
\begin{itemize}
\item Since $-\Delta_x=\ell^{-2}(-\Delta_{\tilde x})
=(4\pi/\ell^2)c(-\Delta_{\tilde x})$, the rescaled kinetic energy
operator on bosonic Fock space $\bigoplus_{j\ge 0}L^2_{\mathrm{sym}}(\Lambda_S^j)$
is $\K=\mathrm d\Gamma(-c\Delta)$, where $\mathrm d\Gamma$ denotes second
quantization.
\item The rescaled pair potential is $v_u(x)=c\ell^2 v(\ell x)$, which has
finite range $R_u=R/\ell=(R/a)u$ and scattering length $u$ (since
$(-2c\Delta+v_u)\tilde f=0$ is equivalent to $(-2\Delta+\ell^2 v(\ell\cdot))\tilde f=0$,
whose exterior solution is $1-u/|x|$). For hard spheres, the rescaled
exclusion radius is $u=R_u$, and the pair interaction $\U$ is identically
zero on the rescaled Dirichlet form domain.
\item Because $H_{N,L}/T=(4\pi/(\ell^2 T))(\K+\U)=\beta H_N$, the inverse
temperature is $\beta$ in \eqref{eq:units}. The healing length $K=u^{-1/2}$
is the spatial scale at which the kinetic energy per particle $cK^{-2}\asymp u$
balances the leading mean-field interaction energy per particle $O(u)$.
\item Because $4\pi c=1$, the free heat kernel $e^{tc\Delta}(x,0)$ on $\R^3$
takes the clean form
\[
 g_t(x)=t^{-3/2}e^{-\pi|x|^2/t}.
\]
We use the same letter $g_t$ for its periodization
$\sum_{m\in\Z^3}g_t(x+Sm)$ on the torus $\Lambda_S$ (or on an auxiliary
torus when specified); the context will always make clear whether Euclidean
or periodic heat kernels are meant.
\end{itemize}

Let $H_j=\K+\U$ denote the rescaled Hamiltonian in the $j$-particle sector
(with $H=\bigoplus_{j\ge 0}H_j$ on Fock space), $Z_j=\tr e^{-\beta H_j}$
the $j$-particle canonical partition function (with $Z_0=1$), and
$F_j=-\beta^{-1}\log Z_j$ the canonical free energy. For any density matrix
$\sigma$ on bosonic Fock space, we write its free energy, one-particle
reduced density matrix (of trace $\langle\N\rangle_\sigma$), and local
expected particle number in a measurable region $D\subset\Lambda_S$ as
\[
 \F(\sigma)=\tr H\sigma+\beta^{-1}\tr(\sigma\log\sigma),\qquad
 \gamma_\sigma(x,y)=\langle a^*(y)a(x)\rangle_\sigma,\qquad
 n_\sigma(D)=\int_D\gamma_\sigma(x,x)\dd x .
\]
We also write $n_\sigma(x)=\gamma_\sigma(x,x)$ for the diagonal particle
density, and $\gamma_N$ for $\gamma_{\Gamma_N}$ in the canonical Gibbs
state $\Gamma_N=e^{-\beta H_N}/Z_N$. Since the constant orbital is
$V^{-1/2}$ on $\Lambda_S$, its expected occupation is
\begin{equation}\label{eq:zero}
 \frac{n_0}{V}=V^{-2}\iint_{\Lambda_S^2}\gamma_N(x,y)\dd x\dd y .
\end{equation}

Table~\ref{tab:scales} collects the principal parameters, spatial scales,
and the exact order in which limits are taken throughout the proof.

\begin{table}[!ht]
\centering
\small
\begin{tabular}{@{}lll@{}}
\toprule
Symbol & Definition / Role & Scale / Regime \\
\midrule
$u$ & Rescaled scattering length $a\rho^{1/3}$ & $u\downarrow 0$ (dilute limit) \\
$R_u$ & Rescaled interaction range $(R/a)u$ & $R_u\asymp u$ ($R_u=u$ for spheres) \\
$K$ & Healing length $u^{-1/2}$ & $1\ll K\ll S$ \\
$H$ & Coarse cube side, $H\in[AK,C_0AK]$ & $K\ll H\ll S$ ($A$ fixed large) \\
$r$ & Fine site side (Sections~\ref{sec:field}--\ref{sec:move}) & $1\ll r\ll K$ ($r\to\infty$ after $u\downarrow 0$) \\
$S,V$ & Rescaled torus side $L\rho^{1/3}$ and volume $S^3$ & $S\to\infty$, $N/V\to 1$ first \\
$\beta,b$ & Inverse temp.\ $4\pi/(\ell^2 T)$ and $(T/\id)^{3/2}=\zeta(3/2)\beta^{-3/2}$ & $\lim b>1$, $\lim b=1$ or $\lim b<1$ \\
$s_0$ & Endpoint separation threshold $u^{1/16}$ & $u\ll s_0\ll 1$ \\
$t_0,\eta$ & Arm duration factor ($P_1\asymp 2t_0r^2$) and mark density $\eta$ & Small fixed; sent to $0$ last \\
\bottomrule
\end{tabular}
\caption{Principal rescaled parameters and spatial hierarchy
$u\ll s_0\ll 1\ll r\ll K\ll H\ll S$. In the condensed regime
(Sections~\ref{sec:field}--\ref{sec:move}), limits are taken in the
strict order: (1) thermodynamic limit $S\to\infty$, $N/V\to 1$;
(2) dilute limit $u\downarrow 0$; (3) fine-site scale $r\to\infty$;
(4) auxiliary parameters $\eta,t_0\downarrow 0$ (with $t_0$ small for each $\eta$).}
\label{tab:scales}
\end{table}

\paragraph{Conventions on limits and constants.}
All asymptotic statements as $u\downarrow 0$ are understood to hold
\emph{after} the thermodynamic limit $S\to\infty$, $N/V\to 1$ (unless a
finite auxiliary torus is explicitly specified). Equivalently, for each
fixed pair $(u,\beta)$, one first takes $S$ sufficiently large and $N/V$
sufficiently close to $1$, and only then decreases $u$. Throughout the
paper, $C,c'>0$ denote positive constants whose values may change from line
to line; they may depend on the fixed interaction $v$ (or hard-sphere
parameter) and on fixed temperature or density margins (such as $\delta$),
while the kinetic coefficient $c=(4\pi)^{-1}$ is fixed throughout. Any
dependence on auxiliary parameters such as $A$, $r$, $t_0$, $\eta$, or $D_1$
is indicated explicitly by subscripts or stated in the surrounding text.

\subsection{Overview of the proof}\label{sec:overview}
By the sequential characterization of the outer limit and supremum in
\eqref{eq:main}, it suffices to consider sequences of densities
$\rho\downarrow 0$ and temperatures $T>0$ along which $\beta$ converges to
some limit $\beta_\infty\in[0,\infty]$ (and hence $b$ converges to
$b_\infty\in[0,\infty]$). The behavior splits cleanly into three regimes:
\begin{enumerate}
\item \emph{Normal regime ($\lim b>1$):} Section~\ref{sec:normal} proves
that for $b\ge 1+\delta$, $\gamma_N(x,y)$ decays exponentially in
$\dist(x,y)$ for small $u$ and large $S$, so $n_0=O(1)$. This yields both
the $T\ge(1+\eps)\id$ half of Corollary~\ref{cor:temp} and Theorem~\ref{th:main}
for $\lim b>1$.
\item \emph{Upper tail for $\lim b\le 1$:} When $\beta_\infty<\infty$,
Section~\ref{sec:end} bounds the relative entropy
$\D(\Gamma_N\Vert\tau_m)=o(V)$ against a massive ideal Bose gas $\tau_m$.
An exponential lower-tail estimate for the ideal occupation in a fixed
momentum annulus $\epsilon\le|p|\le 1/\epsilon$ then bounds the fraction
remaining in $|q|\le\kappa$ by $1-b+o(1)$ with high probability in the
stated limits. When $\lim b=1$, this forces $Y_L(\kappa)\to 0$ in probability.
When $\beta\to\infty$, the upper tail follows directly from $Y_L(\kappa)\le1$
and $b\to0$.
\item \emph{Condensed regime ($b\le 1-\delta$):} By \eqref{eq:zero} and
the upper tail just described, the entire difficulty reduces to proving the
sharp lower bound on the constant-orbital fraction:
\begin{equation}\label{eq:lower}
 \thinf\frac{n_0}{V}\ \ge\ 1-b-o(1)\qquad(u\downarrow 0),
\end{equation}
uniformly for $b\le 1-\delta$ (for any fixed $\delta>0$).
\end{enumerate}

The proof of \eqref{eq:lower} occupies Sections~\ref{sec:number}--\ref{sec:move}.
Figure~\ref{fig:roadmap} summarizes the logical architecture, which
proceeds in four conceptual stages:

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[font=\footnotesize,
  box/.style={draw=black!75,rounded corners=2.5pt,fill=white,align=center,
              inner sep=4.5pt,text width=4.05cm,line width=.55pt},
  core/.style={box,draw=motion,fill=tint,line width=.8pt},
  arr/.style={-{Stealth[length=4.5pt]},draw=black!70,line width=.65pt},
  marr/.style={-{Stealth[length=4.5pt]},draw=motion,line width=.8pt}]
  \node[box] (s2) at (-4.8,6.2) {\textbf{Sec.~\ref{sec:normal}: Normal phase}\\
    Renewal cycle bound\\$\gamma_N(x,y)\le Ce^{-c_1\dist}$};
  \node[box] (s3) at (0,6.2) {\textbf{Sec.~\ref{sec:number}: Particle numbers}\\
    $f(d)$ exists, $C^1$, convex\\$F_j-F_{j-1}\to f'(d)$};
  \node[box] (s4) at (4.8,6.2) {\textbf{Sec.~\ref{sec:free}: Free energy}\\
    $f(d)+p_\beta=uJ_b(d)+o(u)$\\Local coherent field $\phi$};
  \node[box] (s5) at (2.4,3.9) {\textbf{Sec.~\ref{sec:exchange}: Box exchange}\\
    Coarse upper/lower counts\\at healing scales $K,H$};
  \node[box] (s6) at (2.4,1.75) {\textbf{Sec.~\ref{sec:field}: Sparse fields}\\
    Path removal \& smoothing\\on sparse fine lists};
  \node[box] (s8) at (-2.4,-0.4) {\textbf{Sec.~\ref{sec:marks}: Marked segments}\\
    Disjoint regular arms\\\& endpoint separation};
  \node[box] (s7) at (2.4,-0.4) {\textbf{Sec.~\ref{sec:long}: Long-path mass}\\
    Bridge rerooting $\Rightarrow$ lower\\tails for long-cycle time};
  \node[core] (s9) at (-2.4,-2.65) {\textbf{Sec.~\ref{sec:open}: Open-end expansion}\\
    Freezing \& $W_{D'}>0$\\$\gamma_N\ge\int\!\sqrt{C_\Xi(x)C_\Xi(y)}\,\dd\kappa$};
  \node[box] (s10) at (2.4,-2.65) {\textbf{Sec.~\ref{sec:routes}: Good routes}\\
    Multiscale random path\\$\E[\1_{\rm both\ accepted}e^{\kappa_0 I}]\le C$};
  \node[core] (s12) at (-4.8,-5.4) {\textbf{Sec.~\ref{sec:end}: Main theorem}\\
    Relative-entropy upper tail\\$\Rightarrow$ Thm.~\ref{th:main} \& Cor.~\ref{cor:temp}};
  \node[core,text width=4.65cm] (s11) at (0.35,-5.4) {\textbf{Sec.~\ref{sec:move}: Deletion laws}\\
    Telescoping transport \& $L^2$ bound\\
    $\Rightarrow\ \thinf n_0/V\ge 1-b-o(1)$};
  \draw[arr] (s3.east) -- (s4.west);
  \draw[arr] (s3.south) -- ($(s5.north)+(-0.7,0)$);
  \draw[arr] (s4.south) -- ($(s5.north)+(0.7,0)$);
  \draw[arr] (s5.south) -- (s6.north);
  \draw[arr] (s6.south) -- (s7.north);
  \draw[arr] (s6.west) -| (s8.north);
  \draw[arr] (s7.west) -- (s8.east);
  \draw[marr] (s8.south) -- (s9.north);
  \draw[arr] (s9.east) -- (s10.west);
  \draw[marr] (s9.south) -- ++(0,-0.42) -| ($(s11.north)+(-0.9,0)$);
  \draw[marr] (s10.south) -- ++(0,-0.42) -| ($(s11.north)+(0.9,0)$);
  \draw[marr] (s11.west) -- (s12.east);
  \draw[arr] (s2.south) -- (s12.north);
\end{tikzpicture}
\caption{Logical architecture of the proof. Highlighted nodes mark the
central comparison steps leading from local equilibrium to off-diagonal
long-range order.}
\label{fig:roadmap}
\end{figure}

\paragraph{Stage 1: Thermodynamics, local equilibrium, and healing-scale counts (Sections~\ref{sec:number}--\ref{sec:exchange}).}
Section~\ref{sec:number} establishes existence, convexity, and continuous
differentiability of the specific canonical free energy $f(d)$, together
with the adjacent-sector limit $F_j-F_{j-1}\to f'(d)$ (which requires a
geometric radial-clearance deformation in the hard-sphere case to prove
that macroscopic vacancy occurs with high probability).
Section~\ref{sec:free} computes the dilute expansion
$f(d)=-p_\beta+uJ_b(d)+o(u)$ via a Jastrow-tilted displaced ideal gas
upper bound and a sharp local scattering lower bound, and proves that
equality forces local convergence to a mixture of coherent states with
amplitude $\phi(x)=\sqrt{d_0-b_\infty}\,\omega+\xi(x)$.
Section~\ref{sec:exchange} then exchanges particles in arbitrary families
of boxes of side $K$ or $H\asymp AK$ with independent auxiliary tori via a
unitary Fock-space rotation (preceded by a proximity removal that preserves
hard-core constraints). This yields upper density bounds, uniform
integrability of unit-cell counts, and a lower bound $(b+\delta/2)hH^3$
on the population of separated coarse cubes.

\paragraph{Stage 2: Transfer to sparse fine sites and long cycles (Sections~\ref{sec:field}--\ref{sec:marks}).}
To build macroscopic paths avoiding rare bad regions, we need exponential
lower-tail control on \emph{sparse} collections of fine cubes of side
$r\ll K$, not just coarse boxes of side $H$. Section~\ref{sec:field}
introduces a static external field $w$ supported on sparse fine lists,
proves Kato-type bridge bounds and path-removal smoothing estimates, and
derives exponential moment bounds at a time cut. Section~\ref{sec:long}
takes long permutation cycles passing through coarse cubes and reroutes
their roots into the fine probes (Lemma~\ref{le:long});
integrating the derivative of the perturbed partition function then yields
exponential lower tails for the time spent by long cycles in sparse probes.
Section~\ref{sec:marks} uses a multi-segment exponential estimate to show
that the probability that all $n$ sites of a balanced list fail the
neighborhood tests is at most $p_r^n$. These tests require regular
visiting paths, separated cut-phase endpoints, and a dense population
of disjoint marked segments of short diameter.

\paragraph{Stage 3: Positive expansion at the open ends (Section~\ref{sec:open}).}
In the Feynman--Kac representation of $\gamma_N(x,y)$, one distinguished
phase-zero vertex is split into an incoming position $x$ and an outgoing
position $y$. Rather than discarding or crudely bounding the residual
interactions between surviving marked arms (which would destroy the mass
on macroscopic paths), we first apply a deterministic iterative
\emph{freezing} protocol so that all surviving arms are regular, confined,
and separated from frozen paths without coupling the incoming and outgoing
bijections. We then expand the remaining mutual arm interactions into a
strictly positive sum over subsets $D'$ of arms (Lemma~\ref{le:positive}),
keeping the complementary ``free'' marks unconstrained except for pairwise
endpoint separation $>s_0$. By symmetry of $\gamma_N$ and the
arithmetic-geometric mean, this yields the fundamental Hellinger-type
lower bound \eqref{eq:hell},
\[
 \gamma_N(x,y)\ \ge\ \int\sqrt{C_\Xi(x)C_\Xi(y)}\,\dd\kappa(\Xi),
\]
where $C_\Xi(x)\dd x\,\dd\kappa(\Xi)$ is a submeasure of the \emph{closed}
canonical law indexed by the configuration $\Xi$ obtained upon deleting the
distinguished free mark's position.

\paragraph{Stage 4: Multiscale routing and comparison of deletion laws (Sections~\ref{sec:routes}--\ref{sec:move}).}
Averaging \eqref{eq:hell} over two distant small terminal cubes
$I_1\subset A_1$ and $I_2\subset A_2$ reduces \eqref{eq:lower} to finding
submeasures of the two deletion laws $\nu_1,\nu_2$ of mass approaching
$1-b$ and total variation distance $o(1)$. Section~\ref{sec:routes}
constructs a multiscale
randomized simple path of good sites connecting $A_1$ to $A_2$ whose two
independent draws have exponentially bounded encounter count
$\E[\1_{\rm both\ accepted}e^{\kappa_0 I}]\le C$, uniformly in the box
size $S$. Along this path $v_0,v_1,\dots,v_m$, Section~\ref{sec:move}
selects one retained free particle per site and tilts their conditional
densities so that, under Change~1, $v_0$ is kept and each $v_k$ moves to a
common target on edge $e_k$, whereas under Change~2, $v_m$ is kept and each
$v_{k-1}$ moves to the same edge target $e_k$. After deleting $v_0$ in
Change~1 and $v_m$ in Change~2, the resulting deletion laws match up to
$C_r s_0^3=o_u(1)$ independently of the path length $m$. A second-moment
calculation for the path-averaged likelihood ratio shows that neither
change alters the original projection by more than $o(1)$, completing the
proof of \eqref{eq:lower}.

\section{Cycles above the ideal temperature}\label{sec:normal}
In this section we establish exponential decay of $\gamma_N(x,y)$ and the
uniform bound $n_0=O(1)$ whenever $b=(T/\id)^{3/2}\ge 1+\delta$ for a
fixed $\delta>0$. Before proving the proposition, we record our conventions
for the symmetrized Feynman--Kac path representation, which will be used
throughout the paper.

\paragraph{The symmetrized Feynman--Kac representation.}
For the canonical permutation formula and the normalization of the
Wiener measures on a torus, see \cite[Appendix~A]{Ueltschi}.
In the rescaled units of Section~\ref{sec:units}, the canonical partition
function $Z_j=\tr_{L^2_{\mathrm{sym}}(\Lambda_S^j)}e^{-\beta H_j}$ is
represented as a sum over permutations $\pi\in S_j$ and an integral over
$j$ continuous trajectories $\omega_1,\dots,\omega_j:[0,\beta]\to\Lambda_S$
(called \emph{bridges} or \emph{legs} of duration $\beta$) with
$\omega_i(\beta)=\omega_{\pi(i)}(0)$:
\begin{equation}\label{eq:fk}
 Z_j=\frac{1}{j!}\sum_{\pi\in S_j}\int_{\Lambda_S^j}\dd x_1\cdots\dd x_j
     \int\prod_{i=1}^j \dd W^\beta_{x_i,x_{\pi(i)}}(\omega_i)\,
     \mathcal W_{\mathrm{int}}(\omega_1,\dots,\omega_j).
\end{equation}
Here $W^t_{x,y}$ denotes the unnormalized free Brownian bridge measure on
$\Lambda_S$ of diffusivity $c=(4\pi)^{-1}$ and duration $t$, whose total
mass is the periodic heat kernel $g_t(x-y)$. For a bounded nonnegative pair
potential $v_u$, the interaction weight is
\[
 \mathcal W_{\mathrm{int}}(\omega_1,\dots,\omega_j)
 =\exp\!\left(-\sum_{1\le a<b\le j}\int_0^\beta
               v_u\big(\omega_a(s)-\omega_b(s)\big)\dd s\right)\in(0,1],
\]
evaluated at equal times $s\in[0,\beta]$ modulo $\beta$. In the hard-sphere
case, $\mathcal W_{\mathrm{int}}$ is the indicator that the $j$-particle
trajectory remains inside the open allowed set
$\{\dist_{\Lambda_S}(\omega_a(s),\omega_b(s))>u\text{ for all }a<b\}$
for all $s\in[0,\beta]$; this corresponds to the killed Dirichlet heat
semigroup, equivalently the monotone limit under smooth interior exhaustion
of the allowed domain.

Decomposing $\pi$ into disjoint cycles joins consecutive bridges into
closed loops: a \emph{cycle of length $k$} consists of $k$ bridges
concatenated into a periodic trajectory of \emph{duration} $k\beta$,
returning to its starting point at $t=k\beta$. Interactions occur between
any two distinct legs at equal phase modulo $\beta$, including distinct
legs belonging to the same cycle. Because the closed path law is invariant
under time shifts, a \emph{time cut} (the phase $s\in[0,\beta)$ where legs
begin and end) may be moved freely by relabelling. At a time cut, a vertex
where one leg ends and the next leg of the same cycle starts is counted as
a single particle position; equivalently, distinct legs are tested for
interaction on the open time intervals $(0,\beta)$ and the allowed
configurations are imposed at the cuts. Under the normalization $1/j!$ in
\eqref{eq:fk}, an unrooted cycle of length $k$ carries the cyclic symmetry
factor $1/k$, whereas once a distinguished vertex (a \emph{root}) is chosen
on the cycle, this factor $1/k$ cancels.

\begin{prop}\label{pr:normal}
Suppose $b\ge 1+\delta$ for a fixed $\delta>0$. Then there exist positive
constants $C,c_1$ (which may depend on the fixed parameters $u,\beta$, the
interaction, and $\delta$) such that, for all sufficiently small $u$ and
all sufficiently large boxes at fixed $(u,\beta)$,
\[
 0\le\gamma_N(x,y)\le C e^{-c_1\dist(x,y)}
\]
for almost every $(x,y)\in\Lambda_S^2$. In particular, $n_0=O(1)$ uniformly
in the volume, and hence $\rho_+=0$.
\end{prop}

\begin{proof}
We divide the proof into six steps: (1) deriving a lower renewal inequality
for $Z_j$ and an upper cycle expansion for $\gamma_N$; (2) establishing
a priori bounds on $Z_j(\beta)$ and $Z_j(\beta/2)$; (3) bounding the
half-period relative entropy of a bath particle; (4) bounding contacts
between an inserted cycle and the bath; (5) bounding self-contacts of an
inserted cycle; and (6) solving the renewal inequality to deduce
exponential decay.

\partproof{Step 1: Cycle renewal lower bound and open-path upper bound}
For $1\le k\le j$, define $A_{j-k,k}\in[0,1]$ as the probability under the
product of the $(j-k)$-particle canonical path law and an independent
uniformly rooted Euclidean Brownian bridge of duration $k\beta$ (starting
and ending at its root $x_1\in\Lambda_S$ and projected to $\Lambda_S$) that
the $k$ legs of the inserted bridge stay at distance greater than $R_u$
from all $j-k$ legs of the bath and from one another at all equal phases
modulo $\beta$. We claim that
\begin{equation}\label{eq:renew}
 \frac jV Z_j\ge\sum_{k=1}^j(k\beta)^{-3/2} A_{j-k,k}Z_{j-k},
 \qquad 0\le\gamma_N(x,y)\le\sum_{k=1}^N\frac{Z_{N-k}}{Z_N}
                                      g_{k\beta}(x-y).
\end{equation}

To verify the first inequality, decompose the permutation sum in
\eqref{eq:fk} according to the length $k\in\{1,\dots,j\}$ of the cycle
containing label $1$. There are $(j-1)!/(j-k)!$ ordered choices for the
remaining $k-1$ labels in this cycle, and the permutation of the remaining
$j-k$ labels ranges over $S_{j-k}$. Thus the prefactor $1/j!$ factors as
\[
 \frac{1}{j!}\cdot\frac{(j-1)!}{(j-k)!}=\frac{1}{j}\cdot\frac{1}{(j-k)!},
\]
where $1/(j-k)!$ supplies the normalization for the $(j-k)$-particle bath
partition function $Z_{j-k}$. For a lower bound, restrict the closed
$k$-cycle to zero winding on $\Lambda_S$ (which replaces the periodic heat
kernel $g_{k\beta}(0)$ by its Euclidean value $(k\beta)^{-3/2}$), and
lower-bound the interaction weight between the $k$-cycle and the bath
(as well as its self-interaction) by the indicator of the avoidance event
defining $A_{j-k,k}$. Integrating the root $x_1$ over $\Lambda_S$ yields a
volume factor $V$, giving the first inequality of \eqref{eq:renew}.

For the second inequality, recall that the trace-$N$ reduced density
matrix $\gamma_N(x,y) = N\tr_{2,\dots,N}\Gamma_N(x,\cdot;y,\cdot)$ arises
by opening the path of label $1$ with start fixed at $x$ and end fixed at
$y$. Its open cycle of length $k$ again has $(N-1)!/(N-k)!$ ordered
choices for the $k-1$ intermediate labels, and the prefactor
$N/N!=1/(N-1)!$ leaves $1/(N-k)!$ for the $(N-k)$-particle bath. Because
the interaction weight is nonnegative and at most $1$, discarding all
interactions incident to the open cycle (both with the bath and with itself)
leaves the free torus bridge mass $g_{k\beta}(x-y)$ times $Z_{N-k}$, which
yields the second inequality of \eqref{eq:renew} upon dividing by $Z_N$.

\partproof{Step 2: A priori bounds on $Z_j(\beta)$ and $Z_j(\beta/2)$}
We work uniformly over $1\le j\le N$ at sufficiently large $S$ (so that
$N/V\le 3/2$). Since $b=\zeta(3/2)\beta^{-3/2}\ge 1+\delta>1$, we have
$\beta\le \zeta(3/2)^{2/3}$. Put $W=V\beta^{-3/2}$, so that
$N/W=(N/V)\beta^{3/2}\le \frac32\zeta(3/2)<4$. We claim that there exist
constants $c',C>0$ (independent of $j,N,S,u,\beta$ in this range) such that
for small $u$ and large $S$,
\begin{equation}\label{eq:Zbounds}
 \frac{(c'W)^j}{j!}\le Z_j(\beta),\qquad
 Z_j(\beta/2)\le\frac{(CW)^j}{j!}.
\end{equation}

For the lower bound, set $d=\max(2R_u,\sqrt\beta/100)$. Inside $\Lambda_S$,
pack disjoint cubes of side $d$ arranged on a lattice of spacing $2d$, so
that distinct cubes are separated by gaps of width at least $d\ge 2R_u>R_u$
(including across the periodic boundary). The number of such cubes is
$M=\lfloor S/(2d)\rfloor^3$, which for large $S$ satisfies
$M\ge V/(27d^3)$. Since $\beta^{3/2}\le\zeta(3/2)$ and $R_u=O(u)$,
we have $27d^3=27\max((2R_u)^3,\beta^{3/2}/10^6)\le 1/3$ for small $u$,
uniformly in $\beta$. Thus $M\ge 3V\ge 2N\ge 2j$.
Restrict the trace in $Z_j(\beta)$ to the identity permutation with the $j$
particles confined by Dirichlet boundary conditions to $j$ distinct cubes.
Because the gaps exceed $R_u$, no pair interaction occurs. There are
$\binom{M}{j}\ge (M/2)^j/j!$ choices of $j$ cubes (using $M-m\ge M/2$ for
$0\le m<j$), and the one-particle Dirichlet heat trace on a cube of side
$d$ is
\[
 \left(\sum_{n=1}^\infty e^{-\beta c\pi^2 n^2/d^2}\right)^3
 \ge c_0\left(\frac{d}{\sqrt\beta}\right)^3
\]
because $d/\sqrt\beta\ge 1/100$ (for $d/\sqrt\beta\le 1$, the $n=1$ term is
bounded below by a constant, while for $d/\sqrt\beta\ge 1$, the sum is
comparable to the Gaussian integral $\int_0^\infty e^{-\beta c\pi^2 x^2/d^2}\dd x$).
Combining these bounds cancels $d^3$:
\[
 Z_j(\beta)\ge\frac{(M/2)^j}{j!}\Big(c_0(d/\sqrt\beta)^3\Big)^j
 \ge\frac{1}{j!}\left(\frac{c_0}{54}V\beta^{-3/2}\right)^j
 =\frac{(c'W)^j}{j!}.
\]

For the upper bound, dropping the repulsive pair interaction (or removing
the hard-core Dirichlet restriction) gives $Z_j(\beta/2)\le Z_j^{\mathrm{id}}(\beta/2)$.
The ideal grand-canonical partition function at fugacity $z\in(0,1)$ and
inverse temperature $\beta/2$ satisfies
\[
 \sum_{m=0}^\infty z^m Z_m^{\mathrm{id}}(\beta/2)
 =\exp\!\left(\sum_{r=1}^\infty\frac{z^r}{r}V g_{r\beta/2}(0)\right).
\]
Since the periodic heat kernel at the origin
$g_t(0)=V^{-1}\sum_{q\in(2\pi/S)\Z^3}e^{-tc|q|^2}$ is decreasing in $t>0$
and approaches $(\beta/2)^{-3/2}=2^{3/2}\beta^{-3/2}$ at $t=\beta/2$ for
large $S$, we have $V g_{r\beta/2}(0)\le V g_{\beta/2}(0)\le 4W$ for all
$r\ge 1$. Choose $z=j/(10W)$. Using $j\le N$ and $N/W<4$, we have
$z\le 2/5$, so $\sum_{r=1}^\infty z^r/r\le z/(1-z)\le \frac53 z$, and
hence $\log\sum_{m\ge 0}z^m Z_m^{\mathrm{id}}(\beta/2)\le CWz$. Extracting
the $j$th nonnegative term and using $j!\le j^j$ yields
\[
 Z_j(\beta/2)\le z^{-j}e^{CWz}
 =\left(\frac{10W}{j}\right)^j e^{Cj/10}
 \le\frac{(C'W)^j}{j!},
\]
proving \eqref{eq:Zbounds}.

\partproof{Step 3: Half-period relative entropy of a bath particle}
Under the $j$-particle canonical path law at inverse temperature $\beta$,
consider the lifted increment path
$\Delta\omega_i(s)=\tilde\omega_i(s)-\tilde\omega_i(0)$ for
$s\in[0,\beta/2]$ of each particle $i\in\{1,\dots,j\}$ (where
$\tilde\omega_i$ is the continuous lift of $\omega_i$ to $\R^3$). We claim
that the marginal law $\nu_1$ of $\Delta\omega_1$ has relative entropy at
most $C$ with respect to the free Brownian motion law $\mu_{\mathrm{free}}$
of diffusivity $c$ on $[0,\beta/2]$:
\begin{equation}\label{eq:halfent}
 H(\nu_1\Vert\mu_{\mathrm{free}})\le C .
\end{equation}

To prove \eqref{eq:halfent}, let $K_t(X,Y)$ denote the symmetrized
$j$-particle interacting heat kernel on $\Lambda_S^j$,
$K_t(X,Y)=\frac{1}{j!}\sum_{\pi\in S_j}\langle X,e^{-t H_j}\pi Y\rangle$,
and let $\pi_j(\dd X)=K_\beta(X,X)\dd X/Z_j(\beta)$ be the marginal law of
the particle positions at the initial cut $s=0$. Let $\Prob_{\mathrm{half}}$
be the law of the $j$-particle path restricted to $[0,\beta/2]$, with
initial configuration $X=\omega(0)$ and midpoint configuration
$Y=\omega(\beta/2)$. Because integrating out the complementary half-period
$[\beta/2,\beta]$ yields the kernel $K_{\beta/2}(Y,X)$, the Radon--Nikodym
density of $\Prob_{\mathrm{half}}$ with respect to the reference measure
$\pi_j(\dd X)\otimes\Prob_X^{\mathrm{free}}(\dd\omega_{[0,\beta/2]})$
(consisting of initial positions drawn from $\pi_j$ followed by $j$
independent free Brownian motions on $[0,\beta/2]$) is
\[
 \frac{\dd\Prob_{\mathrm{half}}}{\dd(\pi_j\otimes\Prob^{\mathrm{free}})}
 =\mathcal W_{\mathrm{int}}(\omega_{[0,\beta/2]})\,
  \frac{K_{\beta/2}(Y,X)}{K_\beta(X,X)}.
\]
Since $\mathcal W_{\mathrm{int}}\le 1$, its logarithm is nonpositive.
Moreover, because $e^{-(\beta/2)H_j}=(e^{-(\beta/4)H_j})^2$ is positive
semidefinite and symmetric, Cauchy--Schwarz for its integral kernel gives
$K_{\beta/2}(Y,X)\le K_{\beta/2}(X,X)^{1/2}K_{\beta/2}(Y,Y)^{1/2}$.
Under $\Prob_{\mathrm{half}}$, time-shift invariance ensures that $X$ and
$Y$ have the same marginal distribution $\pi_j$. Taking logarithms,
integrating against $\Prob_{\mathrm{half}}$, and applying Jensen's
inequality to the concave function $\log$ yields
\begin{align*}
 H(\Prob_{\mathrm{half}}\Vert\pi_j\otimes\Prob^{\mathrm{free}})
 &\le \int\log\frac{K_{\beta/2}(X,X)^{1/2}K_{\beta/2}(Y,Y)^{1/2}}
                   {K_\beta(X,X)}\,\dd\Prob_{\mathrm{half}}
  =\int\log\frac{K_{\beta/2}(X,X)}{K_\beta(X,X)}\,\dd\pi_j(X) \\
 &\le \log\int\frac{K_{\beta/2}(X,X)}{K_\beta(X,X)}\,
              \frac{K_\beta(X,X)\dd X}{Z_j(\beta)}
  =\log\frac{Z_j(\beta/2)}{Z_j(\beta)}\le Cj,
\end{align*}
where the last inequality follows directly from \eqref{eq:Zbounds}.
Projecting $(X,\omega_{[0,\beta/2]})$ to the $j$-tuple of lifted increments
$(\Delta\omega_1,\dots,\Delta\omega_j)$ cannot increase relative entropy
(data-processing inequality). Under the reference measure
$\pi_j\otimes\Prob^{\mathrm{free}}$, these increments are independent with
product law $\mu_{\mathrm{free}}^{\otimes j}$. By superadditivity of
relative entropy against a product measure and permutation symmetry among
the $j$ particles,
\[
 j\,H(\nu_1\Vert\mu_{\mathrm{free}})
 =\sum_{i=1}^j H(\nu_i\Vert\mu_{\mathrm{free}})
 \le H(\Prob_{\mathrm{inc}}\Vert\mu_{\mathrm{free}}^{\otimes j})\le Cj,
\]
which divides by $j$ to give \eqref{eq:halfent}.

\partproof{Step 4: Contacts between the inserted cycle and the bath}
We now bound the probability that the inserted Euclidean bridge of duration
$k\beta$ comes within distance $R_u$ of any of the $j-k$ bath particles at
equal phase modulo $\beta$. Split each period $[0,\beta]$ into its two
halves $[0,\beta/2]$ and $[\beta/2,\beta]$; by time reversal it suffices to
bound one half-leg of the inserted bridge against one half-period of a bath
particle.

Consider a half-leg of duration $\beta/2$ on a Euclidean Brownian bridge
from $0$ to $0$ of duration $k\beta$ ($k\ge 1$). Conditioning on its
increment $w$ at time $\beta/2$, the remaining bridge of duration
$(k-1/2)\beta$ has transition density $g_{(k-1/2)\beta}(-w)$. Hence the
Radon--Nikodym density of the inserted half-leg increment relative to free
Brownian motion $\mu_{\mathrm{free}}$ of diffusivity $c$ on $[0,\beta/2]$ is
\[
 \frac{g_{(k-1/2)\beta}(-w)}{g_{k\beta}(0)}
 =\left(\frac{k}{k-1/2}\right)^{3/2}e^{-\pi|w|^2/((k-1/2)\beta)}
 \le 2^{3/2}.
\]
In particular, its relative entropy against $\mu_{\mathrm{free}}$ is at
most $\log(2^{3/2})$. Since the inserted bridge is independent of the bath,
the joint law of the inserted half-leg increment and a bath particle's
half-period increment has relative entropy at most $C+\log(2^{3/2})$
against $\mu_{\mathrm{free}}\otimes\mu_{\mathrm{free}}$ by \eqref{eq:halfent}.
Projecting to the difference $D_s$ of these two lifted increments yields a
law $P$ satisfying $H(P\Vert Q)\le C'$, where $Q$ is the law of a free
Brownian motion $B_s$ of diffusivity $2c$ on $[0,\beta/2]$ starting at $0$.

Define successive exit times of $B$ at radius $R_u$ inductively by
$\tau_0=0$ and $\tau_m=\inf\{s>\tau_{m-1}:|B_s-B_{\tau_{m-1}}|=R_u\}$,
and let $J=\max\{m\ge 0:\tau_m\le\beta/2\}$ be the number of such exits
during $[0,\beta/2]$. By Brownian scaling and the strong Markov property,
the increments $\tau_m-\tau_{m-1}$ are i.i.d.\ copies of $R_u^2\sigma$,
where $\sigma$ is the first exit time of a diffusivity-$2c$ Brownian motion
from the unit ball. For any $m\ge 1$, Markov's inequality at exponent
$R_u^{-2}$ gives
\[
 Q(J\ge m)=Q(\tau_m\le\beta/2)
 \le e^{\beta/(2R_u^2)}\E_Q[e^{-\tau_m/R_u^2}]
 =e^{\beta/(2R_u^2)}\big(\E e^{-\sigma}\big)^m.
\]
Put $\theta_0=\E e^{-\sigma}\in(0,1)$ and $\alpha_0=\frac12\log(1/\theta_0)>0$.
Summing the geometric series yields
$\E_Q[e^{\alpha_0 J}]\le 1+C e^{\beta/(2R_u^2)}$, and the entropy
(Donsker--Varadhan) inequality
$\E_P[J]\le\alpha_0^{-1}\big(H(P\Vert Q)+\log\E_Q[e^{\alpha_0 J}]\big)$
implies
\[
 \E_P[J]\le C\left(1+\frac{\beta}{R_u^2}\right).
\]
By construction, every point $D_s$ ($s\in[0,\beta/2]$) lies within distance
$R_u$ of one of the $J+1$ points $D_{\tau_0},\dots,D_{\tau_J}$. Consequently,
the $R_u$-neighborhood of the trajectory $\{D_s:0\le s\le\beta/2\}$ is
covered by $J+1$ balls of radius $2R_u$, whose total volume is at most
$C R_u^3(J+1)$. For fixed increments and bath positions, the inserted
half-leg meets the bath particle within distance $R_u$ on $[0,\beta/2]$
only if the difference of their starting positions falls in this swept
neighborhood. Because the root of the inserted bridge is uniform on
$\Lambda_S$ and independent of both increments and of the bath, averaging
over this root produces a contact probability at most
$V^{-1}CR_u^3(1+\E_P[J])\le CV^{-1}(R_u^3+\beta R_u)$ per half-leg and
bath particle. Summing over all $2k$ half-legs and all $j-k\le N$ bath
particles (with $N/V\le 3/2$) bounds the total bath-contact probability by
\[
 Ck(R_u^3+\beta R_u).
\]

\partproof{Step 5: Self-contacts of the inserted cycle}
When $\beta^{3/2}\ge 1/2$, we claim that for every fixed $k\ge 1$ the
probability that two distinct legs of the inserted $k$-cycle come within
distance $R_u$ of each other at equal phase is $O_k(u)$ (with $O_k$
depending on $k$ and the interaction).

Fix two distinct legs on the $k$-cycle separated by circular index distance
$a'$, where $1\le a'\le k/2$ (so the shorter arc between them has duration
$a'\beta\le k\beta/2$). Partition the phase interval $[0,\beta]$ into
$M_{\mathrm{bin}}=\lceil\beta/R_u^2\rceil=O(\beta/R_u^2)$ equal bins of
duration $\delta_b\le R_u^2$. Fix one bin $[s_0,s_0+\delta_b]$. The union
of the two corresponding bin intervals on the two legs together with the
intervening shorter-arc gap between them occupies a subinterval of the
$k$-cycle of total duration $a'\beta+\delta_b\le \frac12 k\beta+R_u^2$.
Since $\beta\ge 2^{-2/3}$, we have $R_u^2\le k\beta/8$ for small $u$, so
this observed subinterval has duration at most $5k\beta/8$, leaving a
complementary arc of duration at least $3k\beta/8$. As in Step~4, leaving
the complementary arc unconditioned shows that the bridge increments on the
observed subinterval have Radon--Nikodym density at most $(8/3)^{3/2}$
relative to free Brownian motion.

Under free Brownian motion, the two bin increments and the intervening gap
displacement (of duration $a'\beta-\delta_b\ge a'\beta/2\ge\beta/2$) are
mutually independent. Conditional on the two bin increments—which have
diameters $D_1,D_2$—the spatial separation between the two legs at the
start of the bin is a Gaussian random variable of variance proportional to
$a'\beta-\delta_b$, so its density on $\R^3$ is bounded by
$C(a'\beta)^{-3/2}\le C\beta^{-3/2}$ (and on $\Lambda_S$ by the same bound
plus $o(1)$ for large $S$). For a contact within distance $R_u$ to occur
during the bin, this starting separation must lie in the ball of radius
$R_u+D_1+D_2$. Integrating the bounded density over that ball and using
$\E[(R_u+D_1+D_2)^3]\le CR_u^3$ (by Brownian scaling on bins of duration
$\le R_u^2$) bounds the contact probability in one bin by
$C\beta^{-3/2}R_u^3$. Summing over the $O(\beta/R_u^2)$ bins and the
$\binom{k}{2}$ pairs of legs gives a total self-contact probability at most
$Ck^2\beta^{-1/2}R_u=O_k(u)$, since $\beta\ge 2^{-2/3}$ and $R_u=(R/a)u$.

\partproof{Step 6: Solving the renewal inequality and exponential decay}
We now deduce a geometric bound $Z_{N-k}/Z_N\le C z^k$ for some $z\in(0,1)$,
splitting into two cases depending on $\beta$.

\emph{Case 1: $\beta^{3/2}<1/2$.} For $k=1$ there is no self-contact, and
Step~4 gives $A_{j-1,1}\ge 1-C(R_u^3+\beta R_u)\ge 1-Cu$ uniformly in
$1\le j\le N$ (since $\beta<2^{-2/3}$). Retaining only the singleton term
$k=1$ in \eqref{eq:renew} yields
\[
 \frac{Z_{j-1}}{Z_j}\le \frac{j}{V}\,\frac{\beta^{3/2}}{1-Cu}
 \le \frac{N}{V}\,\frac{1}{2(1-Cu)}.
\]
Since $N/V\to 1$, for sufficiently small $u$ and large $S$ the right-hand
side is at most $z:=3/4<1$ for every $1\le j\le N$. Iterating gives
$Z_{N-k}/Z_N\le z^k$ for all $0\le k\le N$.

\emph{Case 2: $\beta^{3/2}\ge 1/2$.} Since $b=\zeta(3/2)\beta^{-3/2}\ge 1+\delta$,
$\beta$ lies in the compact interval
$[2^{-2/3},(\zeta(3/2)/(1+\delta))^{2/3}]$, and
$\sum_{k=1}^\infty(k\beta)^{-3/2}=b\ge 1+\delta$. We may therefore choose
a finite integer $M\ge 1$ and a number $z\in(0,1)$ (uniformly on this
compact interval) such that
\[
 \sum_{k=1}^M z^k(k\beta)^{-3/2} > 1+\frac{\delta}{2}.
\]
By Steps~4 and~5, for all $1\le k\le M$ and all $k\le j\le N$ we have
$A_{j-k,k}\ge 1-C_M u$. Hence, for sufficiently small $u$ and large $S$
(so that $N/V$ is sufficiently close to $1$), the sum
$S_M:=\sum_{k=1}^M z^k(k\beta)^{-3/2}(1-C_M u)$ strictly exceeds $N/V$,
and thus exceeds $j/V$ for all $1\le j\le N$. Define the probability
weights
\[
 p_k=\frac{z^k(k\beta)^{-3/2}(1-C_M u)}{S_M}\qquad(1\le k\le M),
\]
so that $p_k>0$ and $\sum_{k=1}^M p_k=1$. Setting $Y_j'=z^j Z_j$, the first
inequality of \eqref{eq:renew} implies
\begin{equation}\label{eq:Yrec}
 Y_j'\ge \frac{V}{j}\sum_{k=1}^{\min(j,M)}
         z^k(k\beta)^{-3/2}(1-C_M u)Y_{j-k}'
     \ge \sum_{k=1}^{\min(j,M)} p_k Y_{j-k}'
     \qquad(1\le j\le N).
\end{equation}
Fix any $j_0\in\{0,\dots,N\}$. Using only the $k=1$ term in \eqref{eq:Yrec}
iteratively shows that $Y_{j_0+r}'\ge p_1^r Y_{j_0}'\ge p_1^M Y_{j_0}'$ for
all $0\le r\le\min(M,N-j_0)$ (since $p_1\le 1$). For $j>j_0+M$, strong induction via
\eqref{eq:Yrec} gives
\[
 Y_j'\ge \sum_{k=1}^M p_k Y_{j-k}'
     \ge \left(\sum_{k=1}^M p_k\right)p_1^M Y_{j_0}'=p_1^M Y_{j_0}'.
\]
Evaluating at $j=N$ and $j_0=N-k$ yields
$Z_{N-k}/Z_N=z^k Y_{N-k}'/Y_N'\le p_1^{-M}z^k=Cz^k$.

\emph{Exponential decay of $\gamma_N(x,y)$.}
Substitute $Z_{N-k}/Z_N\le Cz^k$ into the second inequality of
\eqref{eq:renew} and expand the periodic heat kernel over image
displacements $w\in x-y+S\Z^3$:
\[
 \gamma_N(x,y)\le C\sum_{k=1}^N\sum_{w\in x-y+S\Z^3}
 (k\beta)^{-3/2}\exp\!\left(-k|\log z|-\frac{\pi|w|^2}{k\beta}\right).
\]
By the arithmetic-geometric mean inequality,
\[
 \frac{1}{2}k|\log z|+\frac{\pi|w|^2}{k\beta}
 \ge \sqrt{\frac{2\pi|\log z|}{\beta}}\,|w|=:c_1'|w|,
\]
so the exponent is bounded above by $-\frac12 k|\log z|-c_1'|w|$. Summing
first over $k\ge 1$ produces a finite constant depending on $(z,\beta)$.
Since every image displacement satisfies $|w|\ge\dist(x,y)$, splitting
$c_1'|w|=c_1|w|+(c_1'-c_1)|w|$ with $c_1=c_1'/2$ gives
\[
 \gamma_N(x,y)\le C' e^{-c_1\dist(x,y)}\sum_{w\in x-y+S\Z^3}e^{-c_1|w|}
 \le C'' e^{-c_1\dist(x,y)},
\]
where the lattice sum is uniformly bounded in $S\ge 1$. Finally, integrating
this bound in \eqref{eq:zero} yields
\[
 n_0=\frac{1}{V}\iint_{\Lambda_S^2}\gamma_N(x,y)\dd x\dd y
    \le C''\int_{\Lambda_S}e^{-c_1\dist(x,0)}\dd x
    \le C''\int_{\R^3}e^{-c_1|x|}\dd x=O(1),
\]
completing the proof of Proposition~\ref{pr:normal}.
\end{proof}

\section{Comparison of particle numbers}\label{sec:number}
Throughout this section we work at fixed $\beta>0$ and fixed small $u>0$;
all constants $C,c'$ may depend on both parameters (as well as the
interaction). Fix a finite density ceiling $D>2$ (which will be chosen in
Section~\ref{sec:slope} independently of $u$) and assume $u$ is small
enough that disjoint cubes separated by more than the interaction range
$R_u$ can accommodate densities up to $4D$.

The goal of this section is to establish the existence, convexity, and
continuous differentiability of the specific canonical free energy $f(d)$,
together with the local chemical-potential limit $F_j-F_{j-1}\to f'(d)$.
This adjacent-sector control is needed later in Sections~\ref{sec:free}
and~\ref{sec:exchange} to compare states of slightly different particle
numbers without losing precision in the free energy.

\begin{lemma}\label{le:thermo}
For $0<d<D$, the thermodynamic limit
\[
 f(d)=\lim_{\substack{j/V\to d\\ S\to\infty}}\frac{F_j}{V}
\]
exists and is a convex function of $d$. For any sequence of
translation-invariant Fock states $\sigma$ on $\Lambda_S$ ($S\to\infty$)
with mean density $\langle\N\rangle_\sigma/V\to d$ and bounded specific
energy $\langle H\rangle_\sigma/V\le C$, we have the upper comparison
\[
 f(d)\le\liminf_{S\to\infty}\frac{\F(\sigma)}{V}.
\]
Moreover, $f$ is continuously differentiable on $(0,D)$, and
\begin{equation}\label{eq:adj}
 \lim_{\substack{j/V\to d\\ S\to\infty}}(F_j-F_{j-1})=f'(d).
\end{equation}
\end{lemma}

\begin{proof}
Because the proof combines three distinct arguments—a geometric
cutting-and-tiling construction for existence and convexity, a singleton
insertion-deletion argument for bounded potentials, and a geometric
vacancy-creation argument for hard spheres—we organize it into seven steps.

\partproof{Step 1: A priori free-energy and energy bounds}
We first verify that $|F_j|\le CV$ and $\langle H_j\rangle_{\Gamma_j}\le CV$
uniformly for $0\le j\le 2DV$ and large $S$.

For the lower bound on $F_j$, because $\U\ge 0$ (or by restricting to the
hard-core domain), $H_j\ge\K_j$. Comparing the canonical state $\Gamma_j$
against the noninteracting grand-canonical Gibbs state at chemical
potential $-1$ (with Hamiltonian $\K+\N$) yields
\[
 F_j=\F(\Gamma_j)\ge\langle\K\rangle_{\Gamma_j}-\beta^{-1}\mathcal S(\Gamma_j)
    \ge -j-\beta^{-1}\log\tr_{\mathcal F}e^{-\beta(\K+\N)}
    =-j-V P^{\mathrm{id}}(\beta,-1)\ge -CV.
\]
For the upper bound on $F_j$, our small-$u$ hypothesis allows us to pack
$j\le 2DV$ disjoint cubes of fixed side $d_0$ separated by gaps exceeding
$R_u$ inside $\Lambda_S$. Placing one particle in the lowest Dirichlet
eigenstate of each of $j$ distinct cubes gives a valid $j$-particle trial
state of energy $O(j)$ and entropy $0$, so $F_j\le CV$.

For the canonical energy bound, apply the Gibbs variational principle at
inverse temperature $\beta/2$ to the noninteracting Hamiltonian $\K$ and
the interacting state $\Gamma_j$. Using $\langle\K\rangle_{\Gamma_j}\le
\langle H_j\rangle_{\Gamma_j}$ and
$\beta^{-1}\mathcal S(\Gamma_j)=\langle H_j\rangle_{\Gamma_j}-F_j(\beta)$,
we find
\[
 F_j^{\mathrm{id}}(\beta/2)
 \le \langle\K\rangle_{\Gamma_j}-\frac{2}{\beta}\mathcal S(\Gamma_j)
 \le \langle H_j\rangle_{\Gamma_j}
     -2\big(\langle H_j\rangle_{\Gamma_j}-F_j(\beta)\big)
 =2F_j(\beta)-\langle H_j\rangle_{\Gamma_j}.
\]
Rearranging gives
$\langle H_j\rangle_{\Gamma_j}\le 2F_j(\beta)-F_j^{\mathrm{id}}(\beta/2)\le CV$
for $0\le j\le 2DV$.

\partproof{Step 2: Cutting, dephasing, and tiling}
Let $\sigma$ be a sequence of translation-invariant Fock states on
$\Lambda_S$ ($S\to\infty$) with mean density $\langle\N\rangle_\sigma/V\to d$
and bounded specific energy $\langle H\rangle_\sigma/V\le C$. We convert
$\sigma$ into a Dirichlet trial state on $\Lambda_S$ and then tile a much
larger torus, taking care to accommodate fluctuating particle numbers.

\emph{Cutting to Dirichlet boundary conditions.}
Choose a smooth angle function $\theta:\Lambda_S\to[0,\pi/2]$ that
vanishes identically in a neighborhood of the torus boundary seam (the
faces of $[0,S]^3$), equals $\pi/2$ at all points at distance at least
$\sqrt S$ from the seam, and satisfies $|\nabla\theta|\le C/\sqrt S$.
Define the one-body isometry
\[
 U:L^2(\Lambda_S)\to L^2(\Lambda_S)\oplus L^2(\Lambda_S),\qquad
 Uf=(f\sin\theta,\,f\cos\theta),
\]
which preserves norms because $\sin^2\theta+\cos^2\theta=1$. Its second
quantization $\Gamma(U)$ is an isometry from bosonic Fock space
$\mathcal F(L^2(\Lambda_S))$ into
$\mathcal F(L^2(\Lambda_S))\otimes\mathcal F(L^2(\Lambda_S))$. Let
$\tilde\sigma=\Gamma(U)\sigma\Gamma(U)^*$, and write $\sigma_{\mathrm{int}}$
and $\sigma_{\mathrm{col}}$ for its two marginals (corresponding to the
interior factor $\sin\theta$ and the collar factor $\cos\theta$,
respectively).
\begin{itemize}
\item \emph{Boundary condition and particle number:} Every wavefunction
in the range of $\sigma_{\mathrm{int}}$ vanishes near the seam, so
$\sigma_{\mathrm{int}}$ satisfies Dirichlet boundary conditions on $[0,S]^3$.
The collar $C_S=\operatorname{supp}(\cos\theta)$ has volume
$|C_S|=O(S^2\sqrt S)=O(V/\sqrt S)$. By translation invariance, $\sigma$ has
constant diagonal density $n_\sigma(x)=\langle\N\rangle_\sigma/V=d+o(1)$, so
\[
 \langle\N\rangle_{\sigma_{\mathrm{col}}}
 =\int_{\Lambda_S}\cos^2\theta(x)\,n_\sigma(x)\dd x
 \le |C_S|\frac{\langle\N\rangle_\sigma}{V}=O(V/\sqrt S)=o(V),
\]
and since $\langle\N\rangle_{\sigma_{\mathrm{int}}}
+\langle\N\rangle_{\sigma_{\mathrm{col}}}=\langle\N\rangle_\sigma$, we
have $\langle\N\rangle_{\sigma_{\mathrm{int}}}/V=d+o(1)$.
\item \emph{Kinetic and interaction energy:} By the product rule, the
cross terms cancel in the IMS localization identity:
\[
 |\nabla(f\sin\theta)|^2+|\nabla(f\cos\theta)|^2
 =|\nabla f|^2+|\nabla\theta|^2|f|^2.
\]
Hence
$\langle\K\rangle_{\sigma_{\mathrm{int}}}+\langle\K\rangle_{\sigma_{\mathrm{col}}}
=\langle\K\rangle_\sigma+c\int|\nabla\theta(x)|^2 n_\sigma(x)\dd x
\le\langle\K\rangle_\sigma+O(V/S)$.
For the pair interaction, in the configuration representation each particle
at $x_i$ enters the interior marginal with weight $\sin^2\theta(x_i)$ and
the collar marginal with weight $\cos^2\theta(x_i)$. The probability that
two particles at $x_i,x_j$ enter the \emph{same} marginal is
$\sin^2\theta(x_i)\sin^2\theta(x_j)+\cos^2\theta(x_i)\cos^2\theta(x_j)\le 1$.
Since $v_u\ge 0$, dropping cross-marginal pair interactions gives
$\langle\U\rangle_{\sigma_{\mathrm{int}}}+\langle\U\rangle_{\sigma_{\mathrm{col}}}
\le\langle\U\rangle_\sigma$. For hard spheres, multiplying by the smooth
factors $\sin\theta,\cos\theta$ preserves vanishing on the coincidence set
by approximating functions in the Dirichlet form domain by smooth
compactly supported functions on the open allowed set.
\item \emph{Collar free energy:} Enlarge the collar $C_S$ by one layer of
unit cubes and partition the enlarged collar into $O(V/\sqrt S)$ nearly
unit cubes with Neumann boundary conditions. Comparing the kinetic
operator on the collar from below by the direct sum of Neumann Laplacians
on these cubes and applying the ideal variational bound at chemical
potential $-1$ on each cell (where the ideal pressure per unit Neumann
cell is bounded) yields
\[
 \F(\sigma_{\mathrm{col}})
 \ge -\langle\N\rangle_{\sigma_{\mathrm{col}}}-C|C_S|=-o(V).
\]
\end{itemize}
Because $\Gamma(U)$ is an isometry, $\mathcal S(\tilde\sigma)=\mathcal S(\sigma)$.
By subadditivity of von Neumann entropy,
$\mathcal S(\sigma)\le\mathcal S(\sigma_{\mathrm{int}})+\mathcal S(\sigma_{\mathrm{col}})$,
and therefore
\[
 \F(\sigma_{\mathrm{int}})
 \le \F(\sigma)-\F(\sigma_{\mathrm{col}})+O(V/S)
 \le \F(\sigma)+o(V).
\]

\emph{Dephasing in particle number and finite truncation.}
Let $P_n$ be the projection onto the $n$-particle sector, put
$p_n=\tr(P_n\sigma_{\mathrm{int}})$, and define the $n$-particle Dirichlet
state $\sigma_n=P_n\sigma_{\mathrm{int}}P_n/p_n$ whenever $p_n>0$.
Dephasing $\sigma_{\mathrm{int}}\mapsto\sum_n p_n\sigma_n$ leaves the
energy unchanged (since $H$ commutes with $\N$) and cannot decrease the
von Neumann entropy; moreover,
$\mathcal S(\sum_n p_n\sigma_n)=\sum_n p_n\mathcal S(\sigma_n)+H(p)$,
where $H(p)=-\sum_n p_n\log p_n$ is the Shannon entropy of the sector
weights. Among all probability distributions on $\Z_{\ge 0}$ with a given
mean $\mu_N=\langle\N\rangle_{\sigma_{\mathrm{int}}}=O(V)$, the geometric
distribution maximizes Shannon entropy, giving
\[
 H(p)\le (1+\mu_N)\log(1+\mu_N)-\mu_N\log\mu_N=O(\log(2+V)).
\]
Consequently,
$\sum_n p_n\F(\sigma_n)\le\F(\sigma_{\mathrm{int}})+\beta^{-1}O(\log(2+V))
\le\F(\sigma)+o(V)$.
For each fixed box $\Lambda_S$, because $\sum_n p_n\langle H_n\rangle_{\sigma_n}<\infty$
and the ideal variational inequality bounds
$\beta^{-1}\mathcal S(\sigma_n)\le\langle\K\rangle_{\sigma_n}+n+VP^{\mathrm{id}}(\beta,-1)$,
both $\sum_n p_n n$ and $\sum_n p_n|\F(\sigma_n)|$ converge absolutely.
Truncating the mixture to finitely many sectors $n\le n_0(S)$ and
renormalizing therefore changes the mean density and the specific free
energy by arbitrarily small amounts.

\emph{Tiling a large torus.}
Fix a small reserve fraction $\xi\in(0,1/2)$ and a large box side $S$.
Consider a much larger torus $\Lambda_{S_{\mathrm{big}}}$ of volume
$V_{\mathrm{big}}=S_{\mathrm{big}}^3$ and particle number $j_{\mathrm{big}}$
with $j_{\mathrm{big}}/V_{\mathrm{big}}\to d$. Partition
$\Lambda_{S_{\mathrm{big}}}$ into a reserve slab of relative volume $\xi$
(separated from the remainder by a gap exceeding $R_u$) and a tiled region
packed with disjoint copies of the Dirichlet box $\Lambda_S$ separated by
fixed gaps exceeding $R_u$ (including across the torus seam). On the tiled
copies, take a tensor product of the finitely many truncated sector states
$\sigma_n$ ($n\le n_0(S)$) in proportions matching their weights rounded to
whole numbers of boxes. Because the boxes are disjoint and separated by
more than $R_u$, both energy and entropy are strictly additive across the
product state.

For fixed $\xi>0$ and sufficiently large $S$, the relative volume lost to
the gaps is $O(1/S)=o(\xi)$, the density mismatch of the truncated mixture
is $o(\xi)$, and as $S_{\mathrm{big}}\to\infty$ the rounding error in
density is $O_S(1/V_{\mathrm{big}})\to 0$ since only finitely many sectors
are used at fixed $S$. Thus the number of particles left
to place in the reserve slab corresponds to a density in $(0,2D)$, which
can be realized exactly using separated single-particle Dirichlet orbitals
at a free-energy cost of at most $O(\xi V_{\mathrm{big}})$. By the
variational principle for $F_{j_{\mathrm{big}}}$, dividing by
$V_{\mathrm{big}}$ and taking $S_{\mathrm{big}}\to\infty$ yields
\[
 \limsup_{\substack{j_{\mathrm{big}}/V_{\mathrm{big}}\to d\\ S_{\mathrm{big}}\to\infty}}
 \frac{F_{j_{\mathrm{big}}}}{V_{\mathrm{big}}}
 \le (1-\xi)\frac{\F(\sigma)}{V}+o_S(1)+O(\xi).
\]
Taking the lower limit along the trial sequence $S\to\infty$ and then
letting $\xi\downarrow 0$ proves the Fock-state comparison. Applying this
comparison to a sequence of canonical Gibbs states $\Gamma_j$ realizing
$\liminf_{j/V\to d, S\to\infty}F_j/V$ (whose specific energy is bounded by
Step~1) proves that the limit $f(d)$ exists. Finally, given
$d_1,d_2\in(0,D)$ and $\lambda\in(0,1)$, tiling a fraction $\lambda$ of the
large torus with canonical boxes of density $d_1$ and a fraction
$1-\lambda$ with canonical boxes of density $d_2$ yields
$f(\lambda d_1+(1-\lambda)d_2)\le\lambda f(d_1)+(1-\lambda)f(d_2)$,
proving convexity.

\partproof{Step 3: Proof of \eqref{eq:adj} for bounded interactions}
We first establish a general lower bound on $F_j-F_{j-1}$ valid for
\emph{both} bounded potentials and hard spheres. Let
$\Gamma_j^{(k)}=\tr_{k+1,\dots,j}\Gamma_j$ be the $k$-particle marginal of
the canonical Gibbs state $\Gamma_j$. Write
$\mathcal S(\sigma)=-\tr(\sigma\log\sigma)$ and set
$\mathcal S(\Gamma_j^{(0)})=0$. For $j=1$ the comparison
\eqref{eq:partialtrace} is immediate from $F_0=0$. For $j\ge 2$,
bosonic symmetry gives
$\langle\K\rangle_{\Gamma_j^{(j-1)}}=\frac{j-1}{j}\langle\K\rangle_{\Gamma_j}$
and
$\langle\U\rangle_{\Gamma_j^{(j-1)}}
=\frac{\binom{j-1}{2}}{\binom{j}{2}}\langle\U\rangle_{\Gamma_j}
=\frac{j-2}{j}\langle\U\rangle_{\Gamma_j}\le\frac{j-1}{j}\langle\U\rangle_{\Gamma_j}$
since $\U\ge 0$. For hard spheres the marginal has finite Dirichlet
energy on the allowed $(j-1)$-particle domain. Indeed, slicing a smooth
compactly supported approximant at the last coordinate gives functions
in the smaller Dirichlet domain, and convergence in the full form norm
implies convergence in the integrated form norm of the slices.
All marginal entropies are
finite by the kinetic-energy bound and the ideal variational principle.
Strong subadditivity \cite[Eq.~(3)]{Ruskai} applies here also on the
infinite-dimensional one-particle space. Indeed, apply monotonicity of
relative entropy under the partial trace over $C$
\cite[Theorem~1]{MR} to $\rho_{ABC}$ and $\rho_A\otimes\rho_{BC}$.
Expanding the two relative entropies gives
$\mathcal S(ABC)+\mathcal S(B)\le\mathcal S(AB)+\mathcal S(BC)$.
Taking $A,C$ to be single particles and $B$ the intervening $k-1$
particles, symmetry shows that the marginal entropy increments
$\mathcal S(\Gamma_j^{(k)})-\mathcal S(\Gamma_j^{(k-1)})$ are
nonincreasing in $k$, so the last increment is at most their average:
\[
 \mathcal S(\Gamma_j)-\mathcal S(\Gamma_j^{(j-1)})
 \le \frac{1}{j}\mathcal S(\Gamma_j),
 \qquad\text{i.e.,}\qquad
 \mathcal S(\Gamma_j^{(j-1)})\ge\left(1-\frac{1}{j}\right)\mathcal S(\Gamma_j).
\]
Testing $\Gamma_j^{(j-1)}$ in the variational principle for $F_{j-1}$
therefore gives
\begin{equation}\label{eq:partialtrace}
 F_{j-1}\le\F(\Gamma_j^{(j-1)})\le\left(1-\frac{1}{j}\right)F_j.
\end{equation}
In particular, on any compact subinterval of $(0,D)$, \eqref{eq:partialtrace}
and Step~1 imply $F_j-F_{j-1}\ge F_j/j\ge -C$, so the partition function
ratio $b_j':=Z_{j-1}/Z_j=e^{\beta(F_j-F_{j-1})}$ is bounded below by a
positive constant $c'>0$.

Now assume $v$ is a bounded finite-range potential. In the closed path
representation \eqref{eq:fk}, let $M(\omega)$ denote the number of
singletons (cycles of length $1$) in a path configuration $\omega$, and
define
\[
 B(\omega)=\int_{\Lambda_S}\dd x\int\dd W^\beta_{x,x}(\omega_0)\,
           \mathcal W_{\mathrm{int}}(\omega_0,\omega),
\]
the total weight of inserting an extra free rooted singleton $\omega_0$
interacting with $\omega$. We verify that uniformly on compact density
subintervals of $(0,D)$, for any singleton $w$ of $\omega$,
\begin{equation}\label{eq:Bbounds}
 c'V\le V g_\beta(0)e^{-\beta j\|v_u\|_1/V}\le B(\omega)\le CV,
 \qquad 0\le B(\omega\setminus w)-B(\omega)\le C.
\end{equation}
The upper bound $B(\omega)\le V g_\beta(0)\le CV$ follows from
$\mathcal W_{\mathrm{int}}\le 1$. For the lower bound, write
$\omega_0(s)=x+\tilde\omega_0(s)$ where $x\in\Lambda_S$ is uniform and
independent of the centered bridge $\tilde\omega_0$; averaging the
interaction exponent over $x\in\Lambda_S$ gives
$-\frac1V\int_{\Lambda_S}\dd x\int_0^\beta\sum_{a=1}^j
v_u(x+\tilde\omega_0(s)-\omega_a(s))\dd s=-\beta j\|v_u\|_1/V$, so
Jensen's inequality yields the first inequality in \eqref{eq:Bbounds}.
For the difference bound, removing the singleton $w$ increases the
interaction factor by $1-\mathcal W_{\mathrm{int}}(\omega_0,w)\le
\int_0^\beta v_u(\omega_0(s)-w(s))\dd s$ (using $1-e^{-y}\le y$);
integrating over the root $x$ at each phase $s$ yields
$B(\omega\setminus w)-B(\omega)\le g_\beta(0)\beta\|v_u\|_1\le C$.

In the path representation, choosing one of the $j$ labels as a singleton
cancels the ratio $j!/(j-1)!=j$, giving the exact insertion-deletion
identity: for any symmetric nonnegative functional $\Phi(\omega',w)$,
\[
 Z_j\E_j\left[\sum_{w\text{ singleton in }\omega}\Phi(\omega\setminus w,w)\right]
 =Z_{j-1}\E_{j-1}\left[\int_{\Lambda_S}\dd x\int\dd W^\beta_{x,x}(w)\,
   \mathcal W_{\mathrm{int}}(w,\omega')\,\Phi(\omega',w)\right].
\]
Taking $\Phi(\omega',w)=1/B(\omega')$ evaluates the right-hand side to
$Z_{j-1}$, yielding the first relation below. Applying the same identity at
index $j+1$ with $\Phi(\omega,w)=1/(M(\omega)+1)$—noting that inserting a
singleton increases the singleton count to $M(\omega)+1$, and that
$\sum_{w\text{ sing}}\frac{1}{M(\omega_+)}=\1_{\{M(\omega_+)\ge 1\}}\le 1$—yields
the second relation:
\[
 b_j'=\E_j\left[\sum_{w\text{ singleton}}\frac{1}{B(\omega\setminus w)}\right],
 \qquad
 (b_{j+1}')^{-1}=\frac{Z_{j+1}}{Z_j}\ge \E_j\left[\frac{B(\omega)}{M(\omega)+1}\right].
\]
Applying Jensen's inequality to the convex function $t\mapsto 1/t$ on the
second relation and then using \eqref{eq:Bbounds} together with
$M(\omega)\le j\le DV$ gives
\begin{align*}
 b_{j+1}'
 &\le \E_j\left[\frac{M(\omega)+1}{B(\omega)}\right]
  = \E_j\left[\frac{1}{B(\omega)}\right]
    +\E_j\left[\sum_{w\text{ singleton}}\frac{1}{B(\omega)}\right] \\
 &\le \frac{1}{c'V}
      +\E_j\left[\sum_{w\text{ singleton}}
        \left(\frac{1}{B(\omega\setminus w)}
              +\frac{C}{B(\omega)B(\omega\setminus w)}\right)\right]
  \le b_j'+\frac{C'}{V}.
\end{align*}
Because $b_j'\ge c'>0$ by \eqref{eq:partialtrace}, the increments
$a_j':=F_j-F_{j-1}=\beta^{-1}\log b_j'$ satisfy the one-sided Lipschitz
bound
\begin{equation}\label{eq:alip}
 a_{j+1}'\le a_j'+\frac{C_1}{V}
\end{equation}
uniformly on any compact subinterval of $(0,D)$.

Now fix $d\in(0,D)$ and a small step $t>0$, and put $m=\lfloor tV\rfloor$.
Iterating \eqref{eq:alip} for $1\le r\le m$ gives
$a_{j+r}'\le a_j'+C_1 t$ and $a_{j-r+1}'\ge a_j'-C_1 t$. Summing over
$r=1,\dots,m$ and dividing by $m$ yields
\[
 \frac{F_{j+m}-F_j}{m}-C_1 t\ \le\ a_j'\ \le\ \frac{F_j-F_{j-m}}{m}+C_1 t.
\]
Sending $S\to\infty$ with $j/V\to d$, every cluster point $a^*$ of $a_j'$
satisfies
\[
 \frac{f(d+t)-f(d)}{t}-C_1 t\ \le\ a^*\ \le\ \frac{f(d)-f(d-t)}{t}+C_1 t.
\]
Letting $t\downarrow 0$ yields $f'_+(d)\le a^*\le f'_-(d)$. Because $f$ is
convex, the reverse inequality $f'_-(d)\le f'_+(d)$ holds everywhere;
hence $f'_-(d)=f'_+(d)=f'(d)=a^*$, proving \eqref{eq:adj} and
differentiability of $f$ for bounded interactions. Since a differentiable
convex function on an open interval has a continuous derivative, $f$ is
$C^1$ on $(0,D)$.

\partproof{Step 4: Hard spheres—mean vacancy bound and partition ratios}
For hard spheres, the naive singleton weight $B(\omega)$ can vanish on
dense configurations, so we instead insert and delete \emph{isolated}
singletons on a fixed spatial grid. Place $M_0\asymp V/u^3$ grid centers
$z_1,\dots,z_{M_0}\in\Lambda_S$ at mutual distance at least $10u$ (with
$M_0\ge 8DV$, possible for small $u$). In the closed path configuration,
define two nonnegative integer counts:
\begin{itemize}
\item $U$ is the number of grid centers $z_i$ whose closed $2u$-ball
$\overline{B(z_i,2u)}$ is avoided by all particle trajectories throughout
the entire period $[0,\beta]$;
\item $J$ is the number of grid centers $z_i$ containing exactly one
singleton confined to the open ball $B(z_i,u/4)$ throughout $[0,\beta]$,
with every other trajectory avoiding $\overline{B(z_i,2u)}$.
\end{itemize}
Such a confined singleton has one-particle weight
$w=\tr e^{\beta c\Delta^{\mathrm D}_{B(0,u/4)}}>0$. Because points inside
$B(z_i,u/4)$ and outside $\overline{B(z_i,2u)}$ are separated by more than
$7u/4>u$, and because distinct centers are separated by at least $10u$, a
confined singleton can be inserted at any vacant center $z_i$ (changing its
status from counted in $U$ to counted in $J$) without violating the
hard-core constraint or altering the classification of any other center.
Summing over which particle is inserted or deleted therefore gives the
exact identity
\begin{equation}\label{eq:vac}
 Z_{j+1}\E_{j+1}J=w Z_j\E_j U .
\end{equation}

We first prove that $\E_j U\ge c'V$ uniformly for $j\le 2DV$. For each
center $z_i$, pick a smooth radial cutoff $\chi_i:\Lambda_S\to[0,1]$ equal
to $0$ on $|x-z_i|\le 9u/4$ and equal to $1$ on $|x-z_i|\ge 3u$, with
$|\nabla\chi_i|\le C/u$, and set $C_i(x_1,\dots,x_j)=\prod_{a=1}^j\chi_i(x_a)$.
Let $H^{(i)}$ denote the hard-sphere Hamiltonian in sector $j$ with the
additional Dirichlet boundary condition forbidding every particle from
entering $\overline{B(z_i,2u)}$. By the killed Feynman--Kac formula,
$Z_j\E_j U=\sum_{i=1}^{M_0}\tr e^{-\beta H^{(i)}}$.

Let $\{\psi\}$ be an orthonormal eigenbasis of $H_j$ with eigenvalues $E$.
Since $C_i\psi$ vanishes on $\{|x_a-z_i|\le 9u/4\}$, it lies in the form
domain of $H^{(i)}$. Set
\[
 t_i=\|C_i\psi\|^2,\qquad e_i=c\int|\nabla C_i|^2|\psi|^2.
\]
Because the $3u$-balls around distinct centers are disjoint, for any
configuration $X=(x_1,\dots,x_j)$ at most $j$ coordinates can lie in
$\bigcup_i B(z_i,3u)$, so $C_i(X)=1$ for at least $M_0-j$ centers; hence
$\sum_{i=1}^{M_0}t_i\ge M_0-j\ge 6DV$. Similarly, the supports of
$\nabla\chi_i$ are disjoint across $i$, giving
$\sum_{i=1}^{M_0}|\nabla C_i(X)|^2\le Cj/u^2$ pointwise and hence
$\sum_{i=1}^{M_0}e_i\le C_u j$ at fixed $u$. By integration by parts (using real $C_i$ and
$H_j\psi=E\psi$), the energy of $C_i\psi$ is
\[
 \langle C_i\psi,H^{(i)}C_i\psi\rangle
 =\langle C_i\psi,H_j C_i\psi\rangle=E t_i+e_i.
\]
Now, in the space of $H^{(i)}$, the vectors $\{C_i\psi\}$ have frame
operator $\sum_\psi |C_i\psi\rangle\langle C_i\psi|=C_i(\sum_\psi|\psi\rangle\langle\psi|)C_i=C_i^2\le I$.
Therefore, expanding in an eigenbasis of $H^{(i)}$ and applying Jensen's
inequality (Peierls--Bogoliubov) to each nonzero vector $C_i\psi/\|C_i\psi\|$
gives
\[
 \tr e^{-\beta H^{(i)}}
 \ge \sum_\psi \langle C_i\psi, e^{-\beta H^{(i)}} C_i\psi\rangle
 \ge \sum_{\psi:\,t_i>0} t_i \exp\!\left(-\beta\frac{E t_i+e_i}{t_i}\right)
 =\sum_{\psi:\,t_i>0} e^{-\beta E}\,t_i\,e^{-\beta e_i/t_i}.
\]
Summing over $i=1,\dots,M_0$ and applying Jensen's inequality in $i$ with
weights $t_i/(\sum_k t_k)$ yields
\[
 Z_j\E_j U
 \ge \sum_\psi e^{-\beta E}\left(\sum_{i=1}^{M_0}t_i\right)
     \exp\!\left(-\beta\frac{\sum_i e_i}{\sum_i t_i}\right)
 \ge Z_j(M_0-j)\exp\!\left(-\frac{\beta C j}{M_0-j}\right)
 \ge c' V Z_j,
\]
since $M_0-j\ge 6DV$ and $j/(M_0-j)\le 1/3$. Thus $\E_j U\ge c'V$. Because
$J\le j+1\le 2DV+1$, \eqref{eq:vac} gives
$Z_{j+1}/Z_j=w\E_j U/\E_{j+1}J\ge c'$. Combining this with the upper
bound $Z_{j+1}/Z_j\le C$ from \eqref{eq:partialtrace} establishes
\begin{equation}\label{eq:hsratio}
 c'\le\frac{Z_{j+1}}{Z_j}\le C
\end{equation}
uniformly on compact positive density intervals in $(0,D)$.

\partproof{Step 5: Hard spheres—factorial $k$-path measure and chain exclusion}
A mean vacancy bound $\E_j U\ge c'V$ alone does not rule out a bimodal
distribution in which $U$ vanishes with positive probability, which would
block \eqref{eq:adj}. We therefore strengthen it to the high-probability
bound: for every $\theta>0$, there exists $\alpha_\theta>0$ (independent
of large $S$) such that
\begin{equation}\label{eq:manyvac}
 \Prob_j(U<\alpha_\theta V)<\theta .
\end{equation}

To establish \eqref{eq:manyvac}, we first prove that on the half-period
$[0,\beta/2]$, the factorial path measure of any fixed number $k\ge 1$ of
ordered distinct trajectories is bounded by $C_1^k$ times the product of
Lebesgue starting measures and independent free Brownian laws of duration
$\beta/2$ (where $C_1$ may depend on $u,\beta$, and the compact density
interval). To see this, extend the observation window $[0,\beta/2]$ by
buffers of length $\beta/8$ at both ends to $[-\beta/8,5\beta/8]$ of
total duration $h=3\beta/4$, leaving a complementary interval of duration
$\beta-h=\beta/4$. Discard all hard-core restrictions involving the $k$
selected particles throughout the extended window $[-\beta/8,5\beta/8]$.
For specified positions $x=(x_1,\dots,x_k)$ at $t=0$ and $y=(y_1,\dots,y_k)$
at $t=\beta/2$, integrating over the free endpoints on the two buffers
$[-\beta/8,0]$ and $[\beta/2,5\beta/8]$ produces the Radon--Nikodym
density against the free product measure on $[0,\beta/2]$:
\[
 \frac{1}{Z_j}\tr_{j-k}\!\left(
   e^{-h H_{j-k}} D_x e^{-(\beta-h)H_j} D_y^*\right),\qquad
 D_x=\prod_{i=1}^k a\big(g_{\beta/8}(x_i-\cdot)\big).
\]
Here $D_x$ acts from the $j$-particle hard-core subspace to the
$(j-k)$-particle hard-core subspace (with the adjoint $D_y^*$ including
compression to the allowed sector); the falling factorial $j!/(j-k)!$ of
ordered particle choices is supplied automatically by the product of $k$
annihilation operators, and the complementary kernel $e^{-(\beta-h)H_j}$
is symmetric at both buffer cuts.

To bound the operator norm of $a(g_{\beta/8}(x_i-\cdot))$ on the hard-core
subspace, cover $\Lambda_S$ by a cubic mesh of side comparable to $u/8$
(so each cell $Q$ has diameter strictly less than $u$). On the hard-core
subspace, at most one particle can occupy any cell $Q$, so for any
$f\in L^2(Q)$, $a^*(f)a(f)\le\|f\|_2^2\N_Q\le\|f\|_2^2$, whence
$\|a(f)\|\le\|f\|_2$. Splitting $g_{\beta/8}(x_i-\cdot)$ across the mesh
cells and applying the triangle inequality gives
\[
 \|a(g_{\beta/8}(x_i-\cdot))\|
 \le \sum_Q \|g_{\beta/8}(x_i-\cdot)\|_{L^2(Q)}
 \le C,
\]
where the sum converges uniformly in $x_i$ and $S$ by Gaussian decay of
$g_{\beta/8}$. Thus $\|D_x\|\le C^k$ and $\|D_y^*\|\le C^k$. Applying the
Schatten H\"older inequality with conjugate exponents $p=\beta/h=4/3$ and
$q=\beta/(\beta-h)=4$ together with \eqref{eq:hsratio} yields
\begin{align*}
 \frac{1}{Z_j}\left|\tr_{j-k}\!\left(e^{-h H_{j-k}}D_x e^{-(\beta-h)H_j}D_y^*\right)\right|
 &\le \frac{\|e^{-h H_{j-k}}\|_{\beta/h}\|D_x\|\|e^{-(\beta-h)H_j}\|_{\beta/(\beta-h)}\|D_y^*\|}{Z_j} \\
 &\le C^{2k}\left(\frac{Z_{j-k}}{Z_j}\right)^{h/\beta}
  \le C_1^k,
\end{align*}
proving the factorial $k$-path bound.

Next, for a given center $z\in\Lambda_S$ and an integer $m\ge 2$, we
exclude the occurrence at any single time $s\in[0,\beta]$ of a
\emph{close chain} of $m$ distinct particles satisfying
\begin{equation}\label{eq:chain}
 |X_1-z|\le 3u,\qquad
 \sum_{i=1}^{m-1}(|X_i-X_{i+1}|-u)\le 6u ,
\end{equation}
where distances in $\Lambda_S$ are always periodic. We claim that the
probability of \eqref{eq:chain} occurring at some time $s\in[0,\beta]$
tends to zero as $m\to\infty$ (after the volume limit). By symmetry it
suffices to treat each half-period $[0,\beta/2]$ separately. Subdivide
$[0,\beta/2]$ into $m^5$ equal time intervals of duration
$\delta_m=\beta/(2m^5)$. Any particle involved in \eqref{eq:chain} lies
inside the ball $B(z,(m+10)u)$ at the time of occurrence. Let $E_{\mathrm{osc}}$
be the event that some path visiting $B(z,(m+10)u)$ during $[0,\beta/2]$
moves by more than $u/(4m)$ from its position at the beginning of one of
the $m^5$ intervals. For a free Brownian path on an interval of duration
$\delta_m$, the probability of exceeding displacement $u/(4m)$ is at most
$C e^{-c'(u/m)^2/\delta_m}=C e^{-c''m^3}$. Moreover, for a lifted path of
diameter $D_1$ on $[0,\beta/2]$, the set of starting points that can visit
$B(z,(m+10)u)$ has volume at most $C((m+10)u+D_1)^3$. Applying the
one-path factorial bound, a union bound over the $m^5$ intervals, and
Cauchy--Schwarz between the start-volume factor and the oscillation tail
gives $\Prob_j(E_{\mathrm{osc}})\le C m^5 m^3 e^{-c''m^3/2}=o_m(1)$.

On $E_{\mathrm{osc}}^c$, if \eqref{eq:chain} holds at some time $s$, then
at the start $s_0$ of the interval containing $s$, each particle $X_i$ has
moved by at most $u/(4m)$, so the relaxed chain inequalities
\[
 |X_1(s_0)-z|\le 4u,\qquad
 \sum_{i=1}^{m-1}(|X_i(s_0)-X_{i+1}(s_0)|-u)\le 7u
\]
hold at the mesh time $s_0$. By the $m$-path factorial bound (which bounds
the marginal $m$-particle density at time $s_0$ by $C_1^m$), integrating
$X_1(s_0)$ over $B(z,4u)$ and integrating the radial excesses
$r_i=|X_i(s_0)-X_{i+1}(s_0)|-u\ge 0$ over the $(m-1)$-dimensional simplex
$\sum_{i=1}^{m-1}r_i\le 7u$ (of volume $(7u)^{m-1}/(m-1)!$, with spherical
Jacobian $(u+r_i)^2\le (8u)^2$ per step) bounds the probability at a fixed
mesh time $s_0$ by $C^m/(m-1)!$. Summing over all $m^5$ mesh times yields
$m^5 C^m/(m-1)!\to 0$ as $m\to\infty$, proving the chain exclusion.

\partproof{Step 6: Hard spheres—radial clearance deformation and coloring}
Set $R_1=(m+12)u$. In addition to excluding the chain \eqref{eq:chain}, we
require a center $z$ to pass the following regularity tests on each
half-period:
\begin{enumerate}
\item every path visiting $B(z,5R_1)$ has lifted diameter at most $R_1/4$
and satisfies a common prescribed modulus of continuity $\varpi$;
\item every path visiting $B(z,5R_1)$ stays at distance at least
$\lambda>0$ from $z$ throughout the half-period;
\item every pair of distinct paths visiting $B(z,5R_1)$ stays at mutual
distance at least $u+\lambda$ throughout the half-period;
\item no particle endpoint at the period cut $s=0$ lies in $B(z,4u)$.
\end{enumerate}
For any given $\theta>0$, we can make the failure probability of tests
1--3 and the chain exclusion at a single center $z$ arbitrarily small
(say, less than $\theta/8$) by first taking $m$ large (for \eqref{eq:chain}
and the diameter bound $R_1/4$, using the one-path factorial bound and the
start-volume factor), then choosing a sufficiently weak modulus $\varpi$
(by tightness of free Brownian motion), and finally choosing $\lambda>0$
sufficiently small. For test~2, a single point is polar for
three-dimensional Brownian motion; for test~3, on any surviving hard-sphere
configuration the minimum pairwise distance is strictly greater than $u$,
so its falling in $(u,u+\lambda)$ has free two-path probability tending to
zero as $\lambda\downarrow 0$ (restricting lifts first to bounded diameter
and using the two-path factorial bound). For test~4, since the $4u$-balls
around distinct grid centers are disjoint (centers are $\ge 10u$ apart), at
most $j\le M_0/4$ centers fail test~4 deterministically (we allow a factor
$2j$ to cover both cut endpoints if viewed separately). By Markov's
inequality, with probability at least $1-\theta/2$, at least $M_0/2$ of
the $M_0$ grid centers pass all tests.

Now fix a center $z$ passing all tests, and work on the two half-periods
separately (lifting trajectories inside $B(z,5R_1)$ to $\R^3$ with origin
at $z$). At each time $s\in[0,\beta]$, define for every particle $i$ the
nonnegative radial outward displacement
\begin{equation}\label{eq:radialshift}
 d_i(s)=\max\!\left(0,\ \max_{i_0,\dots,i_p=i}
 \left\{3u-|X_{i_0}(s)-z|
       -\frac12\sum_{k=0}^{p-1}\big(|X_{i_k}(s)-X_{i_{k+1}}(s)|-u\big)\right\}\right),
\end{equation}
where the inner maximum ranges over all lists $i_0,\dots,i_p=i$ ($p\ge 0$)
of distinct particle indices, including the length-zero list $i_0=i$.
Note that repeating a vertex along a list can only add a nonnegative term
to the subtracted sum and hence cannot increase the braced expression.
Deform each particle radially outwards along its ray from $z$:
\[
 X_i'(s)=z+\left(1+\frac{d_i(s)}{|X_i(s)-z|}\right)\big(X_i(s)-z\big),
\]
which is well-defined and continuous because $|X_i(s)-z|\ge\lambda>0$ by
test~2. Let us verify the four key geometric properties of this
deformation:
\begin{itemize}
\item \emph{Locality:} Because the chain \eqref{eq:chain} is excluded, any
list giving a positive braced value must have $|X_{i_0}-z|<3u$ and
$\sum_{k=0}^{p-1}(|X_{i_k}-X_{i_{k+1}}|-u)<6u$, so it uses fewer than $m$
vertices, all lying within $B(z,R_1)$ (and therefore remaining inside the
ball $B(z,5R_1)$ where tests 1--3 hold).
\item \emph{Clearing the $2u$-ball and fixing the cut endpoints:} Taking
the length-zero list $i_0=i$ gives $d_i\ge 3u-|X_i-z|$, so
$|X_i'(s)-z|=|X_i(s)-z|+d_i(s)\ge 3u$ for every particle $i$ and all
$s\in[0,\beta]$. At the period cut $s=0$, test~4 ensures that every
particle has $|X_{i_0}(0)-z|\ge 4u>3u$, so $d_i(0)=0$ and the endpoints
$X_i(0)=X_i'(0)$ are unchanged.
\item \emph{Clearance preservation:} For any two distinct particles $i,j$,
appending $j$ to an optimal list for $i$ (and symmetrically appending $i$
to an optimal list for $j$) shows immediately from \eqref{eq:radialshift}
that
\[
 |d_i-d_j|\le\frac{1}{2}\big(|X_i-X_j|-u\big).
\]
First consider a pair whose paths both visit $B(z,5R_1)$ in the
half-period under consideration. By test~1 we may use the common local
lift for both paths throughout that half-period, for large $S$.
Write $r_i=|X_i-z|$, $r_j=|X_j-z|$, $\hat u_i=(X_i-z)/r_i$,
$\hat u_j=(X_j-z)/r_j$, and $\mu_{ij}=\min(d_i,d_j)\ge 0$. First shifting
both radii outwards by the common amount $\mu_{ij}$ cannot decrease their
Euclidean distance: letting $\cos\vartheta=\hat u_i\cdot\hat u_j$,
\begin{align*}
 |(r_i+\mu_{ij})\hat u_i-(r_j+\mu_{ij})\hat u_j|^2-|r_i\hat u_i-r_j\hat u_j|^2
 &=2\mu_{ij}(r_i+r_j+\mu_{ij})(1-\cos\vartheta)\ge 0.
\end{align*}
The remaining radial displacement has length $|d_i-d_j|$, so the triangle
inequality gives
\[
 |X_i'-X_j'|\ge |X_i-X_j|-|d_i-d_j|
 \ge u+\frac{1}{2}\big(|X_i-X_j|-u\big)
 \ge u+\frac{\lambda}{2},
\]
using test~3 in the last step. Figure~\ref{fig:radial} illustrates how
equality occurs for two collinear particles. If one path never visits
$B(z,5R_1)$ in this half-period, it is unchanged. The other path is
either unchanged too, in which case the original separation is $>u$,
or moves from $B(z,R_1)$ by at most $3u$, leaving separation at least
$4R_1-3u>u$.
\end{itemize}

\begin{figure}[!ht]
\centering
\definecolor{motion}{rgb}{0.02,0.32,0.37}
\begin{tikzpicture}[font=\small,>=stealth,line cap=round,
  move/.style={->,draw=motion,line width=.85pt},
  initial/.style={draw=black,fill=white,line width=.65pt},
  final/.style={draw=motion,fill=motion,line width=.65pt},
  guide/.style={draw=black!55,line width=.4pt}]
  \begin{scope}[x=.69cm,y=.69cm]
    \filldraw[fill=motion!9,draw=motion!70,line width=.5pt]
      (0,0) circle[radius=2];
    \draw[black!70,dash pattern=on 3pt off 2.3pt]
      (0,0) circle[radius=3];
    \draw[guide,->] (0,0) -- (150:2) node[pos=.49,above=1pt] {$2u$};
    \draw[guide,->] (0,0) -- (212:3) node[pos=.39,below=1pt] {$3u$};
    \fill (0,0) circle[radius=1.5pt] node[below right=0pt] {$z$};
    \foreach \angle/\start/\finish in {86/1.5/3,-76/1.5/3,0/1.5/3,0/3.5/4.5}{
      \draw[move,shorten >=2.8pt] (\angle:\start) -- (\angle:\finish);
      \draw[initial] (\angle:\start) circle[radius=2.1pt];
      \draw[final] (\angle:\finish) circle[radius=2.1pt];
    }
    \node[above=2pt] at (1.5,0) {$i$};
    \node[above=2pt] at (3.5,0) {$j$};
  \end{scope}
  \begin{scope}[shift={(6.25,0)},x=1.15cm,y=1.15cm]
    \draw[guide,densely dotted] (0,1.12) -- (0,-1.12);
    \node[fill=white,inner sep=1.5pt] at (0,0) {$z$};
    \foreach \y/\word in {1.12/Before,-1.12/After}{
      \draw[guide] (0,\y) -- (5.22,\y);
      \fill (0,\y) circle[radius=1.5pt];
      \node[left=5pt] at (0,\y) {\itshape \word};
    }
    \foreach \x/\name in {1.5/i,3.5/j}{
      \draw[initial] (\x,1.12) circle[radius=.5] node {$\name$};
    }
    \foreach \x/\name in {3/i,4.5/j}{
      \draw[draw=motion,fill=motion!14,line width=.7pt]
        (\x,-1.12) circle[radius=.5] node {$\name$};
    }
    \draw[move,shorten <=18pt,shorten >=18pt] (1.5,1.12) -- (3,-1.12)
      node[midway,left=3pt,text=motion] {$d_i=3u/2$};
    \draw[move,shorten <=18pt,shorten >=18pt] (3.5,1.12) -- (4.5,-1.12)
      node[midway,right=3pt,text=motion] {$d_j=u$};
    \foreach \a/\b/\y/\gap in {2/3/1.12/u,3.5/4/-1.12/{u/2}}{
      \draw[line width=.6pt] (\a,\y) -- (\b,\y)
        node[midway,above=4pt,inner sep=1pt] {$\gap$};
      \foreach \x in {\a,\b}
        \draw[line width=.6pt] (\x,\y) ++(0,-.075) -- ++(0,.15);
    }
  \end{scope}
  \begin{scope}[shift={(-.33,-3.88)},x=.305cm,y=.305cm,font=\footnotesize]
    \definecolor{amberclass}{RGB}{187,83,8}
    \definecolor{violetclass}{RGB}{123,65,143}
    \definecolor{blueclass}{RGB}{35,94,171}
    \foreach \x in {0,12,24,36}{
      \filldraw[fill=motion!8,draw=motion!75,line width=.55pt]
        (\x,0) circle[radius=4];
    }
    \draw[guide,densely dotted] (-4.6,0) -- (40.6,0);
    \foreach \x in {12,24}
      \draw[guide] (\x,.6) -- (\x,2.85);
    \draw[<->,line width=.55pt] (12,2.4) -- (24,2.4)
      node[midway,fill=white,inner xsep=3pt,inner ysep=1.5pt] {$>10R_1$};
    \draw[->,draw=motion,line width=.55pt] (0,0) -- (112:4)
      node[pos=.54,right=1pt] {$4R_1$};
    \draw[->,draw=motion,line width=.55pt] (36,0) -- ++(68:4)
      node[pos=.54,left=1pt] {$4R_1$};
    \foreach \x in {0,12,24,36}
      \fill[motion] (\x,0) circle[radius=3pt];
    \foreach \x in {3,15,27}
      \fill[amberclass] (\x,0) ++(-2.7pt,-2.7pt) rectangle ++(5.4pt,5.4pt);
    \foreach \x in {6,18,30}
      \fill[violetclass] (\x,0) ++(0,3.6pt) -- ++(-3.5pt,-6.1pt)
        -- ++(7pt,0) -- cycle;
    \foreach \x in {9,21,33}
      \fill[blueclass] (\x,0) ++(0,3.6pt) -- ++(3.6pt,-3.6pt)
        -- ++(-3.6pt,-3.6pt) -- ++(-3.6pt,3.6pt) -- cycle;
    \node[below=4pt] at (12,0) {$z$};
    \node[below=4pt] at (24,0) {$z'$};
  \end{scope}
\end{tikzpicture}
\caption{Above, open dots move to filled dots at or beyond radius $3u$,
clearing the $2u$-ball. Particles $i$ and $j$ start at radii $3u/2$ and
$7u/2$. The gap between their spheres of radius $u/2$ shrinks from $u$
to $u/2$. Below, matching symbols denote a common color among
selected grid centers. Centers of one color are more than $10R_1$ apart,
so their $4R_1$-balls are disjoint. The shading shows one such class.}
\label{fig:radial}
\end{figure}

Now consider the local \emph{group} of particles whose starting points at
$s=0$ lie within $B(z,2R_1)$. Because every moved path visits $B(z,R_1)$
and has diameter at most $R_1/4$ on each half-period (test~1), this group
contains every moved particle, stays inside $B(z,3R_1)$ before deformation
(and inside $B(z,4R_1)$ after deformation, since $d_i\le 3u$), and has
cardinality bounded by a deterministic packing constant (since cut
endpoints are mutually separated by at least $u$). Moreover, because the
radial map $(X_1,\dots)\mapsto(X_1',\dots)$ is built from a finite maximum
of Lipschitz functions and $|X_i-z|\ge\lambda$, the deformed group
trajectories $X_i'$ inherit a common uniform modulus of continuity from
$\varpi$. Subtracting the linear endpoint interpolation on $[0,\beta]$
places the centered deformed trajectories inside a compact subset of
continuous paths vanishing at $0$ and $\beta$. By Arzel\`a--Ascoli, a
finite $\delta'$-cover of this compact set (with
$\delta'=\min(u,\lambda)/20$), together with the full support of centered
Brownian bridges, shows that independent free Brownian bridges for the
group (with their prescribed cut endpoints) follow the deformed paths $X_i'$
within distance $\min(u,\lambda)/10$ throughout $[0,\beta]$ with
probability bounded below by a uniform constant $p_*>0$ (the zero-winding
local lift on a large torus has probability bounded below uniformly). Every
trajectory in this $\min(u,\lambda)/10$-tube remains confined inside
$B(z,4R_1)$, stays outside $\overline{B(z,2u)}$ (clearing the center $z$),
and preserves mutual distance $>u$ both within the group and against all
outside paths. Indeed, a path visiting $B(z,5R_1)$ during the same
half-period has clearance at least $\lambda/2$ from the deformed group,
and a path staying outside that ball is at least $R_1$ from the tube.

To upgrade this single-center lower bound to a macroscopic fraction of
vacant centers, partition the $M_0$ grid centers into a bounded number $C_0$
of color classes so that any two centers of the same color lie at distance
greater than $10R_1$, as illustrated in the lower panel of
Figure~\ref{fig:radial}. In particular, the $4R_1$-balls around centers
of a single color are pairwise separated by more than $2R_1>u$. Fix one
color class and condition on the following $\sigma$-algebra $\mathcal G$:
\begin{itemize}
\item all cut endpoints at $s=0$ and the permutation $\pi$;
\item all trajectories of particles not belonging to any group of this
color;
\item the indicators of whether each group of this color remains confined
to its respective $4R_1$-ball throughout $[0,\beta]$; and
\item the full trajectories of all groups of this color that fail to be
confined to their $4R_1$-ball.
\end{itemize}
Conditional on $\mathcal G$, the confined groups of this color cannot
interact with one another (their $4R_1$-balls are separated by $>u$), so
they are conditionally independent. Crucially, the event that a center $z$
\emph{passes all tests} implies that its group is confined to $B(z,4R_1)$
and that the $\mathcal G$-measurable conditional probability of the
vacancy event at $z$ is at least $p_*$—indeed, the deformed-tube event
constructed above is allowed given the conditioned outside paths and has
free probability at least $p_*$, while the denominator normalizing the
conditional hard-sphere law is at most $1$. Note that this lower bound
holds purely as a function of $\mathcal G$ and does \emph{not} condition
on the future event that the paths pass the tests.

For each color $a$, let $\mathcal G_a$ denote its conditioning
$\sigma$-algebra and let $G_a$ be the $\mathcal G_a$-measurable event
that at least $M_0/(2C_0)$ of its confined centers have conditional
vacancy probability at least $p_*$. If at least $M_0/2$ centers pass all
tests, some $G_a$ holds, so $\Prob_j(\bigcap_a G_a^c)\le\theta/2$.
On $G_a$ the conditional mean of the number $U_a$ of vacant confined
centers of color $a$ is at least $p_*M_0/(2C_0)$. Conditional independence
and the Bernoulli lower-tail bound give
\[
 \Prob_j\big(G_a\cap\{U_a<p_*M_0/(4C_0)\}\big)
 \le \exp\big(-p_*M_0/(16C_0)\big).
\]
Since $U\ge U_a$, a union bound over the $C_0$ colors proves
\eqref{eq:manyvac} for all sufficiently large $S$.

\partproof{Step 7: Hard spheres—toggling isolated singletons and proof of \eqref{eq:adj}}
We deduce that both $U$ and $J$ are macroscopically large with probability
arbitrarily close to $1$. Bound the indicator of $U\ge\alpha_\theta V$
by $U/(\alpha_\theta V)$ and apply \eqref{eq:vac} with the restriction
$J\le tV$. Inserting an isolated singleton sends $(U,J)$ to $(U-1,J+1)$,
so we obtain
\[
 w\alpha_\theta V\,\Prob_j(U\ge\alpha_\theta V,\,J\le tV)
 \le w\E_j\big[U\1_{\{J\le tV\}}\big]
 =\frac{Z_{j+1}}{Z_j}\E_{j+1}\big[J\1_{\{J\le tV+1\}}\big]
 \le C(tV+1),
\]
using \eqref{eq:hsratio}. Hence
$\Prob_j(U\ge\alpha_\theta V,\,J\le tV)\le C(tV+1)/(w\alpha_\theta V)$,
which can be made arbitrarily small by choosing $t>0$ small after
$\alpha_\theta$. Combined with \eqref{eq:manyvac}, for every $\theta>0$
there exists $\alpha>0$ such that
$\Prob_j(U\ge\alpha V,\,J\ge\alpha V)\ge 1-\theta$ for all large $S$.

On the event $\{U\ge\alpha V,\,J\ge\alpha V\}$, define the random variable
$X=\log(wU/J)$. We claim that for every signed integer $k$ with
$|k|\le\alpha V/2$,
\begin{equation}\label{eq:toggle}
 \frac{Z_{j+k}}{Z_j}\ge
 \E_j\!\left[\1_{\{U,J\ge\alpha V\}}
          \exp\!\big\{kX-C_\alpha(k^2+|k|)/V\big\}\right].
\end{equation}
To prove \eqref{eq:toggle}, decompose any $j$-particle path configuration
by deleting all $J$ isolated singletons counted in $J$, leaving a
remainder configuration of $j-J$ particles having $U+J$ empty centers
(each avoided by the remainder on its closed $2u$-ball). If this fixed
remainder has weight $W_0$ in the Feynman--Kac integral, then reinserting
any subset of $J$ isolated singletons among these $U+J$ empty centers
yields total weight $W_0\binom{U+J}{J}w^J$ in sector $j$, and reinserting
$J+k$ isolated singletons yields total weight
$W_0\binom{U+J}{J+k}w^{J+k}$ in sector $j+k$ (whenever $0\le J+k\le U+J$).
Taking the ratio of these two weights and dropping remainders outside
$\{U,J\ge\alpha V\}$ gives
\[
 \frac{Z_{j+k}}{Z_j}
 \ge \E_j\!\left[\1_{\{U,J\ge\alpha V\}}\,
     \frac{\binom{U+J}{J+k}}{\binom{U+J}{J}}\,w^k\right].
\]
For $k>0$ with $k\le\alpha V/2$, using $U,J\ge\alpha V$ we expand the
binomial ratio directly:
\[
 \frac{\binom{U+J}{J+k}}{\binom{U+J}{J}}w^k
 =\left(\frac{wU}{J}\right)^k
  \prod_{r=0}^{k-1}\frac{1-r/U}{1+(r+1)/J}
 \ge e^{kX}\exp\!\left(-C_\alpha\frac{k^2+k}{V}\right),
\]
since $\log\frac{1-r/U}{1+(r+1)/J}\ge -C_\alpha(r+1)/V$ for $r<k\le\alpha V/2$.
The identical calculation for $k<0$ (writing $k=-|k|$) gives
$\frac{\binom{U+J}{J-|k|}}{\binom{U+J}{J}}w^{-|k|}
\ge e^{kX}\exp(-C_\alpha(k^2+|k|)/V)$, establishing \eqref{eq:toggle}.

Fix $\alpha>0$ small enough that $\Prob_j(U,J\ge\alpha V)$ is bounded
below uniformly for large $S$ along a sequence $j/V\to d\in(0,D)$. On the
event $\{U,J\ge\alpha V\}$, we have $\alpha V\le U,J\le M_0\le CV$, so
$X=\log(wU/J)$ lies in a fixed compact interval. Pass to a subsequence so
that the restricted measures $\Prob_j(\{U,J\ge\alpha V\}\cap\{X\in\cdot\})$
converge weakly to a nonzero finite measure $\mu_*$, and let $x$ be any
point in the support of $\mu_*$. For any $\eta>0$,
$\liminf\Prob_j(U,J\ge\alpha V,\,|X-x|<\eta)>0$, so the probability of
this event contributes $o(V)$ to the logarithm. Applying \eqref{eq:toggle}
restricted to $|X-x|<\eta$ with $k=\pm\lfloor tV\rfloor$ for
$0<t<\alpha/2$, taking logarithms, dividing by $tV$, sending $S\to\infty$,
and then letting $\eta\downarrow 0$ yields:
\begin{itemize}
\item for $k=+\lfloor tV\rfloor$:
$x-C_\alpha t\le \lim\frac{1}{tV}\log\frac{Z_{j+k}}{Z_j}
=-\beta\frac{f(d+t)-f(d)}{t}$;
\item for $k=-\lfloor tV\rfloor$:
$-x-C_\alpha t\le \lim\frac{1}{tV}\log\frac{Z_{j+k}}{Z_j}
=\beta\frac{f(d)-f(d-t)}{t}$.
\end{itemize}
Combining both bounds gives
\[
 -\beta\frac{f(d)-f(d-t)}{t}-C_\alpha t
 \ \le\ x\ \le\
 -\beta\frac{f(d+t)-f(d)}{t}+C_\alpha t .
\]
Letting $t\downarrow 0$ yields $-\beta f'_-(d)\le x\le -\beta f'_+(d)$.
Because $f$ is convex, we also have $f'_-(d)\le f'_+(d)$, i.e.,
$-\beta f'_+(d)\le -\beta f'_-(d)$. Hence equality holds throughout:
$f'_-(d)=f'_+(d)=f'(d)$ and $x=-\beta f'(d)$.

Because this holds for every point $x$ in the support of every restricted
weak limit and $\theta$ can be made arbitrarily small, $X\to-\beta f'(d)$
in probability (defining $X=0$ when $UJ=0$). Finally, applying
\eqref{eq:toggle} with $k=1$ at sector $j-1$ gives
$\liminf\frac{Z_j}{Z_{j-1}}\ge e^{-\beta f'(d)}$, while applying
\eqref{eq:toggle} with $k=-1$ at sector $j$ gives
$\liminf\frac{Z_{j-1}}{Z_j}\ge e^{\beta f'(d)}$. Taking logarithms proves
both inequalities of \eqref{eq:adj}:
$\lim(F_j-F_{j-1})=f'(d)$. Continuous differentiability of $f$ follows
again from convexity.
\end{proof}

\section{Free energy and local equilibrium}\label{sec:free}
In the remainder of the proof we restrict to $\beta\ge\beta_*>0$ (since
high temperatures $b>1$ were already handled in Section~\ref{sec:normal}).
Define the ideal-gas pressure, the interaction-energy quadratic functional,
and the auxiliary infrared mass by
\[
 p_{\beta}=\zeta(5/2)\beta^{-5/2},\qquad
 J_b(d)=2d^2-(d-b)^2,\qquad
 m=u^{5/4}.
\]
Notice that for $d\ge b$, writing $D_0=d-b$ for the excess (condensate)
density gives
\[
 J_b(d)=2(D_0+b)^2-D_0^2=D_0^2+4bD_0+2b^2,
\]
reflecting the direct and exchange weights of condensate-condensate ($1$),
condensate-thermal ($4$), and thermal-thermal ($2$) pair scattering.
All estimates in this section apply both to the main torus $\Lambda_S$
and to finite auxiliary tori of side $S\ge K=u^{-1/2}\to\infty$;
throughout this section $V=S^3$ denotes the volume of the torus under
consideration.

\begin{prop}\label{pr:equil}
Let $u\to 0$, $\beta\to\beta_\infty\in[\beta_*,\infty]$, and
$b\to b_\infty=\zeta(3/2)\beta_\infty^{-3/2}$ (with $b_\infty=0$ when
$\beta_\infty=\infty$).
\begin{enumerate}
\item \emph{Upper bound:} For every bounded $d\ge b$, there exist
translation- and gauge-invariant Fock trial states of mean density
$d+o(1)$ and bounded specific energy satisfying
\begin{equation}\label{eq:trial}
 \frac{\F}{V}\le -p_{\beta}+uJ_b(d)+o(u).
\end{equation}
\item \emph{Lower bound:} Conversely, if a sequence of translation- and
gauge-invariant Fock states has mean density tending to $d_0<\infty$ and
satisfies $\F/V\le -p_{\beta}+O(u)$, then necessarily $d_0\ge b_\infty$ and
\begin{equation}\label{eq:lowerF}
 \liminf\frac{\F/V+p_{\beta}}{u}\ge J_{b_\infty}(d_0).
\end{equation}
\item \emph{Local equilibrium (equality case):} If, in addition, the
quotient in \eqref{eq:lowerF} converges to $J_{b_\infty}(d_0)$, then the
restriction of the state to each fixed bounded cube converges in trace norm
to the mixture of coherent states with random amplitude
\begin{equation}\label{eq:phi}
 \phi(x)=\sqrt{d_0-b_\infty}\,\omega+\xi(x),\qquad
 \E\overline{\xi(0)}\xi(x)=
  \int_{\R^3}\frac{e^{ip\cdot x}}{e^{\beta_\infty c|p|^2}-1}
                         \frac{\dd p}{(2\pi)^3}.
\end{equation}
Here $\omega$ is uniformly distributed on the unit circle $\sph^1\subset\C$,
independent of the centered circular complex Gaussian field $\xi$ (which is
identically zero when $\beta_\infty=\infty$). Furthermore, local first
moments of the particle number converge.
\end{enumerate}
\end{prop}

The proof of Proposition~\ref{pr:equil} spans Subsections~\ref{sec:upper}--\ref{sec:sharp}.
Subsection~\ref{sec:slope} then derives the canonical consequences needed
in the rest of the paper.

\subsection{An upper bound using the scattering solution}\label{sec:upper}
Let $\tau_m$ denote the ideal grand-canonical Gibbs state of $\K+m\N$ on
Fock space, where $\N$ is the particle-number operator and $m=u^{5/4}$.
Its specific pressure $P_m=(\beta V)^{-1}\log\tr e^{-\beta(\K+m\N)}$ and
density $b_m=V^{-1}\langle\N\rangle_{\tau_m}$ satisfy
\begin{equation}\label{eq:heat}
 P_m=p_{\beta}+o(u),\qquad b_m=b+o(1).
\end{equation}

To verify \eqref{eq:heat} uniformly for $\beta\ge\beta_*$ and $S\ge K$,
expand the grand-canonical logarithm in the periodic heat kernel:
\[
 P_m=\sum_{j=1}^\infty\frac{e^{-mj\beta}}{j\beta}\,g_{j\beta}(0),\qquad
 b_m=\sum_{j=1}^\infty e^{-mj\beta}\,g_{j\beta}(0).
\]
Separate each $g_t(0)$ ($t=j\beta$) into its Euclidean zero-winding term
$t^{-3/2}$ and its periodic-image remainder
$g_t^{\neq 0}(0)=\sum_{n\in\Z^3\setminus\{0\}}t^{-3/2}e^{-\pi S^2|n|^2/t}$.
\begin{itemize}
\item \emph{Euclidean mass shift:} Using $0\le 1-e^{-mt}\le mt$, the
pressure shift in infinite space is at most
$m\sum_{j\ge 1}(j\beta)^{-3/2}=mb=O(u^{5/4})=o(u)$. For the density shift,
split at $t=1/m$. The terms with $j\beta\le 1/m$ contribute at most
$\sum_{j\le 1/(m\beta)}m(j\beta)^{-1/2}\le C\sqrt{m}/\beta$.
For the remaining terms, the integral test gives
\[
 \sum_{j>1/(m\beta)}(j\beta)^{-3/2}
 \le C\beta^{-3/2}\min(1,\sqrt{m\beta})\le C\sqrt m/\beta .
\]
Thus the infinite-space density error is $O(\sqrt m)=o(1)$ uniformly
for $\beta\ge\beta_*$.
\item \emph{Finite-box image terms:} For $t=j\beta\le S^2$, we have
$g_t^{\neq 0}(0)\le C t^{-3/2}e^{-c'S^2/t}$. Because $t^{-5/2}e^{-c'S^2/t}
\le CS^{-5}$ and $t^{-3/2}e^{-c'S^2/t}\le CS^{-3}$, summing over at most
$S^2/\beta$ indices yields errors at most $CS^{-3}$ in pressure and $C/S$
in density. For $t=j\beta>S^2$, the full periodic heat kernel
$g_t(0)=V^{-1}\sum_{q\in(2\pi/S)\Z^3}e^{-tc|q|^2}$ satisfies $g_t(0)\le CS^{-3}$
(since $tc(2\pi/S)^2\ge c'>0$). Summing $e^{-mj\beta}/(j\beta)$ over
$j\beta>S^2$ (splitting at $1/m$ if $mS^2<1$) gives a pressure error at
most $CS^{-3}(1+\log_+(1/(mS^2)))$, while summing the geometric series
$e^{-mj\beta}$ gives a density error at most $CS^{-3}/(1-e^{-m\beta})
\le C/S+C/(mS^3)$. Since $S\ge K=u^{-1/2}$ and $m=u^{5/4}$, we have
$S^{-3}\le u^{3/2}$, $S^{-3}\log_+(1/(mS^2))=O(u^{3/2}|\log u|)=o(u)$,
and $mS^3\ge u^{-1/4}\to\infty$, proving \eqref{eq:heat}.
\end{itemize}
The exact same calculation with mass $u$ in place of $m$ shows that
$P_u=p_\beta+O(u)$ and $b_u=b+o(1)$.

\partproof{Displaced ideal state and its two representations}
Put $D_0=d-b\ge 0$, and let $W(\sqrt{D_0})$ be the Weyl displacement
unitary on Fock space satisfying
$W(\sqrt{D_0})^*a(x)W(\sqrt{D_0})=a(x)+\sqrt{D_0}$ (which shifts
only the constant orbital). Define the displaced state
$\tau=W(\sqrt{D_0})\tau_m W(\sqrt{D_0})^*$. Since $\K$ annihilates
constants, $\tau$ is the Gibbs state (with the exact same partition
function $e^{\beta VP_m}$ as $\tau_m$) of the shifted Hamiltonian
\begin{align*}
 H_*&=W(\sqrt{D_0})(\K+m\N)W(\sqrt{D_0})^*
     =\K+m\N-m\sqrt{D_0}\big(a^*(1)+a(1)\big)+mD_0V \\
    &=\K+m\int_{\Lambda_S}\big(a^*(x)-\sqrt{D_0}\big)\big(a(x)-\sqrt{D_0}\big)\dd x
     \ \ge\ \K .
\end{align*}
We use two equivalent descriptions of $\tau$ and its spatial position
process $X$:

\emph{1. Coherent-state mixture (P-representation):}
In the oscillator eigenbasis of each plane-wave mode $p\in(2\pi/S)\Z^3$,
integrating normalized coherent projectors $|z\rangle\langle z|$ against
the centered circular complex Gaussian measure of variance
$G(p)=e^{-\beta(c|p|^2+m)}/(1-e^{-\beta(c|p|^2+m)})$ reproduces the
thermal mode state identically. Tensoring over all modes and applying
$W(\sqrt{D_0})$ shows that $\tau=\E[|\alpha\rangle\langle\alpha|]$ is the
mixture of normalized coherent vectors
$|\alpha\rangle=\bigoplus_{j=0}^\infty e^{-\|\alpha\|^2/2}\alpha^{\otimes j}/\sqrt{j!}$
with random amplitude
\[
 \alpha(x)=\sqrt{D_0}+\xi_m(x),
\]
where $\xi_m$ is a centered circular complex Gaussian field with covariance
operator $G=B(1-B)^{-1}$, $B=e^{-\beta(-c\Delta+m)}$. Conditional on
$\alpha$, the spatial positions $X$ form a Poisson point process on
$\Lambda_S$ of intensity $w(x)=|\alpha(x)|^2$. By Cauchy--Schwarz,
translation invariance, and complex Gaussian Wick contractions
($\E|\xi_m(0)|^2=b_m$, $\E|\xi_m(0)|^4=2b_m^2$), the second factorial
density of $X$ satisfies
\[
 \E_\tau\big[|\alpha(x)|^2|\alpha(y)|^2\big]
 \le \E_\tau|\alpha(0)|^4
 =D_0^2+4D_0 b_m+2b_m^2
 =2(D_0+b_m)^2-D_0^2
 =J_b(d)+o(1),
\]
and likewise the third factorial density is uniformly bounded by
$\E_\tau|\alpha(0)|^6\le C$.

\emph{2. Poisson process of loops and open chains:}
We also express the position law of $X$ under $\tau$ as the union of points
of a Poisson family of ordered lists $(x_1,\dots,x_k)$ of all lengths
$k\ge 1$, governed by the sum of two intensities relative to
$\prod_{i=1}^k\dd x_i$:
\begin{equation}\label{eq:listint}
 \Lambda_{\mathrm{loop}}^{(k)}(x_1,\dots,x_k)
 =\frac{1}{k}B(x_1,x_2)\cdots B(x_k,x_1),\qquad
 \Lambda_{\mathrm{open}}^{(k)}(x_1,\dots,x_k)
 =D_0(1-z)^2\prod_{i=1}^{k-1}B(x_i,x_{i+1}),
\end{equation}
where $z=e^{-\beta m}$ (with the empty product for $k=1$ equal to $1$).
To verify \eqref{eq:listint}, let $0\le h\le 1$ be a measurable multiplier
and put $A=1-h$. Conditional on $\alpha$, the Poisson generating functional
is $\exp(-\langle\alpha,A\alpha\rangle)$. Performing the complex Gaussian
integral over $\xi_m\sim\mathcal{CN}(0,G)$ (rigorously justified via
finite-rank projections onto finitely many Fourier modes and trace-norm
convergence since $\tr G=Vb_m<\infty$) yields
\[
 \log\E_\tau\prod_{x\in X}h(x)
 =-\tr\log(1+GA)-D_0\langle 1,A(1+GA)^{-1}1\rangle .
\]
Since $G=B(1-B)^{-1}$, we have $1+GA=(1-B)^{-1}(1-B+B(1-h))=(1-B)^{-1}(1-Bh)$,
and hence
\[
 -\tr\log(1+GA)=\tr\log(1-B)-\tr\log(1-Bh)
 =\sum_{k=1}^\infty\frac{1}{k}\tr\big[(Bh)^k-B^k\big].
\]
For the second term, using $B1=z1$ (so $(1-B)1=(1-z)1$) and the identity
$1-h=(1-Bh)+(B-1)h$, together with self-adjointness of $B$, we compute
\begin{align*}
 -D_0\langle 1,A(1+GA)^{-1}1\rangle
 &=-D_0(1-z)\langle 1,(1-h)(1-Bh)^{-1}1\rangle \\
 &=-D_0(1-z)\Big(\langle 1,1\rangle
                  +\langle(B-1)1,h(1-Bh)^{-1}1\rangle\Big) \\
 &=-D_0(1-z)V+D_0(1-z)^2\langle 1,h(1-Bh)^{-1}1\rangle \\
 &=D_0(1-z)^2\sum_{k=1}^\infty\big(\langle 1,h(Bh)^{k-1}1\rangle
                                   -\langle 1,B^{k-1}1\rangle\big),
\end{align*}
where the last line used $\sum_{k=1}^\infty(1-z)z^{k-1}V=V$. Comparing
this series with the Poisson log-generating functional
$\sum_{k\ge 1}\int(\prod_{i=1}^k h(x_i)-1)\dd(\Lambda_{\mathrm{loop}}^{(k)}
+\Lambda_{\mathrm{open}}^{(k)})$ proves the Poisson-list representation
\eqref{eq:listint}.

A crucial consequence is the following correlation inequality: for any
symmetric Jastrow factor $G_f(X)=\prod_{i<j}f(x_i-x_j)$ with
$0\le f\le 1$, normalization $Z_f=\E_\tau G_f^2$, and nonnegative function
$A_1$ of an ordered $r$-tuple $X_I$ of distinct particles,
\begin{equation}\label{eq:lists}
 \E_\tau\sum_I A_1(X_I)G_f(X\setminus X_I)^2
 \le Z_f\,\E_\tau\sum_I A_1(X_I).
\end{equation}
Indeed, in the Poisson-list representation, each ordered tuple $X_I$
determines the (at most $r$) lists containing its points together with
the slots they occupy. Dropping all factors of $f\le 1$ that involve any
point of those selected lists only increases $G_f(X\setminus X_I)^2$ to
$G_f(X_{\mathrm{rem}})^2$, where $X_{\mathrm{rem}}$ is the union of all
unselected lists. By the Slivnyak--Mecke property of a Poisson point
process (cancellation of Poisson factorials), conditional on the selected
lists and slots, the unselected lists follow the exact original Poisson
law, so $\E[G_f(X_{\mathrm{rem}})^2]=Z_f$. Summing over all choices of
selected lists and slots recovers \eqref{eq:lists}.

\partproof{Scattering Jastrow factor and normalization}
Fix a large cutoff radius $D_1>R/a$. For a bounded potential set $\lambda=1$
and let $f_0$ be the radial zero-energy scattering solution of
$(-2c\Delta+v_u)f_0=0$ on $\R^3$ with $f_0(x)=1-u/|x|$ for $|x|\ge R_u$.
For hard spheres, choose an auxiliary core enlargement $1<\lambda<D_1$ and
set $f_0(x)=(1-\lambda u/|x|)_+$. Define the truncated Jastrow factor by
\[
 f(x)=\begin{cases}
  f_0(x)/(1-\lambda/D_1), & |x|\le D_1 u,\\
  1, & |x|>D_1 u.
 \end{cases}
\]
Note that $0\le f\le 1$, $f$ is Lipschitz (and vanishes on $|x|\le\lambda u$
in the hard-sphere case, with $\lambda>1$ providing a strict hard-core
margin for form approximation), $f(D_1 u)=1$, and
$f'(D_1 u^-)=\frac{\lambda u}{(1-\lambda/D_1)(D_1 u)^2}$. Integrating by
parts on the ball $B(0,D_1 u)$ (using $(-2c\Delta+v_u)f=0$ on the
annulus, with the potential term omitted for spheres) and recalling
$c=(4\pi)^{-1}$ gives
\begin{equation}\label{eq:scatint}
 \int_{\R^3}\left(c|\nabla f|^2+\frac{1}{2}v_u f^2\right)\dd x
 =c\int_{\partial B(0,D_1 u)}f\,\partial_r f\,\dd\sigma
 =\frac{\lambda u}{1-\lambda/D_1},
 \qquad \int_{\R^3}|\nabla f|\dd x\le C_{D_1}u^2 .
\end{equation}
Here the $L^1$ gradient bound follows by integrating $|\nabla f(r)|\le C\lambda u/r^2$
on $r\le D_1 u$ (in the bounded case $|\nabla f(r)|\le C/u$ on $r\le R_u$).

Define the Jastrow-tilted trial state
\[
 \sigma=\frac{G_f\tau G_f}{Z_f},\qquad Z_f=\E_\tau[G_f(X)^2].
\]
We first bound $-\log Z_f$ and verify that the tilted mean density remains
$d+o(1)$. Conditional on the coherent amplitude $\alpha$ (with
$w=|\alpha|^2$), let $Z(t)=\E_{\mathrm{Pois}(tw)}[G_f(X)^2]$ for
$t\in[0,1]$. Differentiating the Poisson series via Mecke's formula gives
\begin{align*}
 Z'(t)&=\int_{\Lambda_S}w(x)\,\E_{\mathrm{Pois}(tw)}
        \!\left[G_f(X\cup\{x\})^2-G_f(X)^2\right]\dd x \\
      &=-\int_{\Lambda_S}w(x)\,\E_{\mathrm{Pois}(tw)}
        \!\left[G_f(X)^2\left(1-\prod_{y\in X}f(x-y)^2\right)\right]\dd x.
\end{align*}
Dividing by $-Z(t)$ and writing $\E_{t,f}$ for the $G_f^2$-tilted Poisson
expectation yields
\[
 -(\log Z)'(t)
 =\int_{\Lambda_S}w(x)\,\E_{t,f}\!\left[1-\prod_{y\in X}f(x-y)^2\right]\dd x
 \le \int_{\Lambda_S}w(x)\,\E_{t,f}\!\left[\sum_{y\in X}\big(1-f(x-y)^2\big)\right]\dd x.
\]
By Mecke's formula, inserting a point $y$ multiplies $G_f(X)^2$ by
$\prod_{z\in X}f(y-z)^2\le 1$, so the one-point intensity of the tilted
law $\E_{t,f}$ is bounded above by $tw(y)$. Hence
\[
 -(\log Z)'(t)\le t\iint_{\Lambda_S^2}w(x)w(y)\big(1-f(x-y)^2\big)\dd x\dd y.
\]
Integrating $t$ from $0$ to $1$ gives
$-\log Z(1)\le\frac12\iint w(x)w(y)(1-f(x-y)^2)\dd x\dd y$. Applying
Jensen's inequality in $\alpha$ to $Z_f=\E_\alpha[Z(1)]$, and using the
second factorial density bound $\E[w(x)w(y)]\le J_b(d)+o(1)$ together with
$\int(1-f^2)\le C_{D_1}u^3$, we obtain
\begin{equation}\label{eq:Zf}
 -\log Z_f\le \E_\alpha[-\log Z(1)]\le C_{D_1}Vu^3.
\end{equation}

Since $0\le G_f^2\le 1$, the joint tilted probability law of $(\alpha,X)$
(whose Radon--Nikodym derivative is $G_f(X)^2/Z_f$) has relative entropy
at most $-\log Z_f\le C_{D_1}Vu^3$ against the untilted law under $\tau$.
For $Y=\|\alpha\|^2$, the complex Gaussian formula gives, for $|t|\le c'm$,
\[
 \log\E_\tau e^{t\|\alpha\|^2}
 =-\tr\log(1-tG)+tD_0\langle 1,(1-tG)^{-1}1\rangle,
\]
and expanding to second order around $t=0$ using $\|G\|\le C/m$ and
$\tr G=Vb_m=O(V)$ yields
$\log\E_\tau e^{t(Y-\E_\tau Y)}\le C t^2(\|G\|\tr G+D_0V\|G\|)\le CVt^2/m$.
For $Y=|X|$, conditional on $\alpha$ we have $|X|\sim\mathrm{Pois}(\|\alpha\|^2)$,
so $\E[e^{t|X|}\mid\alpha]=e^{(e^t-1)\|\alpha\|^2}$, giving the same
quadratic log-moment bound (with $t$ replaced by $e^t-1$). Applying the
entropy inequality $\pm(\E_f Y-\E_\tau Y)\le |t|^{-1}(C_{D_1}Vu^3+CVt^2/m)$
at $t=\pm\sqrt{mu^3}=\pm u^{17/8}\ll m$ yields
\[
 \frac{|\E_f Y-\E_\tau Y|}{V}
 \le C_{D_1}\sqrt{\frac{u^3}{m}}=C_{D_1}u^{7/8}=o(1),
\]
so both tilted means $\E_f\|\alpha\|^2/V$ and $\E_f|X|/V=\langle\N\rangle_\sigma/V$
equal $d+o(1)$.

\partproof{Free energy evaluation for $\sigma$}
Set $\tilde\sigma=\tau^{1/2}G_f^2\tau^{1/2}/Z_f$. Because $G_f\tau G_f$
and $\tau^{1/2}G_f^2\tau^{1/2}$ have the exact same nonzero spectrum,
$\tr(\sigma\log\sigma)=\tr(\tilde\sigma\log\tilde\sigma)$. Moreover,
$0\le G_f^2\le 1$ implies $\tilde\sigma\le\tau/Z_f$ as operators. By
operator monotonicity of the logarithm and
$\log\tau=-\beta H_*-\beta VP_m$,
\[
 \beta^{-1}\tr(\sigma\log\sigma)
 \le \beta^{-1}\tr\!\big(\tilde\sigma\log(\tau/Z_f)\big)
 =-VP_m-\beta^{-1}\log Z_f
  -\frac{\tr\big(\tau\cdot\frac12\{G_f^2,H_*\}\big)}{Z_f},
\]
where we used cyclicity and self-adjointness to write
$\tr(\tau^{1/2}G_f^2\tau^{1/2}H_*)=\frac12\tr(\tau\{G_f^2,H_*\})$.
Adding $\langle\K+\U\rangle_\sigma\le\langle H_*\rangle_\sigma+\langle\U\rangle_\sigma$
(since $H_*\ge\K$) produces
\begin{equation}\label{eq:tilttrial}
 \F(\sigma)\le -VP_m-\beta^{-1}\log Z_f+\langle\U\rangle_\sigma+
 \frac{\tr\tau\big(G_fH_*G_f-\frac12\{G_f^2,H_*\}\big)}{Z_f}.
\end{equation}

We evaluate each part of the double-commutator term
$G_fH_*G_f-\frac12\{G_f^2,H_*\}$ (justified first in the eigenbasis of
$H_*$, using finite number moments and the Lipschitz multipliers):
\begin{itemize}
\item \emph{Number and constant terms ($m\N+mD_0V$):} These commute with
$G_f$ and cancel identically.
\item \emph{Source term ($-m\sqrt{D_0}(a^*(1)+a(1))$):} In configuration
space, $a^*(1)$ maps a configuration $X$ to $X\cup\{x\}$ (integrated over
$x$). Evaluating the matrix element of
$-m\sqrt{D_0}(G_f a^*(1)G_f-\frac12 G_f^2 a^*(1)-\frac12 a^*(1)G_f^2)$
in a coherent state $|\alpha\rangle$ yields the factor
\[
 \frac{1}{2}m\sqrt{D_0}\big(G_f(X\cup\{x\})-G_f(X)\big)^2
 \le \frac{1}{2}m\sqrt{D_0}\,G_f(X)^2,
\]
because $0\le G_f(X\cup\{x\})\le G_f(X)$. Summing over both orientations
($a^*(1)$ and $a(1)$) and averaging over $\alpha$ bounds the normalized
source contribution in \eqref{eq:tilttrial} by
$m\sqrt{D_0}\E_f\int_{\Lambda_S}|\alpha(x)|\dd x
\le m\sqrt{D_0}V^{1/2}(\E_f\|\alpha\|^2)^{1/2}=O(mV)=o(uV)$.
\item \emph{Kinetic and pair terms:} By the product rule for the real
multiplier $G_f$, the kinetic contribution to the numerator in
\eqref{eq:tilttrial} is $c\E_\tau\sum_i|\nabla_i G_f(X)|^2$. Write
\[
 \nabla_i G_f(X)=\sum_{j\ne i}\nabla f(x_i-x_j)
   \prod_{\substack{a<b\\\{a,b\}\ne\{i,j\}}} f(x_a-x_b).
\]
This identity holds almost everywhere even where a hard-sphere factor
vanishes. Squaring gives diagonal pair terms ($j=k$) and off-diagonal
triple cross terms ($j\ne k$). Combining the diagonal pair terms with
$\langle\U\rangle_\sigma$, and noting that
$G_f(X)^2\le f(x_i-x_j)^2 G_f(X\setminus\{x_i,x_j\})^2$,
we apply \eqref{eq:lists} with two labels to the pair terms and three
labels to the cross terms. By \eqref{eq:scatint}
and our factorial density bounds, the combined kinetic plus interaction
cost divided by $V$ is at most
\[
 \big(J_b(d)+o(1)\big)\frac{\lambda u}{1-\lambda/D_1}
 +C\left(\int_{\R^3}|\nabla f|\dd x\right)^2
 =\big(J_b(d)+o(1)\big)\frac{\lambda u}{1-\lambda/D_1}+O_{D_1}(u^4).
\]
\end{itemize}
Combining this with \eqref{eq:heat} and \eqref{eq:Zf} (noting
$-\beta^{-1}\log Z_f\le C_{D_1}Vu^3=o(uV)$) gives
$\F(\sigma)/V\le -p_\beta+uJ_b(d)\frac{\lambda}{1-\lambda/D_1}+o_{D_1}(u)$.
Dephasing $\sigma$ in particle number (which makes it gauge-invariant)
leaves $\langle H\rangle$ unchanged and can only decrease $\F(\sigma)$.
Finally, choosing $D_1\to\infty$ and $\lambda\downarrow 1$ sufficiently
slowly as $u\downarrow 0$ (a diagonal sequence) yields \eqref{eq:trial}.

To verify that these trial states have bounded specific energy (as needed
in Lemma~\ref{le:thermo}), apply the ideal variational inequality with
half the kinetic energy ($\K/2$) and chemical potential $-1$ (whose
pressure is $O(1)$):
\[
 \F(\sigma)
 =\frac{1}{2}\langle\K\rangle_\sigma+\langle\U\rangle_\sigma-\langle\N\rangle_\sigma
  +\Big(\langle\K/2+\N\rangle_\sigma-\beta^{-1}\mathcal S(\sigma)\Big)
 \ge \frac{1}{2}\langle\K\rangle_\sigma+\langle\U\rangle_\sigma-\langle\N\rangle_\sigma-CV.
\]
Since $\F(\sigma)/V$ and $\langle\N\rangle_\sigma/V$ are bounded above,
$\langle H\rangle_\sigma/V\le C$. This completes the proof of the upper
bound \eqref{eq:trial}.

\subsection{A local bound on multiple occupancy}\label{sec:multi}
We now turn to the lower bound and local convergence in
Proposition~\ref{pr:equil}. Set the high-momentum cutoff
\[
 P_*=\log(1/u),
\]
and decompose every one-particle function into low- and high-momentum parts
$f=f_<+f_>$ corresponding to Fourier modes $|p|\le P_*$ and $|p|>P_*$.
Write $\K_>=\mathrm d\Gamma(-c\Delta\1_{|p|>P_*})$ for the high-momentum
kinetic energy. For any Fock state $\sigma$ of finite energy and finite
mean particle number, define its relative-entropy free-energy excess with
respect to $\tau_m$:
\[
 \mathcal R=\langle\K+m\N\rangle_\sigma-\beta^{-1}\mathcal S(\sigma)+VP_m
           =\beta^{-1}\D(\sigma\Vert\tau_m)\ge 0,
\]
where $\mathcal S(\sigma)=-\tr(\sigma\log\sigma)$ is the von Neumann
entropy and $\D(\sigma\Vert\tau_m)=\tr[\sigma(\log\sigma-\log\tau_m)]$
is the quantum relative entropy.

\partproof{High-momentum kinetic energy and low-momentum moments}
We claim that for every fixed $0<\eps<1$,
\begin{equation}\label{eq:mom}
 (1-\eps)\langle\K_>\rangle\le\mathcal R+o(uV),\qquad
 \langle\mathrm d\Gamma(|p|^{2j}\1_{|p|\le P_*})\rangle
 \le C_j\big(V+(1+P_*^{2j-2})\mathcal R\big)\quad(1\le j\le 4).
\end{equation}
Both inequalities follow from perturbing the dispersion $\omega(p)=c|p|^2+m$
in the ideal variational principle:
\begin{itemize}
\item For the first bound, lower the high-momentum dispersion on
$|p|>P_*$ from $c|p|^2+m$ to $\eps c|p|^2+m$, defining $\tilde\K_\eps=\K-(1-\eps)\K_>$.
By the Gibbs variational principle for $\tilde\K_\eps+m\N$,
\[
 (1-\eps)\langle\K_>\rangle
 =\langle\K+m\N\rangle-\beta^{-1}\mathcal S
  -\big(\langle\tilde\K_\eps+m\N\rangle-\beta^{-1}\mathcal S\big)
 \le \mathcal R+V\big(P^{\mathrm{id}}(\tilde\K_\eps+m\N)-P_m\big).
\]
The pressure change is
\begin{align*}
 P^{\mathrm{id}}(\tilde\K_\eps+m\N)-P_m
 &=\frac{1}{\beta V}\sum_{|p|>P_*}\log\frac{1-e^{-\beta(c|p|^2+m)}}{1-e^{-\beta(\eps c|p|^2+m)}} \\
 &\le \frac{C}{\beta V}\sum_{|p|>P_*}e^{-\beta\eps c|p|^2}
  \le C_\eps e^{-c'\eps\beta_* P_*^2}=o(u),
\end{align*}
because $P_*^2=(\log(1/u))^2\gg\log(1/u)$.
\item For the second bound, let $h_j(p)=\frac{c|p|^{2j}\1_{|p|\le P_*}}{2(1+P_*^{2j-2})}$,
so that $0\le h_j(p)\le \frac12 c|p|^2$ everywhere. Perturbing the
dispersion by $-h_j(p)$ yields
\[
 \langle\mathrm d\Gamma(h_j)\rangle
 \le \mathcal R+V\big(P^{\mathrm{id}}(\K-\mathrm d\Gamma(h_j)+m\N)-P_m\big).
\]
By the fundamental theorem of calculus along the linear path
$\K-s\,\mathrm d\Gamma(h_j)+m\N$ ($s\in[0,1]$), the pressure difference is
bounded by the expectation of $V^{-1}\mathrm d\Gamma(h_j)$ in the ideal
gas with reduced dispersion $\frac12 c|p|^2+m$ (since the occupation
number is increasing in $s$):
\[
 \frac{1}{V}\sum_{|p|\le P_*}\frac{h_j(p)}{e^{\beta(c|p|^2/2+m)}-1}
 \le \frac{C}{1+P_*^{2j-2}}\cdot\frac{1}{V}\sum_{0<|p|\le P_*}\frac{|p|^{2j}}{e^{\beta_* c|p|^2/2}-1}
 \le \frac{C_j}{1+P_*^{2j-2}},
\]
where the shell sum over $|p|\le P_*$ converges uniformly in $S$ and
$\beta\ge\beta_*$ because $|p|^{2j}/(e^{\beta_* c|p|^2/2}-1)$ decays
super-polynomially at large $|p|$ and behaves as $|p|^{2j-2}$ near $p=0$
(integrable in 3D for all $j\ge 1$). Multiplying through by
$2(1+P_*^{2j-2})/c$ gives the second inequality of \eqref{eq:mom}.
\end{itemize}
Both bounds in \eqref{eq:mom} hold identically when $m$ is replaced by $u$
in the definition of $\mathcal R$.

\partproof{Multiple occupancy in small cubes}
Let $\{Q\}$ be a collection of disjoint cubes in $\Lambda_S$ of side length
in $[l,2l]$, where $0<l<1$ is fixed, and write $N_Q=\#(X\cap Q)$ for the
number of particles in $Q$. For hard spheres, choose any fixed nonzero
bounded nonnegative radial step function supported strictly inside the
physical core $|x|<a$ and rescale it as $v_u(x)=c\ell^2 v(\ell x)$; on
the zero-extended hard-sphere state this comparison potential has zero
expectation, so we may write $\U_Q$ for the internal pair interaction
inside $Q$ in both models uniformly. We claim that for small $u$,
\begin{equation}\label{eq:multi}
 \frac{u}{l^3}\sum_Q\E\big[N_Q\1_{\{N_Q\ge 2\}}\big]
 \le C\left(\langle\K_>\rangle+\sum_Q\langle\U_Q\rangle\right)
    +\frac{Cu}{l}\sum_{j=1}^3 l^{2j-2}
        \langle\mathrm d\Gamma(|p|^{2j}\1_{|p|\le P_*})\rangle .
\end{equation}

To prove \eqref{eq:multi}, we first establish a one-body Poincaré--Sobolev
bound on any cube $Q$ of side $\in[l,2l]$ and any fixed partner $y\in Q$:
for every $w\in H^1(Q)$,
\begin{equation}\label{eq:poincare}
 \frac{u}{l^3}\int_Q|w(x)|^2\dd x
 \le C\int_Q\big(|\nabla w(x)|^2+v_u(x-y)|w(x)|^2\big)\dd x .
\end{equation}
Indeed, for small $u$ (so $R_u\ll l$), the cube $Q$ contains at least one
inward octant of the ball $B(y,R_u)$, giving
$\int_Q v_u(x-y)\dd x\ge \frac18\int_{\R^3}v_u=c'u$. Moreover, the
$L^{3/2}$ norm of $v_u$ is scale-invariant in three dimensions:
$\|v_u\|_{3/2}=c\|v\|_{3/2}\le C$. Let $\bar w_Q=|Q|^{-1}\int_Q w$ be the
mean of $w$ on $Q$. Using $|\bar w_Q|^2\le 2|w(x)|^2+2|w(x)-\bar w_Q|^2$,
integrating against $v_u(x-y)$ over $Q$, and applying H\"older's inequality
with exponents $(3/2,3)$ followed by the scale-invariant three-dimensional
Sobolev--Poincar\'e inequality $\|w-\bar w_Q\|_{L^6(Q)}\le C\|\nabla w\|_{L^2(Q)}$
gives
\begin{align*}
 c'u|\bar w_Q|^2
 &\le 2\int_Q v_u(x-y)|w(x)|^2\dd x
      +2\|v_u\|_{3/2}\|w-\bar w_Q\|_{L^6(Q)}^2 \\
 &\le 2\int_Q v_u(x-y)|w(x)|^2\dd x+C\|\nabla w\|_{L^2(Q)}^2.
\end{align*}
On the other hand,
$\frac{u}{l^3}\int_Q|w|^2\le C u|\bar w_Q|^2+\frac{2u}{l^3}\int_Q|w-\bar w_Q|^2
\le Cu|\bar w_Q|^2+C\frac{u}{l}\|\nabla w\|_{L^2(Q)}^2$ by the standard
Poincar\'e inequality on $Q$. Since $u/l\le 1$ for small $u$, combining
the two estimates yields \eqref{eq:poincare}.

Now work on a fixed $n$-particle wavefunction $\Psi$, distinguish one
particle coordinate $x_i$ with all other coordinates $Y$ fixed, and write
$\psi(x)=\Psi(x,Y)=\psi_<(x)+\psi_>(x)$ for the one-coordinate slice.
Whenever a cube $Q$ contains at least one point of $Y$, pick a single
partner $y=y(Q,Y)\in Y\cap Q$ (depending only on $Y$ and $Q$). Define
$w(x)=\psi_>(x)+\psi_<(y)$, so $\nabla w=\nabla\psi_>$. By the
fundamental theorem of calculus, for all $x\in Q$,
\[
 |\psi(x)-w(x)|=|\psi_<(x)-\psi_<(y)|\le 2\sqrt{3}\,l\sup_{Q}|\nabla\psi_<|.
\]
Applying \eqref{eq:poincare} to $w$, replacing $w$ by $\psi$ on the left
and in the potential term on the right via $|a|^2\le 2|b|^2+2|a-b|^2$,
and noting that $\int_Q v_u(x-y)\dd x\le Cu$ yields
\[
 \frac{u}{l^3}\int_Q|\psi(x)|^2\dd x
 \le C\int_Q\big(|\nabla\psi_>(x)|^2+v_u(x-y)|\psi(x)|^2\big)\dd x
     +Cul^2\sup_{Q}|\nabla\psi_<|^2.
\]
By the scaled $H^2$ Sobolev embedding on a cube $Q$ of side $\asymp l$,
the squared supremum of each first derivative is bounded by
\[
 \sup_{Q}|\nabla\psi_<|^2
 \le C\left(l^{-3}\int_Q|\nabla\psi_<|^2
            +l^{-1}\int_Q|\nabla^2\psi_<|^2
            +l\int_Q|\nabla^3\psi_<|^2\right).
\]
Multiply by $ul^2$, integrate over $Y$, and sum over all cubes $Q$
occupied by $Y$ and all distinguished labels $i$. On the left-hand side,
every particle $x_i\in Q$ belonging to a cube with $N_Q\ge 2$ has a
partner in $Y\cap Q$, so the left side equals
$\frac{u}{l^3}\sum_Q\E[N_Q\1_{\{N_Q\ge 2\}}]$. On the right-hand side,
the cubes $Q$ are disjoint, each pair $(x_i,y)$ is charged at most twice
(once from $x_i$ and once from $y$), and summing the $H^2$-embedding
integrals over the disjoint cubes $Q\subset\Lambda_S$ bounds them by the
global Fourier moments $\langle\mathrm d\Gamma(|p|^{2j}\1_{|p|\le P_*})\rangle$
for $j=1,2,3$. This proves \eqref{eq:multi}.

\partproof{Uniform integrability and local trace-norm precompactness}
For any sequence of translation-invariant states satisfying the hypothesis
$\F/V\le -p_\beta+O(u)$ of Proposition~\ref{pr:equil}, the relation
$\F/V+p_\beta=(\mathcal R+\langle\U\rangle)/V-m\langle\N\rangle/V+(p_\beta-P_m)$
and \eqref{eq:heat} imply $\mathcal R+\langle\U\rangle=O(uV)$. Applying
\eqref{eq:mom} (noting $uP_*^4\mathcal R=O(u^2 P_*^4 V)=o(uV)$) and
\eqref{eq:multi} on a full tiling of $\Lambda_S$ by cubes of side
$\in[l,2l]$ yields
\[
 \limsup_{u\to 0}\frac{1}{V}\sum_Q\E\big[N_Q\1_{\{N_Q\ge 2\}}\big]
 \le Cl^2.
\]
By translation invariance, averaging over grid shifts shows that for any
fixed bounded cube $\Lambda_0\subset\Lambda_S$, subdividing $\Lambda_0$
into $O(l^{-3})$ subcells of side $l$ bounds the expected number of
particles in $\Lambda_0$ lying in multiply occupied subcells by
$Cl^2|\Lambda_0|$ in the limit. Since at most $O(l^{-3})$ particles can
occupy singly occupied subcells of $\Lambda_0$, for any $M>C_0 l^{-3}$
every configuration with $N_{\Lambda_0}>M$ has at least half its particles
in multiply occupied subcells, giving
$\limsup \E[N_{\Lambda_0}\1_{\{N_{\Lambda_0}>M\}}]\le 2Cl^2|\Lambda_0|$.
Sending $l\downarrow 0$ proves that the local particle number
$N_{\Lambda_0}$ is uniformly integrable along the sequence.

Moreover, restricting the one-coordinate gradient to $\Lambda_0$ and using
translation invariance bounds the expected Neumann kinetic energy of the
local state $\sigma_{\Lambda_0}$ by
$|\Lambda_0|\langle\K\rangle_\sigma/V\le C|\Lambda_0|$ (from the ideal
variational bound with $\K/2$ as at the end of Subsection~\ref{sec:upper}).
Let $T_{\Lambda_0}=\mathrm d\Gamma(-c\Delta_{\Lambda_0}^{\mathrm N}+1)$
on Fock space over $\Lambda_0$. Because the one-body operator
$-c\Delta_{\Lambda_0}^{\mathrm N}+1$ has discrete spectrum tending to
infinity and strictly positive bottom eigenvalue $1$, its second
quantization $T_{\Lambda_0}$ has compact resolvent (every spectral
subspace $\{T_{\Lambda_0}\le E\}$ is finite-dimensional). Since
$\tr(T_{\Lambda_0}\sigma_{\Lambda_0})\le C|\Lambda_0|$, Markov's
inequality bounds the spectral tail $\tr(P_{>E}\sigma_{\Lambda_0})\le C|\Lambda_0|/E$.
Writing $\sigma_{\Lambda_0}=P_{\le E}\sigma_{\Lambda_0}P_{\le E}
+P_{\le E}\sigma_{\Lambda_0}P_{>E}+P_{>E}\sigma_{\Lambda_0}P_{\le E}
+P_{>E}\sigma_{\Lambda_0}P_{>E}$, Cauchy--Schwarz bounds the trace norm
of the off-diagonal terms by $2(\tr P_{>E}\sigma_{\Lambda_0})^{1/2}
=O(E^{-1/2})$. Since finite-dimensional trace-class balls are compact,
the sequence of local states $\{\sigma_{\Lambda_0}\}$ is precompact in
trace norm.

\subsection{Identification of the local state}\label{sec:ident}
Pass to a subsequence along which the local states on every fixed bounded
cube converge in trace norm. We first show that the limiting local state
is a mixture of coherent states with amplitude $\phi(x)=Z+\xi(x)$, where
$Z$ is a circular complex random variable independent of the thermal
Gaussian field $\xi$ in \eqref{eq:phi} (with $\xi\equiv 0$ when
$\beta_\infty=\infty$).

\partproof{Case 1: Finite limiting inverse temperature ($\beta_\infty<\infty$)}
Perform the standard coherent-state (Husimi) POVM measurement on all
Fourier modes $|p|\le P_*$, recording the complex outcomes
$Z_p\in\C$ ($|p|\le P_*$). Recall that for a single bosonic mode, the
resolution of the identity $\int_\C|z\rangle\langle z|\,\frac{\dd^2 z}{\pi}=I$
gives measurement density $p(z)=\pi^{-1}\langle z|\rho|z\rangle$, whose
second moment in the number basis is
$\E|Z_p|^2=\sum_{n\ge 0}\rho_{nn}\int\frac{|z|^{2n+2}}{\pi n!}e^{-|z|^2}\dd^2 z
=\sum_{n\ge 0}(n+1)\rho_{nn}=1+\langle\nn_p\rangle$.
By translation invariance, distinct Fourier modes are uncorrelated:
$\E\overline{Z_p}Z_q=\delta_{pq}(1+\langle\nn_p\rangle)$. Under the
reference ideal state $\tau_m$, the measured outcomes $\{Z_p\}$ are
independent centered circular complex Gaussian variables of variances
$1+G(p)$, where $G(p)=(e^{\beta(c|p|^2+m)}-1)^{-1}$.

Introduce the intermediate momentum threshold
\[
 \lambda_*=u^{1/4}.
\]
Because the Husimi measurement is a quantum-to-classical channel,
monotonicity of relative entropy gives
$H(\{Z_p\}_{|p|\le P_*}\Vert\tau_m^{\mathrm{meas}})
\le\D(\sigma\Vert\tau_m)=\beta\mathcal R=O(uV)$
(using $\beta\to\beta_\infty<\infty$ and \eqref{eq:heat}). For continuous
outcomes, apply \cite[Theorem~1]{MR} to each finite measurable partition
of the outcomes, using a diagonal output state, and take the supremum
over partitions to recover the classical relative entropy. By the chain
rule for classical relative entropy, decomposing into the low modes
$Z_{\mathrm{lo}}=\{Z_p:|p|\le\lambda_*\}$ and the upper modes
$Z_{\mathrm{hi}}=\{Z_p:\lambda_*<|p|\le P_*\}$ yields
\begin{equation}\label{eq:chainent}
 \E_{Z_{\mathrm{lo}}}\Big[H\big(Z_{\mathrm{hi}}\mid Z_{\mathrm{lo}}
   \ \Vert\ \tau_{m,\mathrm{hi}}^{\mathrm{meas}}\big)\Big]
 \le H(\{Z_p\}_{|p|\le P_*}\Vert\tau_m^{\mathrm{meas}})
 \le C uV .
\end{equation}

Let $f_1\in C_c^\infty(\R^3;\C)$ be a smooth compactly supported test
function (embedded in $\Lambda_S$ for large $S$), with Fourier transform
$\widehat f_1(p)=\int_{\R^3}e^{-ip\cdot x}f_1(x)\dd x$. Consider the
spatially averaged characteristic observable
\[
 \Phi(Z_{\mathrm{lo}},Z_{\mathrm{hi}})
 =\frac{1}{V}\int_{\Lambda_S}
   \exp\!\left(2i\operatorname{Im}\sum_{|p|\le P_*}
     \overline{Z_p}\,V^{-1/2}e^{-ip\cdot x}\widehat f_1(p)\right)\dd x .
\]
For fixed $Z_{\mathrm{lo}}$, both the real and imaginary parts of $\Phi$
are Lipschitz functions of the upper-mode vector $Z_{\mathrm{hi}}$ (in
the Euclidean norm $\ell^2$) with Lipschitz constant at most
$2\|\widehat f_1\|_\infty/\sqrt{V}$. Indeed, changing $Z_{\mathrm{hi}}$
to $Z_{\mathrm{hi}}'$ changes the exponent by
$2i\operatorname{Im}\sum_{\lambda_*<|p|\le P_*}(\overline{Z_p-Z_p'})V^{-1/2}e^{-ip\cdot x}\widehat f_1(p)$;
using $|e^{i\alpha}-e^{i\beta}|\le|\alpha-\beta|$, Cauchy--Schwarz in $x$,
and Parseval's identity on $\Lambda_S$ gives
\[
 \big|\Phi(Z_{\mathrm{lo}},Z_{\mathrm{hi}})-\Phi(Z_{\mathrm{lo}},Z_{\mathrm{hi}}')\big|
 \le \frac{2}{\sqrt{V}}\left(\sum_{\lambda_*<|p|\le P_*}
      |Z_p-Z_p'|^2|\widehat f_1(p)|^2\right)^{1/2}
 \le \frac{2\|\widehat f_1\|_\infty}{\sqrt{V}}\|Z_{\mathrm{hi}}-Z_{\mathrm{hi}}'\|_2.
\]
Under $\tau_{m,\mathrm{hi}}^{\mathrm{meas}}$, the real and imaginary
components of $Z_{\mathrm{hi}}$ are independent Gaussians with variances
bounded by $\sigma_{\max}^2=\sup_{|p|>\lambda_*}(1+G(p))/2\le C/\lambda_*^2$.
For any $L$-Lipschitz function $F$ of a standard real Gaussian vector $X$,
the Maurey--Pisier argument gives
$\log\E e^{t(F(X)-\E F(X))}\le(\pi^2/8)t^2 L^2$.
Indeed, by Jensen with an independent copy $Y$,
$\E e^{t(F(X)-\E F(X))}\le\E e^{t(F(Y)-F(X))}$.
Writing the rotational
interpolation $X_v=X\cos v+Y\sin v$ ($0\le v\le\pi/2$) with tangent
$X_v'=-X\sin v+Y\cos v$ (which is an independent standard normal vector
at each $v$), Jensen's inequality in $v$ gives
\begin{align*}
 \E e^{t(F(Y)-F(X))}
 &=\E\exp\!\left(t\int_0^{\pi/2}\nabla F(X_v)\cdot X_v'\dd v\right) \\
 &\le \frac{2}{\pi}\int_0^{\pi/2}\E\exp\!\left(\frac{\pi}{2}t\,\nabla F(X_v)\cdot X_v'\right)\dd v
  \le e^{\pi^2 t^2 L^2/8}
\end{align*}
by integrating over the independent normal $X_v'$ conditional on $X_v$
(where $|\nabla F(X_v)|\le L$). Scaling by $\sigma_{\max}\le C/\lambda_*$
and $L=2\|\widehat f_1\|_\infty/\sqrt{V}$ shows that under
$\tau_{m,\mathrm{hi}}^{\mathrm{meas}}$, both $\operatorname{Re}\Phi$
and $\operatorname{Im}\Phi$ have centered log-moment bounded by
$C_{f_1}t^2/(\lambda_*^2 V)$. Applying the entropy inequality
$|\E_P\Phi-\E_Q\Phi|\le t^{-1}(H(P\Vert Q)+C_{f_1}t^2/(\lambda_*^2 V))$
conditional on $Z_{\mathrm{lo}}$, optimizing over $t>0$ to get
$C_{f_1}(H(P\Vert Q)/(\lambda_*^2 V))^{1/2}$, averaging over
$Z_{\mathrm{lo}}$ via Cauchy--Schwarz and \eqref{eq:chainent}, shows that
replacing $Z_{\mathrm{hi}}$ by an independent ideal copy
$\tilde Z_{\mathrm{hi}}\sim\tau_{m,\mathrm{hi}}^{\mathrm{meas}}$ changes
$\E[\Phi]$ by at most
\[
 C_{f_1}\left(\frac{CuV}{\lambda_*^2 V}\right)^{1/2}
 =C_{f_1}\frac{\sqrt{u}}{\lambda_*}=C_{f_1}u^{1/4}=o(1).
\]

By translation invariance of $\sigma$ and $\tau_m$, the expectation of
$\Phi$ equals its integrand at $x=0$. Separating the low and upper modes
at $x=0$ yields
\[
 \E[\Phi]
 =\E\exp\!\left(2i\operatorname{Im}\sum_{|p|\le\lambda_*}
                \overline{Z_p}\,V^{-1/2}\widehat f_1(p)\right)
  \cdot\E_{\tau_m}\exp\!\left(2i\operatorname{Im}\sum_{\lambda_*<|p|\le P_*}
                \overline{\tilde Z_p}\,V^{-1/2}\widehat f_1(p)\right)+o(1).
\]
In the low-mode factor, since $|\widehat f_1(p)-\widehat f_1(0)|\le C_{f_1}|p|
\le C_{f_1}\lambda_*$ and
$\E\big|V^{-1/2}\sum_{|p|\le\lambda_*}\overline{Z_p}(\widehat f_1(p)-\widehat f_1(0))\big|^2
=\frac{1}{V}\sum_{|p|\le\lambda_*}(1+\langle\nn_p\rangle)|\widehat f_1(p)-\widehat f_1(0)|^2
\le C_{f_1}\lambda_*^2(\lambda_*^3+\langle\N\rangle_\sigma/V)=O_{f_1}(\lambda_*^2)$,
we may replace $\widehat f_1(p)$ by $\widehat f_1(0)$ at cost
$O_{f_1}(\lambda_*)=o(1)$. Set
$Z_{(S)}=V^{-1/2}\sum_{|p|\le\lambda_*}Z_p$. Then
$\E|Z_{(S)}|^2=V^{-1}\sum_{|p|\le\lambda_*}(1+\langle\nn_p\rangle)\le C$.
Because the states are gauge-invariant (commuting with $\N$), each
$Z_p$ transforms by $e^{i\theta}Z_p$ under a global gauge rotation, so
$Z_{(S)}$ has a circularly symmetric law. Passing to a further subsequence,
$Z_{(S)}$ converges weakly to a circularly symmetric complex random
variable $Z$.

Now relate $\E[\Phi]$ back to the quantum Weyl operator
$W(f_1)=\exp(a^*(f_1)-a(f_1))$. Let $(f_1)_{\le P_*}$ denote the Fourier
projection of $f_1$ onto $|p|\le P_*$. For a single bosonic mode, the
Husimi characteristic function satisfies
\[
 \E\big[e^{2i\operatorname{Im}(\overline{Z_p}\alpha_p)}\big]
 =\tr\!\big(\rho\,e^{\alpha_p a_p^*-\overline{\alpha_p}a_p}\big)\,
  e^{-|\alpha_p|^2/2},
\]
as follows from the Baker--Campbell--Hausdorff identity
$e^{\alpha a^*-\overline\alpha a}=e^{-|\alpha|^2/2}e^{\alpha a^*}e^{-\overline\alpha a}$
and the coherent-state resolution of the identity. Tensoring over
$|p|\le P_*$ gives
\[
 \E[\Phi]=\big\langle\exp\!\big(a^*((f_1)_{\le P_*})-a((f_1)_{\le P_*})\big)\big\rangle_\sigma
          \exp\!\Big(-\frac{1}{2}\|(f_1)_{\le P_*}\|_2^2\Big).
\]
Furthermore, replacing $(f_1)_{\le P_*}$ by $f_1$ in the Weyl expectation
costs $o(1)$. Indeed, writing $g=f_1-(f_1)_{\le P_*}$ for the high-momentum
tail, $\|g\|_2\to 0$ rapidly since $f_1\in C_c^\infty$, and by
Duhamel's formula
\[
 \big|\langle W(f_1)-W((f_1)_{\le P_*})\rangle_\sigma\big|
 \le \big\|(a^*(g)-a(g))\sigma^{1/2}\big\|_{\mathrm{HS}}
 \le \big(\langle a^*(g)a(g)\rangle_\sigma\big)^{1/2}
    +\big(\langle a(g)a^*(g)\rangle_\sigma\big)^{1/2}.
\]
By translation invariance,
\[
 \langle a^*(g)a(g)\rangle_\sigma
 =\frac{1}{V}\sum_{|p|>P_*}|\widehat f_1(p)|^2\langle\nn_p\rangle_\sigma
 \le \frac{\langle\N\rangle_\sigma}{V}\sup_{|p|>P_*}|\widehat f_1(p)|^2=o(1),
\]
and by the canonical commutation relation
$\langle a(g)a^*(g)\rangle_\sigma=\langle a^*(g)a(g)\rangle_\sigma+\|g\|_2^2=o(1)$.

On the other hand, evaluating the ideal Gaussian integral over
$\tilde Z_{\mathrm{hi}}$ explicitly gives
\[
 \E_{\tau_m}\exp\!\left(2i\operatorname{Im}\sum_{\lambda_*<|p|\le P_*}
              \overline{\tilde Z_p}\,V^{-1/2}\widehat f_1(p)\right)
 =\exp\!\left(-\frac{1}{V}\sum_{\lambda_*<|p|\le P_*}
              (1+G(p))|\widehat f_1(p)|^2\right).
\]
Dividing out the measurement factor $\exp(-\frac12\|(f_1)_{\le P_*}\|_2^2)$
(and noting that $\frac1V\sum_{|p|\le\lambda_*}|\widehat f_1(p)|^2=O(\lambda_*^3)\to 0$
and $\frac1V\sum_{|p|\le P_*}|\widehat f_1(p)|^2=\|(f_1)_{\le P_*}\|_2^2\to\|f_1\|_2^2$),
the exponent $-(1+G(p))$ combines with $+\frac12$ to leave $-\frac12-G(p)$.
Finally, the Riemann sum $\frac1V\sum_{\lambda_*<|p|\le P_*}G(p)|\widehat f_1(p)|^2$
converges to $\int_{\R^3}(e^{\beta_\infty c|p|^2}-1)^{-1}|\widehat f_1(p)|^2\frac{\dd p}{(2\pi)^3}$:
indeed, for any fixed $\eta>0$, the nonzero modes in $0<|p|\le\eta$ have
mass bounded by $C\int_{|p|\le\eta}|p|^{-2}\dd p=O(\eta)$ (by the
inverse-square bound $G(p)\le C|p|^{-2}$), and the zero-mode contribution
is excluded since $|p|>\lambda_*>0$. We therefore obtain the limiting
Weyl characteristic function
\begin{equation}\label{eq:weyllim}
 \lim\big\langle\exp(a^*(f_1)-a(f_1))\big\rangle_\sigma
 =\exp\!\left(-\frac{1}{2}\|f_1\|_2^2
   -\int_{\R^3}\frac{|\widehat f_1(p)|^2}{e^{\beta_\infty c|p|^2}-1}
               \frac{\dd p}{(2\pi)^3}\right)
  \E\big[e^{2i\operatorname{Im}(\overline{Z}\widehat f_1(0))}\big].
\end{equation}

\partproof{Case 2: Diverging inverse temperature ($\beta_\infty=\infty$)}
When $\beta\to\infty$, the ideal variational bound with kinetic energy
$\K/2$ and mass $m$ together with \eqref{eq:heat} gives
$\frac12\langle\K\rangle_\sigma/V\le \F(\sigma)/V+P_m^{(c/2)}+m\langle\N\rangle_\sigma/V
\le (p_\beta^{(c/2)}-p_\beta)+O(u)=o(1)$ (since $p_\beta=\zeta(5/2)\beta^{-5/2}\to 0$).
Thus the kinetic energy per unit volume $\langle\K\rangle_\sigma/V$ tends
to zero. Choose a momentum radius $\lambda_*\downarrow 0$ slowly enough
that $\lambda_*^{-2}\langle\K\rangle_\sigma/V\to 0$; then by Markov's
inequality in momentum space, the density of particles with $|p|>\lambda_*$
satisfies
\[
 \frac{1}{V}\sum_{|p|>\lambda_*}\langle\nn_p\rangle_\sigma
 \le \frac{1}{c\lambda_*^2}\frac{\langle\K\rangle_\sigma}{V}\longrightarrow 0.
\]
Perform the Husimi measurement only on the low modes $|p|\le\lambda_*$.
Split $f_1=f_{\mathrm{lo}}+g$ into $|p|\le\lambda_*$ and $|p|>\lambda_*$,
so $W(f_1)=W(f_{\mathrm{lo}})W(g)$ commutes across orthogonal subspaces.
For the tail test $g$, the mean annihilation norm squared
$\langle a^*(g)a(g)\rangle_\sigma\le\|\widehat f_1\|_\infty^2 V^{-1}\sum_{|p|>\lambda_*}\langle\nn_p\rangle_\sigma\to 0$,
so we cannot drop the vacuum commutator $\|g\|_2^2$. If $\|g\|_2\to 0$,
the creation bound above shows $W(g)\to I$ in expectation. If $\|g\|_2$
stays bounded away from zero, let $\hat g=g/\|g\|_2$ be the normalized
tail mode; then $\langle a^*(\hat g)a(\hat g)\rangle_\sigma\to 0$, which
means the reduced state of the single mode $\hat g$ converges in trace
norm to the vacuum $|0\rangle\langle 0|$. Consequently,
$\langle W(f_{\mathrm{lo}})W(g)\rangle_\sigma
=\langle W(f_{\mathrm{lo}})\rangle_\sigma\langle 0|W(g)|0\rangle+o(1)
=\langle W(f_{\mathrm{lo}})\rangle_\sigma e^{-\|g\|_2^2/2}+o(1)$.
Evaluating $\langle W(f_{\mathrm{lo}})\rangle_\sigma$ via the Husimi
measurement on $|p|\le\lambda_*$ (just as in Case~1) yields
\eqref{eq:weyllim} with zero thermal integral (matching $\xi\equiv 0$).

\partproof{Uniqueness of the local state}
Since the Weyl characteristic function $\langle e^{a^*(f_1)-a(f_1)}\rangle$
restricted to any finite-dimensional subspace of $L^2(\Lambda_0)$ uniquely
determines the reduced density matrix on that finite-mode Fock space
(by the quantum Fourier inversion theorem for Weyl operators), and since
the local states are trace-norm precompact, \eqref{eq:weyllim} uniquely
identifies the limiting local state on every bounded cube $\Lambda_0$ as
the mixture of coherent states with amplitude $\phi(x)=Z+\xi(x)$ (with
$Z,\xi$ independent). Because the local particle count $N_{\Lambda_0}$ is
uniformly integrable by Subsection~\ref{sec:multi}, its first moment
converges to the limiting expectation:
\[
 d_0=\frac{\E_{\mathrm{lim}}[N_{\Lambda_0}]}{|\Lambda_0|}
    =\E|\phi(0)|^2=\E|Z|^2+\E|\xi(0)|^2=\E|Z|^2+b_\infty.
\]
In particular, $\E|Z|^2=d_0-b_\infty\ge 0$, which proves $d_0\ge b_\infty$.

\subsection{A sharp local scattering inequality}\label{sec:sharp}
It remains to prove the free-energy lower bound \eqref{eq:lowerF} and
deduce that $|Z|^2=d_0-b_\infty$ almost surely in the equality case.

Fix $0<l<1/8$ and pick a smooth, radial probability density $h_l$ on $\R^3$
obtained by rescaling a fixed radial density supported in the annulus
$1/2<|x|<1$ to the annulus $l/2<|x|<l$ (so $\int h_l=1$). For an
$n$-particle wavefunction $\psi$ and each distinguished coordinate $x_i$,
denote the remaining coordinates by $Y$. Say that a partner $y\in Y$ is
\emph{isolated in $Y$} if $\dist(y,y')>2l$ for every $y'\in Y\setminus\{y\}$;
notice that the balls $B(y,l)$ around distinct isolated partners $y\in Y$
are pairwise disjoint. Define a nonnegative quadratic form $\A_l$ on Fock
space by
\[
 \langle\psi,\A_l\psi\rangle
 =\sum_i\int\dd Y\sum_{y\text{ isolated in }Y}
   \left|\int_{\Lambda_S}h_l(x-y)\psi(x,Y)\dd x\right|^2 .
\]
For hard spheres, fix $0<a_0<a$ and $M>0$ and rescale the physical
step potential $M\1_{\{|x|<a_0\}}$ as in Section~\ref{sec:units}.
It has zero expectation in the zero-extended hard-sphere state. With
$\kappa_M=\sqrt{M/2}$ its physical scattering length is
\[
 \widehat a=a_0-\frac{\tanh(\kappa_M a_0)}{\kappa_M},
 \qquad \frac{\widehat u}{u}=\frac{\widehat a}{a}.
\]
Indeed, the regular radial solution multiplied by the radius is
proportional to $\sinh(\kappa_M r)$ inside the step and equals
$r-\widehat a$ outside. Matching its logarithmic derivative at $a_0$
gives the formula. Keep $a_0,M$ fixed through the limits in $u$ and $l$.
For a bounded potential, use the original potential $v_u$ and set
$\widehat u=u$.

We claim that for every fixed $0<\eps<1$, fixed $0<l<1/8$, and fixed
comparison potential, all sufficiently small $u$ satisfy
\begin{equation}\label{eq:sharp}
 (1-\eps)\langle\K_>\rangle+\langle\U\rangle
 \ge (1-C\eps)\widehat u\langle\A_l\rangle
     -C_\eps V(ul+u^3 l^{-3}).
\end{equation}

\begin{proof}[Proof of \eqref{eq:sharp}]
Fix the remaining coordinates $Y$, a distinguished label $i$, and an
isolated partner $y\in Y$. On the ball $B(y,l)$, write the one-coordinate
slice $\psi(x)=\psi_<(x)+\psi_>(x)$ and set $w(x)=\psi_>(x)+\psi_<(y)$,
so that $\nabla w=\nabla\psi_>$.
\begin{enumerate}
\item \emph{Replacing $\psi$ by $w$ in the potential:} For $x\in B(y,R_u)$,
$|\psi(x)-w(x)|=|\psi_<(x)-\psi_<(y)|\le R_u\sup_{B(y,l)}|\nabla\psi_<|$.
By the elementary inequality
$|a|^2\ge(1-\eps)|b|^2-C_\eps|a-b|^2$, using $\int v_u\le Cu$ and $R_u=O(u)$,
we obtain
\[
 \frac{1}{2}\int_{B(y,l)}v_u(x-y)|\psi(x)|^2\dd x
 \ge \frac{1-\eps}{2}\int_{B(y,l)}v_u(x-y)|w(x)|^2\dd x
     -C_\eps u^3\sup_{B(y,l)}|\nabla\psi_<|^2.
\]
\item \emph{Radial scattering inequality on $B(y,l)$:} For every radius
$r\in(l/2,l)$ (larger than $R_u$ for small $u$), we discard angular
gradients in spherical coordinates centered at $y$:
\begin{align*}
 &\int_{B(y,r)}\left(c|\nabla w|^2+\frac{1}{2}v_u(x-y)|w|^2\right)\dd x \\
 &\qquad\ge \int_{\sph^2}\dd\omega\int_0^r
     \left(c|\partial_\rho w(y+\rho\omega)|^2
           +\frac{1}{2}v_u(\rho)|w(y+\rho\omega)|^2\right)\rho^2\dd\rho .
\end{align*}
For almost every ray $\omega\in\sph^2$, the unique minimizer of the
one-dimensional radial functional with prescribed outer boundary value
$w(y+r\omega)$ is a constant multiple of the scattering solution
$f_{\mathrm{sc}}(\rho)$ solving $(-2c\Delta+v_u)f_{\mathrm{sc}}=0$
with $f_{\mathrm{sc}}(\rho)=1-\widehat u/\rho$ outside the range.
Integrating by parts as in \eqref{eq:scatint} shows that the minimum along
ray $\omega$ equals
$\frac{\widehat u}{4\pi(1-\widehat u/r)}|w(y+r\omega)|^2$. Integrating
over $\omega\in\sph^2$ gives
\begin{align*}
 \int_{B(y,l)}\left(c|\nabla w|^2+\frac{1}{2}v_u(x-y)|w|^2\right)\dd x
 &\ge \frac{\widehat u}{1-\widehat u/r}
     \int_{\sph^2}|w(y+r\omega)|^2\frac{\dd\omega}{4\pi} \\
 &\ge \widehat u\int_{\sph^2}|w(y+r\omega)|^2\frac{\dd\omega}{4\pi}.
\end{align*}
Averaging this inequality over $r\in(l/2,l)$ against the radial
probability density $4\pi r^2 h_l(r)\dd r$ and applying Jensen's inequality
yields
\begin{align*}
 \int_{B(y,l)}\left(c|\nabla w|^2+\frac{1}{2}v_u(x-y)|w|^2\right)\dd x
 &\ge \widehat u\int_{\R^3}h_l(x-y)|w(x)|^2\dd x \\
 &\ge \widehat u\left|\int_{\R^3}h_l(x-y)w(x)\dd x\right|^2.
\end{align*}
\item \emph{Replacing $w$ back by $\psi$ in the $h_l$-average:} Because
$h_l$ is radial, its first moment $\int(x-y)h_l(x-y)\dd x$ vanishes.
By Taylor's theorem to second order around $y$,
\[
 \left|\int h_l(x-y)\big(\psi(x)-w(x)\big)\dd x\right|
 =\left|\int h_l(x-y)\big(\psi_<(x)-\psi_<(y)\big)\dd x\right|
 \le Cl^2\sup_{B(y,l)}|\nabla^2\psi_<|.
\]
Squaring via $|a|^2\ge(1-\eps)|b|^2-C_\eps|a-b|^2$ introduces another
factor $(1-\eps)$ and subtracts an error $C_\eps\widehat u l^4\sup_{B(y,l)}|\nabla^2\psi_<|^2$.
\item \emph{Summing over disjoint balls and labels:} Sum over all isolated
partners $y\in Y$ (whose balls $B(y,l)$ are pairwise disjoint), integrate
in $Y$, and sum over all labels $i$. Because $\U=\frac12\sum_i\sum_{y\in Y}v_u(x_i-y)$
and $\K_>=\sum_i c\int|\nabla_i\psi_>|^2$, the left-hand side is bounded
above by $(1-\eps)\langle\K_>\rangle+\langle\U\rangle$. On the right-hand
side, we bound the summed squared suprema using the scaled $H^2$ Sobolev
embedding on the disjoint balls $B(y,l)$:
\begin{align*}
 \sum_{y\text{ isolated}}\sup_{B(y,l)}|\nabla\psi_<|^2
 &\le C\sum_{j=1}^3 l^{2j-5}\int_{\Lambda_S}|\nabla^j\psi_<|^2,\\
 \sum_{y\text{ isolated}}\sup_{B(y,l)}|\nabla^2\psi_<|^2
 &\le C\sum_{j=2}^4 l^{2j-7}\int_{\Lambda_S}|\nabla^j\psi_<|^2.
\end{align*}
Taking expectation and applying \eqref{eq:mom} through order $j=4$
(recall $\mathcal R=O(uV)$ and $P_*=\log(1/u)$, so
$(1+P_*^{2j-2})\mathcal R=o(V)$ for small $u$) bounds the two integrated
error sums by $C_\eps V u^3 l^{-3}$ and $C_\eps V \widehat u l^4 l^{-3}\le C_\eps V ul$,
respectively. This establishes \eqref{eq:sharp}.
\end{enumerate}
\end{proof}

\partproof{Passing to the limit and equality case}
By translation invariance, $V^{-1}\langle\A_l\rangle$ equals the
expectation of the local operator obtained by restricting the isolated
partner $y$ to a fixed unit cube $Q_0=[0,1]^3$. This restricted operator
depends only on particles inside the enlarged cube
$Q_0^{+2l}=[-2l,1+2l]^3$, is nonnegative, and in the $k$-particle local
sector is bounded by $k(k-1)\|h_l\|_2^2$. For any finite cutoff $K_0$,
truncating to local sectors $k\le K_0$ gives a bounded nonnegative local
operator; passing to the trace-norm limit of Subsection~\ref{sec:ident}
and then letting $K_0\to\infty$ by monotone convergence yields a lower
bound evaluated directly in the limiting coherent-state mixture with
amplitude $\phi=Z+\xi$.

In a coherent vector $|\phi\rangle$, integrating the distinguished
coordinate against $h_l(x-y)$ produces the factor
$|\int h_l(x-y)\phi(x)\dd x|^2$, while the remaining coordinates $Y$ form
a Poisson point process of intensity $|\phi|^2$. By Mecke's formula,
selecting a partner $y\in Q_0$ and requiring that $Y\setminus\{y\}$ has
no points in $B(y,2l)$ gives the exact expectation
\[
 \liminf\frac{1}{V}\langle\A_l\rangle
 \ge \E\left[|\phi(0)|^2\left|\int_{\R^3}h_l(x)\phi(x)\dd x\right|^2
             \exp\!\left(-\int_{|x|\le 2l}|\phi(x)|^2\dd x\right)\right]
\]
(using translation invariance of $\phi$ to shift $y$ to $0$). Note that
the Gaussian field $\xi$ has finite spectral moments of all orders (by
exponential decay of $(e^{\beta_\infty c|p|^2}-1)^{-1}$ at large $|p|$)
and hence admits a smooth (in particular continuous) version.

On the other hand, writing
$\K=\big(\K-(1-\eps)\K_>\big)+(1-\eps)\K_>$ and applying the ideal
variational inequality to $\K-(1-\eps)\K_>+m\N$ (whose pressure is
$p_\beta+o(u)$ as in Subsection~\ref{sec:multi}), we combine with
\eqref{eq:sharp} to obtain
\[
 \frac{\F/V+p_\beta}{u}
 \ge (1-C\eps)\frac{\widehat u}{u}\cdot\frac{1}{V}\langle\A_l\rangle
     -C_\eps(l+u^2 l^{-3})-o(1).
\]
Send $u\to 0$ first, then let $l\downarrow 0$ and apply Fatou's lemma
(using continuity of $\phi$ so $\int h_l\phi\to\phi(0)$ and
$\int_{|x|\le 2l}|\phi|^2\to 0$ almost surely), and let $\eps\downarrow 0$.
For hard spheres, now let $M\to\infty$ and then $a_0\uparrow a$, so
$\widehat u/u\to 1$. This yields
\begin{align*}
 \liminf\frac{\F/V+p_\beta}{u}
 &\ge \E|\phi(0)|^4
  =\E\big|Z+\xi(0)\big|^4 \\
 &=\E|Z|^4+4\E|Z|^2\,\E|\xi(0)|^2+\E|\xi(0)|^4 \\
 &=\E|Z|^4+4b_\infty(d_0-b_\infty)+2b_\infty^2 \\
 &\ge (d_0-b_\infty)^2+4b_\infty(d_0-b_\infty)+2b_\infty^2
  =J_{b_\infty}(d_0),
\end{align*}
where we used independence and circular symmetry of $Z$ and $\xi(0)$ in
the expansion, $\E|\xi(0)|^4=2b_\infty^2$ by Wick's theorem, and
$\E|Z|^4\ge(\E|Z|^2)^2=(d_0-b_\infty)^2$ by Cauchy--Schwarz. This proves
\eqref{eq:lowerF}. Moreover, equality forces $\E|Z|^4=(\E|Z|^2)^2$, so
$|Z|^2=d_0-b_\infty$ almost surely. Circular symmetry of $Z$ then forces
$Z=\sqrt{d_0-b_\infty}\,\omega$ with $\omega$ uniform on $\sph^1$ and
independent of $\xi$, proving \eqref{eq:phi} and completing the proof of
Proposition~\ref{pr:equil}.

\subsection{Canonical consequences}\label{sec:slope}
We now combine Lemma~\ref{le:thermo} and Proposition~\ref{pr:equil} to
pin down the canonical free energy $f(d)$, its derivative $f'(d)$, and a
global supporting-line lower bound across all particle numbers $j\ge 0$.

\partproof{Dilute asymptotics of $f(d)$ and $f'(d)$}
Whenever $d$ stays at a fixed positive distance above $b$ and within a
bounded density interval (with $d<D$), we have
\begin{equation}\label{eq:slope}
 f(d)=-p_{\beta}+uJ_b(d)+o(u),\qquad f'(d)=2u(d+b)+o(u).
\end{equation}
Let us verify both assertions carefully:
\begin{itemize}
\item \emph{Upper bound on $f(d)$:} Fix a small $t>0$ so that $d-t>b$.
Apply \eqref{eq:trial} at densities $d+t$ and $d-t$. For each small $u$,
pass to thermodynamic subsequences of these Fock trial states; their
limiting densities $d_+(u)=d+t+o_u(1)$ and $d_-(u)=d-t+o_u(1)$ bracket
$d$ once $u$ is small enough, and Lemma~\ref{le:thermo} gives
$f(d_\pm(u))\le -p_\beta+uJ_b(d\pm t)+o(u)$. Interpolating $f(d)$
between $d_-(u)$ and $d_+(u)$ by convexity of $f$, sending $u\downarrow 0$,
and then letting $t\downarrow 0$ yields $f(d)\le -p_\beta+uJ_b(d)+o(u)$.
\item \emph{Lower bound on $f(d)$ and local convergence:} For each pair
$(u,\beta)$, choose a sequence of large boxes so that the canonical Gibbs
states $\Gamma_j$ ($j/V\to d$) satisfy $F_j/V=f(d)+o(u)$ (possible by
Lemma~\ref{le:thermo}). Since $\Gamma_j$ is translation- and
gauge-invariant, \eqref{eq:lowerF} gives the matching lower bound
$f(d)\ge -p_\beta+uJ_b(d)+o(u)$. Equality holds, so Proposition~\ref{pr:equil}
also implies local convergence of canonical Gibbs states to \eqref{eq:phi}.
\item \emph{Derivative $f'(d)$:} By convexity of $f$, for any fixed small
$t>0$ with $d-t>b$,
\[
 \frac{f(d)-f(d-t)}{t}\le f'(d)\le\frac{f(d+t)-f(d)}{t}.
\]
Dividing by $u$, taking $u\downarrow 0$ using the first assertion of
\eqref{eq:slope}, and then letting $t\downarrow 0$ gives
$f'(d)/u\to J_b'(d)=2(d+b)$, proving the second assertion of \eqref{eq:slope}.
\end{itemize}
Because the proof is sequential, \eqref{eq:slope} holds uniformly along
sequences of varying densities $d$ staying uniformly inside $(b,D)$ at
positive distance from $b$.

\emph{The critical endpoint $b\to 1$.}
When $b\to 1$, we only require the leading-order asymptotics
$F_N/V+p_\beta=o(1)$ in the successive limits (needed in
Section~\ref{sec:end}). For the lower bound, the ideal variational
inequality at mass $m$ gives $F_N/V\ge -P_m-mN/V=-p_\beta+o(1)$ by
\eqref{eq:heat}. For the upper bound, fix any small $t>0$ and interpolate
by convexity of $f$ between density $\eta'\downarrow 0$ and density $1+t$:
at density $1+t>b$, \eqref{eq:slope} gives $f(1+t)=-p_\beta+o(1)$; near
the vacuum ($\eta'\downarrow 0$), $f(\eta')\to 0$ (using separated
Dirichlet orbitals for the upper bound $f(\eta')\le C\eta'$ and the ideal
variational bound with chemical potential $-\mu_0\to-\infty$ for the lower
bound $f(\eta')\ge -\mu_0\eta'-P^{\mathrm{id}}(\beta,-\mu_0)$). Thus
$f(1)\le \frac{1}{1+t}f(1+t)+\frac{t}{1+t}\cdot 0$, and letting
$t\downarrow 0$ gives $f(1)\le -p_\beta+o(1)$.

\partproof{Global supporting-line bound across all particle numbers}
Assume henceforth that $b\le 1-\delta$ for a fixed $\delta>0$ unless
stated otherwise. Set $s=f'(1)$, so that $s=2u(1+b)+o(u)$ by
\eqref{eq:slope}. We claim that for sufficiently small $u$, and for all
sufficiently large boxes $\Lambda_S$ at fixed $(u,\beta)$,
\begin{equation}\label{eq:support}
 F_j\ge F_N+s(j-N)-u^2|j-N|\qquad\text{for all }j\ge 0.
\end{equation}
Let us verify \eqref{eq:support} in three density regimes:
\begin{enumerate}
\item \emph{Near density $1$:} By Lemma~\ref{le:thermo}, $f'$ is
continuous at $1$ and $F_k-F_{k-1}\to f'(k/V)$ uniformly on compact
subintervals. Choose $\eta_0>0$ (depending on $u,\beta$) so small that
$|f'(d)-s|<u^2/2$ for $|d-1|\le 2\eta_0$. Then for all sufficiently large
boxes (with $|N/V-1|<\eta_0$), every index $k$ between $j$ and $N$ with
$|j/V-1|\le\eta_0$ satisfies $|(F_k-F_{k-1})-s|\le u^2$, and summing
gives \eqref{eq:support}.
\item \emph{Remaining compact densities $0\le j/V\le D$ with $|j/V-1|>\eta_0$:}
Apply Lemma~\ref{le:thermo} with ceiling $D+1$, choosing $u$ small
enough for this fixed ceiling. The vacuum bounds above also give
$F_j/V\to0$ along any sequence with $j/V\to0$, by first fixing $\mu_0$
and then sending $\mu_0\to\infty$ in the ideal lower bound. Thus $f$
extends continuously to $[0,D]$ with $f(0)=0$, and
$F_j/V=f(j/V)+o(1)$ uniformly there by subsequence compactness.
Convexity gives $f(d)\ge f(1)+s(d-1)$. Since $N/V\to1$ and
$|j-N|\ge\eta_0 V/2$ eventually, the term $u^2|j-N|$ absorbs the
$o(V)$ error at fixed $u,\beta$.
\item \emph{Large densities $j/V>D$:} In the hard-sphere case, sectors
exceeding packing density are forbidden (infinite free energy). For all
allowed sectors $j$, apply the multiple-occupancy bound \eqref{eq:multi}
at a small fixed $l\in(0,1)$ covering the entire torus $\Lambda_S$,
together with \eqref{eq:mom}. Because every cube with $N_Q\le 1$ holds at
most one particle and there are $O(l^{-3}V)$ cubes, we have
$\sum_Q \E_\sigma[N_Q\1_{\{N_Q\ge 2\}}]\ge\langle\N\rangle_\sigma-Cl^{-3}V$. Substituting
\eqref{eq:mom} into \eqref{eq:multi} gives, for any state $\sigma$,
\[
 c'ul^{-3}\big(\langle\N\rangle-Cl^{-3}V\big)
 \le C\big(\mathcal R+\langle\U\rangle\big)
     +\frac{Cu}{l}\big(V+(1+P_*^4)\mathcal R\big).
\]
For small $u$, $uP_*^4/l\ll 1$, so the term $\frac{Cu}{l}(1+P_*^4)\mathcal R$
is absorbed into $C(\mathcal R+\langle\U\rangle)$. Recalling
$\F(\sigma)+VP_m=\mathcal R+\langle\U\rangle-m\langle\N\rangle$, we obtain
\[
 \F(\sigma)+VP_m\ge \big(c''ul^{-3}-m\big)\langle\N\rangle-C'ul^{-6}V.
\]
Choose the fixed scale $l$ small enough that $c''l^{-3}>10$ (so the linear
coefficient of $\langle\N\rangle$ exceeds $9u$, well above $s=2u(1+b)+o(u)\le 5u$),
and then fix $D$ (independently of $u$) large enough that the excess slope
$(9u-s)D$ overwhelms the intercept $C'ul^{-6}+uJ_b(1)$. This covers all
$j>DV$ and proves \eqref{eq:support}.
\end{enumerate}

Finally, for any Fock state $\sigma$ whose particle-number distribution
$J'$ has mean absolute deviation $M=\E|J'-j_0|$ from a prescribed integer
$j_0$, dephasing $\sigma$ in particle number gives
$\F(\sigma)\ge \E[F_{J'}]-\beta^{-1}\mathcal S(J')$, so \eqref{eq:support}
extends to Fock states with the subtraction of $\beta^{-1}\mathcal S(J')$.
Among all distributions on $\Z$ with $\E|J'-j_0|\le M$, the two-sided
geometric law $\Prob(J'=j_0+k)\propto e^{-\gamma|k|}$ maximizes Shannon
entropy, yielding the elementary upper bound
\begin{equation}\label{eq:geom_ent}
 \mathcal S(J')\le C+\log(1+M).
\end{equation}

\section{Local particle numbers by exchange}\label{sec:exchange}
Recall that we work in the condensed regime $b\le 1-\delta$ with
$s=f'(1)=2u(1+b)+o(u)$. Fix a constant $B>10$ large enough that
$|s|+2u\le Bu$ for all small $u$, set $\mu=Bu$, and for any density matrix
$\sigma$ supported in a particle-number sector $j\le N$ define its
chemical-potential excess free energy by
\begin{equation}\label{eq:E}
 E(\sigma)=\F(\sigma)-F_N+\mu(N-j)\ \ge\ u(N-j).
\end{equation}
The lower bound $E(\sigma)\ge u(N-j)$ follows immediately from
\eqref{eq:support}, since
$F_j-F_N+\mu(N-j)\ge (Bu-s-u^2)(N-j)\ge u(N-j)$.

In Sections~\ref{sec:field} and~\ref{sec:long} we will need upper and
lower bounds on local particle counts in arbitrary collections of $h$
healing-scale boxes (including a single box $h=1$) that depend only on $h$
and $E(\sigma)$, rather than on the full torus volume $V$. We obtain these
by exchanging particles between the physical state $\sigma$ and
independent auxiliary tori via a unitary Fock-space rotation.

\begin{lemma}\label{le:exchange}
Let $\sigma$ be a state in sector $j\le N$ with excess $E(\sigma)$ as in
\eqref{eq:E}.
\begin{enumerate}
\item \emph{Coarse upper bound:} For any union $U$ of $h\ge 1$ grid cubes
of side length between $K$ and $2K$,
\begin{equation}\label{eq:coarse}
 n_\sigma(U)\le C\big(hK^3+E(\sigma)/u\big).
\end{equation}
\item \emph{Uniform integrability and multiple occupancy:} If $0<q\le 1$
and $qE(\sigma)\le ChK$, then on any subdivision of $U$ into unit-scale
cells $Q$ of side length between $1$ and $2$,
\begin{equation}\label{eq:UI}
 \lim_{M\to\infty}\limsup_{u\to 0}
   \frac{q}{hK^3}\sum_Q\E_\sigma\big[N_Q\1_{\{N_Q>M\}}\big]=0 .
\end{equation}
Moreover, on any subdivision into small subcells $Q'$ of side length
comparable to a fixed small $l\in(0,1)$, the mean number of particles in
multiply occupied subcells satisfies
\[
 \limsup_{u\to 0}\frac{q}{hK^3}\sum_{Q'}\E_\sigma\big[N_{Q'}\1_{\{N_{Q'}\ge 2\}}\big]
 \le Cl^2.
\]
Fixed enlargements of $U$ and bounded overlaps among cells are allowed.
\item \emph{Coarse lower bound:} Let $C_1,\dots,C_h$ be $h$ cubes of
common side length $H\in[AK,C_0AK]$ (with $C_0\ge 1$ fixed) at mutual
distance at least $H$. If $E(\sigma)=o(hK)$, then for a sufficiently large
fixed constant $A$ and all sufficiently small $u$,
\begin{equation}\label{eq:fill}
 \sum_{i=1}^h n_\sigma(C_i)\ge (b+\delta/2)hH^3 .
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
We first present the general two-step Fock-space exchange mechanism—which
preserves the hard-core Dirichlet domain and controls all kinetic,
interaction, and entropy costs—and then apply it in two configurations to
prove the upper and lower count estimates.

\partproof{Step 1: The Fock-space exchange mechanism (screening and rotation)}
Suppose we are given a family of disjoint test regions in $\Lambda_S$.
Pair each test region with an independent auxiliary torus carrying an
independent auxiliary input state of bounded particle density, and
identify the relevant interior chart of each auxiliary torus with the
corresponding neighborhood of the test region in $\Lambda_S$. Figure~\ref{fig:exchange}
illustrates the geometry for one test cube.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[font=\footnotesize,>=stealth,line cap=round]
  \begin{scope}[x=.62cm,y=.62cm]
    \filldraw[fill=black!4,draw=black!65,line width=.6pt] (-3.75,-3.75) rectangle (3.75,3.75);
    \filldraw[fill=motion!12,draw=motion!55,dashed,line width=.55pt] (-3.1,-3.1) rectangle (3.1,3.1);
    \filldraw[fill=motion!24,draw=motion!80,line width=.6pt] (-2.45,-2.45) rectangle (2.45,2.45);
    \filldraw[fill=white,draw=motion,line width=.8pt] (-1.75,-1.75) rectangle (1.75,1.75);
    \node[align=center,text=motion] at (0,0) {\bfseries Plateau\\$\varphi=\pi/2$\\(full exchange)};
    \node[inner sep=0pt,font=\scriptsize] at (0,-3.425) {Outer region ($\varphi=0$, unchanged)};
    \draw[->,draw=motion!85,line width=.55pt] (4.55,1.85) -- (2.78,1.85);
    \node[right,align=left] at (4.55,1.85) {Proximity screening zone\\($\theta_a$ removes close pairs)};
    \draw[->,draw=motion,line width=.55pt] (4.55,0.1) -- (2.1,0.1);
    \node[right,align=left] at (4.55,0.1) {Mixing collar\\($0<\varphi<\pi/2$, $|\nabla\varphi|\le C/K$)};
    \draw[->,draw=black!70,line width=.55pt] (4.55,-1.65) -- (3.75,-1.65);
    \node[right,align=left] at (4.55,-1.65) {Identified chart boundary\\(side $H$ or $24K$)};
  \end{scope}
\end{tikzpicture}
\caption{Geometry of the Fock-space particle exchange on one test cube.
Auxiliary particles entering the screening zone within distance $2R_0 u$
of an indicated particle are routed to a discarded species before the
pointwise unitary rotation $R_\varphi$ swaps the physical and retained
auxiliary species across the mixing collar.}
\label{fig:exchange}
\end{figure}

The exchange acts on the joint state $\sigma\otimes\sigma_{\mathrm{aux}}$
in two stages:

\emph{Stage A (Proximity screening of auxiliary particles).}
If we simply rotated the physical and auxiliary wavefunctions into one
another, a physical particle and an auxiliary particle lying within
distance $R_u$ in the mixing collar could enter the same output marginal
and create a forbidden hard-core overlap (or large pair energy). To prevent
this, we first split each auxiliary particle into a \emph{retained} and a
\emph{discarded} species using configuration-dependent amplitudes
$(\cos\theta_a,\sin\theta_a)$.

Fix $R_0\ge R/a$ (so $2R_0 u\ge 2R_u$). For a physical configuration
$X=(x_1,\dots,x_j)$ and an auxiliary configuration $Y=(y_1,\dots,y_m)$,
associate to each auxiliary coordinate $y_a$ a real angle
$\theta_a(X,Y)\in[0,\pi/2]$ defined symmetrically in $X$ and in
$Y\setminus\{y_a\}$: for a proximity test against a given set of target
positions (physical particles, or other auxiliary particles, restricted by
a smooth spatial cutoff on $y_a$ to the screening zone inside the common
chart), let $\theta_a=\pi/2$ when $y_a$ lies at distance at most $2R_0 u$
from the nearest target particle, let $\theta_a=0$ beyond distance
$3R_0 u$, and interpolate smoothly with Lipschitz constant $C/u$. If
multiple proximity tests are imposed, take the pointwise maximum of the
corresponding angles.

In the symmetric tensor representation, append the unit vector
$(\cos\theta_a(X,Y),\sin\theta_a(X,Y))\in\R^2$ to each auxiliary
coordinate $y_a$, leaving the physical list $X$ untouched. Because the
assignment is equivariant under permutations of $X$ and of $Y$, grouping
by species defines an exact Fock-space isometry from
$\mathcal F_{\mathrm{ph}}\otimes\mathcal F_{\mathrm{aux}}$ into
$\mathcal F_{\mathrm{ph}}\otimes\mathcal F_{\mathrm{ret}}\otimes\mathcal F_{\mathrm{disc}}$.
Notice two crucial properties:
\begin{itemize}
\item \emph{Exact kinetic cost:} Because the derivative
$\nabla_{X,Y}(\cos\theta_a,\sin\theta_a)=(-\sin\theta_a,\cos\theta_a)\nabla_{X,Y}\theta_a$
is pointwise orthogonal to $(\cos\theta_a,\sin\theta_a)$ at every
configuration, all cross terms between $\nabla\Psi$ and $\nabla\theta_a$
vanish identically. Hence the kinetic energy increases by exactly
\[
 \Delta\K_{\mathrm{screen}}=c\,\E\sum_{a=1}^m|\nabla_{X,Y}\theta_a(X,Y)|^2,
\]
where $\nabla_{X,Y}$ differentiates with respect to \emph{all} physical
and auxiliary coordinates. Crucially, the distance to the nearest particle
in a list, $d(y_a,X)=\min_b|y_a-x_b|$, is $1$-Lipschitz in $y_a$ and also
$1$-Lipschitz in the full vector $X$ (in $\ell^2$ norm, since almost
everywhere only the unique nearest neighbor $x_b$ contributes to the
gradient). Therefore $|\nabla_{X,Y}\theta_a|^2\le(C/u^2)\1_{\{\theta_a>0\}}$.
Thus the expected number of potentially screened auxiliary particles
(those with $\theta_a>0$) bounds the mean discarded count directly and,
multiplied by $C/u^2$, bounds $\Delta\K_{\mathrm{screen}}$. Because the
auxiliary input is independent of $\sigma$ and has bounded density, a
proximity test against physical particles in a region $W$ produces mean
screened count at most $Cu^3 n_\sigma(W^+)$ (where $W^+$ is the
$3R_0 u$-enlargement of $W$).
\item \emph{Fixed physical number preserved:} The physical list $X$ is
unmodified by screening, so the physical particle number remains strictly
fixed at $j$.
\end{itemize}

\emph{Stage B (Pointwise unitary rotation).}
Let $\varphi$ be a smooth angle equal to $0$ outside the common chart
and taking values in $[0,\pi/2]$ inside. Apply the second quantization of
the one-body unitary rotation
\[
 R_\varphi(x)=\begin{pmatrix}\cos\varphi(x)&\sin\varphi(x)\\
                             -\sin\varphi(x)&\cos\varphi(x)\end{pmatrix}
\]
to the pair of field operators $(a_{\mathrm{ph}}(x),a_{\mathrm{ret}}(x))^T$,
leaving the discarded species untouched. Let $\sigma_{\mathrm{ph}}^{\mathrm{out}}$,
$\sigma_{\mathrm{aux}}^{\mathrm{out}}$, and $\sigma_{\mathrm{disc}}$
denote the three output marginals.
\begin{itemize}
\item \emph{Kinetic cost:} Applying the product rule to $R_\varphi$ yields
the usual IMS term $c|\nabla\varphi|^2(a_{\mathrm{ph}}^*a_{\mathrm{ph}}
+a_{\mathrm{ret}}^*a_{\mathrm{ret}})$ plus cross terms linear in
$a_{\mathrm{ph}}^*a_{\mathrm{ret}}$ and $a_{\mathrm{ret}}^*a_{\mathrm{ph}}$.
Because the pre-rotation state still has a \emph{fixed} physical particle
number $j$, every mixed one-body expectation
$\langle a_{\mathrm{ph}}^*(x)a_{\mathrm{ret}}(y)\rangle$ vanishes
identically. Thus the kinetic cost of rotation is bounded by
\[
 \Delta\K_{\mathrm{rot}}
 =c\int|\nabla\varphi(x)|^2\big(n_\sigma(x)+n_{\mathrm{ret}}(x)\big)\dd x
 \le c\int|\nabla\varphi(x)|^2\big(n_\sigma(x)+n_{\mathrm{aux}}(x)\big)\dd x .
\]
\item \emph{Interaction energy and hard-core preservation:} Consider the
pair interaction in the physical and auxiliary outputs. Whenever a
physical particle and an auxiliary particle lie within the interaction
range $R_u$ in the mixing zone (where both could enter a common output),
the screening in Stage~A sets $\theta_a=\pi/2$ ($\cos\theta_a=0$), so no
such mixed pair survives in the retained species. Matrix elements with two
physical particles on one side and two auxiliary particles on the other
vanish identically because the pre-rotation physical particle number is
fixed at $j$. For a pair of physical particles at $(x,y)$, the probabilities
of entering the physical output together and entering the auxiliary output
together are $\cos^2\varphi(x)\cos^2\varphi(y)$ and
$\sin^2\varphi(x)\sin^2\varphi(y)$, which sum to at most $1$. For two
retained auxiliary particles the two probabilities are interchanged.
For hard spheres, every same-input pair entering an interacting output
inherits the original hard-core vanishing when its input is interacting.
In Step~2 the auxiliary input is ideal, and screening against other
auxiliary particles gives the required separation for retained pairs.
Mixed pairs in the mixing zone have separation at least $2R_0u>u$.
These support properties preserve the Dirichlet form domain by Lipschitz
multiplication of smooth form-domain approximants and zero extension
across the unused chart boundary.
\item \emph{Free-energy bookkeeping:} Because both stages are isometries,
joint von Neumann entropy is preserved. By subadditivity of entropy,
\begin{equation}\label{eq:exch_balance}
 \F(\sigma_{\mathrm{ph}}^{\mathrm{out}})
 +\F(\sigma_{\mathrm{aux}}^{\mathrm{out}})
 +\F(\sigma_{\mathrm{disc}})
 \le \F(\sigma)+\F(\sigma_{\mathrm{aux}})
     +\Delta\K_{\mathrm{screen}}+\Delta\K_{\mathrm{rot}}
     +\Delta\U,
\end{equation}
where $\Delta\U\le 0$ denotes any interaction savings (for example,
physical pair energy removed from a plateau). The discarded species is
ideal. For auxiliary tori of sides $H_i$, the ideal variational inequality
at chemical potential $-1/u$ gives
\[
 \F(\sigma_{\mathrm{disc}})
 \ge -\frac{1}{u}\langle\N\rangle_{\sigma_{\mathrm{disc}}}
     -\sum_i H_i^3 P_{H_i}^{\mathrm{id}}(\beta,-1/u).
\]
On a torus of side $H_i$ the heat kernel at the origin is bounded by
$C(t^{-3/2}+H_i^{-3})$. Summing its pressure series with fugacity
$e^{-\beta/u}$ gives
\[
 P_{H_i}^{\mathrm{id}}(\beta,-1/u)
 \le C e^{-\beta/u}\big(\beta^{-5/2}+\beta^{-1}H_i^{-3}\big).
\]
This is exponentially small uniformly for $\beta\ge\beta_*$ and
$H_i\ge K$, including the contribution of the constant mode.
For $\sigma_{\mathrm{ph}}^{\mathrm{out}}$, let $J'$ be its random
particle number. By \eqref{eq:support} and
\eqref{eq:geom_ent},
\[
 \F(\sigma_{\mathrm{ph}}^{\mathrm{out}})
 \ge F_N+s(\E J'-N)-u^2\E|J'-N|
     -\beta^{-1}\big(C+\log(1+\E|J'-j|)\big).
\]
Because particles outside the mixing regions are unchanged and the total
number inside the mixing regions (physical plus retained plus discarded)
is conserved, $\E|J'-j|$ is bounded by the mean total input particle count
in the mixing regions.
\end{itemize}

\partproof{Step 2: Upper counts—proof of \eqref{eq:coarse}, multiple occupancy, and \eqref{eq:UI}}
Let $U$ be a union of $h\ge 1$ grid cubes $C_1,\dots,C_h$ of side length
in $[K,2K]$. Partition the $h$ cubes into a bounded number of color
families so that enlarged cubes of side $24K$ around cubes of the same
family are pairwise disjoint; we treat one family at a time and sum over
the bounded number of families.

Pair each cube $C_i$ in the family with an auxiliary torus $T_i$ of side
$24K$ carrying the noninteracting Gibbs state $\tau_u$ at mass $u$. By
\eqref{eq:heat} (at mass $u$) and Wick's theorem, $\tau_u$ has pressure
$P_u=p_\beta+O(u)$ and bounded first and second factorial densities.
Choose a concentric enlargement $C_i^+\subset T_i$ of side $5K$ and
write $U^+=\bigcup_i C_i^+$. Choose the Stage~B angle $\varphi=\pi/2$
on the plateau $C_i$, supported in the concentric cube of side $4K$,
with $|\nabla\varphi|\le C/K$. In Stage~A, test auxiliary pairs
using the periodic metric of $T_i$. For the test against physical
particles, multiply the proximity angle by a smooth cutoff equal to
one on the $3R_0u$-neighborhood of $\operatorname{supp}\varphi$,
vanishing within $K/8$ of the boundary of $C_i^+$ and outside
$C_i^+$, with gradient bounded by $C/K$. Thus every physical particle
entering this test lies in $U^+$, and screening is complete wherever
a mixed pair could interact after rotation.

Let us tally each cost term using the key scaling relations $K^{-2}=u$ and
$uK^3=K$:
\begin{itemize}
\item \emph{Screening and discarded output:} The expected number of
screened auxiliary particles is at most $Cu^3(hK^3+n_\sigma(U^+))$ (using
the bounded second factorial density of $\tau_u$ for auxiliary-auxiliary
tests and bounded density for physical-auxiliary tests). Multiplying by
$C/u^2$ for $\Delta\K_{\mathrm{screen}}$ and by $1/u$ for
$-\F(\sigma_{\mathrm{disc}})$ gives at most
$Cu(hK^3+n_\sigma(U^+))=C(hK+un_\sigma(U^+))$.
\item \emph{Rotation gradient:} Since $|\nabla\varphi|^2\le C/K^2=Cu$,
$\Delta\K_{\mathrm{rot}}\le Cu(hK^3+n_\sigma(U^+))=C(hK+un_\sigma(U^+))$.
\item \emph{Chemical-potential and physical-output terms:} Evaluate the
auxiliary output free energies using the \emph{noninteracting} Hamiltonian
$\K+u\N$, which produces the ideal excesses $\mathcal R_i\ge 0$ (at mass
$u$) on each $T_i$. Meanwhile, because particles in the plateaus $C_i$ are
completely transferred out of the physical output ($\varphi=\pi/2$), their
internal physical pair interaction $\sum_i\langle\U_{C_i}\rangle_\sigma$
is absent from $\sigma_{\mathrm{ph}}^{\mathrm{out}}$ and appears as a
saving $-\Delta\U\ge\sum_i\langle\U_{C_i}\rangle_\sigma$. Comparing the
slopes $-u$ (on the auxiliary tori) and $s=O(u)$ (from \eqref{eq:support})
using exact particle conservation costs at most $O(u)$ per local input
particle, while the terms in $N-j$ are absorbed into $E(\sigma)$ via
\eqref{eq:E} (since $\mu-s-u^2\ge u$).
\item \emph{Number-entropy cost:} Since
$\E|J'-j|\le C(hK^3+n_\sigma(U^+))$ and $K^{-3}=u^{3/2}\le u$, factoring
$hK^3$ out of the logarithm and using $\log(1+x)\le x$ gives
\[
 \log(1+\E|J'-j|)
 \le \log(C'hK^3)+\log\!\left(1+\frac{Cn_\sigma(U^+)}{hK^3}\right)
 \le Ch\log(2K)+Cu n_\sigma(U^+).
\]
\end{itemize}
Collecting all terms from \eqref{eq:exch_balance} and summing over the
bounded number of color families yields
\begin{equation}\label{eq:rough}
 \sum_{i=1}^h\big(\mathcal R_i+\langle\U_{C_i}\rangle_\sigma\big)
 \le C\big(E(\sigma)+hK+un_\sigma(U^+)\big).
\end{equation}

On each plateau $C_i$, $\varphi=\pi/2$, so the position distribution of
the auxiliary output $\sigma_{\mathrm{aux},i}^{\mathrm{out}}$ restricted
to $C_i$ coincides identically with the original physical position
distribution of $\sigma$ in $C_i$. Subdivide each $C_i$ into subcells $Q'$
of side in $[l,2l]$ ($0<l<1$ fixed). Applying the multiple-occupancy bound
\eqref{eq:multi} on each plateau $C_i$ together with \eqref{eq:mom} (at
mass $u$) on each auxiliary torus $T_i$, and absorbing the $uP_*^4\mathcal R_i/l$
terms into $\mathcal R_i$ for small $u$, we obtain from \eqref{eq:rough}:
\begin{equation}\label{eq:exch_multi}
 \frac{u}{l^3}\sum_{Q'}\E_\sigma\big[N_{Q'}\1_{\{N_{Q'}\ge 2\}}\big]
 \le C\big(E(\sigma)+hK/l+un_\sigma(U^+)\big),
\end{equation}
where $C$ is independent of $l$ once $u$ is sufficiently small (depending
on $l$). Notice that the term $hK/l$ arises from $\frac{Cu}{l}\cdot h(24K)^3$
via $uK^3=K$.

To deduce \eqref{eq:coarse}, note that singly occupied subcells contribute
at most $Cl^{-3}hK^3$ particles to $U$. Adding this to $l^3/u$ times
\eqref{eq:exch_multi} gives
\[
 n_\sigma(U)
 \le Cl^{-3}hK^3+C\frac{l^3}{u}E(\sigma)+Cl^2 hK^3+Cl^3 n_\sigma(U^+).
\]
For the fixed finite torus $\Lambda_S$, define the finite supremum
\[
 \Theta=\sup_U\frac{n_\sigma(U)}{hK^3+E(\sigma)/u},
\]
ranging over all nonempty unions $U$ of $h\ge 1$ grid cubes of side in
$[K,2K]$. Cover $U^+$ by $C_1 h$ grid cubes, so that
$n_\sigma(U^+)\le C_1\Theta(hK^3+E(\sigma)/u)$. Dividing the preceding
inequality by $hK^3+E(\sigma)/u$ and taking the supremum over $U$ yields
\[
 \Theta\le C(l^{-3}+l^2+l^3)+CC_1 l^3\Theta.
\]
Fix $l\in(0,1)$ small enough that $CC_1 l^3\le 1/2$ and absorb the last
term into the left-hand side; this gives $\Theta\le C'$ independently of
$S,u,\sigma,h$, proving \eqref{eq:coarse}.

Now return to an arbitrary fixed small $l\in(0,1)$ and suppose $0<q\le 1$
satisfies $qE(\sigma)\le ChK$. By \eqref{eq:coarse} on $U^+$, we have
$un_\sigma(U^+)\le C(hK+E(\sigma))$. Multiplying \eqref{eq:exch_multi}
by $ql^3/(uhK^3)=ql^3/(hK)$ gives
\[
 \frac{q}{hK^3}\sum_{Q'}\E_\sigma\big[N_{Q'}\1_{\{N_{Q'}\ge 2\}}\big]
 \le C\frac{ql^3}{hK}\left(E(\sigma)+\frac{hK}{l}+hK\right)
 \le Cl^2+Cl^3\le C'l^2,
\]
proving the multiple-occupancy assertion. Finally, each unit-scale cell
$Q$ of side in $[1,2]$ contains at most $C_2 l^{-3}$ subcells $Q'$ of side
in $[l,2l]$, so at most $C_2 l^{-3}$ particles in $Q$ can lie in singly
occupied subcells. Hence for any $M>2C_2 l^{-3}$, whenever $N_Q>M$, at
least half of the particles in $Q$ lie in multiply occupied subcells $Q'$,
giving
\[
 \limsup_{u\to 0}\frac{q}{hK^3}\sum_Q\E_\sigma\big[N_Q\1_{\{N_Q>M\}}\big]
 \le 2C'l^2.
\]
Sending $l\downarrow 0$ proves \eqref{eq:UI}. Fixed enlargements and
bounded overlaps are handled by splitting into a bounded number of
disjoint families.

\partproof{Step 3: Lower counts—proof of \eqref{eq:fill}}
Let $C_1,\dots,C_h$ be $h$ cubes of common side $H\in[AK,C_0AK]$ separated
by distance at least $H$, and assume $E(\sigma)=o(hK)$. Pair each cube
$C_i$ with an auxiliary torus $T_i$ of side $H$ (so $H\ge AK\ge K$),
carrying the interacting trial state $\sigma_{\mathrm{trial}}$ of
Proposition~\ref{pr:equil} (eq.~\eqref{eq:trial}) at density $d=1$, which
has mean density $1+o(1)$ and specific free energy
$\F(\sigma_{\mathrm{trial}})/H^3\le -p_\beta+uJ_b(1)+o(u)$.

In Stage~B, choose $\varphi=\pi/2$ at all points of $C_i$ at distance at
least $3K$ from $\partial C_i$, $\varphi=0$ within distance $K$ of
$\partial C_i$, and $|\nabla\varphi|\le C/K$ on the mixing collar
$\{K\le\dist(\cdot,\partial C_i)\le 3K\}$. In Stage~A, test auxiliary
particles \emph{only} against physical particles, using a spatial cutoff
on the auxiliary coordinate equal to $1$ for face distances in $[K/2,4K]$
and equal to $0$ outside $[K/4,5K]$. Let us check why this permits using
the \emph{interacting} free energy in both the physical and auxiliary
outputs:
\begin{itemize}
\item Away from the shell $\{K/2\le\dist(\cdot,\partial C_i)\le 4K\}$, the
two species are either completely exchanged ($\varphi=\pi/2$) or untouched
($\varphi=0$), so no mixed pair can enter a common output there; inside
the shell, screening removes every auxiliary particle within $2R_0 u$ of a
physical particle.
\item Because $\varphi=0$ within distance $K\gg R_u$ of the faces of $C_i$,
no physical particle transferred into $T_i$ comes within distance $K$ of
the identified faces of $T_i$, so no new interaction pair can form across
the periodic boundary of $T_i$.
\end{itemize}
Consequently, $\Delta\U\le 0$ holds with the full interacting Hamiltonian
$H$ in both outputs.

Cover the $h$ enlarged shells $\{K/4\le\dist(\cdot,\partial C_i)\le 5K\}$
by $O(hH^2/K^2)$ grid cubes of side $K$. By \eqref{eq:coarse}, the total
expected number of physical particles in these shells is at most
$C(hH^2 K+E(\sigma)/u)$. Hence the screening gradient, discarded-output
cost, and rotation gradient together cost at most
\[
 Cu\big(hH^2 K+E(\sigma)/u\big)+o(uhH^3)
 =O\!\left(\frac{u}{A}hH^3\right)+o(uhH^3),
\]
because $H^2 K/H^3=K/H\le 1/A$ and $E(\sigma)=o(hK)=o(uhH^3)$ (as
$K\le H\le uhH^3$ since $uH^3\ge A^3 u K^3=A^3 K$).

Define the averaged auxiliary output state $\Omega$ on the torus $T_H$ of
side $H$ by taking the equal mixture over $i=1,\dots,h$ of the marginals
$\sigma_{\mathrm{aux},i}^{\mathrm{out}}$, and then averaging over all
translations of $T_H$ and over global gauge rotations. Then $\Omega$ is a
translation- and gauge-invariant Fock state on $T_H$ whose mean density
$d'=\langle\N\rangle_\Omega/H^3$ satisfies
\[
 \left|d'-\frac{\sum_{i=1}^h n_\sigma(C_i)}{hH^3}\right|\le\frac{C}{A}+o(1),
 \qquad d'\le C,
\]
since the cubes agree with the auxiliary outputs on the interior plateau
and the boundary shells of thickness $3K$ carry density at most $C/A+o(1)$
by \eqref{eq:coarse}.

Now subtract $s$ times the total particle number from both sides of the
free-energy balance \eqref{eq:exch_balance}. Using exact conservation of
total particle number across all outputs (with discarded particles
contributing at most $O(u^2 h H^2 K)=o(uhH^3)$), \eqref{eq:support} for
the physical output gives
\[
 \F(\sigma_{\mathrm{ph}}^{\mathrm{out}})-s\E J'
 \ge F_N-sN-u^2(N-j)-O(u^2 hH^3)-O(h\log(2H)),
\]
where we bounded $\E|J'-N|\le(N-j)+\E|J'-j|\le(N-j)+ChH^3$. On the
input side,
$\F(\sigma)-F_N+s(N-j)=E(\sigma)-(\mu-s)(N-j)\le E(\sigma)-2u(N-j)$,
which absorbs $u^2(N-j)$ completely. Since $E(\sigma)=o(uhH^3)$ and
$h\log(2H)=o(uhH^3)$ (as $uH^3\ge A^3 u^{-1/2}\gg\log(2H)$), convexity of
the free energy $\F$ under mixing, translation averaging, and phase
averaging yields
\[
 \frac{\F(\Omega)}{H^3}-sd'
 \le -p_\beta+uJ_b(1)-s+\frac{Cu}{A}+o(u).
\]
Notice that the shell constant $C$ is independent of $A$. Pass to a
subsequence $u\to 0$ along which $d'\to d_\infty'<\infty$ and
$b\to b_\infty$. Applying the lower bound \eqref{eq:lowerF} of
Proposition~\ref{pr:equil} on the torus $T_H$ (which has side
$H\ge AK\to\infty$) together with $s/u\to 2(1+b_\infty)=J_{b_\infty}'(1)$
from \eqref{eq:slope} gives
\[
 J_{b_\infty}(d_\infty')-J_{b_\infty}(1)-J_{b_\infty}'(1)(d_\infty'-1)
 \le \frac{C}{A}.
\]
Because $J_b(d)=2d^2-(d-b)^2=d^2+2bd-b^2$ is a monic quadratic in $d$,
its second-order Taylor remainder is identically $(d'-1)^2$:
\[
 J_{b_\infty}(d_\infty')-J_{b_\infty}(1)-J_{b_\infty}'(1)(d_\infty'-1)
 =(d_\infty'-1)^2.
\]
Hence $\limsup_{u\to 0}(d'-1)^2\le C/A$, so
$\liminf_{u\to 0}\frac{\sum_i n_\sigma(C_i)}{hH^3}\ge 1-C/\sqrt{A}-C/A$.
Since $1-b\ge\delta$, fixing $A$ sufficiently large ensures
$1-C/\sqrt{A}-C/A>b+\delta/2$, proving \eqref{eq:fill}.
\end{proof}

\section{Sparse tests and removal of paths}\label{sec:field}
To build macroscopic paths avoiding rare bad regions (Section~\ref{sec:routes}),
we must transfer the healing-scale box bounds of Lemma~\ref{le:exchange}
down to \emph{sparse} collections of much smaller fine cubes of side
$r\ll K$, and obtain exponential tail control on their particle counts.

Pass to a subsequence along which $\beta$ converges in $[\beta_*,\infty]$
and either
\[
 \beta u\to 0\qquad\text{or}\qquad \beta u\ge c_0>0.
\]
Since $K^2=1/u$, the ratio $\beta u=\beta/K^2$ compares one thermal period
$\beta$ to the healing-length diffusion time $K^2$: when $\beta u\to 0$,
many periods fit inside diffusion time $K^2$; when $\beta u\ge c_0$, a
fixed positive fraction of $K^2$ fits inside a single period $\beta$ (and
constants in calculations involving that fraction may depend on $c_0$).

Fix the large constant $A$ from Lemma~\ref{le:exchange}. Divide the torus
$\Lambda_S$ into \emph{coarse cubes} of side $H\in[AK,C_0AK]$ (with
$C_0\ge 1$ fixed), and subdivide these into \emph{fine cubes} (also called
\emph{fine sites}) of side $r$. Throughout Sections~\ref{sec:field}--\ref{sec:move},
limits are always taken in the strict order
\begin{equation}\label{eq:orders}
 S\to\infty,\ N/V\to 1,\qquad\text{then }u\downarrow 0,\qquad\text{then }r\to\infty .
\end{equation}
A nominal fine side $r$ may be rounded within fixed multiplicative factors,
uniformly across all estimates. We write $o_u(1)$ for errors tending to
zero as $u\downarrow 0$ (after $S\to\infty$) at fixed $r$, and $o(1)$ for
errors tending to zero in the full successive limits \eqref{eq:orders}.

\paragraph{Sparse lists and balanced lists.}
Fix an exponent $0<\nu<1$ (which will be chosen as $\log_{b_0}2$ in
Section~\ref{sec:routes}) and a constant $C_1<\infty$.
\begin{itemize}
\item A \emph{sparse list} is a collection of $n\ge 1$ distinct fine-site
centers $z_1,\dots,z_n$ such that every ball of radius $t\in[r,4K]$
contains at most $C_1(t/r)^\nu$ centers from the list.
\item A \emph{balanced list} is a sparse list consisting of $m_1\ge 1$
centers inside each of $h\ge 1$ coarse cubes $C_1,\dots,C_h$ whose coarse
lattice coordinates are at mutual $\ell^\infty$ distance greater than $30$
(so $n=hm_1$). Covering a coarse cube of side $H\asymp AK$ by $O_A(1)$
balls of radius $4K$ gives $m_1\le C_A(K/r)^\nu$, and therefore
\[
 nr=hm_1 r\le C_A h K^\nu r^{1-\nu}=o_u(hK)
\]
at every fixed $r$, precisely because $\nu<1$.
\end{itemize}
Associated to any sparse list $\{z_i\}_{i=1}^n$, define the exponential
envelope function
\[
 \Psi(x)=\sum_{i=1}^n e^{-\dist(x,z_i)/r}.
\]
Because the centers $z_i$ lie on a grid of spacing $r$ (so the shell
$kr\le\dist(x,z_i)<(k+1)r$ contains $O((k+1)^2)$ centers), $\Psi$
satisfies the uniform bounds
\[
 \|\Psi\|_\infty\le C,\qquad
 |\nabla\Psi(x)|\le\frac{\Psi(x)}{r}\quad(\text{a.e.}),\qquad
 \int_{\Lambda_S}\Psi(x)\dd x\le Cnr^3.
\]
The constants in the estimates below allow fixed multiplicative multiples
of the fine radius $r$.

\subsection{A static external field}\label{sec:extfield}
We first establish a Kato-type integral bound showing that a free Brownian
bridge of duration up to $4K^2$ spends only $O(r^2)$ integrated $\Psi$-time
near a sparse list.

\partproof{Kato-type bridge estimate}
We claim that for every normalized free Brownian bridge on $\Lambda_S$ of
duration $t\le 4K^2$ between any endpoints $x,y\in\Lambda_S$,
\begin{equation}\label{eq:kato}
 \E_{xy}^t\int_0^t\Psi(X_s)\dd s\le Cr^2 .
\end{equation}
To prove \eqref{eq:kato}, condition on the winding vector $m\in\Z^3$ of
the bridge. Lifted to $\R^3$, at time $s\in(0,t)$ the position $X_s$ is a
Gaussian vector with mean $c_s=x+\frac{s}{t}(y+Sm-x)$ and heat time
(variance parameter) $v=s(1-s/t)\le t/4\le K^2$.

First consider the indicator $\1_{E_0}$ of the union of radius-$2r$ balls
$E_0=\bigcup_{i=1}^n B(z_i,2r)$ (periodically lifted to $\R^3$). When
$v\ge r^2$, we have $\sqrt{v}\in[r,K]$. Partition $\R^3$ into concentric
shells $\{w:j\sqrt{v}\le|w-c_s|<(j+1)\sqrt{v}\}$ ($j\ge 0$); the $j$th
shell can be covered by $O((j+1)^3)$ balls of radius $\sqrt{v}$. A ball in this cover can intersect $B(z_i,2r)$ only if $z_i$
lies in the concentric ball of radius $\sqrt v+2r\le 3\sqrt v\le 4K$.
Sparseness bounds the number of such centers by $C(\sqrt{v}/r)^\nu$,
so the covered volume of $E_0$ in each ball is at most
$Cr^3(\sqrt{v}/r)^\nu$. Multiplying by the Gaussian density
$v^{-3/2}e^{-\pi j^2}$ on the $j$th shell and summing over $j\ge 0$ gives
\[
 \int_{E_0}g_v(w-c_s)\dd w
 \le C v^{-3/2}r^3\left(\frac{\sqrt{v}}{r}\right)^\nu
     \sum_{j=0}^\infty (j+1)^3 e^{-\pi j^2}
 \le C\left(\frac{r}{\sqrt{v}}\right)^{3-\nu}.
\]
Because $\Psi(w)\le C\sum_{k\in\Z^3}e^{-|k|}\1_{E_0+rk}(w)$ (covering the
exponential tail by lattice translates of $E_0$ at spacing $r$), applying
the preceding bound to each translated center $c_s-rk$ and summing over
$k\in\Z^3$ gives $\E[\Psi(X_s)]\le C(r/\sqrt{v})^{3-\nu}$ for all
$v\ge r^2$. For $v<r^2$ (occurring within duration $2r^2$ of $s=0$ or
$s=t$), we simply use $\|\Psi\|_\infty\le C$. Integrating over $s\in[0,t]$
by symmetry around $t/2$ (using $v\ge s/2$ on the first half) yields
\[
 \E_{xy}^t\int_0^t\Psi(X_s)\dd s
 \le 4Cr^2+2C\int_{r^2}^{\infty}\left(\frac{r}{\sqrt{s}}\right)^{3-\nu}\dd s
 \le Cr^2+\frac{C'}{1-\nu}r^2\le C''r^2,
\]
where the integral converges uniformly in $t$ because $\nu<1$ (so
$(3-\nu)/2>1$). This proves \eqref{eq:kato}.

Iterating the conditional bridge law in the ordered Dyson series for any
potential $|w|\le\eps\Psi/r^2$ gives
\[
 \E_{xy}^t\left[\frac{1}{k!}\left(\int_0^t|w(X_s)|\dd s\right)^k\right]
 =\E_{xy}^t\int_{0<s_1<\dots<s_k<t}\prod_{a=1}^k|w(X_{s_a})|\dd s_1\cdots\dd s_k
 \le (C\eps)^k,
\]
since conditional on $X_{s_1},\dots,X_{s_{k-1}}$, the remaining bridge on
$[s_{k-1},t]$ has duration $\le 4K^2$ and obeys \eqref{eq:kato}. Summing
over $k\ge 0$ shows that for small $\eps$, a potential $|w|\le\eps\Psi/r^2$
multiplies the free heat kernel by at most $(1-C\eps)^{-1}$ and has mean
absolute action $O(\eps)$ under any normalized free bridge of duration
$\le 4K^2$.

\partproof{Perturbed partition functions and two path-removal formulas}
For a bounded measurable external field $w$ satisfying $|w|\le\eps\Psi/r^2$,
let $Y_j(w)=\tr_j\exp\big(-\beta(H_j+\sum_{a=1}^j w(x_a))\big)$ be the
$j$-particle partition function in the presence of $w$ (setting $Y_j(w)=0$
for $j<0$). Define the maximal sector ratio and normalized sector weights
\begin{equation}\label{eq:max}
 Q(w)=\max_{0\le j\le N}e^{\beta\mu(j-N)}\frac{Y_j(w)}{Z_N},\qquad
 q_j=e^{\beta\mu(j-N)}\frac{Y_j(w)}{Z_N Q(w)}\in[0,1].
\end{equation}
Note that $Q(0)=1$ (because $e^{\beta\mu(j-N)}Z_j/Z_N=e^{-\beta(F_j-F_N+\mu(N-j))}\le 1$
for all $j\le N$ by \eqref{eq:E}, with equality at $j=N$). Write
$\Gamma_j^w$, $n_j$, $\gamma_j$, and $\E_j^w$ for the Gibbs state,
diagonal density, one-particle kernel, and path expectation in sector $j$
with field $w$, and let $E_j=E(\Gamma_j^w)$ denote the \emph{zero-field}
excess \eqref{eq:E} of $\Gamma_j^w$. Since
$-\beta^{-1}\log Y_j(w)=\F(\Gamma_j^w)+\int w n_j$, subtracting
$F_N-\mu(N-j)$ immediately yields the exact identity
\begin{equation}\label{eq:maxE}
 E_j=-\beta^{-1}\log(Qq_j)-\int_{\Lambda_S}w(x)n_j(x)\dd x .
\end{equation}

We now record two path-removal formulas that isolate a trajectory of
duration $2l$ (either spanning multiple whole periods or lying inside a
single period) from the remaining interacting bath:
\begin{enumerate}
\item \emph{Whole-period removal ($l=k_0\beta$):} Consider a root $x$ at
phase $0$ in sector $j$, and split according to whether its cycle has
length $\le 2k_0$ or $>2k_0$. On a cycle of length $>2k_0$, remove the two
adjacent portions of duration $l=k_0\beta$ on either side of $x$, ending at
vertices $y$ and $z$ (at phase $0$), and discard all pair interactions
incident to the removed $2k_0$ legs. The remaining open cycle still has at
least one leg, so the permutation factorials pair with the remaining
$j-2k_0$ particles exactly as in \eqref{eq:renew} to leave the residual
open kernel $Y_{j-2k_0}(w)\gamma_{j-2k_0}(y,z)$. Multiplying by the sector
weight $e^{\beta\mu(j-N)}/(Z_N Q)=e^{2\mu l}e^{\beta\mu(j-2k_0-N)}/(Z_N Q)$
gives the residual open kernel
\[
 e^{2\mu l}\,q_{j-2l/\beta}\,\gamma_{j-2l/\beta}(y,z)
\]
in the $q_j$-weighted measure, to be integrated against the two
unnormalized field-weighted free bridge measures $y\to x$ and $x\to z$ of
duration $l$. On cycles of length $k\le 2k_0$, discarding incident
interactions and using $q_{j-k}\le 1$ together with the Kato bridge bound
$(1-C\eps)^{-1}$ bounds their contribution to $q_j n_j(x)$ by
$\sum_{k\beta\le 2l}e^{\mu k\beta}g_{k\beta}(0)/(1-C\eps)$.

\item \emph{Subperiod removal ($0<t<\beta$):} Consider $k$ ordered
distinct particles observed during a subinterval of duration $t\in(0,\beta)$,
with starting positions $X=(x_1,\dots,x_k)$ and ending positions
$Y=(y_1,\dots,y_k)$. Dropping all pair interactions incident to these $k$
particles during the interval $[0,t]$ (while keeping all $j$ particles
fully interacting on the complementary interval $[t,\beta]$) leaves the
$q_j$-weighted residual kernel below. It is integrated against the
$k$ unnormalized bridge measures
$e^{-\int_0^t w(\omega_i(s))\dd s}\dd W^t_{x_i y_i}(\omega_i)$,
which retain the external field on the selected particles.
\begin{equation}\label{eq:arc}
 \frac{e^{\mu kt}}{Z_N Q}
 \tr_{j-k}\!\left(e^{-t\widehat H_{j-k}}D_X
              e^{-(\beta-t)\widehat H_j}D_Y^*\right),
 \qquad
 \widehat H_a=H_a+\sum_{i=1}^a w(x_i)-\mu(a-N),
\end{equation}
where $D_X=a(x_1)\cdots a(x_k)$ (understood as an integral kernel smeared
against the free bridge kernels or smooth test functions). Here the
prefactor $e^{\mu kt}$ arises from the identity
$e^{\beta\mu(j-N)}=e^{t\mu(j-k-N)}e^{(\beta-t)\mu(j-N)}e^{\mu kt}$, while
symmetrization at the complementary cut and the $k$ annihilators supply
the exact falling factorial $j!/(j-k)!$. The integral kernel \eqref{eq:arc}
is nonnegative (it is an integral of nonnegative path weights).

When \eqref{eq:arc} is integrated against $\prod_{i=1}^k\overline{f_i(x_i)}f_i(y_i)$
for one-body functions $f_1,\dots,f_k$, write $D_f=\prod_{i=1}^k a(f_i)$.
Keeping the prefactor $e^{\mu kt}$ outside, expansion in
orthonormal eigenpairs $(\psi_a,E_a)$ of
$\widehat H_j$ and $(\varphi_b,E'_b)$ of $\widehat H_{j-k}$ yields
\[
 \frac{1}{Z_N Q}\tr_{j-k}\!\left(e^{-t\widehat H_{j-k}}D_f
   e^{-(\beta-t)\widehat H_j}D_f^*\right)
 =\frac{1}{Z_N Q}\sum_{a,b}|\langle\varphi_b,D_f\psi_a\rangle|^2
   \big(e^{-\beta E_a}\big)^{1-t/\beta}\big(e^{-\beta E'_b}\big)^{t/\beta}.
\]
Applying the weighted arithmetic-geometric mean inequality
$u^{1-\theta}v^\theta\le(1-\theta)u+\theta v$ with $\theta=t/\beta$ to
each summand bounds this expression by
\begin{equation}\label{eq:amgm}
 \left(1-\frac{t}{\beta}\right)q_j\langle D_f^*D_f\rangle_j
 +\frac{t}{\beta}q_{j-k}\langle D_fD_f^*\rangle_{j-k}.
\end{equation}
Indeed, in the first sum
$\sum_b|\langle\varphi_b,D_f\psi_a\rangle|^2=\|D_f\psi_a\|^2
=\langle\psi_a,D_f^*D_f\psi_a\rangle$ because annihilation preserves the
hard-core constraint on the remaining coordinates; in the second sum, the
norm of the creation vector $D_f^*\varphi_b$ compressed to the allowed
$j$-particle subspace is at most its full-space norm, giving
$\sum_a|\langle\varphi_b,D_f\psi_a\rangle|^2\le\langle\varphi_b,D_fD_f^*\varphi_b\rangle$.
Furthermore, for two different smearing lists $f=(f_1,\dots,f_k)$ and
$g=(g_1,\dots,g_k)$, applying Cauchy--Schwarz directly to the
eigenbasis sum $\sum_{a,b}\langle\varphi_b,D_f\psi_a\rangle
\overline{\langle\varphi_b,D_g\psi_a\rangle}e^{-(\beta-t)E_a-tE'_b}$
bounds the cross trace by the geometric mean of the two diagonal traces.
\end{enumerate}

\begin{lemma}\label{le:smooth}
For sufficiently small fixed $\eps>0$, we have:
\begin{enumerate}
\item For every sparse list $\{z_i\}_{i=1}^n$ and every state $\sigma$ in
any sector $j\le N$,
\begin{equation}\label{eq:thin}
 \int_{\Lambda_S}\Psi(x)\,n_\sigma(x)\dd x
 \le C\big(nr^3+r^2 E(\sigma)\big).
\end{equation}
\item For every external field $0\le w\le\eps\Psi/r^2$ supported on a
balanced list (with $h$ coarse cubes $C_1,\dots,C_h$), uniformly over all
sectors $0\le j\le N$ and all common translation vectors $v\in\Lambda_S$,
\begin{equation}\label{eq:sup}
 q_j E_j=o_u(hK),\qquad
 \sum_{i=1}^h\operatorname*{ess\,sup}_{x\in 3C_i+v}q_j n_j(x)\le C_A h .
\end{equation}
Here $3C_i$ denotes the cube concentric with $C_i$ of three times its side
length.
\end{enumerate}
\end{lemma}

\begin{proof}
We first derive a uniform Gaussian smoothing inequality for $q_j n_j(x)$,
valid for any field $|w|\le\eps\Psi/r^2$ (of either sign).

\partproof{Step 1: The Gaussian smoothing inequality}
We claim that there exists a duration $l\asymp K^2$ and, for each $j$, a
set $I_j\subset\{0,\dots,N\}$ of at most two sector indices such that
\begin{equation}\label{eq:smooth}
 q_j n_j(x)\le C+C\sum_{a\in I_j}\int_{\Lambda_S}g_l(x-y)\,q_a n_a(y)\dd y .
\end{equation}
Note that for $l\asymp K^2=1/u$ and $\mu=Bu$, we have $e^{2\mu l}=O(1)$.
We check both temperature regimes:
\begin{itemize}
\item \emph{Case $\beta u\to 0$:} Put $l=\beta\lfloor K^2/\beta\rfloor\asymp K^2$
and apply the whole-period removal formula. The short-cycle sum
$\sum_{k\beta\le 2l}e^{\mu k\beta}g_{k\beta}(0)/(1-C\eps)$ is bounded by
$C\sum_{k\ge 1}(k\beta)^{-3/2}\le C\beta_*^{-3/2}=O(1)$. For the long-cycle
term, positivity of the one-particle kernel gives
$\gamma_{j-2l/\beta}(y,z)\le\frac12(n_{j-2l/\beta}(y)+n_{j-2l/\beta}(z))$.
Integrating against the two field-weighted free bridges $y\to x$ and
$x\to z$ (bounding each field weight by $(1-C\eps)^{-1}$ via \eqref{eq:kato}
and integrating out the free variable via $\int g_l=1$) yields
\eqref{eq:smooth} with $I_j=\{j-2l/\beta\}$ if $j>2l/\beta$, and
$I_j=\varnothing$ otherwise.
\item \emph{Case $\beta u\ge c_0>0$:} Put $l=\min(1,c_0/4)K^2$, so that
$t:=2l\le\beta/2<\beta$. Apply the subperiod removal formula
\eqref{eq:arc}--\eqref{eq:amgm} with $k=1$ and duration $t=2l$ centered at
the root $x$. Again the Kato bound \eqref{eq:kato} replaces the field on
the two free half-bridges $y\to x$ and $x\to z$ by a constant factor,
leaving the smearing function $f_x(y)=g_l(x-y)$. In \eqref{eq:amgm},
positivity of $\gamma_a$ gives
$\langle a^*(f_x)a(f_x)\rangle_a=\iint g_l(x-y)g_l(x-z)\gamma_a(y,z)\dd y\dd z
\le\int g_l(x-y)n_a(y)\dd y$, while the canonical commutation relation
gives $\langle a(f_x)a^*(f_x)\rangle_{j-1}=\langle a^*(f_x)a(f_x)\rangle_{j-1}+\|g_l\|_2^2$,
where $\|g_l\|_2^2=g_{2l}(0)=O(l^{-3/2})=O(1)$. This proves
\eqref{eq:smooth} with $I_j=\{j,j-1\}$ for $j\ge1$. For $j=0$ the
left-hand side vanishes and we take $I_0=\varnothing$.
\end{itemize}

\partproof{Step 2: Nonnegative fields on balanced lists—proof of \eqref{eq:sup}}
Suppose $0\le w\le\eps\Psi/r^2$ on a balanced list. Because $w\ge 0$, we
have $Y_j(w)\le Z_j$, hence $Q(w)\le Q(0)=1$. On the other hand, testing
the unperturbed canonical Gibbs state $\Gamma_N$ in the variational
principle for $Y_N(w)$ (and using translation invariance $n_N\equiv N/V\to 1$)
gives
\[
 0\le -\beta^{-1}\log Q(w)
 \le -\beta^{-1}\log\frac{Y_N(w)}{Z_N}
 \le \int_{\Lambda_S}w(x)n_N(x)\dd x
 \le C\eps\frac{nr^3}{r^2}=C\eps nr.
\]
From \eqref{eq:maxE}, using $w\ge 0$ and the elementary inequality
$-q_j\log q_j\le 1/e$ for $q_j\in[0,1]$, we obtain
\[
 q_j E_j
 =-q_j\beta^{-1}\log Q(w)-\beta^{-1}q_j\log q_j-q_j\int w n_j
 \le C\eps nr+\frac{1}{e\beta}=o_u(hK),
\]
since $nr=o_u(hK)$ for a balanced list and $hK\ge K\to\infty$. This proves
the first assertion of \eqref{eq:sup}.

For the second assertion, fix a common shift $v\in\Lambda_S$ and pick
points $x_i\in 3C_i+v$ ($i=1,\dots,h$). In the convolution
$\int g_l(x_i-y)q_a n_a(y)\dd y$ from \eqref{eq:smooth}, tile $\Lambda_S$
by cubes of side $K'=S/\lfloor S/K\rfloor\in[K,2K]$. Index the cubes
by their offsets $m$ from the cube containing $x_i$, taking one
representative of least absolute value in each periodic coordinate
and breaking ties consistently. Because the coarse cubes
$C_i$ are separated by lattice distance $>30$, for each fixed offset
$m\in\Z^3$ the $h$ grid cubes at offset $m$ from $x_1,\dots,x_h$ have
bounded overlap (splitting into a bounded number of disjoint unions $U_m$
of at most $h$ cubes of side $K'$). On the cube at offset $m$, the
periodic distance is at least $K'(|m|-\sqrt 3)_+$. Summing the Gaussian
images gives $g_l(x_i-y)\le CK^{-3}e^{-c'|m|^2}$ since $l\asymp K^2$
and $S/K\to\infty$. We may extend the resulting nonnegative sum over
representatives to all of $\Z^3$.
Applying the coarse upper bound \eqref{eq:coarse} to each $U_m$, summing
over $i=1,\dots,h$ and $m\in\Z^3$, and using $K^{-3}/u=1/K$ gives
\[
 \sum_{i=1}^h q_j n_j(x_i)
 \le Ch+C\sum_{a\in I_j}\sum_{m\in\Z^3}e^{-c'|m|^2}K^{-3}
     \big(hK^3+q_a E_a/u\big)
 \le Ch+C\sum_{a\in I_j}\left(h+\frac{q_a E_a}{K}\right)
 \le C_A h.
\]
Taking the essential supremum over $x_i\in 3C_i+v$ proves \eqref{eq:sup}.
Note that enlarging $3C_i$ to any concentric multiple $a_0 H$ costs at most
an additional factor $C(1+a_0)^3$ by covering with common translates of
$3C_i$.

\partproof{Step 3: Negative fields on arbitrary sparse lists—proof of \eqref{eq:thin}}
Now let $\{z_i\}_{i=1}^n$ be any sparse list and set $w=-\eps\Psi/r^2\le 0$.
Because $w\le 0$, $Q(w)\ge Q(0)=1$, so $-\beta^{-1}\log Q(w)\le 0$. Define
$M=\max_{0\le j\le N}q_j\int|w|n_j$. By \eqref{eq:maxE},
$q_j E_j\le M+1/(e\beta)$ for every $j$.

To bound $M$, multiply \eqref{eq:smooth} by $|w(x)|=\eps\Psi(x)/r^2$ and
integrate over $x\in\Lambda_S$. Write
$\Psi(x)\le C\sum_{k\in\Z^3}e^{-|k|}\sum_{i=1}^n\1_{B(z_i+rk,2r)}(x)$.
For each fixed shift $k\in\Z^3$ and each periodic grid offset $m$
chosen as in Step~2, consider the side-$K'$ grid cubes covering the $n$
shifted points $z_i+rk+mK'$. By sparseness, each such cube contains
at most $C(K/r)^\nu$ of these $n$ centers. We may
therefore partition the $n$ centers into at most $L_0\le C(K/r)^\nu$
subfamilies such that, within each subfamily $\alpha$, the covering
side-$K'$ cubes are distinct (forming a union $U_\alpha$ of $h_\alpha$ grid
cubes with $\sum_{\alpha=1}^{L_0}h_\alpha=n$). Integrating $\eps/r^2$ over
each ball $B(z_i+rk,2r)$ contributes $O(\eps r)$, while $g_l\le CK^{-3}e^{-c'|m|^2}$
on offset $m$, since the shift of the kernel center by at most
$2r\ll K'$ changes only the constants in the Gaussian bound.
Applying \eqref{eq:coarse} to each $U_\alpha$, summing over
$\alpha=1,\dots,L_0$, and then over $k,m\in\Z^3$ gives
\begin{align*}
 M&\le C\eps nr
       +C\eps\frac{r}{K^3}\sum_{\alpha=1}^{L_0}
         \big(h_\alpha K^3+(M+1)/u\big) \\
  &\le C\eps\left(nr+\frac{r}{K^3}\cdot nK^3
                  +\frac{r}{K^3}\left(\frac{K}{r}\right)^\nu\frac{M+1}{u}\right)
   =C\eps\left(nr+\left(\frac{r}{K}\right)^{1-\nu}(M+1)\right),
\end{align*}
where we used $K^{-3}/u=1/K$ so $\frac{r}{K}(K/r)^\nu=(r/K)^{1-\nu}\le 1$.
For sufficiently small fixed $\eps$, $C\eps(r/K)^{1-\nu}\le 1/2$, so we
absorb the $M$ term into the left-hand side to obtain $M\le C'\eps nr$
(since $n\ge 1,r\ge 1$).

At a maximizing sector $j_*$ in \eqref{eq:max}, we have $q_{j_*}=1$ and
$E_{j_*}\ge 0$, so \eqref{eq:maxE} yields
\[
 \beta^{-1}\log Q(w)=\int_{\Lambda_S}|w|n_{j_*}-E_{j_*}\le M\le C'\eps nr.
\]
Finally, let $\sigma$ be any state in any sector $j\le N$. By the Gibbs
variational principle for $H_j+\sum_{a=1}^j w(x_a)$,
\begin{align*}
 E(\sigma)-\frac{\eps}{r^2}\int_{\Lambda_S}\Psi n_\sigma
 &=\F(\sigma)+\int w n_\sigma-F_N+\mu(N-j) \\
 &\ge -\beta^{-1}\log\!\left(e^{\beta\mu(j-N)}\frac{Y_j(w)}{Z_N}\right)
  \ge -\beta^{-1}\log Q(w)
  \ge -C'\eps nr.
\end{align*}
Rearranging and dividing by $\eps/r^2$ gives
$\int\Psi n_\sigma\le C(nr^3+r^2 E(\sigma))$, proving \eqref{eq:thin}.
\end{proof}

\subsection{Counts at a time cut and a single-path bound}\label{sec:cut}
We next convert the static-field bound \eqref{eq:thin} into an exponential
moment bound for the particle count at a fixed time cut under the
unperturbed canonical path law $\E_j^0$, and record a single-path measure
bound for later use in Section~\ref{sec:long}.

\partproof{Exponential moment at a time cut}
Write $S_\Psi=\sum_{\alpha=1}^j\Psi(x_\alpha)$ for the sum of $\Psi$ over
the $j$ particle positions at phase $0$. We claim that for a sufficiently
small constant $c'>0$,
\begin{equation}\label{eq:cut}
 e^{\beta\mu(j-N)}\frac{Z_j}{Z_N}\,\E_j^0\big[e^{tS_\Psi}\big]
 \le e^{Ctnr^3},\qquad
 0\le t\le c'\min\!\left(1,\frac{\beta}{r^2}\right).
\end{equation}

To prove \eqref{eq:cut}, we first establish a general variational tilting
inequality. For any real Lipschitz one-body function $f_2:\Lambda_S\to\R$,
set the multiplicative operator $g(X)=\exp(\frac12\sum_{\alpha=1}^j f_2(x_\alpha))$,
$Z'=\langle g^2\rangle_j^0=\E_j^0[\exp(\sum_\alpha f_2(x_\alpha))]$, and
define the tilted state $\sigma=g\Gamma_j g/Z'$ in sector $j$. We claim
\begin{equation}\label{eq:tilt}
 E(\sigma)\le -\beta^{-1}\log\!\left(e^{\beta\mu(j-N)}\frac{Z_j Z'}{Z_N}\right)
        +\int_{\Lambda_S}\left(\beta^{-1}f_2(x)+\frac{c}{4}|\nabla f_2(x)|^2\right)
         n_\sigma(x)\dd x .
\end{equation}
To verify \eqref{eq:tilt}, consider the operator
$\tilde\sigma=\Gamma_j^{1/2}g^2\Gamma_j^{1/2}/Z'$, which has the exact
same nonzero spectrum—and hence the same von Neumann entropy—as $\sigma$.
Let $p_0(X)=\Gamma_j(X,X)$ be the unperturbed diagonal position density
and $p_g(X)=g(X)^2 p_0(X)/Z'$ the tilted position density. For each $X$
with $p_0(X)>0$, let $|\phi_X\rangle=\Gamma_j^{1/2}|X\rangle/\sqrt{p_0(X)}$
be the normalized column of $\Gamma_j^{1/2}$. Then the classical-to-quantum
channel $p\mapsto\int p(X)|\phi_X\rangle\langle\phi_X|\dd X$ maps $p_0$
to $\Gamma_j$ and $p_g$ to $\tilde\sigma$. By monotonicity of relative
entropy under this channel (apply \cite[Theorem~1]{MR} to finite
spatial partitions and use lower semicontinuity),
\[
 \beta\tr(\tilde\sigma H_j)-\mathcal S(\sigma)-\beta F_j
 =\D(\tilde\sigma\Vert\Gamma_j)
 \le H(p_g\Vert p_0)
 =\int p_g(X)\log\frac{g(X)^2}{Z'}\dd X
 =\int_{\Lambda_S}f_2 n_\sigma-\log Z'.
\]
On the other hand, comparing $\tr(\sigma H_j)$ with
$\tr(\tilde\sigma H_j)=\frac{1}{2Z'}\tr(\Gamma_j\{g^2,H_j\})$ by the
product rule (as in Subsection~\ref{sec:upper}) gives
\[
 \tr(\sigma H_j)-\tr(\tilde\sigma H_j)
 =\frac{c}{Z'}\E_j^0\sum_{\alpha=1}^j|\nabla_\alpha g|^2
 =\frac{c}{4}\int_{\Lambda_S}|\nabla f_2(x)|^2 n_\sigma(x)\dd x.
\]
Dividing the relative-entropy bound by $\beta$, adding this gradient
difference, and adding $F_j-F_N+\mu(N-j)=-\beta^{-1}\log(e^{\beta\mu(j-N)}Z_j/Z_N)$
yields \eqref{eq:tilt}.

Now set $f_2=t\Psi$ ($t\ge 0$) and define the convex function
\[
 \Phi(t)=\max_{0\le j\le N}\log\!\left(e^{\beta\mu(j-N)}\frac{Z_j}{Z_N}
                                       \E_j^0\big[e^{tS_\Psi}\big]\right).
\]
Note that $\Phi(0)=0$ and $\Phi(t)\ge 0$ for all $t\ge 0$ (by taking
$j=N$ and using $S_\Psi\ge 0$). At any point $t>0$ where $\Phi$ is
differentiable (almost every $t>0$, by convexity), let $j$ be an active
maximizing sector and $\sigma$ the corresponding tilted state. Then
$\Phi'(t)=\int\Psi n_\sigma$, while the logarithmic term in
\eqref{eq:tilt} is $-\beta^{-1}\Phi(t)\le 0$. Using $|\nabla\Psi|\le\Psi/r$,
\eqref{eq:tilt} gives
\[
 E(\sigma)\le\left(\frac{t}{\beta}+\frac{Ct^2}{r^2}\right)
             \int_{\Lambda_S}\Psi n_\sigma .
\]
Substituting this into \eqref{eq:thin} yields
\[
 \int_{\Lambda_S}\Psi n_\sigma
 \le Cnr^3+C\left(\frac{tr^2}{\beta}+t^2\right)\int_{\Lambda_S}\Psi n_\sigma.
\]
For $0\le t\le c'\min(1,\beta/r^2)$ with $c'$ sufficiently small, the
coefficient $C(tr^2/\beta+t^2)$ is at most $1/2$, so absorbing into the
left-hand side gives $\Phi'(t)=\int\Psi n_\sigma\le 2Cnr^3$. Integrating
from $0$ to $t$ proves \eqref{eq:cut}.

\partproof{A single-path measure bound under a nonnegative field}
We record one further consequence of \eqref{eq:arc}--\eqref{eq:amgm} and
Lemma~\ref{le:smooth}, used repeatedly for bath-contact estimates in
Section~\ref{sec:long}. Fix a small constant $d_*>0$ satisfying
$8d_*<\beta_*$, and let $0\le w\le\eps\Psi/r^2$ be a nonnegative field on
a balanced list as in \eqref{eq:sup}. On any time interval $[s_1,s_2]$ of
duration $t_1=s_2-s_1\le 2d_*$, the $q_j$-weighted sum over all $j$
particles of the marginal law of a single path $X_{[s_1,s_2]}$ (with
starting point $x=X_{s_1}$ and ending point $y=X_{s_2}$) is bounded above
by the free Brownian motion measure $\dd x\,\Prob_x(\dd X_{[s_1,s_2]})$
multiplied by
\begin{equation}\label{eq:onepath}
 C\big(D_j(x)+D_j(y)\big),\qquad
 D_j=1+g_{d_*}*(q_j n_j+q_{j-1}n_{j-1}).
\end{equation}
For $j=0$ the path sum is empty and we put $q_{-1}n_{-1}=0$.
For $j\ge1$, extend $[s_1,s_2]$ by a buffer of duration $d_*$ on each side to
an interval of total duration $t=t_1+2d_*\le 4d_*<\beta/2$. Drop all pair
interactions and the nonnegative field $w$ on the selected particle
throughout $[s_1-d_*,s_2+d_*]$. Applying \eqref{eq:arc}--\eqref{eq:amgm}
with $k=1$ and the two buffer smearing functions $f_x(\cdot)=g_{d_*}(x-\cdot)$
and $f_y(\cdot)=g_{d_*}(y-\cdot)$, together with Cauchy--Schwarz between
$f_x$ and $f_y$ (and noting $e^{\mu t}=O(1)$ and $\|g_{d_*}\|_2^2=O(1)$),
produces the multiplier $C(D_j(x)+D_j(y))$. By \eqref{eq:sup} and
Gaussian averaging over shifts, the smoothed densities $D_j$ also satisfy
the supremum bound $\sum_{i=1}^h\sup_{x\in 3C_i+v}D_j(x)\le C_A h$ on all
common translates $v\in\Lambda_S$. Moreover, by time reversal of free
Brownian motion, we may equivalently parametrize the free path backwards
from $y$ when integrating the term $D_j(y)$.

\section{A lower bound on the mass of long paths}\label{sec:long}
Let $\{z_i\}_{i=1}^n$ be a balanced list ($m_1$ fine sites inside each of
$h$ well-separated coarse cubes $C_1,\dots,C_h$, with $n=hm_1$). Fix a
relative side $\lambda\in(0,1]$, and let $D$ be the union of the $n$
concentric subcubes of side $\lambda r$ centered at the fine sites $z_i$,
which we call \emph{probes}. Thus $|D|=n(\lambda r)^3$. All statements in
this section hold for every fixed $\lambda\in(0,1]$ (with constants
allowed to depend on $\lambda$).

The main result of this section, Lemma~\ref{le:long}, shows that even when
a small repulsive external potential $w=t\1_D$ pushes particles out of the
sparse probes $D$, the density inside $D$ strictly exceeds the thermal
density $b$ by a uniform margin $a_0>0$. Integrating this bound in $t$
(Subsection~\ref{sec:tails}) then produces exponential lower-tail
estimates for the amount of time that long cycles spend in $D$.

\begin{lemma}\label{le:long}
There exist constants $a_0,\eps_0>0$ (independent of the balanced list and
of the volume) such that for every $0\le t\le\eps_0/r^2$ and $w=t\1_D$,
every maximizing sector $j$ in \eqref{eq:max} satisfies
\begin{equation}\label{eq:probe}
 n_j(D)\ge (b+a_0)|D|
\end{equation}
in the successive limits \eqref{eq:orders}.
\end{lemma}

\begin{proof}
We structure the proof into five steps: isolating a macroscopic population
of long-cycle roots on the coarse cubes; rerooting their bridges into the
probes $D$; bounding self-contacts and field action; bounding bath
contacts via an anchor-independent majorant; and finally restoring the
short-cycle thermal density $b$ when $\beta_\infty<\infty$.

\partproof{Step 1: Isolating long-cycle roots and restricting anchor displacements}
On $D$ we have $\Psi\ge e^{-\sqrt{3}\lambda/2}$, so
$0\le w\le e^{\sqrt{3}\lambda/2}\eps_0\Psi/r^2$. Choose $\eps_0$
small enough for Lemma~\ref{le:smooth}. At any maximizing sector $j$
in \eqref{eq:max}, we have $q_j=1$, so
Lemma~\ref{le:smooth} (eq.~\eqref{eq:sup}) gives $E_j=o_u(hK)$.
Applying the coarse lower bound \eqref{eq:fill} of Lemma~\ref{le:exchange}
therefore yields
\[
 \sum_{i=1}^h n_j(C_i)\ge (b+\delta/2)hH^3.
\]
Fix a small parameter $\tau>0$ (to be chosen after $D_2,M,\lambda_0,d$
below). We select a long-bridge duration $l\asymp_\tau K^2$ and a
population of \emph{retained roots} in $\bigcup_{i=1}^h C_i$ according to
our two temperature regimes:
\begin{itemize}
\item \emph{Case $\beta u\to 0$:} Put $l=\beta\lfloor\tau K^2/\beta\rfloor$,
and retain only phase-$0$ vertices lying on cycles of duration strictly
greater than $2l$ (i.e., length $>2l/\beta$). By the whole-period removal
formula of Section~\ref{sec:field} (dropping the nonnegative field $w$ and
all interactions on excluded cycles, and using $q_{j-k}\le 1$), the
excluded short-cycle density at any point $x\in\Lambda_S$ is bounded by
\begin{equation}\label{eq:short}
 \sum_{k\beta\le 2l}e^{\mu k\beta}g_{k\beta}(0)\le b+o_u(1).
\end{equation}
To verify \eqref{eq:short}, note that after the volume limit $S\to\infty$,
$g_{k\beta}(0)=(k\beta)^{-3/2}$; for $k\beta\le 2l$ we have
$e^{\mu k\beta}\le e^{2\mu l}\le e^{2B\tau}\le C$, providing the summable
majorant $C(k\beta)^{-3/2}$, while for every fixed $k$, $\mu k\beta=Buk\beta\to 0$
so $e^{\mu k\beta}\to 1$. Since $l/\beta\to\infty$, dominated convergence
with majorant $C(k\beta_*)^{-3/2}$ gives
$\sum_{k\beta\le 2l}e^{\mu k\beta}(k\beta)^{-3/2}=b+o_u(1)$.
\item \emph{Case $\beta u\ge c_0>0$:} Put $l=\tau K^2$ with $4\tau<c_0$
(so $2l<\beta/2$) and retain \emph{all} phase-$0$ vertices. In this case
$\beta\ge c_0/u\to\infty$, so $b=\zeta(3/2)\beta^{-3/2}=o_u(1)$.
\end{itemize}
In either regime, subtracting the short-cycle contribution leaves a
retained mean particle count in $\bigcup_{i=1}^h C_i$ of at least
\[
 (b+\delta/2)hH^3-(b+o_u(1))hH^3\ge\frac{\delta}{3}hH^3.
\]

For each retained root $x_0\in C_i$, observe the two adjacent path
portions of duration $l$ on either side of $x_0$, and call their remote
endpoints $y$ and $z$ the \emph{anchors} (both lie at phase $0$ in the
many-period case, and at phases $-l$ and $+l$ in the one-period case).
Fix a large cutoff $D_2>0$ and discard any retained root for which
$|x_0-y|>D_2\sqrt{l}$ or $|x_0-z|>D_2\sqrt{l}$. Because
$g_l(w)\1_{\{|w|>D_2\sqrt{l}\}}\le Ce^{-c'D_2^2}g_{2l}(w)$, plugging this
tail bound into the two removal formulas of Section~\ref{sec:field} (using
$\gamma_{j-2l/\beta}(y,z)\le\frac12(n(y)+n(z))$ in the many-period case,
and \eqref{eq:amgm} with Cauchy--Schwarz on the two broadened heat kernels
in the one-period case) and integrating \eqref{eq:sup} on common
translates against the normalized Gaussian $g_{2l}$ bounds the discarded
mean count by
\[
 C_A e^{-c'D_2^2}hH^3,
\]
with constants independent of small fixed $\tau$. Fix $D_2$ large enough
that this loss is small compared to $\delta hH^3$, and restrict $\tau$
small enough that $D_2\sqrt{l}\le D_2\sqrt{\tau}K<H$; then every surviving
pair of anchors $(y,z)$ lies inside the triple cube $3C_i$.

\partproof{Step 2: Changing the root of a bridge}
Fix a choice of one probe $D_i'\subset C_i$ (out of the $m_1$ probes in
$C_i$) for each coarse cube $i=1,\dots,h$. Distinguish one retained root
and condition on all \emph{exterior data}: the two anchors $y$ and $z$,
all trajectories outside the two duration-$l$ bridge portions incident to
the root, and the cycle combinatorics.

Given this exterior data, let $I_{\mathrm{old}}$ be the unnormalized path
integral over old roots $x_0\in C_i$ (subject to the anchor restriction
$|x_0-y|,|x_0-z|\le D_2\sqrt{l}$ and any further restrictions on old
roots imposed in Step~4) together with their two duration-$l$ bridges
$y\to x_0\to z$, interactions, and field weights. Dropping all nonnegative
interactions and field weights bounds
\[
 I_{\mathrm{old}}\le\int_{C_i}g_l(y-x_0)g_l(x_0-z)\dd x_0
 \le g_{2l}(y-z)\le C l^{-3/2}.
\]
Let $I_{\mathrm{new}}$ be the corresponding unnormalized integral over new
roots $x\in D_i'$ with the \emph{exact same} exterior data and anchors
$y,z$. Whenever $I_{\mathrm{old}}>0$, both anchors $y,z$ lie in $3C_i$,
so for every $x\in D_i'\subset C_i$ we have
$|x-y|,|x-z|\le C_A H\le C_{A,\tau}\sqrt{l}$. Hence the product of the
two direct Euclidean heat kernels is uniformly bounded below by
$g_l(y-x)g_l(x-z)\ge c_{A,\tau}l^{-3}$.

Sample $x$ uniformly on $D_i'$ and take two independent normalized
Euclidean Brownian bridges along the local lifts $y\to x$ and $x\to z$ of
duration $l$. Let $p_i$ denote the sum of (i) the expected field action
$\int_0^l w+\int_0^l w$ on the two new bridges, and (ii) the probability
that any contact within distance $R_u$ at equal phase occurs involving at
least one new leg (either between two new legs or between a new leg and
an exterior bath leg; notice the two old bridge portions have been removed).
The exterior interaction and field actions are identical in $I_{\mathrm{old}}$
and $I_{\mathrm{new}}$. Using the elementary lower bound
$\1_{\{\text{no contact}\}}e^{-\text{field}}\ge\1_{\{\text{no contact}\}}-\text{field}$
(from $e^{-a}\ge 1-a$ for $a\ge 0$), taking expectation over $x$ and the
new bridges, and comparing $l^{-3/2}\asymp_\tau K^{-3}\asymp_{A,\tau}H^{-3}$
with $I_{\mathrm{old}}\le Cl^{-3/2}$ yields, whenever $I_{\mathrm{old}}>0$,
\begin{equation}\label{eq:change}
 I_{\mathrm{new}}
 \ge c_{A,\tau}|D_i'|l^{-3}(1-p_i)_+
 \ge c'_{A,\tau}|D_i'|H^{-3}(1-p_i)_+ I_{\mathrm{old}}.
\end{equation}
When $I_{\mathrm{old}}=0$, the comparison of $I_{\mathrm{new}}$ with
the rightmost expression in \eqref{eq:change} follows from nonnegativity.
Only this comparison is used below.

The decisive advantage of \eqref{eq:change} is that $p_i$ depends
\emph{solely on the exterior data} (including the anchors $y,z$).
Integrating \eqref{eq:change} against the exterior measure therefore
bounds the contribution of $D_i'$ to $n_j(D)$ below by
$c'_{A,\tau}|D_i'|H^{-3}$ times the expectation—under the \emph{original
closed law} $\E_j^w$—of the sum over retained old roots in $C_i$ of
$(1-p_i)_+$. We may freely discard additional old roots in this lower
bound, and we never need to control the conditional law of the bath given
two prescribed anchors. In Steps~3 and~4 we show that for one probe $D_i'$
per coarse cube, the total discarded root count plus the summed error
$p_i$ over surviving retained roots is at most $(\delta/6)hH^3$ in mean.

\partproof{Step 3: Field action and self-contact estimates}
Since $0\le w\le C\eps_0\Psi/r^2$ and $l\le 4K^2$, the Kato bridge bound
\eqref{eq:kato} bounds the expected field action on the two new bridges
by $C\eps_0$.

For self-contacts among legs of the two new bridges, there is nothing to
check when $2l<\beta$ (the one-period case, where no two new legs share a
phase). Suppose therefore that $\beta u\to 0$ and write $k_0=l/\beta\ge 4$.
Divide the period $[0,\beta]$ into $O(\beta/u^2)$ equal bins of duration
$\delta_b\asymp u^2$.
\begin{itemize}
\item \emph{Two legs on the same new bridge:} Consider two legs at index
separation $a'\in\{1,\dots,k_0-1\}$ (there are $k_0-a'$ such pairs on each
bridge). At any equal phase, the spatial difference between the two legs
on a Euclidean bridge of duration $k_0\beta$ is Gaussian with heat time
$v=a'\beta(1-a'/k_0)\ge\beta/2\ge\beta_*/2$. Fix a bin of length
$\delta_b\asymp u^2$. Condition on the two centered bin increments (the
endpoints minus linear drift, together with their independent pin-to-pin
internal fluctuations inside the two bins). Because the covariances
between the initial leg difference and the two bin increments are $O(u^2)$
while the $2\times 2$ covariance matrix of the two bin increments has
smallest eigenvalue at least $c'u^2$, conditioning reduces the heat time
of the initial difference to at least $v-Cu^2\ge v/2$, leaving a Gaussian
density bounded by $Cv^{-3/2}$. Because the linear drift speed along the
bridge is $|x-y|/l=O_A(K/l)=O_{A,\tau}(u^{1/2})=o_u(1)$, the oscillation
of each leg across the bin has third moment $O(u^3)$, so the required
initial separation for a contact ($R_u$ plus both oscillations) has third
moment $O(u^3)$. Integrating the density $Cv^{-3/2}$ over this ball gives
at most $Cu^3 v^{-3/2}$ per bin. Summing over all leg pairs uses
\[
 \sum_{a'=1}^{k_0-1}(k_0-a')\big[a'(1-a'/k_0)\big]^{-3/2}
 =k_0^{3/2}\sum_{a'=1}^{k_0-1}(a')^{-3/2}(k_0-a')^{-1/2}
 \le Ck_0
\]
(splitting the sum at $a'=k_0/2$).
\item \emph{Two legs on different new bridges:} Label the legs by
$a',a''\in\{0,\dots,k_0-1\}$, and set $d_a=\min(a,k_0-1-a)$ for the
distance to the nearer pin. Because the two bridges are independent given
$x$, the heat time of their difference at equal phase is at least
$\frac12\beta(d_{a'}+d_{a''})$. If $d_{a'}+d_{a''}\ge 1$, conditioning
on the two centered bin increments decreases this heat time by at most
$Cu^2$, as above. Each value $m'=d_{a'}+d_{a''}$ occurs at most
$4(m'+1)$ times, so summing $(d_{a'}+d_{a''})^{-3/2}$ over these pairs
gives $O(\sqrt{k_0})\le O(k_0)$. There are four boundary pairs with
$d_{a'}=d_{a''}=0$.
\begin{enumerate}
\item If one is a first leg ($a'=0$, near $y$ or $x$) and the other is a
last leg ($a''=k_0-1$, near $x$ or $z$), then at phase $s\in[0,\beta]$
their distances to the nearer pins are $s$ and $\beta-s$, so their
combined heat time is at least $c'\beta$ even after conditioning on the
bin increments for small $u$.
\item If both are first legs ($a'=a''=0$) or both are last legs
($a'=a''=k_0-1$), then in the linear interpolation of their difference,
the uniform root $x\in D_i'$ enters with coefficient of magnitude at least
$1-2/k_0\ge 1/2$ (for $k_0\ge 4$). Condition on both centered bridges.
The difference at the start of the bin is then an affine function of $x$
with density bounded by $C_\lambda r^{-3}$ under the uniform root law.
The contact radius can be bounded independently of $x$ by $R_u$ plus
the two centered oscillations and $C_A K\delta_b/l$ for the drifts.
Its third moment is $O(u^3)$ for sufficiently small $u$ at fixed $\tau$.
Thus each of these two pairs costs at most $C_\lambda u^3r^{-3}$ per bin.
\end{enumerate}
\end{itemize}
Summing the ordinary pairs and the two exceptional pairs separately
over $O(\beta/u^2)$ bins bounds the total self-contact probability by
\[
 C\frac{\beta}{u^2}\big(k_0u^3\beta^{-3/2}+u^3r^{-3}\big)
 \le Cu\big(l\beta^{-3/2}+\beta r^{-3}\big)\le Cul ,
\]
since $k_0\beta=l$, $\beta_*\le\beta\le l$ and $r\ge1$. The constant
is independent of $\tau$. At fixed parameters the periodized Gaussian
densities obey the same bounds for sufficiently large $S$, and the
affine image of the probe projects injectively to the torus.

\partproof{Step 4: Bath-contact estimates and the anchor-independent majorant}
Because the old anchors $y,z$ are themselves part of the closed
configuration, they are correlated with the bath. We handle this in two
stages: first filtering out crowded anchors (to control the short initial
interval $[0,d]$ near each anchor), and then bounding contacts on the rest
of the bridge via a majorant that does not depend on the exact location of
the anchor inside its unit cell.

\emph{Anchor filtering.}
Fix a large count threshold $M$ and a small clearance radius $\lambda_0>0$.
Discard a retained root $x_0\in C_i$ if either of its anchors $y,z$ fails
either of the following tests at its respective cut phase:
\begin{enumerate}
\item its unit mesh cell contains more than $M$ particles;
\item another particle at that phase lies within distance $4\lambda_0$ of
that anchor.
\end{enumerate}
Because shifting forward or backward by duration $l$ along a cycle is a
bijection on the particles at the cut phase, the uniform integrability
bound \eqref{eq:UI} of Lemma~\ref{le:exchange} (with $q=1$, since
$E_j=o_u(hK)$) makes the mean loss from test~1 an arbitrarily small
multiple of $hH^3$ once $M$ is chosen large. Similarly, covering $\Lambda_S$
by a bounded number of shifted grids of side comparable to $\lambda_0$
places every pair within $4\lambda_0$ into a common subcell, so the
multiple-occupancy assertion of Lemma~\ref{le:exchange} bounds the mean
loss from test~2 by $C_A\lambda_0^2 hH^3$.

\emph{Initial segment $[0,d]$ near an anchor.}
Fix $0<d<d_*$ (to be chosen small after $\lambda_0$). On $[0,d]$ from $y$,
the new bridge moves by more than $\lambda_0$ with probability at most
$Ce^{-c'\lambda_0^2/d}$ for small $u$ (since its linear drift speed is
$O_A(K/l)=o_u(1)$). Whenever the new bridge stays within $\lambda_0$ of
$y$, any bath particle (excluding the old outgoing trajectory from $y$)
that contacts it within $R_u\ll\lambda_0$ must reach within $2\lambda_0$
of $y$. Because test~2 ensures every other particle started at distance
$>4\lambda_0$ from $y$, such a bath particle must move by at least
$\lambda_0$ during $[0,d]$. To bound this contribution, we simply count
\emph{all} trajectories in the closed law on $[0,d]$ whose diameter $D_3$
is at least $\lambda_0$. A trajectory of diameter $D_3$ can come within
$2\lambda_0$ of at most $C(1+D_3)^3$ unit cells, which contain at most
$CM(1+D_3)^3$ eligible anchors by test~1. Applying the single-path bound
\eqref{eq:onepath} (integrating the free starting point over the union of
$3C_i$ enlarged by $D_3+3$, whose $D_j$-integral is bounded by
$C_A hH^3(1+D_3)^3$ via \eqref{eq:sup} on common translates) and then
integrating the Gaussian maximum tail $\Prob_{\mathrm{free}}(D_3\ge s)
\le Ce^{-c's^2/d}$ over $s\ge\lambda_0$ yields a total loss at most
\[
 C_A M e^{-c'\lambda_0^2/d}hH^3.
\]
Time reversal gives the identical bound on the final interval $[l-d,l]$
adjacent to $z$.

\emph{Remaining bulk intervals via an anchor-independent majorant.}
Split each new bridge ($y\to x$ and $x\to z$) at its midpoint $l/2$.
Subdivide the half read from the anchor on $[d,l/2]$ and the half read
from the uniform root $x\in D_i'$ on $[0,l/2]$ into $O(l)$ intervals
$[v,v+s']$ of length $s'\le d_*$ (shortening the interval adjacent to
$l/2$ so $v+s'\le l/2$). Fix one relative unit-cell index inside $3C_i$,
determining a single anchor cell $Q_i\subset 3C_i$ in each coarse cube
(there are $O(H^3)$ relative indices in total). For a closed bath sample
$\omega$ and any anchor $a\in Q_i$, let $B_i(a,\omega)$ be the expected
number of bath legs (conservatively using \emph{all} old paths as the
bath) contacted on the fixed interval $[v,v+s']$ by the new bridge with
anchor $a$, averaged over $x\in D_i'$. We construct a measurable majorant
$B_i^*(\omega)$, \emph{independent} of $a\in Q_i$, such that
\begin{equation}\label{eq:contact}
 B_i(a,\omega)\le B_i^*(\omega)\quad\text{for all }a\in Q_i,
 \qquad
 \sum_{i=1}^h\E_j^w B_i^*\le C_{A,d}hu .
\end{equation}
Because $B_i^*(\omega)$ does not depend on the precise location of $a$ in
$Q_i$, \eqref{eq:contact} holds even though the anchor $a$ is correlated
with the bath $\omega$.

To construct $B_i^*$, write $a_{\mathrm s},a_{\mathrm e}$ for the starting
and ending pins of the bridge in the direction in which the half is read.
At time $v\le l/2$, the bridge position $X_v$ is Gaussian of heat time
$v(1-v/l)$ centered at $a_{\mathrm s}+\frac{v}{l}(a_{\mathrm e}-a_{\mathrm s})$.
Conditional on $X_v$, the subsequent increments $B_{[0,s']}$ on $[v,v+s']$
in the local Euclidean lift have Radon--Nikodym density relative to free
Brownian motion given by
\[
 \frac{g_{l-v-s'}(a_{\mathrm e}-X_v-B_{s'})}{g_{l-v}(a_{\mathrm e}-X_v)}
 =\left(\frac{l-v}{l-v-s'}\right)^{3/2}
  \exp\!\left(\pi\frac{|a_{\mathrm e}-X_v|^2}{l-v}
              -\pi\frac{|a_{\mathrm e}-X_v-B_{s'}|^2}{l-v-s'}\right).
\]
Putting $w'=a_{\mathrm e}-X_v$ and expanding the exponent gives
\[
 \frac{|w'|^2}{l-v}-\frac{|w'-B_{s'}|^2}{l-v-s'}
 =\frac{-s'|w'|^2+2(l-v)w'\cdot B_{s'}-(l-v)|B_{s'}|^2}{(l-v)(l-v-s')}
 \le \frac{2w'\cdot B_{s'}}{l-v-s'}.
\]
Since $l-v-s'\asymp l$, Cauchy--Schwarz yields, for any small fixed
$\epsilon'>0$,
\[
 \frac{g_{l-v-s'}(a_{\mathrm e}-X_v-B_{s'})}{g_{l-v}(a_{\mathrm e}-X_v)}
 \le C\exp\!\left(\epsilon'|B_{s'}|^2
                  +C_{\epsilon'}\frac{|a_{\mathrm e}-X_v|^2}{l^2}\right).
\]
Because $|a_{\mathrm e}-a_{\mathrm s}|\le C_A K$ (so
$|a_{\mathrm e}-a_{\mathrm s}|^2/l^2=O_{A,\tau}(u)\to 0$) and
$v(1-v/l)\le l/4\ll l^2$, the second exponential
$\exp(C_{\epsilon'}|a_{\mathrm e}-X_v|^2/l^2)$ is absorbed uniformly for
small $u$ (at fixed $\tau$) by broadening the heat time of the Gaussian
law of $X_v$ by a fixed constant factor.

We now replace the variable anchor $a\in Q_i$ by the fixed center of the
unit cube $Q_i$:
\begin{itemize}
\item \emph{Half read from the anchor ($v\ge d$):} For fixed $x\in D_i'$,
replacing $a_{\mathrm s}=a\in Q_i$ by the center of $Q_i$ shifts the
Gaussian center by at most $\sqrt{3}$ while the heat time is at least
$v(1-v/l)\ge d/2$. Slightly broadening the Gaussian again absorbs this
unit-order shift at cost depending only on $d$ (not on $\tau$). One then
averages over $x\in D_i'$.
\item \emph{Half read from the uniform root ($v\in[0,l/2]$):} Replacing
the remote anchor $a_{\mathrm e}=a\in Q_i$ by the center of $Q_i$ shifts
the interpolated mean $x+\frac{v}{l}(a-x)$ by at most $\sqrt{3}\,v/l$,
which is bounded in units of $\sqrt{v}$ even as $v\downarrow 0$. Moreover,
the uniform root $x\in D_i'$ enters with weight $1-v/l\ge 1/2$, so
convolving the uniform density on $D_i'$ with $g_{v(1-v/l)}$ is bounded by
a constant times a Gaussian of heat time $C(r^2+v)$ centered at the
interpolated center (using the cell $Q_i$ of the remote anchor for the
count cap $M$).
\end{itemize}
Thus, in every case, integrating the bath-contact count against these
broadened normalized Gaussian initial laws (with fixed centers in $3C_i$
and heat times $v_i\le C_A K^2$) and the $e^{\epsilon'|B_{s'}|^2}$-weighted
free increments defines an anchor-independent majorant $B_i^*(\omega)$
with prefactors independent of small $\tau$.

To verify the expectation bound in \eqref{eq:contact}, subdivide
$[v,v+s']$ into $O(d_*/u^2)$ bins of length at most $u^2$. Write each
broadened new starting point as its fixed center plus $\sqrt{v_i}G_1$
using a single common standard heat-kernel random variable $G_1$ across
$i=1,\dots,h$, and couple the free increments of the new bridge and the
bath across $i$ as well. On one bin, a bath trajectory parameterized
forward (or backward, for the $D_j(y)$ term in \eqref{eq:onepath}) can
contact the new path only if its start lies in a ball of radius
$U_1=R_u+\mathrm{osc}_{\mathrm{new}}+\mathrm{osc}_{\mathrm{bath}}$ around
the new start plus a common displacement. Applying \eqref{eq:onepath} and
the common-translate supremum bound \eqref{eq:sup} for $D_j$ bounds the
sum over $i=1,\dots,h$ of these ball integrals by
$C_A h U_1^3(1+|G_1|+U_1)^3$ (the factor $(1+|G_1|+U_1)^3$ covers small
differences in $v_i$ and the ball radius $U_1$). Taking Gaussian moments—with
$\epsilon'$ chosen small enough that $\E[e^{\epsilon'|B_{s'}|^2}]<\infty$—gives
$C_A h u^3$ per bin, and summing over $O(d_*/u^2)$ bins proves
\eqref{eq:contact}.

For each sample $\omega$, at most $M$ surviving anchors lie in each cell
$Q_i$ (by test~1), and injectivity of the time shift along cycles ensures
each anchor corresponds to at most one retained root, so $Q_i$ contributes
at most $M B_i^*(\omega)$. Summing over $O(H^3)$ relative cell indices
and $O(l)$ intervals bounds the total bulk bath-contact loss by
\[
 C_{A,d} M hH^3 u l.
\]

\emph{Closing the parameter loop.}
Choose the fixed constants in the strict order: (1) $D_2$ and $M$ large;
(2) $\lambda_0$ small; (3) $d$ small (making $C_A M e^{-c'\lambda_0^2/d}$
small); (4) $\tau$ small (using $C_{A,d}M u l\le C_{A,d}M\tau$ and
$Cul\le C\tau$, while ensuring $D_2\sqrt{\tau}K<H$);
and finally (5) $\eps_0$ small (making the field action $C\eps_0$ small).
Then all discarded counts and contact/field errors sum to at most
$(\delta/6)hH^3$, leaving at least $(\delta/6)hH^3$ retained roots with
$(1-p_i)_+$ integrated in \eqref{eq:change}. Summing \eqref{eq:change}
over all $m_1$ choices of a probe per coarse cube yields a long-path
contribution to $n_j(D)$ of at least $a_1|D|$ for a uniform constant
$a_1>0$. When $\beta\to\infty$, $b\to 0$, so this already establishes
\eqref{eq:probe}.

\partproof{Step 5: Restoring short cycles at bounded inverse temperature}
Suppose now that $\beta_\infty<\infty$. At an active maximizing sector $j$
in \eqref{eq:max}, we have $N-j\le E_j/u=o_u(hK^3)=o(V)$ (since
$hH^3\le V$), so $j/V\to 1$. Combining \eqref{eq:max}, the free-energy
asymptotic \eqref{eq:slope}, and $-\beta^{-1}\log Q(w)\le C\eps nr=o(V)$
gives
\[
 \frac{1}{V}\log Y_j(w)=\beta p_\beta+o(1).
\]
Fix any integer $k\ge 1$, and let $C_k$ be the number of permutation
cycles of length $k$. Under the ideal grand-canonical state $\tau_m$
(with $\log Z_{\tau_m}=\beta P_m V=\beta p_\beta V+o(V)$ by
\eqref{eq:heat}), $C_k$ is a Poisson random variable with mean
$V e^{-mk\beta}g_{k\beta}(0)/k=V(k\beta)^{-3/2}/k+o(V)$, so any fixed
deviation $|C_k/V-(k\beta)^{-3/2}/k|>\eta$ has ideal probability at most
$e^{-c_\eta V}$. Because restricting $\tau_m$ to sector $j$ and weighting
by the nonnegative pair interaction and external field $w$ changes the
partition function by only $\exp(o(V))$, and $C_k/V\le j/V\le 2$ is
bounded, the mean cycle count per volume under the perturbed canonical
law $\E_j^w$ also converges:
\[
 \frac{1}{V}\E_j^w[C_k]=\frac{(k\beta)^{-3/2}}{k}+o(1).
\]
On the other hand, rooting and removing one cycle of length $k$ (and
dropping its nonnegative field and interactions) bounds
$V^{-1}\E_j^w[C_k]\le k^{-1}g_{k\beta}(0)Y_{j-k}(w)/Y_j(w)$. Comparing
these two relations yields $\liminf Y_{j-k}(w)/Y_j(w)\ge 1$, while
maximality of $j$ in \eqref{eq:max} gives
$Y_{j-k}(w)/Y_j(w)\le e^{\beta\mu k}=1+o_u(1)$. Hence, for every fixed
$k\ge 1$,
\[
 \frac{Y_{j-k}(w)}{Y_j(w)}=1+o(1),\qquad q_{j-k}=1+o(1).
\]

Now obtain a lower bound on the density of length-$k$ cycles inside $D$
by inserting a free zero-winding cycle of length $k$ rooted uniformly in
each probe of $D$, interacting with the $(j-k)$-particle bath:
\begin{itemize}
\item the external field $w\le\eps_0/r^2$ integrated over duration $k\beta$
has action at most $O_k(r^{-2})=o(1)$;
\item self-contacts of the inserted $k$-cycle have probability $O_k(u)$
by the exact argument of Proposition~\ref{pr:normal} (Step~5);
\item bath contacts against sector $j-k$ (with $q_{j-k}=1+o(1)$) have
average probability per probe at most $O_k(u)$ by the majorant bound
\eqref{eq:contact} without an anchor cap: indeed, reading each half of
the $k$-cycle from its uniform root on a probe of side $\lambda r$, the
half-cycle increment has Radon--Nikodym density at most $2^{3/2}$ relative
to free Brownian motion (as in Proposition~\ref{pr:normal}, Step~4), and
convolving the uniform root with the bridge position produces a Gaussian
majorant of heat time comparable to $r^2+k\beta$ for large $r$.
\end{itemize}
Consequently, for each fixed $k\ge 1$, cycles of length $k$ contribute
$(k\beta)^{-3/2}|D|+o(|D|)$ to $n_j(D)$. Choose $K_1$ large enough that
$\sum_{k=1}^{K_1}(k\beta)^{-3/2}\ge b-a_1/4$. For small $u$, the finite
lengths $k\le K_1$ are strictly below $2l/\beta\to\infty$, so they are
disjoint from the long cycles counted in Steps~1--4. Adding the two
contributions gives $n_j(D)\ge (b+\frac34 a_1)|D|+o(|D|)$, proving
\eqref{eq:probe} with $a_0=a_1/2$.
\end{proof}

\subsection{Lower tails for the unperturbed law}\label{sec:tails}
We now convert Lemma~\ref{le:long} into exponential lower-tail bounds on
the occupation of sparse probes $D$ under the \emph{unperturbed} canonical
path law $\Prob_N^0$.

Let $N_D(s)$ denote the number of particles lying in $D$ at phase
$s\in[0,\beta]$, and write $X(D)=\int_0^\beta N_D(s)\dd s$ for the total
phase-time spent in $D$. The function $t\mapsto\log Q(t\1_D)$ is convex
(as the maximum of log-Laplace transforms), and at every point of
differentiability its derivative equals $-\beta n_j(D)$ at an active
maximizing sector $j$. By Lemma~\ref{le:long}, this derivative is at most
$-\beta(b+a_0)|D|$ for all $0\le t\le\eps_0/r^2$. Integrating from $0$ to
$t$ (using $Q(0)=1$) and retaining only the $j=N$ sector in the maximum
\eqref{eq:max} yields the exponential Laplace bound
\begin{equation}\label{eq:minus}
 \E_N^0\big[e^{-tX(D)}\big]\le Q(t\1_D)\le e^{-\beta t(b+a_0)|D|},
 \qquad 0\le t\le\frac{\eps_0}{r^2}.
\end{equation}

\partproof{Case 1: Bounded inverse temperature ($\beta_\infty<\infty$)}
Let $X_{\mathrm{sh}}$ denote the portion of $X(D)=\int_0^\beta N_D(s)\dd s$
contributed by cycles of duration at most $2l$ (as in \eqref{eq:short}).
We bound the upper exponential moment of $X_{\mathrm{sh}}$: for any small
fixed $\eta_1>0$ and $t'=\eta_1/r^2$,
\begin{equation}\label{eq:shortexp}
 \log\E_N^0\big[e^{t'X_{\mathrm{sh}}}\big]
 \le t'\beta|D|(1+C\eta_1)\sum_{k\beta\le 2l}e^{\mu k\beta}g_{k\beta}(0).
\end{equation}
To prove \eqref{eq:shortexp}, write $X_{\mathrm{sh}}=\sum_\gamma X_\gamma$
as a sum over short cycles $\gamma$ of duration $\le 2l$, and expand
$e^{t'X_{\mathrm{sh}}}=\prod_\gamma(1+(e^{t'X_\gamma}-1))$ over all
unordered collections of distinct short cycles. For each selected
collection of total particle count $a$, discard all interactions incident
to the selected cycles and use $Z_{N-a}/Z_N\le e^{\beta\mu a}$ (from
\eqref{eq:E}). The sum over unordered collections then factors into the
exponential of the single-cycle sum (each unrooted cycle of length $k$
carrying the cyclic factor $1/k$):
\[
 \log\E_N^0\big[e^{t'X_{\mathrm{sh}}}\big]
 \le \sum_{k\beta\le 2l}\frac{e^{\mu k\beta}}{k}
     \int_{\Lambda_S}\dd x\int\dd W^{k\beta}_{x,x}(\gamma)\,
     \big(e^{t'X_k(\gamma)}-1\big).
\]
Using the elementary inequality $e^y-1\le ye^y$ ($y\ge 0$), write
$X_k(\gamma)=\int_0^{k\beta}\1_D(\gamma(s))\dd s$, root the cycle at the
time $s$ selected by this integral (which yields a factor $k\beta$ by
cyclic invariance, cancelling $1/k$ and placing the root inside $D$), and
apply the Kato bridge bound \eqref{eq:kato} to the remaining normalized
bridge expectation $\E_{xx}^{k\beta}[e^{t'X_k}]\le(1-C\eta_1)^{-1}\le 1+C\eta_1$.
This gives \eqref{eq:shortexp}.

Now choose $\eta_1>0$ small enough that $C\eta_1 b<a_0/8$. Combining
\eqref{eq:shortexp} with \eqref{eq:short} shows that for $t'=\eta_1/r^2$,
\[
 \Prob_N^0\big\{X_{\mathrm{sh}}\ge (b+a_0/4)\beta|D|\big\}
 \le \exp\!\big(-t'(b+a_0/4)\beta|D|+t'(b+a_0/8+o_u(1))\beta|D|\big)
 \le e^{-c'nr},
\]
since $t'\beta|D|=\eta_1\beta\lambda^3 nr\asymp nr$. Meanwhile, Markov's
inequality applied to \eqref{eq:minus} at $t=\eps_0/r^2$ gives
\[
 \Prob_N^0\big\{X(D)\le (b+a_0/2)\beta|D|\big\}
 \le e^{-\beta t(a_0/2)|D|}\le e^{-c'nr}.
\]
By a union bound on the two events, we obtain the exponential lower tail
for the long-cycle occupation time in $D$:
\begin{equation}\label{eq:time}
 \Prob_N^0\big\{X(D)-X_{\mathrm{sh}}\le a_2\beta nr^3\big\}
 \le 2e^{-c'nr}
\end{equation}
for a uniform constant $a_2>0$.

\partproof{Case 2: Diverging inverse temperature ($\beta\to\infty$)}
When $\beta\to\infty$, we do not need to exclude short cycles, and we
obtain a sharper lower tail directly for the instantaneous particle count
$N_D(0)$ at phase $0$:
\begin{equation}\label{eq:cold}
 \Prob_N^0\big\{N_D(0)\le a_3 nr^3\big\}\le e^{-c'nr^3}
\end{equation}
for a uniform constant $a_3>0$.

To prove \eqref{eq:cold}, choose a smooth cutoff function $\eta_0$
satisfying $0\le\eta_0\le\1_D$, $\eta_0=1$ on the concentric half-sized
probes $D_{1/2}$ (of side $\lambda r/2$), and $|\nabla\eta_0|\le C/r$,
and set $\chi=\eta_0^2$. Then $0\le\chi\le\1_D$, $\chi\ge\1_{D_{1/2}}$,
and $|\nabla\chi|^2=4\eta_0^2|\nabla\eta_0|^2\le C\chi/r^2$.
Applying \eqref{eq:minus} on the smaller probes $D_{1/2}$ at
$t=\eps_0/r^2$ gives $Y_N(t\chi)\le Y_N(t\1_{D_{1/2}})\le Z_N e^{-\beta t a_0|D_{1/2}|}$.
By the Gibbs variational principle for $H_N+t\sum_{\alpha=1}^N\chi(x_\alpha)$,
every $N$-particle state $\sigma$ therefore satisfies
\[
 E(\sigma)+t\int_{\Lambda_S}\chi n_\sigma
 =\F(\sigma)-F_N+t\int_{\Lambda_S}\chi n_\sigma
 \ge -\beta^{-1}\log\frac{Y_N(t\chi)}{Z_N}
 \ge t a_0|D_{1/2}|=:a_4 nr.
\]
Now fix $z\in[0,1]$ and apply the tilting inequality \eqref{eq:tilt} in
sector $j=N$ with $f_2=-z\chi\le 0$, writing
$Z'(z)=\E_N^0[\exp(-z\sum_{\alpha=1}^N\chi(x_\alpha))]$ and $\sigma_z$
for the corresponding tilted state. By Jensen's inequality in $\E_N^0$
(and translation invariance $n_N\equiv N/V\to 1$),
$-\log Z'(z)\le z\E_N^0[\sum_\alpha\chi(x_\alpha)]\le Cznr^3$. Since
$f_2\le 0$ and $|\nabla f_2|^2\le Cz^2\chi/r^2$, \eqref{eq:tilt} gives
\[
 E(\sigma_z)\le \frac{Cznr^3}{\beta}+\frac{Cz^2}{r^2}\int_{\Lambda_S}\chi n_{\sigma_z}.
\]
Combining this with $E(\sigma_z)+t\int\chi n_{\sigma_z}\ge a_4 nr$ yields
\[
 a_4 nr\le\frac{Cznr^3}{\beta}+\left(t+\frac{Cz^2}{r^2}\right)
          \int_{\Lambda_S}\chi n_{\sigma_z}.
\]
At any fixed $r$, since $\beta\to\infty$ as $u\downarrow 0$, the first
term $Cznr^3/\beta$ is negligible compared to $a_4 nr$ for small $u$,
while $t+Cz^2/r^2\le C'/r^2$. Consequently,
\[
 -\frac{\dd}{\dd z}\log Z'(z)=\int_{\Lambda_S}\chi n_{\sigma_z}
 \ge c'nr^3\qquad\text{for all }z\in[0,1].
\]
Integrating $z$ from $0$ to $1$ gives
$\E_N^0[e^{-N_D(0)}]\le\E_N^0[e^{-\sum_\alpha\chi(x_\alpha)}]=Z'(1)\le e^{-c'nr^3}$.
Applying exponential Markov's inequality with $a_3=c'/2$ proves
\eqref{eq:cold}.

\section{Disjoint marked segments}\label{sec:marks}
From this point forward, all probabilities and expectations refer to the
unperturbed closed canonical path law $\Prob_N^0$ (in sector $N$ with zero
external field), augmented by independent auxiliary randomizations as
specified below. Throughout Sections~\ref{sec:marks}--\ref{sec:routes}, we
use the shorthand $p_r^n$ for any upper bound whose base $p_r$ tends to zero
in the successive limits \eqref{eq:orders} ($S\to\infty$, $u\downarrow 0$,
$r\to\infty$), allowing the base $p_r$ to change from line to line. Notice
that a bound of the form $p_r^n$ automatically absorbs exponential
combinatorial factors $C^n$ as well as any fixed positive fraction in the
exponent (since $C^n(p_r')^{c'n}=(C(p_r')^{c'})^n=:p_r^n$).

In this section we introduce a random marking of phase-$0$ vertices that
carves out disjoint path segments of duration $P_1\asymp 2t_0 r^2$, and
prove (Lemma~\ref{le:marks}) that on any balanced list of $n$ fine sites,
the probability that all $n$ sites fail local regularity, endpoint
separation, or segment-density tests is exponentially small, at most
$p_r^n$.

\subsection{An exponential bound for collections of segments}\label{sec:segs}
We begin with a general upper bound for sums over unordered collections
$\mathcal B$ of $k$ path segments starting at a common phase and having a
common duration $P_1$. We consider two settings simultaneously:
\begin{enumerate}
\item \emph{Whole periods ($P_1=k_1\beta$, $k_1\in\Z_{\ge 1}$):}
$\mathcal B$ ranges over unordered collections of $k$ segments in which
all $kk_1$ legs are distinct (though segments are allowed to touch at their
endpoints, where one segment's terminal vertex is another segment's
starting vertex).
\item \emph{Subperiods ($0<P_1<\beta$):} $\mathcal B$ ranges over
unordered collections of $k$ segments belonging to $k$ distinct particles
during a fixed subinterval of duration $P_1$ inside one period.
\end{enumerate}

Let $w_1(\omega)\ge 0$ be a measurable weight assigned to a single
segment $\omega$ of duration $P_1$. Suppose there exists a nonnegative
continuous kernel $U(x,y)$ on $\Lambda_S^2$, bounded by a constant
($0\le U(x,y)\le C$), whose row and column integrals satisfy
\[
 \int_{\Lambda_S}U(x,y)\dd y\le\theta\Psi(x),\qquad
 \int_{\Lambda_S}U(x,y)\dd x\le\theta\Psi(y),
\]
such that $U$ defines a positive semidefinite trace-class integral
operator on $L^2(\Lambda_S)$ with
\[
 \tr U=\int_{\Lambda_S}U(x,x)\dd x\le C\theta nr^3,
\]
and dominates the free-bridge integral of $w_1$:
\begin{equation}\label{eq:Umaj}
 2e^{\mu P_1}\int w_1(\omega)\,\dd W^{P_1}_{xy}(\omega)\le U(x,y),
\end{equation}
where $W^t_{xy}$ is the unnormalized free Brownian bridge measure on
$\Lambda_S$. (We will verify the trace-class identity directly for every
kernel $U$ used below.) Then, for all sufficiently small $\theta$
satisfying $\theta\le c'\min(1,\beta/r^2)$,
\begin{equation}\label{eq:segs}
 \E_N^0\sum_{|\mathcal B|=k}\prod_{\omega\in\mathcal B}w_1(\omega)
 \le 2^{-k}\exp(C\theta nr^3).
\end{equation}

\begin{proof}
We treat the whole-period and subperiod settings in turn, showing that
both reduce to the same combinatorial expansion into directed rings and
strings controlled by \eqref{eq:cut}.

\partproof{Case 1: Whole periods ($P_1=k_1\beta$)}
Discard all pair interactions incident to the $k$ selected segments.
Removing their $kk_1$ legs leaves $a=N-kk_1$ remaining legs, and applying
\eqref{eq:Umaj} extracts the prefactor $2^{-k}e^{-\mu k P_1}=2^{-k}e^{\beta\mu(a-N)}$
together with the partition-function ratio $Z_a/Z_N$.

Consider the directed graph whose edges are the $k$ selected segments
(from starting cut vertex to ending cut vertex). Since each cut vertex
has in-degree at most $1$ and out-degree at most $1$, the connected
components of $\mathcal B$ are of two types:
\begin{itemize}
\item \emph{Complete rings} of $j\ge 1$ segments closing into a full
permutation cycle of $jk_1$ legs: integrating out the $j$ shared cut
vertices yields $\tr(U^j)=\int U^j(x,x)\dd x$, divided by $j$ because
any of the $j$ segment starts may serve as the root (equivalently, an
unrooted permutation cycle of length $jk_1$ carries factor $1/(jk_1)$,
and there are $k_1$ equivalent phase-$0$ offsets dividing it into $j$
segments of $k_1$ legs, leaving $k_1/(jk_1)=1/j$). A collection of $r_j$
unordered rings of size $j$ carries the symmetry divisor $1/r_j!$.
\item \emph{Directed strings} of $j\ge 1$ consecutive segments:
integrating out the $j-1$ internal vertices produces the iterated kernel
$U^j(x,y)$, which is spliced into a cut vertex of the remaining
$a$-particle permutation. For $s_1$ ordered strings inserted at $s_1$
distinct cut vertices, the remaining $a$-particle bath contributes the
reduced $s_1$-particle kernel $\gamma_a^{(s_1)}(x_1,\dots,x_{s_1};y_1,\dots,y_{s_1})$
of trace $(a)_{s_1}=a!/(a-s_1)!$ (the choices of labels for the removed
legs cancel the permutation factorials from $N!$ down to $a!$, leaving
$(a)_{s_1}$ choices of insertion cuts). Dividing by $s_1!$ accounts for
unordered strings.
\end{itemize}

Holding $a$ fixed and dropping the constraint that the total number of
segments across all rings and strings equals $k$ (retaining $2^{-k}$
outside), the sum over rings and strings factors cleanly:
\begin{enumerate}
\item \emph{Ring sum:} For $j=1$, $\tr U\le C\theta nr^3$. For $j\ge 2$,
using $\|U\|_\infty\le C$, the row-integral bound $\int U(y,z)\dd z\le\theta\Psi(y)\le C\theta$,
and $\int\Psi\le Cnr^3$ gives
\[
 \tr(U^j)=\iint U(x,y)U^{j-1}(y,x)\dd x\dd y
 \le \|U\|_\infty\iint U^{j-1}(y,x)\dd x\dd y
 \le C\theta nr^3(C\theta)^{j-2}.
\]
Summing over all unordered ring multiplicities gives at most
$\exp\big(\sum_{j\ge 1}\tr(U^j)/j\big)\le\exp(C\theta nr^3)$ for small
$\theta$.
\item \emph{String sum:} Define the total string kernel
$K_{\mathrm{str}}(x,y)=\sum_{j=1}^\infty U^j(x,y)\ge 0$. By induction on
the row and column bounds (with $\|\Psi\|_\infty\le C$), $K_{\mathrm{str}}$
has row and column integrals bounded by $2\theta\Psi$ for small $\theta$.
Because the reduced $s_1$-particle kernel $\gamma_a^{(s_1)}$ is positive
semidefinite,
$|\gamma_a^{(s_1)}(X;Y)|\le\frac12(\gamma_a^{(s_1)}(X;X)+\gamma_a^{(s_1)}(Y;Y))$.
Integrating $\prod_{m=1}^{s_1}K_{\mathrm{str}}(x_m,y_m)$ over the
opposite variables $Y$ (or $X$) replaces each kernel by its row (or
column) bound $2\theta\Psi$. Summing over $s_1=0,\dots,a$ with factor
$1/s_1!$ reconstructs the elementary symmetric polynomials:
\[
 \sum_{s_1=0}^a\frac{1}{s_1!}\E_a^0\sum_{\substack{i_1,\dots,i_{s_1}\\ \text{distinct}}}
   \prod_{m=1}^{s_1}\big(2\theta\Psi(x_{i_m})\big)
 =\E_a^0\prod_{i=1}^a\big(1+2\theta\Psi(x_i)\big)
 \le \E_a^0\big[e^{2\theta S_\Psi}\big].
\]
\end{enumerate}
Multiplying by $e^{\beta\mu(a-N)}Z_a/Z_N$ and applying the time-cut
exponential bound \eqref{eq:cut} (with $t=2\theta\le c'\min(1,\beta/r^2)$)
bounds the string contribution by $\exp(C\theta nr^3)$, proving
\eqref{eq:segs} for whole periods.

\partproof{Case 2: Subperiods ($0<P_1<\beta$)}
By the subperiod removal formula \eqref{eq:arc} (at $t=P_1$ and $w=0$, so
$Q=1$), dividing by $k!$ for unordered collections of $k$ distinct
particles and using positivity of the integral kernel \eqref{eq:arc} to
replace each free-bridge weight by $2^{-1}e^{-\mu P_1}U(x,y)$ bounds the
left-hand side of \eqref{eq:segs} by $2^{-k}/k!$ times the trace in
\eqref{eq:arc} divided by $Z_N$ and integrated against $U^{\otimes k}$.
Here $e^{-\mu k P_1}$ cancels the prefactor $e^{\mu k P_1}$.

Because $U$ is positive semidefinite and trace class, write its spectral
decomposition $U(x,y)=\sum_\alpha\lambda_\alpha\overline{\phi_\alpha(x)}\phi_\alpha(y)$
with $\lambda_\alpha\ge 0$ and $\sum_\alpha\lambda_\alpha=\tr U<\infty$,
and first work with a finite-rank truncation $U_M$ of $U$. Applying
\eqref{eq:amgm} to each ordered $k$-tuple of eigenvector indices
$\vec\alpha=(\alpha_1,\dots,\alpha_k)$ with $D_{\vec\alpha}=\prod_{m=1}^k a(\phi_{\alpha_m})$
gives an upper bound of $2^{-k}$ times a convex combination of the
following two terms, with weights $1-P_1/\beta$ and $P_1/\beta$.
\begin{itemize}
\item The normal-ordered term in sector $N$ is
$\frac{1}{k!}\int U_M^{\otimes k}(X;Y)\gamma_N^{(k)}(X;Y)\dd X\dd Y$,
representing $k$ isolated single-segment strings in sector $N$.
\item The anti-normal-ordered term in sector $a=N-k$ is
\[
 \frac{e^{\beta\mu(a-N)}Z_a}{k!\,Z_N}
 \sum_{\alpha_1,\ldots,\alpha_k=1}^{M}
 \left(\prod_{m=1}^k\lambda_{\alpha_m}\right)
 \langle D_{\vec\alpha}D_{\vec\alpha}^*\rangle_a .
\]
The tuple may contain repeated indices. The creators stand to the
right of the annihilators, and the compression to the allowed hard-core
sector was already dropped in \eqref{eq:amgm}.
Commuting all creators to the left of all annihilators using the
canonical commutation relations $[a(\phi),a^*(\psi)]=\langle\phi,\psi\rangle$
produces Wick contractions. Visualizing each of the $k$ copies of $U_M$
as a directed edge from an incoming end (annihilator) to an outgoing end
(creator), each commutator contraction joins an outgoing end to an
incoming end by the identity kernel, composing the kernels. Every partial
matching appears exactly once, partitioning the $k$ edges into directed
cycles (rings) and directed paths (strings, including isolated edges).
Permuting the $k$ edge labels cancels $k!$, leaving precisely the factor
$1/j$ per ring of length $j$ and the unordered-component factorials from
Case~1.
\end{itemize}
At fixed $N$ and $k$, the field operators smeared with unit vectors have
bounded norms between the finitely many sectors $N-k,\dots,N$, so every
sum over $k$ eigenvalues converges absolutely bounded by
$C_{N,k}(\tr U)^k$. Sending the spectral truncation $M\to\infty$ restores
the full nonnegative kernel $U$, after which dropping the total-length
constraint and applying the exact rings-and-strings bound of Case~1
proves \eqref{eq:segs} for subperiods as well.
\end{proof}

\subsection{Marking, regularity, and neighborhoods of the cuts}\label{sec:cutnbhd}
We now define the random marking and cutting protocol that isolates
disjoint path segments around phase-$0$ vertices. Choose a small marking
density $0<\eta<1/10$ and then a small duration factor $t_0>0$ (both
independent of $r,u,S$, to be sent to zero only at the very end of
Section~\ref{sec:move}). The construction adapts naturally to our two
inverse-temperature regimes:
\begin{itemize}
\item \emph{Bounded inverse temperature ($\beta_\infty<\infty$):}
Let $P=2\lfloor t_0 r^2/\beta\rfloor+1$ be an odd integer, so that
$P_1:=P\beta\asymp 2t_0 r^2$. Mark every phase-$0$ vertex independently
with probability $\alpha=\eta/P$. Call a marked vertex \emph{eligible} if
the next marked vertex along its cycle in either direction is at least
$P+1$ legs away (including its own return, so an eligible mark necessarily
lies on a cycle of length at least $P+1$). Around each eligible mark, cut
a centered \emph{segment} of duration $P_1=P\beta$; its two halves—called
\emph{arms}—each have half-integer duration $(P/2)\beta$, so both
\emph{anchors} (the two endpoints of the segment) lie at phase $\beta/2$.
The \emph{elementary pieces} of the configuration are all half-periods of
duration $\beta/2$ (both inside the arms and in the exterior).

\item \emph{Diverging inverse temperature ($\beta\to\infty$):}
Set $P_1=2t_0 r^2<\beta/2$ (for small $u$ at fixed $r$) and mark every
phase-$0$ vertex deterministically, so $\alpha=1$ and every phase-$0$
vertex is eligible. Around each mark, cut the centered segment of
duration $P_1$ running from phase $-P_1/2$ to phase $+P_1/2$; the two
\emph{arms} run from phase $0$ to the two \emph{anchors} at phases
$-P_1/2$ and $+P_1/2$. The \emph{elementary pieces} under test are the two
arm-time intervals $[-P_1/2,0]$ and $[0,P_1/2]$ (since the complementary
interval $[P_1/2,\beta-P_1/2]$ cannot interact with the interiors of the
arms at equal phase).
\end{itemize}

In both constructions, an exterior endpoint meeting an anchor is
identified with that anchor as a single cut vertex, and every elementary
piece under test has duration bounded by a constant $C_r$ at fixed $r$.
Define the endpoint separation scale
\[
 s_0=u^{1/16}.
\]
An elementary piece is called \emph{regular} if on its continuous lift to
$\R^3$:
\begin{enumerate}
\item its oscillation on every subinterval of length at most $u^{1/4}$ is
at most $s_0/10=\frac{1}{10}u^{1/16}$; and
\item its oscillation on every subinterval of length at most $u^{7/4}$ is
at most $u^{4/5}$.
\end{enumerate}
Notice that free Brownian motion has typical displacements $u^{1/8}\ll u^{1/16}$
over time $u^{1/4}$ and $u^{7/8}\ll u^{4/5}$ over time $u^{7/4}$, so
irregularity is super-exponentially rare as $u\downarrow 0$.

\begin{lemma}\label{le:marks}
Let $\{z_i\}_{i=1}^n$ be a balanced list of fine sites. Test each fine
site on the ball $B(z_i,200r)$ by requiring all four of the following
conditions:
\begin{enumerate}
\item at most $r^{10}$ elementary pieces visit $B(z_i,200r)$;
\item every elementary piece visiting $B(z_i,200r)$ is regular;
\item at each of the cut phases (phase $0$ and phase $\beta/2$ when
$\beta_\infty<\infty$; phases $-P_1/2,0,+P_1/2$ when $\beta\to\infty$), no
two distinct vertices inside $B(z_i,200r)$ lie within distance $s_0$ of
each other;
\item the concentric half-sized cube of side $r/2$ at $z_i$ contains at
least $a_{\mathrm m}\alpha r^3$ eligible marks whose full segments have
lifted diameter at most $r/8$ (for a uniform constant $a_{\mathrm m}>0$).
\end{enumerate}
For sufficiently small fixed $t_0>0$, the probability that \emph{every}
site of the balanced list fails one or more of these four requirements is
at most $p_r^n$ (in the limits \eqref{eq:orders}).
\end{lemma}

\begin{proof}
We divide the proof into five parts: building the positive-semidefinite
majorant $U$ for \eqref{eq:segs}, proving requirements 1 and 2 (visitor
cap and regularity), proving requirement 3 (endpoint separation), proving
requirement 4 (dense short-diameter eligible marks), and finally reducing
mixed failures across sites to a single test on a balanced sublist.

\partproof{Part A: Free-path tails and the common majorant $U$}
Consider a free Brownian trajectory of duration $d$ with $c_1\le d\le Cr^2$
(for fixed $c_1,C>0$). Define its successive exit count $J_1$ at radius
$r$ (as in Proposition~\ref{pr:normal}, Step~4). Since each radius-$r$
ball intersects a bounded number of balls $B(z_i,200r)$, the number $J_2$
of tested balls visited by the path satisfies $J_2\le C(1+J_1)$.
For the first exit time $\sigma_r$ from a ball of radius $r$, standard
Brownian scaling gives $\Prob(\sigma_r\le v)\le Ce^{-c'r^2/v}$, so
splitting $\E[e^{-z'\sigma_r}]$ at $v=r/\sqrt{z'}$ yields
$\E[e^{-z'\sigma_r}]\le Ce^{-c'r\sqrt{z'}}$. By Markov's inequality on
the sum of $k$ i.i.d.\ copies of $\sigma_r$ and optimizing $z'\asymp(kr/d)^2$,
we obtain the free exit tail
\[
 \Prob(J_1\ge k)\le C\exp(-c'k^2 r^2/d)\qquad(k\ge 1).
\]
Likewise, the lifted diameter has tail $\Prob(\mathrm{diam}\ge a)\le Ce^{-c'a^2/d}$.
For irregularity, covering $[0,d]$ by overlapping meshes of intervals of
length $2u^{1/4}$ and $2u^{7/4}$ and applying the Gaussian maximum tail
shows that an elementary piece fails regularity with free probability at
most $C_r\exp(-c'u^{-1/10})$ (since $s_0^2/u^{1/4}=u^{-1/8}$ and
$(u^{4/5})^2/u^{7/4}=u^{-3/20}$). To convert any such free-path tail into
an unnormalized bridge-kernel bound from $x$ to $y$, split the bridge at
its midpoint $d/2$ (with a small overlap around the midpoint for
oscillation tests): on each half, leaving the complementary half free
multiplies the free-path probability by at most $Cd^{-3/2}$.

To apply \eqref{eq:segs} (especially in the subperiod setting, which
requires $U$ to be positive semidefinite and trace class), we use the
following common majorant: for $w_1=e^{z J_2}-1$ ($0<z\le 1$) on a
segment of duration $d\in[c_1,Cr^2]$, we claim that \eqref{eq:Umaj} holds
with
\begin{equation}\label{eq:major}
 U(x,y)=Cz\sqrt{\Psi(x)}\,g_{C'd}(x-y)\sqrt{\Psi(y)}
\end{equation}
for a sufficiently large constant $C'$. The factor $e^{\mu d}$ in
\eqref{eq:Umaj} is bounded since $\mu d\le CBu r^2=o_u(1)$. Also,
$e^{zJ_2}-1\le zJ_2 e^{J_2}$, and a visit to the union $E=\bigcup_i B(z_i,200r)$
forces the path diameter to be at least $\max(\dist(x,E),\dist(y,E),\dist(x,y))$.
Summing the exit tail gives a uniform bound on the unnormalized kernel
weighted by $e^{4J_2}$ divided by $d^{-3/2}$; applying H\"older's
inequality (taking fixed fractional powers of the exit-moment kernel bound
and the three Gaussian diameter tails for $\dist(x,E)$, $\dist(y,E)$, and
$\dist(x,y)$) produces the broadened heat kernel $g_{C'd}(x-y)$ (using
just the nearest periodic image for the lower bound on $g_{C'd}$) times
Gaussian decay in $\dist(x,E)/\sqrt{d}$ and $\dist(y,E)/\sqrt{d}$. Since
$d\le Cr^2$, these Gaussian distance-to-union tails are bounded by
constants times $\sqrt{\Psi(x)}$ and $\sqrt{\Psi(y)}$, yielding
\eqref{eq:major}.

Let us verify the operator properties of \eqref{eq:major}: let $T$ be the
integral operator with kernel $T(x,y)=\sqrt{\Psi(x)}\,g_{C'd/2}(x-y)$.
By the heat semigroup identity $\int g_{C'd/2}(x-w)g_{C'd/2}(w-y)\dd w=g_{C'd}(x-y)$,
we have $U=Cz\,TT^*$, so $U$ is manifestly positive semidefinite,
Hilbert--Schmidt factored, and trace class with
\[
 \tr U=Cz\|T\|_{\mathrm{HS}}^2
      =Cz\,g_{C'd}(0)\int_{\Lambda_S}\Psi(x)\dd x
      =\int_{\Lambda_S}U(x,x)\dd x\le C''znr^3.
\]
For the row and column bounds, the triangle inequality gives
$\Psi(y)\le e^{\dist(x,y)/r}\Psi(x)$, whence
$\int U(x,y)\dd y\le Cz\Psi(x)\int e^{|w|/(2r)}g_{C'd}(w)\dd w\le C'z\Psi(x)$
since $d\le Cr^2$. Thus \eqref{eq:major} gives the required kernel bounds
with $\theta=C'z$. We apply \eqref{eq:segs} only when this parameter
satisfies its smallness condition.

We will also use two variants of \eqref{eq:major} with the exact same
factorization $T T^*$ and a smaller prefactor $\theta$:
\begin{itemize}
\item \emph{Irregular visits:} Call a segment irregular if either of its
elementary pieces is irregular. Restricting $w_1=(e^{zJ_2}-1)\1_{\{\text{irregular}\}}$
with $z=|\log u|$ gives $\theta=o_u(1)$ smaller than every power of $u$,
because the exit moment grows at most as $\exp(C_r(1+|\log u|)^2)$ while
irregularity costs $C_r\exp(-c'u^{-1/10})$.
\item \emph{Large-diameter segments:} Write $D_{\rm seg}=\operatorname{diam}(\omega)$
on the continuous lift. For $w_0>0$ consider the two weights
\[
 (e^{J_2}-1)\1_{\{D_{\rm seg}>w_0r\}},
 \qquad
 \1_{\{X_{d/2}\text{ in a tested cube}\}}\1_{\{D_{\rm seg}>w_0r\}} .
\]
A visit is necessary in both cases, so each weight is at most
$e^{J_2}\1_{\{J_2\ge1\}}\1_{\{D_{\rm seg}>w_0r\}}$.
Apply H\"older's inequality to the unnormalized bridge measure with
exponents $4,4,6,6,6$ for the exit moment, the diameter event, and the
three distance tails used in \eqref{eq:major}, respectively.
The diameter event supplies the factor $\exp(-c'w_0^2r^2/d)$.
The other factors give the same kernel after increasing $C'$, so we
may take $\theta=C\exp(-c'w_0^2r^2/d)$ uniformly for $c_1\le d\le Cr^2$.
\end{itemize}

\partproof{Part B: Visitor cap, regularity, and large-diameter legs}
For a family of pairwise disjoint segments at a common cut, every
subcollection in the product expansion is admissible in \eqref{eq:segs}.
Thus summing over $k\ge0$ gives
\[
 \E_N^0\prod_{\omega}\big(1+w_1(\omega)\big)
 \le\sum_{k=0}^\infty\E_N^0\sum_{|\mathcal B|=k}\prod_{\omega\in\mathcal B}w_1(\omega)
 \le\sum_{k=0}^\infty 2^{-k}\exp(C\theta nr^3)
 =2\exp(C\theta nr^3).
\]
For bounded $\beta$, apply this to whole legs of duration $\beta$ (which
encompass the two half-period elementary pieces); for diverging $\beta$,
apply it to the centered segments of duration $P_1=2t_0 r^2$.
\begin{itemize}
\item \emph{Requirement 1 (visitor cap):} Set $w_1=e^{zJ_2}-1$ with
$z=c'/r^2$, so $\theta=C/r^2$ (satisfying $\theta\le c'\min(1,\beta/r^2)$)
and $\E_N^0[\exp(z\sum J_2)]\le 2\exp(Cnr)$. Each segment consists of
two elementary pieces. Both may visit the same ball, so the number of
piece--ball incidences is at most $2\sum J_2$. If every tested site has
more than $r^{10}$ visiting pieces, then $\sum J_2\ge nr^{10}/2$.
Markov's inequality bounds the probability by
$2\exp(Cnr-c'nr^8/2)=p_r^n$.
\item \emph{Requirement 2 (regularity):} Apply the irregular-visit variant
with $z=|\log u|$ and $\theta=o_u(1)$: then
$\E_N^0[u^{-\sum J_2^{\mathrm{irreg}}}]\le 2\exp(o_u(1)nr^3)$. If every
site has at least one irregular visitor, $\sum J_2^{\mathrm{irreg}}\ge n$,
giving probability at most $2 u^n\exp(o_u(1)nr^3)=p_r^n$.
\item \emph{Auxiliary bound for bounded $\beta$ (large-diameter legs):}
Apply the large-diameter variant with the weight
$(e^{J_2}-1)\1_{\{D_{\rm seg}>r/16\}}$ on whole legs of duration $\beta$.
This gives $\theta=Ce^{-c'r^2}$ and bounds the exponential moment of
$\sum_\omega J_2(\omega)\1_{\{D_{\rm seg}(\omega)>r/16\}}$.
By Markov's inequality, the probability that visits to the $n$ sites by legs
of diameter $>r/16$ exceed any fixed positive multiple of $nr^3$ is at
most $2\exp(Ce^{-c'r^2}nr^3-c''nr^3)=p_r^n$.
\end{itemize}

\partproof{Part C: Endpoint separation at each cut phase (requirement 3)}
Fix one cut phase. Tile $\Lambda_S$ by nearly unit \emph{parent} cubes
and subdivide each parent into $m_2^3$ equal \emph{child} cubes of side
$\asymp m_2^{-1}$, where $m_2=\lceil u^{-1/32}\rceil$ (so the child side
$u^{1/32}$ is much larger than $s_0=u^{1/16}$). Put
\[
 z=\frac{1}{100}\log(1/u),\qquad p=e^{-3z/2}=u^{3/200}.
\]
Notice the three key asymptotic relations as $u\downarrow 0$:
\begin{align*}
 e^z p&=e^{-z/2}=u^{1/200}=o_u(1),\qquad
 e^{2z}p=e^{z/2}=u^{-1/200}\to\infty, \\
 p m_2^3&\asymp u^{3/200-3/32}=u^{-63/800}\to\infty.
\end{align*}
In each parent cube meeting $\bigcup_{i=1}^n B(z_i,202r)$, independently
choose a uniformly random subset of $\lfloor pm_2^3\rfloor$ child cubes,
and let $U_0$ be the union of all selected children.

Consider segments centered at the fixed cut phase, of duration $\beta$
when $\beta_\infty<\infty$ and fixed duration $2d_*$ when $\beta\to\infty$.
Let $N_{U_0}$ count particles lying in $U_0$ at the midpoint phase. For
the weight $w_1=(e^z-1)\1_{U_0}(X_{\mathrm{mid}})$, integrating the
product of the two half-segment heat kernels over the selected children
within each parent cube bounds each heat kernel on a parent by a constant
times a broadened Gaussian at the parent's center; because the selected
volume fraction in every parent is at most $p$ and every selected parent
lies near the tested balls, the resulting kernel is bounded by
\eqref{eq:major} with $z$ replaced by $Ce^z p=o_u(1)$. Applying
\eqref{eq:segs} (summed over $k$) conditional on $U_0$ therefore gives
\[
 \E_N^0\big[e^{zN_{U_0}}\big]\le 2\exp\big(o_u(1)nr^3\big)
 \qquad\text{(in fact }2\exp(o_u(1)n)\text{ at fixed }r\text{)}.
\]

Now suppose that every tested ball $B(z_i,200r)$ contains a pair of
distinct cut-phase vertices within distance $s_0$. Pick one such close
pair per ball. Consider the eight grid shifts obtained by shifting the
child lattice by $0$ or half a child side along each of the three
coordinate axes. Since $s_0\ll m_2^{-1}$, every close pair falls inside a
single child cube under at least one of the eight shifts; hence one shift
puts at least $n/8$ pairs into common child cubes. Because each ball
$B(z_i,200r)$ has only a bounded number of other tested centers within
$405r$, we may greedily retain exactly $j=\lceil c'n\rceil$ of these
pairs in \emph{distinct} parent cubes for a small fixed $c'>0$. Their
random child selections are independent. Because $pm_2^3\to\infty$, the probability that
random set $U_0$ covers all $j$ of these child cubes is at least $(p/2)^j$.
Whenever it does, those $j$ pairs contribute at least $2j$ particles to
$N_{U_0}$, yielding a factor $e^{2zj}$. Averaging over the auxiliary
choices of $U_0$ and summing over the eight shifts therefore gives
\[
 \Prob_N^0(\text{all }n\text{ balls fail sep.})\cdot\left(\frac{e^{2z}p}{2}\right)^j
 \le 8\max_{\text{shifts}}\E\big[e^{zN_{U_0}}\big]\le 16\exp\big(o_u(1)n\big).
\]
Since $e^{2z}p=u^{-1/200}\to\infty$ and $j\ge c'n$, this bounds the
simultaneous failure probability by $p_r^n$.

\partproof{Part D: Dense short-diameter eligible marks (requirement 4)}
Let $D_{1/2}$ and $D_{1/4}$ denote the unions of the concentric
half-sized and quarter-sized subcubes of the $n$ fine sites.
\begin{itemize}
\item \emph{When $\beta_\infty<\infty$:} Apply the long-cycle lower tail
\eqref{eq:time} on $D_{1/4}$. Except with probability at most
$2e^{-c'nr}=p_r^n$, cycles of duration $>2l$ spend phase-time at least
$a_2\beta nr^3$ in $D_{1/4}$. Any leg visiting $D_{1/4}$ whose diameter
is at most $r/16$ necessarily has its phase-$0$ starting vertex inside
$D_{1/2}$. By the large-diameter leg bound in Part~B, visits by legs of
diameter $>r/16$ contribute at most $\frac12 a_2\beta nr^3$ except at cost
$p_r^n$. Thus, except at cost $p_r^n$, there are at least $c'nr^3$
phase-$0$ vertices lying in $D_{1/2}$ on cycles of length $>2l/\beta$.
For small $u$ at fixed $r$, these cycles have more than $10P$ legs.
Partition each such long cycle into consecutive blocks of between $P$ and
$2P$ vertices, and color the blocks using a bounded number of colors so
that enlarging each block by $P$ vertices on both sides yields pairwise
disjoint enlargements within each color. Before revealing the independent
marks, pick a color containing at least a fixed fraction of the indicated
phase-$0$ vertices in $D_{1/2}$. Within this color, the event that a block
receives exactly one mark among its indicated vertices and zero marks
elsewhere in its $P$-enlargement guarantees that this mark is eligible;
these events are mutually independent across blocks of the chosen color
and each has probability at least
$c'\alpha(1-\alpha)^{4P}\cdot(\#\text{indicated in block})
\ge c''\alpha\cdot(\#\text{indicated in block})$ (since $\alpha P=\eta<1/10$).
By the independent Bernoulli lower tail, the total number of eligible
marks in $D_{1/2}$ is at least $a_5\alpha nr^3$ except with probability
at most $\exp(-c'\alpha nr^3)$.
\item \emph{When $\beta\to\infty$:} Every phase-$0$ vertex is eligible
($\alpha=1$), so \eqref{eq:cold} applied to $D_{1/2}$ directly gives at
least $a_3 nr^3$ eligible marks in $D_{1/2}$ except at cost
$e^{-c'nr^3}=p_r^n$.
\end{itemize}

Decrease $a_5$ if necessary so that $a_5\le a_3$ in the second case.
Because segments centered on eligible marks are pairwise disjoint, we can
discard those of lifted diameter greater than $r/8$ using \eqref{eq:segs}
directly: set $w_1=\alpha\1_{\{\text{midpoint}\in D_{1/2},\,\mathrm{diam}>r/8\}}$,
retaining only the factor $\alpha$ for the independent mark at the
segment's midpoint and dropping the remaining eligibility constraints for
an upper bound. Since $P_1\asymp 2t_0 r^2$, the large-diameter variant of
\eqref{eq:major} gives $\theta=C\alpha e^{-c'/t_0}$. Choosing $t_0>0$
small enough ensures that $\theta$ satisfies the hypothesis of
\eqref{eq:segs} and $C\theta\le c''a_5\alpha\ll a_5\alpha$. Applying
\eqref{eq:segs} at $k=\lceil a_5\alpha nr^3/2\rceil$ (and dividing by
$1$ for the probability of having at least $k$ such segments) bounds the
probability of having at least $k$ large-diameter eligible segments by
\[
 2^{-k}\exp(C\theta nr^3)\le\exp(-c'\alpha nr^3).
\]
Notice that in both regimes $\alpha r^3\ge c_{\eta,t_0}r\to\infty$ (since
$P\asymp t_0 r^2/\beta$ for bounded $\beta$, and $\alpha=1$ for
$\beta\to\infty$), so $\exp(-c'\alpha nr^3)=p_r^n$. Subtracting these
large-diameter segments leaves at least $\frac12 a_5\alpha nr^3$ eligible
marks in $D_{1/2}$ of segment diameter $\le r/8$, proving requirement~4
with $a_{\mathrm m}<a_5/2$ (by pigeonhole, if all $n$ sites failed
requirement~4, their total would be less than $a_{\mathrm m}\alpha nr^3$).

\partproof{Part E: Reduction from mixed failures to a single failure}
Finally, suppose every site in the balanced list fails at least one of the
four requirements. Treat each cut phase in requirement~3 separately,
giving at most six failure types. Some type occurs on at least $n/6$
of the $n=hm_1$ sites. At least $h/12$ coarse cubes then contain at least
$m_1/12$ such failures, since otherwise their total would be less than
$(h/12)m_1+h(m_1/12)=n/6$. Retaining exactly $\lceil m_1/12\rceil$
failing sites in each of $\lceil h/12\rceil$ such cubes produces a
balanced sublist of size $n'\ge n/144$ with the same failure everywhere.
The factor $6\cdot 2^n$ for the choice of type and sublist is absorbed
into $p_r^{n'}$ by changing the base in $p_r^n$. This
completes the proof of Lemma~\ref{le:marks}.
\end{proof}

\section{A positive expansion at the open ends}\label{sec:open}
We now reach the conceptual heart of the proof of \eqref{eq:lower}:
we bound $\gamma_N(x,y)$ from below by comparing two finite measures
on a \emph{common} configuration space with one particle deleted.
A nearest-neighbor path joining sites at distance comparable to $S$
has at least $c'S/r$ steps. Even a small fixed loss per step would
drive the mass to zero. We isolate surviving marked arms by a
deterministic freezing protocol and expand their mutual interaction
weight into a sum of \emph{strictly positive} terms indexed by subsets
$D'$ of the arms. Lemma~\ref{le:positive} bounds the probability that
$D'$ contains any prescribed collection of arms.

\subsection{Assignments, conditioning, and iterative freezing}\label{sec:assign}
In the Feynman--Kac representation \eqref{eq:fk}, assign independent
labels $1,\dots,N$ to the vertices at each cut phase (two cuts, at phases
$0$ and $\beta/2$, when $\beta_\infty<\infty$; three cuts, at phases
$-P_1/2,0,+P_1/2$, when $\beta\to\infty$) and sum over independent
permutations joining successive cut phases with a normalization factor
$1/N!$ per cut. By composition and relabelling, this reproduces the exact
closed canonical law.

To represent the off-diagonal one-particle kernel $\gamma_N(x,y)$ on the
same footing, sum over a distinguished phase-$0$ label
$\ell_*\in\{1,\dots,N\}$, split its incoming arm endpoint at $x$ from its
outgoing arm endpoint at $y$ (leaving $x$ and $y$ unintegrated), require
$\ell_*$ to be marked, and multiply by $1/\alpha$ (recall $\alpha=\eta/P$
for $\beta_\infty<\infty$ and $\alpha=1$ for $\beta\to\infty$). Summing
over all marks and over $\ell_*$ reproduces the partial trace $\gamma_N(x,y)$
of trace $N$. For testing eligibility of marks, the split ends $(x,y)$
still count as the single vertex $\ell_*$ in the underlying permutation.
Symmetry of the real kernel allows us to take $x$ as the incoming
endpoint. For a lower bound we drop all terms in which $\ell_*$ is
ineligible.

Now expose (condition on) the following structural data:
\begin{itemize}
\item all path trajectories exterior to the eligible segments;
\item all anchor positions of the eligible segments;
\item the ordered interior leg labels of each incoming arm and each
outgoing arm, read outward from its anchor; and
\item the set of eligible mark names at phase $0$,
\end{itemize}
while leaving the \emph{two bijections}—matching incoming arms to eligible
mark names, and outgoing arms to eligible mark names—unspecified.
Crucially, every pair of bijections is combinatorially valid and carries
the exact same permutation factorials and marking probabilities:
\begin{itemize}
\item In the whole-period construction ($\beta_\infty<\infty$), each
exterior path component between consecutive eligible marks has a fixed
number of legs, and reattaching incoming arms of length $(P/2)\beta$ and
outgoing arms of length $(P/2)\beta$ via any pair of bijections leaves
all distances between consecutive marks along cycles unchanged; in
particular, every eligible mark still has gaps of at least $P+1$ legs on
both sides (including when a cycle returns to the same mark), and the
gap tests of all other marks remain unaltered.
\item In the subperiod construction ($\beta\to\infty$), every phase-$0$
vertex is eligible and reattaching arms on $[-P_1/2,0]$ and $[0,P_1/2]$
at phase $0$ is simply permutation composition at the intermediate cut.
\end{itemize}

\partproof{The iterative freezing protocol}
To eliminate irregular, crowded, or poorly separated arms without creating
any hidden coupling between the incoming and outgoing bijections, we
\emph{freeze} bad marks iteratively. Freezing a mark means permanently
recording its incoming and outgoing arm assignments, its phase-$0$
position(s), and its full arm trajectories. We apply the exact same three
rules simultaneously in both the closed expression and the split
expression; at the split distinguished mark $\ell_*$, we apply every
endpoint test separately to $x$ and to $y$, without testing the distance
between $x$ and $y$. Afterward, we discard all terms in which $\ell_*$ is
frozen.
\begin{enumerate}
\item \emph{Individual arm quality:} Freeze a mark if either of its two
arms has an irregular elementary piece, ends at distance greater than $6r$
from its anchor, or leaves the ball of radius $10r$ around its anchor on
its continuous lift.
\item \emph{Initial eligible crowding and separation:} On the original
lists of eligible marks and anchors, freeze a mark if either of its
anchors has more than $r^{10}$ anchors of the same phase within distance
$50r$, or has a distinct anchor of the same phase within distance $s_0$.
Also freeze both marks in any pair of distinct eligible mark positions
within distance $s_0$ of each other. Apply Rules~1 and~2 simultaneously in
the initial round.
\item \emph{Iterative conflicts with frozen pieces:} Include all relevant
exterior pieces among the initial frozen pieces (in the subperiod
construction, only exterior pieces on $[-P_1/2,0]$ and $[0,P_1/2]$ can
interact with arm interiors and need be tested for visitors; for the
anchor cap in Rule~2 we may count both phases $\pm P_1/2$ together with
threshold $2r^{10}$, while keeping the $s_0$-separation test within each
phase). At each subsequent round, freeze any remaining mark if:
\begin{itemize}
\item for either of its anchors, more than $r^{10}$ frozen pieces visit
the $12r$-ball about that anchor, or any frozen visitor is irregular; or
\item either of its anchors or its mark endpoint(s) lies within distance
$s_0$ of a distinct frozen vertex of the same phase (where a shared
exterior endpoint meeting an anchor counts as a single vertex).
\end{itemize}
Add the data of all newly frozen marks to the frozen set at the end of
the round, and repeat until no further marks are frozen.
\end{enumerate}

Figure~\ref{fig:open} illustrates the resulting decomposition into
exterior paths, frozen segments, surviving free arms, and the split
distinguished mark.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[font=\footnotesize,>=stealth,line cap=round]
  \draw[black!45,dashed,line width=.5pt] (-5.3,1.8) -- (5.3,1.8)
    node[right,text=black!70] {anchor cut ($\beta/2$ or $\pm P_1/2$)};
  \draw[black!45,dashed,line width=.5pt] (-5.3,-1.2) -- (5.3,-1.2)
    node[right,text=black!70] {mark cut (phase $0$)};

  \draw[black!55,line width=.9pt] (-4.5,2.7) .. controls (-4.2,2.3) .. (-4.0,1.8);
  \draw[black!55,line width=.9pt] (-4.0,1.8) .. controls (-3.5,0.6) and (-4.2,-0.3) .. (-3.6,-1.2);
  \draw[black!55,line width=.9pt] (-3.6,-1.2) .. controls (-3.1,-0.2) and (-2.8,0.8) .. (-2.5,1.8);
  \draw[black!55,line width=.9pt] (-2.5,1.8) .. controls (-2.3,2.3) .. (-2.0,2.7);
  \fill[black!60] (-4.0,1.8) circle[radius=2pt] (-2.5,1.8) circle[radius=2pt];
  \fill[black!60] (-3.6,-1.2) circle[radius=2.3pt] node[below=3pt,text=black!70] {frozen mark};
  \node[above=1pt,text=black!65,font=\scriptsize] at (-3.25,2.65) {exterior / frozen};

  \draw[black!55,line width=.9pt] (-0.9,2.7) -- (-0.8,1.8);
  \draw[black!55,line width=.9pt] (0.5,1.8) -- (0.6,2.7);
  \draw[motion,line width=1pt] (-0.8,1.8) .. controls (-0.9,0.5) and (-0.4,-0.3) .. (-0.15,-1.2);
  \draw[motion,line width=1pt] (-0.15,-1.2) .. controls (0.2,-0.2) and (0.4,0.6) .. (0.5,1.8);
  \fill[motion] (-0.8,1.8) circle[radius=2.1pt] node[above left=1pt] {$a_i^{\rm in}$};
  \fill[motion] (0.5,1.8) circle[radius=2.1pt] node[above right=1pt] {$a_i^{\rm out}$};
  \draw[draw=motion,fill=white,line width=.9pt] (-0.15,-1.2) circle[radius=2.6pt]
    node[below=3pt,text=motion] {free mark $U_i$};

  \draw[black!55,line width=.9pt] (1.9,2.7) -- (2.0,1.8);
  \draw[black!55,line width=.9pt] (4.7,1.8) -- (4.8,2.7);
  \draw[motion,line width=1.1pt] (2.0,1.8) .. controls (1.9,0.6) and (2.2,-0.2) .. (2.4,-1.2);
  \draw[motion,line width=1.1pt] (4.3,-1.2) .. controls (4.5,-0.2) and (4.7,0.6) .. (4.7,1.8);
  \fill[motion] (2.0,1.8) circle[radius=2.1pt] node[above left=1pt] {$a_*^{\rm in}$};
  \fill[motion] (4.7,1.8) circle[radius=2.1pt] node[above right=1pt] {$a_*^{\rm out}$};
  \fill[motion] (2.4,-1.2) circle[radius=2.6pt] node[below=4pt,xshift=-4pt,text=motion] {$x$ (incoming)};
  \fill[motion] (4.3,-1.2) circle[radius=2.6pt] node[below=4pt,xshift=4pt,text=motion] {$y$ (outgoing)};
  \draw[motion!70,densely dotted,line width=.8pt] (2.58,-1.2) -- (4.12,-1.2)
    node[midway,above=2pt,font=\scriptsize,text=motion] {split $\ell_*$};
\end{tikzpicture}
\caption{Decomposition at the cuts. Exterior trajectories and frozen marks
(gray) are conditioned on completely; surviving free arms (teal) carry
individual kernels $k_i$ between anchors and phase-$0$ marks, with the
distinguished free mark $\ell_*$ split into $x$ and $y$ in $\gamma_N(x,y)$.}
\label{fig:open}
\end{figure}

\partproof{Exact decoupling of the surviving bijections}
Record the complete round-by-round freezing history. We verify that,
conditional on this record, the remaining constraints on the \emph{surviving}
arms and marks are solely:
\begin{enumerate}
\item individual regularity, $10r$-confinement, and endpoint-to-anchor
distance $\le 6r$ for each surviving arm;
\item separation $>s_0$ of each surviving mark position from all frozen
(fixed) phase-$0$ vertices; and
\item pairwise separation $>s_0$ between distinct surviving mark
positions.
\end{enumerate}
Indeed, every conflict triggering freezing in the initial round involves
only vertices and paths recorded when those marks are frozen, and none of
the remaining allowed configurations can introduce a new conflict. In each
subsequent round, a mark frozen in round $t$ fails a test against paths
frozen prior to round $t$ (all recorded in the history); meanwhile, every
surviving arm satisfies the final tests against the entire final frozen
set, hence automatically passed all earlier rounds by monotonicity of the
frozen set. Induction on the rounds reconstructs the exact freezing
history from these conditions alone. In particular, \emph{no hidden
constraint couples the incoming bijection to the outgoing bijection among
the surviving arms}.

Moreover, if a fine site $z_i$ passes all four neighborhood tests of
Lemma~\ref{le:marks} on $B(z_i,200r)$, then every eligible mark in the
concentric half-sized cube of $z_i$ whose segment has lifted diameter at
most $r/8$ necessarily survives all three freezing rules: its anchors and
every $10r$-, $12r$-, or $50r$-ball around them lie well inside
$B(z_i,200r)$, where all visitors are regular, their count is at most
$r^{10}$, and all distinct vertices at each cut phase are separated by
more than $s_0$.

\subsection{Individual arm weights and the positive interaction expansion}\label{sec:weights}
For each surviving arm $i$ with anchor $a_i$, let $k_i(x)$ denote its
unnormalized transition kernel to a phase-$0$ mark position $x$: that is,
the integral over trajectories of arm $i$ from $a_i$ to $x$ weighted by
its individual regularity and $10r$-confinement indicators, its
self-interactions, and its interactions against all frozen pieces, set to
zero outside the allowed endpoint set (where $|x-a_i|\le 6r$ and $x$ is
separated by $>s_0$ from all fixed phase-$0$ vertices). We claim that on
its allowed endpoint set,
\begin{equation}\label{eq:arm}
 \big(1-\epsilon_1(t_0)-o_u(1)\big)g_{P_1/2}(x-a_i)
 \le k_i(x)\le g_{P_1/2}(x-a_i),
 \qquad \epsilon_1(t_0)\xrightarrow[t_0\downarrow 0]{} 0,
\end{equation}
where we may use the direct Euclidean heat kernel on the left.

Let us verify each contribution to the lower bound in \eqref{eq:arm}:
\begin{itemize}
\item \emph{Confinement and regularity:} Since $|x-a_i|\le 6r$, the linear
interpolation between $a_i$ and $x$ stays within distance $6r$ of $a_i$,
leaving a radial margin of $4r$ before the boundary of $B(a_i,10r)$.
Because the arm duration is $P_1/2\asymp t_0 r^2$, a centered Brownian
bridge of duration $P_1/2$ exits radius $4r$ with probability at most
$Ce^{-c'/t_0}=:\epsilon_1(t_0)\to 0$ as $t_0\downarrow 0$. Failure of
regularity on the bounded duration $P_1/2\le C_r$ has free bridge
probability $o_u(1)$ at fixed $r$ by the two modulus estimates.
\item \emph{Interaction with regular frozen pieces:} Fix one regular
frozen piece visiting $B(a_i,12r)$ (by Rule~3, at most $r^{10}$ such
pieces exist). Place a buffer of length $u^{1/4}$ at each of the
two pins of the full arm, namely $a_i$ and $x$. In a buffer, a frozen
piece overlapping the arm at equal phase on the same side of the cut
has its corresponding endpoint at distance $>s_0$ from the pin by
Rule~3 and the allowed endpoint condition. An exterior piece sharing
$a_i$ lies on the opposite side of that cut. Regularity bounds both
displacements by $s_0/10$, so the distance in the buffer is at least
$4s_0/5>R_u$.

At every time $v$ outside these two buffers, including any intermediate
cut of a multi-period arm, the free bridge of duration $T_a=P_1/2$
has heat time $v(1-v/T_a)\ge u^{1/4}/2$. Its spatial density is thus
at most $C_r u^{-3/8}$. No separation at the intermediate cuts is
assumed. Split the overlaps at the elementary-piece boundaries and
the two buffer boundaries, then use a mesh of spacing at most $u^{7/4}$
on each resulting interval, including its endpoints. By regularity on
intervals of length $u^{7/4}$, both the arm
and the frozen piece oscillate by at most $u^{4/5}$ between consecutive
mesh points, so any contact within $R_u\ll u^{4/5}$ forces their distance
at the nearest mesh point to be at most $R_u+2u^{4/5}\le Cu^{4/5}$.
Integrating the bounded density $C_r u^{-3/8}$ over a ball of radius
$Cu^{4/5}$ and summing over the $O_r(u^{-7/4})$ mesh points bounds the
contact probability by
\[
 C_r u^{-7/4}\cdot u^{-3/8}\cdot(u^{4/5})^3
 =C_r u^{-7/4-3/8+12/5}=C_r u^{11/40}=o_u(1).
\]
Summing over the at most $r^{10}$ frozen visitors still costs $o_u(1)$ at
fixed $r$.
\item \emph{Self-interaction within one arm:} In the subperiod case, the
arm has duration $P_1/2<\beta/2$, so no two points share a phase. In the
multi-period case, the arm has half-integer duration $(P/2)\beta$, so
distinct equal-phase points are separated by a positive integer multiple
of $\beta$ and cannot both lie near a pin at the same phase; hence the
heat time of their difference is bounded below uniformly in $u$, and the
exact same $u^{7/4}$-mesh argument bounds self-contact by $o_u(1)$.
\end{itemize}
Combining these bounds proves \eqref{eq:arm}.

\partproof{Mutual interaction defect and the positive expansion}
Now fix valid endpoints for all surviving arms and sample their
trajectories independently from their normalized individual laws
(proportional to the weights defining $k_i(x)$). For each unordered pair
$e=\{i,j\}$ of distinct surviving arms, define the mutual interaction
defect $d_e=d_{ij}=1-\mathcal W_{\mathrm{int}}(\text{arm }i,\text{arm }j)\in[0,1]$.
We claim that $\E[d_{ij}]\le e_u\to 0$ as $u\downarrow 0$ at fixed $r$,
uniformly over all allowed endpoint assignments:
\begin{itemize}
\item Whenever either arm is outside its $u^{1/4}$-buffer from its pins,
its conditional bridge density is at most $C_r u^{-3/8}$, so independence
and the $u^{7/4}$-mesh argument (divided by the individual normalization
factors $\ge 1/2$) bound the contact probability by $C_r u^{11/40}=o_u(1)$.
\item Whenever both arms are inside $u^{1/4}$-buffers on the same side of
a cut phase, their pins at that cut phase are distinct surviving vertices
separated by $>s_0$ (note that the two arms meeting at a common mark lie
on \emph{opposite} sides of phase $0$, both in the closed case and after
splitting), so regularity prevents contact.
\end{itemize}

Because every surviving arm is confined to the $10r$-ball about its
anchor, two surviving arms can interact ($d_{ij}$ can be nonzero) only if
their anchors lie at distance at most $21r$ from each other. For either
anchor phase, all surviving anchors lying within $21r$ of a given anchor
are within $42r<50r$ of one another; by Rule~2, the number of such anchors
is bounded by $2r^{10}$. Thus the interaction graph $G_{\mathrm{arm}}$ on
surviving oriented arms has maximum degree bounded by a finite constant
$\Delta_r<\infty$ and is completely determined by the anchor list
\emph{before} assigning surviving endpoints.

\begin{lemma}\label{le:positive}
Conditional on the surviving endpoint data, the averaged mutual
interaction weight $\E\prod_{e\in E(G_{\mathrm{arm}})}(1-d_e)$ admits a
strictly positive expansion indexed by subsets $D'$ of surviving arms:
\[
 \E\prod_{e\in E(G_{\mathrm{arm}})}(1-d_e)
 =\sum_{D'} \Prob_{\mathrm{Ber}(q)}(D')\,W_{D'},
 \qquad W_{D'}>0\quad\text{for all }D',
\]
where each weight $W_{D'}$ depends only on the individual arm laws of
arms in $D'$. Under the probability law on $D'$ proportional to
$\Prob_{\mathrm{Ber}(q)}(D')W_{D'}$, the probability that $D'$ contains
any prescribed set of $k$ distinct arms is at most $(3q)^k$, for a
parameter $q=o_u(1)$ at fixed $r$.
\end{lemma}

\begin{proof}
For any edge set $F'\subset E(G_{\mathrm{arm}})$, let $V(F')$ be the set
of arms incident to $F'$, and set $m(F')=\E[\prod_{e\in F'}d_e]\ge 0$.
Enlarging $e_u>0$ if necessary (keeping $e_u=o_u(1)$), choose the
independent vertex-inclusion probability
\[
 q=e_u^{1/(4+4\Delta_r)}=o_u(1),
\]
and let $D'$ include each surviving arm independently with probability $q$.
For every subset $D'$ of surviving arms, define
\[
 W_{D'}=\sum_{F':\,V(F')\subset D'}(-1)^{|F'|}q^{-|V(F')|}m(F').
\]
Because $\Prob_{\mathrm{Ber}(q)}(V(F')\subset D')=q^{|V(F')|}$, taking
expectation over $D'$ immediately cancels $q^{-|V(F')|}$ and yields the
exact expansion
\[
 \E_{D'}[W_{D'}]
 =\sum_{F'\subset E(G_{\mathrm{arm}})}(-1)^{|F'|}m(F')
 =\E\prod_{e\in E(G_{\mathrm{arm}})}(1-d_e).
\]
Moreover, $W_{D'}$ plainly depends only on the individual laws of the
arms in $D'$.

To prove that $W_{D'}>0$ and control its single-vertex ratios, we show by
induction on $|D'|$ that for every nonempty $D'$ and every $i\in D'$,
\begin{equation}\label{eq:Wratio}
 \left|\frac{W_{D'}}{W_{D'\setminus\{i\}}}-1\right|<\frac{1}{2}.
\end{equation}
The base case is $W_\varnothing=1$. For the inductive step, assume that
$W_S/W_{S\setminus\{v\}}\in[1/2,3/2]$ for all proper subsets $S\subsetneq D'$
and $v\in S$. Partition the sum defining $W_{D'}$ according to the
connected component $F_0$ of $F'$ containing vertex $i$ (taking
$F_0=\varnothing$ if $i\notin V(F')$, which sums exactly to
$W_{D'\setminus\{i\}}$). Whenever $F_0\ne\varnothing$, its vertex set
$V(F_0)$ has cardinality $j:=|V(F_0)|\ge 2$, and the remainder
$F_1=F'\setminus F_0$ has $V(F_1)\subset D'\setminus V(F_0)$ disjoint from
$V(F_0)$. Because distinct arms are independent, $m(F_0\cup F_1)=m(F_0)m(F_1)$,
so summing over $F_1$ factors out $W_{D'\setminus V(F_0)}$ exactly:
\[
 \frac{W_{D'}}{W_{D'\setminus\{i\}}}-1
 =\sum_{\substack{F_0\text{ conn., }i\in V(F_0)\\ V(F_0)\subset D',\,|V(F_0)|\ge 2}}
  (-1)^{|F_0|}q^{-|V(F_0)|}m(F_0)\frac{W_{D'\setminus V(F_0)}}{W_{D'\setminus\{i\}}}.
\]
We bound the three factors for a connected edge set $F_0$ on $j\ge 2$
vertices:
\begin{enumerate}
\item Deleting the $j-1$ vertices of $V(F_0)\setminus\{i\}$ sequentially
from $D'\setminus\{i\}$ and using the inductive hypothesis
$W_S/W_{S\setminus\{v\}}\ge 1/2$ at each step gives
$W_{D'\setminus V(F_0)}/W_{D'\setminus\{i\}}\le 2^{j-1}$.
\item Construct a maximal matching $M_0\subset F_0$ greedily: each edge in
$M_0$ blocks at most $2+2\Delta_r$ vertices (its two endpoints and their
neighbors in $G_{\mathrm{arm}}$), so $|M_0|\ge j/(2+2\Delta_r)$. Because
the edges of $M_0$ have pairwise disjoint endpoints (hence independent arm
trajectories) and $0\le d_e\le 1$,
\[
 m(F_0)\le m(M_0)=\prod_{e\in M_0}\E[d_e]\le e_u^{j/(2+2\Delta_r)}=q^{2j}.
\]
\item The number of connected edge sets $F_0\subset E(G_{\mathrm{arm}})$
containing $i$ on $j$ vertices is at most $C_r^j$ (enumerating a spanning
tree of $j$ vertices in degree $\le\Delta_r$ and choosing a subset of the
at most $j\Delta_r/2$ remaining edges).
\end{enumerate}
Combining these three bounds gives
\[
 \left|\frac{W_{D'}}{W_{D'\setminus\{i\}}}-1\right|
 \le \sum_{j=2}^\infty C_r^j\,q^{-j}\,q^{2j}\,2^{j-1}
 \le \sum_{j=2}^\infty (2C_r q)^j < \frac{1}{2}
\]
once $u$ is small enough that $2C_r q<1/3$, closing the induction for
\eqref{eq:Wratio} and proving $W_{D'}>0$ for all $D'$.

Finally, weight the $\mathrm{Bernoulli}(q)$ law on $D'$ by $W_{D'}$ and
normalize. Conditional on $D'\setminus\{i\}$, the odds of including arm
$i$ are
\[
 \frac{q}{1-q}\cdot\frac{W_{(D'\setminus\{i\})\cup\{i\}}}{W_{D'\setminus\{i\}}}
 \le \frac{3q}{2(1-q)}\le 3q,
\]
so the conditional probability of including arm $i$ given all other arms
is at most $3q$. Multiplying over any $k$ distinct arms proves the
$(3q)^k$ inclusion bound.
\end{proof}

\partproof{The Hellinger-type lower bound on $\gamma_N(x,y)$}
With Lemma~\ref{le:positive} in hand, expand the mutual interaction weight
in both the closed and split expressions as a sum over $D'$. Record $D'$
together with the incoming/outgoing assignments and phase-$0$ position of
every surviving mark that has at least one arm in $D'$; call the remaining
surviving marks \emph{free}. Recording these marks fixes $W_{D'}$ and
their individual arm factors completely (note that their trajectories are
\emph{not} added back into the freezing rules).

Retain only terms in which the distinguished label $\ell_*$ is free. Let
$\Xi$ denote the complete configuration of fixed data: the exterior paths,
anchors, freezing history, $D'$ and recorded marks, the distinguished
label $\ell_*$, and the phase-$0$ positions of all \emph{other} free
marks—while forgetting the bijections matching the free incoming and
outgoing arms to the free marks. Collect all fixed common prefactors
(including $W_{D'}$, exterior weights, recorded-mark weights, the sum
over $\ell_*$, and $1/\alpha$) into a positive measure $\dd\kappa(\Xi)$.

Given $\Xi$, let $A_\Xi(x)$ be the sum over all bijections of the free
incoming arms to the free marks of the product of their individual kernels
$k_i$, evaluated with the distinguished mark placed at $x$ (including the
separation indicator that $x$ stays at distance $>s_0$ from all other free
and fixed phase-$0$ vertices). Define $B_\Xi(y)$ identically for the free
outgoing arms with the distinguished mark placed at $y$. Because we have
discarded only nonnegative terms (frozen or $D'$-recorded distinguished
marks) and every summand $W_{D'}$ is positive, the reconstruction yields
\[
 \gamma_N(x,y)\ge\int A_\Xi(x)B_\Xi(y)\dd\kappa(\Xi),
 \qquad\text{where}\quad C_\Xi(x):=A_\Xi(x)B_\Xi(x).
\]
Notice that $C_\Xi(x)\dd x\,\dd\kappa(\Xi)$ is precisely the closed
canonical law summed over free distinguished marks with weight $1/\alpha$,
retaining the distinguished mark's position $x$ and the remainder $\Xi$.
Because $\gamma_N$ is symmetric ($\gamma_N(x,y)=\gamma_N(y,x)$),
symmetrizing and applying the arithmetic-geometric mean inequality gives
\begin{equation}\label{eq:hell}
\begin{aligned}
 \gamma_N(x,y)
 &=\frac{\gamma_N(x,y)+\gamma_N(y,x)}{2}
  \ge\int\frac{A_\Xi(x)B_\Xi(y)+A_\Xi(y)B_\Xi(x)}{2}\,\dd\kappa(\Xi) \\
 &\ge\int\sqrt{C_\Xi(x)C_\Xi(y)}\,\dd\kappa(\Xi).
\end{aligned}
\end{equation}
Equation~\eqref{eq:hell} is the bridge from off-diagonal long-range order
to a comparison of two closed-system deletion laws.

\subsection{The conditional law of free mark positions and good sites}\label{sec:conditional}
We now expose the pairing between incoming and outgoing free arms.
Unless a distinguished mark is explicitly summed over, probabilities
and expectations below refer to the original closed canonical law with
marks and the conditional choice of $D'$ from Lemma~\ref{le:positive}.
Summing over the free distinguished marks with weight $1/\alpha$ gives
the submeasure $C_\Xi(x)\dd x\,\dd\kappa(\Xi)$.

On the closed side, each free mark joins one incoming free arm to one
outgoing free arm; pair these two arms and index the resulting pair $i$
by its incoming anchor. Conditional on this pairing, all weights are
invariant under relabelling the original names of the free marks, so the
original free mark names are distributed as a uniformly random bijection.
Call a free pair \emph{retained} if its incoming and outgoing anchors lie
within distance $r$ of each other, and define the \emph{home} of a
retained pair to be the fine site containing its incoming anchor.

Define the conditioning $\sigma$-algebra $\mathcal E$ by exposing:
\begin{itemize}
\item all fixed data prior to assigning the free marks (exterior paths,
anchors, freezing history, $D'$, and recorded marks);
\item the pairing of incoming and outgoing free arms; and
\item the phase-$0$ positions of all \emph{unretained} free pairs,
\end{itemize}
leaving unexposed the phase-$0$ positions $U=(U_i)$ of the retained free
pairs and the uniform assignment of original free mark names. Conditional
on $\mathcal E$, the positions $U_i$ of the retained pairs follow the
soft-repulsion/hard-core Gibbs distribution
\begin{equation}\label{eq:pi}
 \pi(\dd U)=\frac{1}{Z_{\mathcal E}}\prod_i h_i(U_i)\dd U_i
            \prod_{i<j}\1_{\{|U_i-U_j|>s_0\}},
\end{equation}
where $h_i(u)$ is the normalized probability density proportional to
$k_i^{\mathrm{in}}(u)k_i^{\mathrm{out}}(u)$ multiplied by the indicator
that $u$ lies at distance $>s_0$ from all fixed (frozen, $D'$-recorded,
and unretained) phase-$0$ vertices.

\partproof{Uniform density bounds for $h_i$}
We claim that for fixed $t_0>0$, there exists $G_0=G_0(t_0)<\infty$ such
that every retained pair $i$ satisfies
\begin{equation}\label{eq:density}
\begin{aligned}
 h_i(u)&\le G_0 r^{-3}\qquad\text{everywhere}, \\
 h_i(u)&\ge G_0^{-1}r^{-3}\qquad
 \text{on its home and face-adjacent sites off fixed exclusions}.
\end{aligned}
\end{equation}
Indeed, because the two anchors of a retained pair lie within distance $r$
of each other and the incoming anchor lies inside its home fine cube of
side $r$, every point $u$ in the home or in any face-adjacent fine cube
lies at distance at most $4r$ from both anchors (well inside the allowed
$6r$-ball). By \eqref{eq:arm} and $P_1/2\asymp t_0 r^2$, the unnormalized
product $k_i^{\mathrm{in}}(u)k_i^{\mathrm{out}}(u)$ is supported within
$6r$ of the incoming anchor, bounded above by $C_{t_0}r^{-6}$ everywhere,
and bounded below by $c_{t_0}r^{-6}$ on the home and its face neighbors
off the fixed exclusions. By the Rule~2--3 visitor and anchor caps, at
most $C_r$ fixed phase-$0$ positions lie near this region, excluding a
volume of at most $C_r s_0^3=o_u(1)r^3$. Thus the normalization integral
of $k_i^{\mathrm{in}}k_i^{\mathrm{out}}$ is comparable to $r^{-3}$ (with
constants depending on $t_0$), proving \eqref{eq:density}.

Similarly, because each $h_i$ is supported within $6r$ of its incoming
anchor, two retained pairs $i,j$ can interact via $\1_{\{|U_i-U_j|>s_0\}}$
only if their homes lie at $\ell^\infty$ lattice distance at most $30$
from one another. The anchor caps bound the number of such neighboring
retained pairs by $C_r$, so integrating out a single variable $U_i$ given
all other positions $(U_k)_{k\ne i}$ yields a single-site conditional
normalization of at least $1-C_r s_0^3$, uniformly in $(U_k)_{k\ne i}$.

\partproof{Good sites and their failure probability}
Call a fine site \emph{good} if it is home to at least
$a_{\mathrm m}\alpha r^3/2$ retained free pairs (where $a_{\mathrm m}>0$
is the constant from Lemma~\ref{le:marks}), and \emph{bad} otherwise.
Note that goodness is measurable with respect to $\mathcal E$. We claim
that for every balanced list of $n$ fine sites,
\begin{equation}\label{eq:bad}
 \Prob\{\text{all }n\text{ sites of the balanced list are bad}\}
 \le p_r^n .
\end{equation}
Indeed, if a fine site passes all four neighborhood tests of
Lemma~\ref{le:marks}, then it has at least $a_{\mathrm m}\alpha r^3$
eligible marks in its concentric half-sized cube whose segments have
diameter at most $r/8$. Every such mark survives the freezing protocol,
and its two anchors lie inside the fine site at mutual distance at most
$r/8<r$ by the segment diameter bound, so it forms a retained pair with home
at that site unless one of its arms is absorbed into $D'$. Therefore, any
passing site that turns out to be bad must lose at least one such
surviving mark to $D'$.

On any specified subset of $j$ passing sites, choosing one lost surviving
mark per site selects $j$ distinct marks (and hence at least $j$ distinct
arms, in at most $C_r^j$ ways by the visitor/anchor caps). To apply
Lemma~\ref{le:positive}, sample the original closed path configuration
first and then draw $D'$ conditionally on the exterior data, assignments,
and endpoints (independently of the integrated arm interiors given these
data); the expansion identity $\E_{D'}W_{D'}=\E\prod(1-d_e)$ ensures
that this coupling has the exact required marginal law. By
Lemma~\ref{le:positive}, the conditional probability of including a
prescribed set of $j$ arms in $D'$ is at most $(3q)^j$, so the
probability that $j$ specified passing sites are all bad is at most
$(C_r q)^j=o_u(1)^j$. Combining this with Lemma~\ref{le:marks} via the
balanced-sublist pigeonhole argument (Part~E of Lemma~\ref{le:marks})
yields \eqref{eq:bad}.

\section{Paths of good sites}\label{sec:routes}
To transport the deleted particle from a fine site $A_1$ to a distant fine
site $A_2$ without accumulating errors proportional to the path length, we
need a randomized simple nearest-neighbor path of good sites with two
crucial properties:
\begin{enumerate}
\item it succeeds (avoids all bad sites) with probability $1-o(1)$,
uniformly in the endpoints $A_1,A_2$ and the torus side $S$; and
\item two independent draws in the same environment $\mathcal E$ have
few close encounters, uniformly in the separation between $A_1$ and $A_2$
and in $S$.
\end{enumerate}
Benjamini, Pemantle and Peres \cite{BPP} constructed a law on oriented
paths in $\Z^3$ for which two independent paths have an exponential
tail for the number of intersections. Here the endpoints are prescribed,
the paths must avoid the same random set of bad sites, and nearby
vertices also count as encounters. We construct the paths by recursive
subdivision from the full torus side $S$ through the coarse scale $H$
down to the fine scale $r$.

\paragraph{The multiscale block hierarchy.}
Fix a large integer branching base $b_0>30$ (whose precise numerical
threshold is chosen in Step~4 below) and set the sparseness exponent
\[
 \nu=\log_{b_0}2\in(0,1),
\]
so that $b_0^\nu=2$. Choose the number of coarse cubes per torus side to
be $b_0^{J_{\mathrm{hi}}}$, the largest power of $b_0$ not exceeding
$S/(AK)$; the coarse cube side is then $H=S/b_0^{J_{\mathrm{hi}}}\in[AK,b_0 AK)$.
Similarly, for a nominal fine side $r_*$, subdivide each coarse cube into
$b_0^J$ fine sites per side, where $b_0^J$ is the largest power of $b_0$
not exceeding $H/r_*$; the fine site side is then $r=H/b_0^J\in[r_*,b_0 r_*)$.
Thus level-$j$ blocks ($0\le j\le J_{\mathrm{top}}:=J+J_{\mathrm{hi}}$)
are aligned cubes of side $b_0^j$ fine sites: level~$0$ is the fine grid,
level~$J$ is the coarse grid, and level~$J_{\mathrm{top}}$ consists of a
single block equal to the entire torus $\Lambda_S$. All constants in the
sparse estimates of Sections~\ref{sec:field}--\ref{sec:open} may depend on
this fixed integer $b_0$.

\begin{lemma}\label{le:path}
For any two prescribed distinct fine sites $A_1,A_2$ in $\Lambda_S$, there
exists a randomized simple nearest-neighbor path of good fine sites
connecting $A_1$ to $A_2$, with an option of rejection, satisfying:
\begin{enumerate}
\item the rejection probability is $o(1)$ in \eqref{eq:orders}, uniformly
in $A_1,A_2$ and in the torus size $S$;
\item if two paths are drawn independently given the environment
$\mathcal E$, and $I$ counts the number of ordered pairs of vertices
(one from each path) at periodic $\ell^\infty$ fine-lattice distance at
most $30$, then there exist constants $\kappa_0>0$ and $C<\infty$
(independent of the number of levels $J_{\mathrm{top}}$) such that
\begin{equation}\label{eq:paths}
 \E\big[\1_{\mathrm{both\ accepted}}\,e^{\kappa_0 I}\big]\le C .
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
We divide the proof into four steps: defining recursive block badness and
proving double-exponential probability bounds; bounding the rejection
probability; constructing the recursive simple-path refinement with
detours; and establishing the exponential encounter recursion.

\partproof{Step 1: Recursive badness and binary-tree bounds}
Level-$0$ badness (a fine site being home to fewer than $a_{\mathrm m}\alpha r^3/2$
retained pairs) was defined in Subsection~\ref{sec:conditional}.
Inductively, for each level $j\ge 1$, declare a level-$j$ block
\emph{bad} if it contains two bad level-$(j-1)$ children whose
$\ell^\infty$ child-index distance inside the block is at least $2$;
otherwise declare the block \emph{good}.

In any \emph{good} level-$j$ block, all bad children (if any exist) have
pairwise $\ell^\infty$ index distance at most $1$, so they are contained
in a rectangular sub-box $R_{\mathrm{bad}}$ of children having width at
most $2$ along each of the three coordinate axes (at most $2\times 2\times 2$
children). Remove this smallest enclosing rectangular box $R_{\mathrm{bad}}$
(removing nothing if all children are good), and call all remaining
children of the good block \emph{safe}. Every safe child is in particular
good.

Consider $h$ coarse cubes at pairwise $\ell^\infty$ coarse-lattice
distance greater than $30$, and fix one prescribed level-$j$ block
($0\le j\le J$) inside each coarse cube. We claim that
\begin{equation}\label{eq:tree}
 \Prob\{\text{all }h\text{ prescribed level-}j\text{ blocks are bad}\}
 \le (b_0^6 p_r)^{h 2^j}.
\end{equation}
Indeed, by induction on $j$, any bad level-$j$ block contains a binary
tree of $2^j$ distinct bad fine leaves: at level $j$, choose $2$ bad
level-$(j-1)$ children (at most $\binom{b_0^3}{2}<b_0^6$ choices), then
choose $2$ bad level-$(j-2)$ children inside each, and so forth; the total
number of choices for the tree inside one block is at most
$(b_0^6)^{1+2+\dots+2^{j-1}}\le(b_0^6)^{2^j}$. Moreover, the union of
these $h 2^j$ fine leaves satisfies the sparseness growth bound. To check
this, take any ball of radius $k\in[1,4K/r]$ in fine-site units, and let
$m\ge 0$ be the smallest integer with $b_0^m\ge k$. Then $b_0^{m-1}<k$,
so $2^m=2\cdot(b_0^{m-1})^\nu<2k^\nu$. Since the ball has radius
$k\le b_0^m$, it meets at most a bounded number of aligned level-$m$
blocks, and up to the coarse level ($m\le J$) each aligned level-$m$ block
contains at most $2^m<2k^\nu$ selected leaves (for $m\le j$, it contains
at most one height-$m$ subtree of $2^m$ leaves; for $j<m\le J$, each
coarse cube contains only one prescribed level-$j$ block of $2^j<2^m$
leaves). Hence the $h2^j$ leaves form a balanced list with $m_1=2^j$, so
\eqref{eq:bad} and a union bound over the $(b_0^6)^{h2^j}$ tree choices
yield \eqref{eq:tree}.

Now pass \emph{above} the coarse scale ($j>J$). Note that we do \emph{not}
have spatial independence between coarse cubes. Instead, given any
arbitrary collection of $h$ distinct coarse cubes, greedily retain a
maximal subset at pairwise $\ell^\infty$ coarse distance $>30$; each
selected coarse cube eliminates at most $61^3$ others, leaving at least
$c'h$ separated coarse cubes. Applying \eqref{eq:tree} at $j=J$ to these
separated coarse cubes shows that the probability that all $h$ coarse
cubes are bad is at most
\[
 p_*^h,\qquad\text{where}\quad p_*:=(b_0^6 p_r)^{c' 2^J}.
\]
For any specified level-$(J+k)$ block ($k\ge 0$), being bad forces the
existence of a binary tree down to $2^k$ distinct bad coarse cubes (at
most $(b_0^6)^{2^k}$ choices), giving probability at most
$(b_0^6 p_*)^{2^k}$—without assuming any independence above scale $K$.

\partproof{Step 2: Rejection rule and uniform failure bound}
Reject the configuration if either (i) the single top block (at level
$J_{\mathrm{top}}$) is bad, or (ii) any block along the ancestor chain of
$A_1$ or $A_2$ fails to be safe inside its parent. A sufficient condition
for a child to be safe inside its parent is that \emph{all} $b_0^3$
children of that parent are good. Summing the union bound over all
levels below and above $J$ for both ancestor chains, plus the top block,
yields
\[
 \Prob(\text{reject})
 \le 2\sum_{j=1}^J b_0^3(b_0^6 p_r)^{2^{j-1}}
     +2\sum_{k=1}^{J_{\mathrm{hi}}}b_0^3(b_0^6 p_*)^{2^{k-1}}
     +(b_0^6 p_*)^{2^{J_{\mathrm{hi}}}}.
\]
Because $p_r\to 0$ in \eqref{eq:orders} and $p_*\le(b_0^6 p_r)^{c'}$ while
$b_0$ is fixed, both double-exponentially decaying geometric series tend
to zero uniformly in $A_1,A_2$ and in the total depth $J_{\mathrm{top}}$.

\partproof{Step 3: Recursive simple-path refinement and detours}
Assume the configuration is accepted. We construct a simple face-adjacent
path of good level-$j$ blocks from the level-$j$ ancestor of $A_1$ to the
level-$j$ ancestor of $A_2$ inductively from $j=J_{\mathrm{top}}$ down to
$j=0$. At the top level $J_{\mathrm{top}}$, the path consists of the
single good top block.

Given a simple face-adjacent path of good level-$j$ parent blocks ($j\ge 1$)
whose terminal blocks contain the safe level-$(j-1)$ ancestors of $A_1$
and $A_2$, refine to level $j-1$ as follows (see Figure~\ref{fig:routing}):
\begin{enumerate}
\item \emph{Face portals:} Across each shared face between two
consecutive parent blocks on the level-$j$ path, there are $b_0^2$
face-adjacent pairs of level-$(j-1)$ children. Because each parent removed
a rectangular box $R_{\mathrm{bad}}$ of size at most $2\times 2\times 2$,
each $R_{\mathrm{bad}}$ intersects the shared face in at most $4$
children; hence at least $b_0^2-8$ adjacent pairs have both children safe.
Independently across all crossed faces, choose one safe adjacent pair
uniformly at random.
\item \emph{Designated children and intermediate waypoint:} Each parent
block on the path now has two designated safe children: its entry portal
and its exit portal (substituting the prescribed safe level-$(j-1)$
ancestor of $A_1$ for the missing entry face at the first parent, and of
$A_2$ for the missing exit face at the last parent—or both if the parent
path has only one vertex). If a parent's two designated children coincide,
retain that single child. Otherwise, independently in each parent block,
choose a uniformly random safe intermediate child $w$ (from at least
$b_0^3-8$ safe children).
\item \emph{Axis-aligned walk and detours around $R_{\mathrm{bad}}$:}
In each parent block with distinct designated children $u_1,u_2$, walk
from $u_1$ to $w$ by changing the three coordinates in succession—starting
with the coordinate \emph{normal} to the entry face whenever $u_1$ is a
face portal, and using a fixed coordinate order if $u_1$ is a prescribed
terminal child. Construct the analogous 3-segment walk from $u_2$ to $w$,
reverse it, and concatenate the two walks at $w$.

For each maximal run of the concatenated walk inside
$R_{\mathrm{bad}}$, replace the excursion by a shortest path in its
outer one-cell layer $L_1$, the set of children inside the parent at
$\ell^\infty$ distance $1$ from $R_{\mathrm{bad}}$. Both adjacent
vertices lie in $L_1$ because the designated children are safe. This
rule also covers a turn of the walk inside the removed box. Every child in $L_1$ is safe. To
verify that $L_1$ is always face-connected (even when $R_{\mathrm{bad}}$
touches the boundary of the parent block): because $b_0>30$ and
$R_{\mathrm{bad}}$ spans at most $2$ indices in each axis, along each of
the three coordinate directions at least one outer face slab of $L_1$
(shifted by $\pm 1$ along that axis) lies inside the parent block.
Extending the two transverse coordinate intervals of each available outer
face slab by $1$ on either side and clipping to $\{0,\dots,b_0-1\}^3$
causes any two available outer slabs in different coordinate directions to
intersect along a shared edge cell inside $L_1$. Thus $L_1$ is
face-connected, has bounded size ($|L_1|\le 4^3-1=63$), and at most a
bounded number of detours occur per parent.
\item \emph{Loop erasure:} Erase loops within each parent block, leaving
a simple path of safe (hence good) level-$(j-1)$ children of length at
most $Cb_0$ per parent. Concatenating across the chosen face portals
yields a simple face-adjacent path of good level-$(j-1)$ blocks.
\end{enumerate}

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[font=\footnotesize,>=stealth,line cap=round]
  \begin{scope}[x=.46cm,y=.46cm]
    \filldraw[fill=black!2,draw=black!75,line width=.75pt] (0,0) rectangle (9,9);
    \draw[black!15,line width=.35pt,step=.46cm] (0,0) grid (9,9);
    \filldraw[fill=black!22,draw=black!75,line width=.7pt] (4,4) rectangle (6,6);
    \node[font=\scriptsize,align=center] at (5,5) {$R_{\mathrm{bad}}$};
    \draw[motion!60,dashed,line width=.6pt] (3,3) rectangle (7,7);
    \node[font=\scriptsize,text=motion!85,below right=0pt] at (3,3) {layer $L_1$};
    \fill[motion] (0.5,4.5) circle[radius=3.5pt] node[left=6pt,text=motion] {$u_1$ (entry)};
    \fill[motion] (8.5,2.5) circle[radius=3.5pt] node[right=6pt,text=motion] {$u_2$ (exit)};
    \draw[motion,line width=1.15pt] (0.5,4.5) -- (3.5,4.5) -- (3.5,6.5)
      -- (6.5,6.5) -- (6.5,4.5) -- (6.5,2.5) -- (8.5,2.5);
    \draw[draw=motion,fill=white,line width=1pt] (6.5,4.5) circle[radius=3.5pt]
      node[right=5pt,text=motion,fill=black!2,inner sep=1pt] {$w$ (random)};
    \node[above=4pt] at (4.5,9) {Good parent block ($b_0\times b_0\times b_0$ children)};
    \node[right,align=left,text width=5.6cm] at (12.8,4.6) {%
      \textbf{Refinement inside one parent:}\\[3pt]
      1. Choose safe face portals $u_1,u_2$ uniformly across crossed faces ($\ge b_0^2-8$ choices).\\[3pt]
      2. Choose safe waypoint $w$ uniformly inside the parent ($\ge b_0^3-8$ choices).\\[3pt]
      3. Walk $u_1\to w$ (changing face-normal axis first) and $u_2\to w$, detouring around the $\le 2\times 2\times 2$ removed box $R_{\mathrm{bad}}$ in the face-connected layer $L_1$.\\[3pt]
      4. Erase loops ($\le Cb_0$ children per parent).};
  \end{scope}
\end{tikzpicture}
\caption{Two-dimensional cross-section of one level of the multiscale
routing refinement inside a good level-$j$ parent block.}
\label{fig:routing}
\end{figure}

\partproof{Step 4: Exponential moment recursion for encounters}
Draw two paths independently given $\mathcal E$. For each level $j$, let
$I_j$ denote the number of ordered pairs $(P,P')$ of level-$j$ vertices
(with $P$ on Path~1 and $P'$ on Path~2) at periodic $\ell^\infty$
level-$j$ index distance at most $1$. Condition on $\mathcal E$ and on
both parent paths through level $j$. We claim that there exist numerical
constants $c',C>0$ (independent of $b_0$ and of the number of levels) such
that for every $0\le z\le c'/b_0$,
\begin{equation}\label{eq:rec}
 \E\big(e^{z I_{j-1}}\mid\text{parent paths and }\mathcal E\big)
 \le \exp\!\left(Cb_0 z+\frac{C}{b_0}z I_j\right).
\end{equation}

To prove \eqref{eq:rec}, observe first that two level-$(j-1)$ children can
lie at $\ell^\infty$ distance $\le 1$ only if their level-$j$ parents
$(P,P')$ lie at $\ell^\infty$ distance $\le 1$ (i.e., are counted in
$I_j$). For each such pair $(P,P')$, let $Y_{P,P'}$ denote the number of
encountering level-$(j-1)$ child pairs in $P\times P'$. Because each
parent contains at most $Cb_0$ children of its path and each child has at
most $27$ neighbors within $\ell^\infty$ distance $1$, we have the
deterministic bound $Y_{P,P'}\le C_1 b_0$.
\begin{itemize}
\item \emph{Terminal parent pairs:} Each path has at most two terminal
parents, each paired with at most $27$ parents of the other path.
Thus at most $4\times27=108$ pairs involve a terminal parent. Charging
these deterministically contributes at most $108C_1b_0z$ to the
exponent in \eqref{eq:rec}.
\item \emph{Child-visit probability in a nonterminal parent:} Fix a
nonterminal parent $P$ and any prescribed child $c\in P$. We claim that
Path~1 visits $c$ (or its bounded neighborhood, accounting for detours)
with conditional probability at most $C/b_0^2$. We may sample $w$
even if the two portals coincide and ignore it in that case. Each of the
two portals and $w$ has density at most $2$ relative to the corresponding
unrestricted uniform choice, since $b_0^2-8\ge b_0^2/2$ and
$b_0^3-8\ge b_0^3/2$. These three draws are independent, so the joint
density is at most $8$. Work first under the unrestricted product law.
Along the 3-segment walk from a face portal $u_1$ to $w$,
\begin{enumerate}
\item on the \emph{first} segment (which changes the face-normal
coordinate), the two fixed transverse coordinates are those of $u_1$—two
independent uniform indices in $\{0,\dots,b_0-1\}$;
\item on the \emph{second} segment, one fixed coordinate comes from $u_1$
and the other from $w$—again two independent uniform indices;
\item on the \emph{third} segment, both fixed coordinates come from
$w$—again two independent uniform indices.
\end{enumerate}
In every segment, visiting a bounded neighborhood of $c$ constrains two
independent uniform indices in $\{0,\dots,b_0-1\}$ to a set of bounded
size, which has probability at most $C/b_0^2$ (and detours occur only when
a segment hits the bounded box $R_{\mathrm{bad}}$, which is handled by
the exact same bound when $c\in L_1$, since $R_{\mathrm{bad}}$ has side
$\le 2$). Returning to the safe choices costs at most the factor $8$.
By independence of Path~1 and Path~2, summing this $C/b_0^2$
probability over the at most $27 C b_0$ children of $P$ adjacent to the
vertices of Path~2 in $P'$ gives
\[
 \E\big[Y_{P,P'}\mid\text{parent paths and }\mathcal E\big]
 \le \frac{C'}{b_0}
\]
for every nonterminal pair $(P,P')$.
\item \emph{Coloring into independent classes:} Each nonterminal count
$Y_{P,P'}$ depends on two intermediate draws (for $P$ and $P'$) and at
most four face-portal draws (entry and exit of $P$ and $P'$). Because
each parent participates in at most $27$ pairs of $I_j$ and each face is
shared by two parents, each random draw enters at most a bounded number
of pair counts $Y_{P,P'}$. Consequently, the dependency graph on
nonterminal pairs has bounded maximum degree, so we may partition all
nonterminal pairs into a bounded number $C_2$ of color classes such that
within each class $\alpha$, the random variables $\{Y_{P,P'}\}$ depend on
disjoint draws and are mutually independent.
\end{itemize}
In the remainder of this step all expectations until \eqref{eq:rec} is
proved are conditional on the parent paths and $\mathcal E$.
Now choose $c'=1/(C_1 C_2)$ so that $0\le C_2 z Y_{P,P'}\le 1$ whenever
$0\le z\le c'/b_0$. Using $e^x\le 1+ex$ for $x\in[0,1]$, each nonterminal
pair satisfies
\[
 \E\big[e^{C_2 z Y_{P,P'}}\mid\text{parent paths and }\mathcal E\big]
 \le 1+e C_2 z\,\E[Y_{P,P'}]
 \le \exp\!\left(\frac{C''}{b_0}z\right).
\]
Multiplying across independent pairs within each class $\alpha$ and
applying H\"older's inequality across the $C_2$ classes gives
\begin{align*}
 \E\Big[\exp\!\Big(z\sum_{\text{nonterm.}}Y_{P,P'}\Big)
        \,\Big|\,\text{parent paths and }\mathcal E\Big]
 &\le \prod_{\alpha=1}^{C_2}\left(
       \E\Big[\exp\!\Big(C_2 z\sum_{(P,P')\in\text{class }\alpha}Y_{P,P'}\Big)\Big]
     \right)^{1/C_2} \\
 &\le \exp\!\left(\frac{C''}{b_0}z I_j\right),
\end{align*}
proving \eqref{eq:rec} with purely numerical constants.

Finally, fix the integer base $b_0>30$ large enough that $C/b_0\le 1/2$
in \eqref{eq:rec}. Because $b_0>30$, any two level-$0$ fine sites at
$\ell^\infty$ distance $\le 30$ must belong to level-$1$ parents at
$\ell^\infty$ distance $\le 1$ (counted in $I_1$), and each such level-$1$
parent pair contributes at most $C_3 b_0$ fine-level encounters at
distance $\le 30$ (at most $Cb_0$ vertices on Path~1 inside the parent,
each having at most $61^3$ neighbors within distance $30$). Thus
$I\le C_3 b_0 I_1$. Set $z_1=\kappa_0 C_3 b_0$, choosing $\kappa_0>0$ small
enough that $z_1\le c'/b_0$. Applying \eqref{eq:rec} inductively from
level $j=1$ up to the single top block $J_{\mathrm{top}}$ (where
$I_{J_{\mathrm{top}}}=1$), with the exponent halving at each level
($z_k=z_1 2^{-(k-1)}$), yields
\begin{align*}
 \E\big[\1_{\mathrm{both\ accepted}}\,e^{\kappa_0 I}\big]
 &\le \E\big[\1_{\mathrm{both\ accepted}}\,e^{z_1 I_1}\big] \\
 &\le \exp\!\left(Cb_0 z_1\sum_{m=0}^{\infty}2^{-m}+z_1 2^{-(J_{\mathrm{top}}-1)}\right)
  \le \exp(2Cb_0 z_1+z_1)=C,
\end{align*}
independently of $J_{\mathrm{top}}$. This proves \eqref{eq:paths}.
\end{proof}

\section{Comparison of the two deletion laws}\label{sec:move}
We now combine the Hellinger-type lower bound \eqref{eq:hell} from
Section~\ref{sec:open} with the multiscale good-site routes of
Section~\ref{sec:routes} to prove \eqref{eq:lower}:
$\thinf n_0/V\ge 1-b-o(1)$ as $u\downarrow 0$ for every $b\le 1-\delta$.

Write $e=1-b\ge\delta$ for the target condensate fraction. Inside each
fine site of side $r$, excise a boundary margin of width $w_0 r$, where
\[
 w_0=t_0^{1/4}<\frac{1}{8}
\]
(chosen so that $w_0^2/t_0=t_0^{-1/2}\to\infty$ as $t_0\downarrow 0$),
leaving a concentric inner cube of side $(1-2w_0)r$. Subdivide this inner
cube into equal small \emph{terminal cubes} of side length in
$[t_0^2 r/2, t_0^2 r]$. For any terminal cube $I_1$ inside a fine site
$A_1$, recall the individual retained-pair densities $h_i$ from
\eqref{eq:pi} and define
\[
 p_i(I_1)=\int_{I_1}h_i(x)\dd x,\qquad
 L_1=\frac{1}{\alpha|I_1|}\sum_{i:\,\mathrm{home}(i)=A_1}p_i(I_1).
\]
Both $p_i(I_1)$ and $L_1$ are measurable with respect to $\mathcal E$.

\begin{lemma}\label{le:end}
Uniformly over all terminal cubes $I_1\subset A_1$,
\begin{equation}\label{eq:end}
 \E|L_1-e|\le C\eta+C\exp(-c'/\sqrt{t_0})+o(1)
\end{equation}
in the successive limits \eqref{eq:orders}. The constants $C,c'>0$ in the
first two error terms are independent of small $\eta$ and $t_0$.
\end{lemma}

\begin{proof}
We trace the particle count in $I_1$ through each step of the marking,
cutting, freezing, and positive-expansion pipeline.

\partproof{Step 1: Total particle count in $I_1$}
We first show that the normalized total particle count $N_{I_1}/|I_1|$ in
$I_1$ converges to $1$ in $L^1$ in the successive limits \eqref{eq:orders}.
At fixed $r$, Proposition~\ref{pr:equil} and \eqref{eq:slope} give
convergence in distribution of $N_{I_1}$, as $S\to\infty$ and then
$u\downarrow 0$, to the count $N_{I_1}^{\mathrm{lim}}$ in the limiting
coherent-state mixture with amplitude
$\phi(x)=\sqrt{1-b_\infty}\,\omega+\xi(x)$ from \eqref{eq:phi}.
Uniform integrability of local counts therefore gives convergence of
$\E|N_{I_1}/|I_1|-1|$ to $\E|N_{I_1}^{\mathrm{lim}}/|I_1|-1|$.

Conditional on $\phi$, the limiting count in $I_1$ is Poisson with
intensity $|\phi(x)|^2$ (and mean $\int_{I_1}|\phi(x)|^2\dd x$). Using
independence and circular symmetry of $\omega$ and $\xi$, Wick's theorem
gives the spatial covariance of $|\phi|^2$ at separation $x$:
\[
 \operatorname{Cov}\big(|\phi(0)|^2,|\phi(x)|^2\big)
 =|g(x)|^2+2(1-b_\infty)\operatorname{Re}g(x),
 \qquad g(x)=\E\big[\overline{\xi(0)}\xi(x)\big].
\]
Because the spectral density $(e^{\beta_\infty c|p|^2}-1)^{-1}$ belongs
to $L^1(\R^3)$ (with $g\equiv 0$ when $\beta_\infty=\infty$), $g(x)$ is
bounded and tends to $0$ as $|x|\to\infty$ by the Riemann--Lebesgue lemma.
Consequently, as $|I_1|\to\infty$ (with $r\to\infty$),
\[
 \operatorname{Var}\!\left(\frac{N_{I_1}^{\mathrm{lim}}}{|I_1|}\right)
 =\frac{1}{|I_1|}
  +\frac{1}{|I_1|^2}\iint_{I_1\times I_1}
    \Big(|g(x-y)|^2+2(1-b_\infty)\operatorname{Re}g(x-y)\Big)\dd x\dd y
 \longrightarrow 0.
\]
Thus $N_{I_1}/|I_1|\to 1$ in $L^1$. (To handle varying rounded side
lengths $r\in[r_*,b_0 r_*)$ at fixed nominal scale $r_*$, pass to
converging subsequences of the side length of $I_1$ and bound the
symmetric difference between adjacent cubes by the mean density $1$;
translation invariance covers every spatial offset uniformly.)

\partproof{Step 2: Subtracting short cycles ($\le P$)}
When $\beta\to\infty$, no short cycles are excluded and $b\to 0$.
In this case set $P=0$ for the cycle-length comparisons in this proof,
keeping $\alpha=1$ and $P_1=2t_0r^2$. Suppose now that
$\beta_\infty<\infty$, and let $N_{I_1}^{\mathrm{sh}}$ count
phase-$0$ vertices in $I_1$ belonging to cycles of length at most $P$. We
claim that $N_{I_1}^{\mathrm{sh}}/|I_1|\to b$ in $L^1$ in \eqref{eq:orders}.

For the first moment, the fixed-length Poisson comparison of
Lemma~\ref{le:long} (applied at $w=0$ and $j=N$) shows that each fixed
cycle length $k$ has density $(k\beta)^{-3/2}+o_u(1)$ in $I_1$; sending
$P\asymp t_0 r^2/\beta\to\infty$ as $r\to\infty$ gives
$\E[N_{I_1}^{\mathrm{sh}}]/|I_1|=b+o(1)$. For the second moment, split
pairs of phase-$0$ vertices in $I_1$ on short cycles ($\le P$) according
to whether they lie on different cycles or on the same cycle:
\begin{itemize}
\item pairs on \emph{different} short cycles contribute at most
$|I_1|^2\big(\sum_{k\le P}e^{\mu k\beta}g_{k\beta}(0)\big)^2$ by removing
two cycles and dropping their interactions (using $Z_{N-a}/Z_N\le e^{\beta\mu a}$);
\item pairs on the \emph{same} short cycle contribute at most
$P\,\E[N_{I_1}^{\mathrm{sh}}]\le CP|I_1|$.
\end{itemize}
Dividing by $|I_1|^2$ and noting that
$\sum_{k\le P}e^{\mu k\beta}g_{k\beta}(0)=b+o(1)$ and
$P/|I_1|\asymp r^2/r^3=1/r\to 0$, we obtain
$\limsup\E[(N_{I_1}^{\mathrm{sh}}/|I_1|-b)^2]\le 0$, proving $L^1$
convergence to $b$. Subtracting from Step~1 shows that the normalized
count of phase-$0$ vertices in $I_1$ on cycles of length $>P$ converges in
$L^1$ to $e=1-b$.

\partproof{Step 3: Marking, eligibility, diameter, freezing, and passing to $L_1$}
We now track the remaining filtering steps on phase-$0$ vertices in $I_1$
belonging to cycles of length $>P$:
\begin{enumerate}
\item \emph{Independent marking:} Marking each vertex independently with
probability $\alpha$ and dividing by $\alpha|I_1|$ preserves $L^1$
convergence to $e$, because conditional on the vertex count $M$, the
marked count is $\mathrm{Binomial}(M,\alpha)$ with normalized variance
$\frac{M\alpha(1-\alpha)}{(\alpha|I_1|)^2}\le\frac{M/|I_1|}{\alpha|I_1|}\to 0$
(since $\alpha|I_1|\ge c_{t_0,\eta}r\to\infty$).
\item \emph{Eligibility loss:} In the whole-period construction, a given
marked vertex on a cycle of length $>P$ fails eligibility if and only if
at least one of the $P$ preceding or $P$ succeeding vertices on its cycle
is also marked, which occurs with probability at most $2P\alpha=2\eta$.
The normalized $L^1$ loss from ineligibility is therefore at most $C\eta$.
\item \emph{Large-diameter segments ($>w_0 r/2$):} Discard any eligible
mark in $I_1$ whose segment of duration $P_1\asymp 2t_0 r^2$ has lifted
diameter greater than $w_0 r/2$. We claim the normalized mean count of
such segments is at most $C\exp(-c'w_0^2/t_0)=C\exp(-c'/\sqrt{t_0})$:
\begin{itemize}
\item In the whole-period case, remove the $P$ legs of the segment (leaving
at least one leg on the cycle, since its length exceeds $P$). At fixed $r$,
$Z_{N-P}/Z_N\le e^{\mu P\beta}=1+o_u(1)$, and by positivity and
translation invariance of $\gamma_{N-P}$ we have
$\gamma_{N-P}(y,z)\le(N-P)/V\le 2$. The marking probability $\alpha$
cancels the normalization by $\alpha$. Integrating out the two anchors
leaves two free Brownian motions of duration $P_1/2$ starting from the
root. If the segment diameter exceeds $w_0 r/2$, one of them moves more
than $w_0r/4$ from the root, with probability at most
$C\exp(-c'w_0^2 r^2/P_1)\le C\exp(-c'/\sqrt{t_0})$.
\item In the subperiod case, apply \eqref{eq:arc}--\eqref{eq:amgm} at
$k=1$, bounding the kernel of an arm exceeding diameter $w_0 r/4$ by
$C\exp(-c'w_0^2/t_0)g_{CP_1}$ (from the two half-path maximum bounds as
in \eqref{eq:major}, with the root fixed) and the other arm by its free
kernel. The normal-ordered terms are bounded by the sector densities
$\le 2$, and the commutator term contributes $O(P_1^{-3/2})=o(1)$.
\end{itemize}
\item \emph{Freezing and $D'$ losses:} Because $I_1$ sits at distance at
least $w_0 r$ from the faces of $A_1$, every eligible mark in $I_1$ whose
segment has diameter at most $w_0 r/2$ has both of its anchors inside
$A_1$ and at mutual distance at most $w_0 r<r$ (so its home is $A_1$).
If site $A_1$ passes the four neighborhood tests of Lemma~\ref{le:marks}
(which fails with probability $o(1)$), every such mark survives freezing;
the normalized mean lost when $A_1$ fails Lemma~\ref{le:marks} is $o(1)$
by uniform integrability of the normalized marked counts. Finally, the
mean loss to $D'$ tends to zero at fixed $r$ by the single-arm inclusion
bound $3q=o_u(1)$ of Lemma~\ref{le:positive}.
\end{enumerate}

Conversely, every retained free pair counted in $L_1$ whose position $U_i$
falls in $I_1$ belongs to this original marked population in $I_1$. Thus
the observed retained count $\widehat L_1:=(\alpha|I_1|)^{-1}
\sum_{i:\,\mathrm{home}(i)=A_1}\1_{\{U_i\in I_1\}}$ satisfies
$\E|\widehat L_1-e|\le C\eta+C\exp(-c'/\sqrt{t_0})+o(1)$.
Finally, conditional on $\mathcal E$ and on all other retained positions
$(U_k)_{k\ne i}$, the conditional probability $\Prob(U_i\in I_1\mid\mathcal E,(U_k)_{k\ne i})$
differs from $p_i(I_1)$ by at most $C_r s_0^3$ (by \eqref{eq:pi}--\eqref{eq:density}
and the uniform single-site normalization bound $1-C_r s_0^3$). Because
the anchor cap ensures at most $C_r$ retained pairs have home $A_1$,
summing over $i$ gives $|\E[\widehat L_1\mid\mathcal E]-L_1|\le C_r s_0^3=o_u(1)$.
Applying Jensen's inequality $\E|\E[\widehat L_1\mid\mathcal E]-e|\le\E|\widehat L_1-e|$
proves \eqref{eq:end}.
\end{proof}

\subsection{Averaging the open ends and representing the deletion measures}\label{sec:avg}
Let $I_1\subset A_1$ and $I_2\subset A_2$ be two terminal cubes belonging
to two \emph{distinct} fine sites $A_1\ne A_2$, with corresponding local
weights $L_1,L_2$. In the closed submeasure density $C_\Xi(x)$ of
\eqref{eq:hell}, restrict the sum over free assignments to those terms in
which the distinguished free pair is retained and has home $A_j$, writing
$C_\Xi^{A_j}(x)\le C_\Xi(x)$ for this restricted density ($j=1,2$).
Note that this restriction is imposed \emph{after} obtaining \eqref{eq:hell}.
Define two finite measures $\nu_1,\nu_2$ on the common remainder space of
$\Xi$ by averaging over $I_1$ and $I_2$:
\[
 \dd\nu_j(\Xi)=\frac{1}{|I_j|}\int_{I_j}C_\Xi^{A_j}(x)\dd x\,\dd\kappa(\Xi),
 \qquad j=1,2.
\]

We relate the square-root affinity $\int\sqrt{\dd\nu_1\,\dd\nu_2}$ to the
average of $\gamma_N(x,y)$ over $I_1\times I_2$. Fix $j\in\{1,2\}$ and
consider any contributing term in $C_\Xi^{A_j}(x)$ as $x$ varies over
$I_j$: its $x$-dependent factor is the product of two individual kernels
$k^{\mathrm{in}}(x)k^{\mathrm{out}}(x)$ times the indicator excluding
$s_0$-balls around fixed and other free phase-$0$ vertices. Both anchors
lie within distance $4r$ of every point in $I_j$. On $|x-a|\le 4r$,
the direct Euclidean kernel satisfies
\[
 |\nabla_x\log g_{P_1/2}(x-a)|
 =\frac{2\pi|x-a|}{P_1/2}
 \le\frac{C}{t_0 r}.
\]
The other periodic images contribute a relative $o(1)$ as $S\to\infty$
at fixed $r,t_0$. Because $I_j$ has diameter at most $\sqrt{3}\,t_0^2 r$, the product
$g_{P_1/2}(x-a^{\mathrm{in}})g_{P_1/2}(x-a^{\mathrm{out}})$ varies across
$I_j$ by a ratio of at most $\exp(C t_0^2 r/(t_0 r))=\exp(C t_0)$.
Combined with \eqref{eq:arm}, the ratio of maximum to minimum of each
term off the excluded $s_0$-balls is at most
$\exp(Ct_0)(1-\epsilon_1(t_0)-o_u(1))^{-2}$, while the excluded $s_0$-balls
remove volume at most $C_r s_0^3=o_u(1)|I_j|$ from $I_j$. Therefore,
setting $D_*=1+\epsilon_2(t_0)+o_u(1)$ (with $\epsilon_2(t_0)\to 0$ as
$t_0\downarrow 0$), every summand—and hence the full sum $C_\Xi^{A_j}(x)$—satisfies
\[
 \sup_{x\in I_j} C_\Xi^{A_j}(x)
 \le D_*\cdot\frac{1}{|I_j|}\int_{I_j}C_\Xi^{A_j}(x)\dd x.
\]
Now observe the elementary reverse-Jensen inequality: if a nonnegative
function $f$ on $I_j$ has average $m'=|I_j|^{-1}\int_{I_j}f$ and satisfies
$f\le D_* m'$, then $f\le\sqrt{f}\sqrt{D_*m'}$ pointwise.
The case $m'=0$ is immediate. For $m'>0$, averaging over $I_j$ yields
\[
 \frac{1}{|I_j|}\int_{I_j}\sqrt{f(x)}\dd x
 \ge\frac{m'}{\sqrt{D_* m'}}=\sqrt{\frac{m'}{D_*}}.
\]
Applying this to $C_\Xi^{A_1}(x)$ on $I_1$ and $C_\Xi^{A_2}(y)$ on $I_2$
inside \eqref{eq:hell} yields
\begin{equation}\label{eq:aff}
 \frac{1}{|I_1||I_2|}\iint_{I_1\times I_2}\gamma_N(x,y)\dd x\dd y
 \ge D_*^{-1}\int\sqrt{\dd\nu_1\,\dd\nu_2},
\end{equation}
where $\int\sqrt{\dd\nu_1\,\dd\nu_2}$ denotes the Hellinger affinity (the
integral of the geometric mean of the densities of $\nu_1,\nu_2$ with
respect to any common dominating measure).

\partproof{Probabilistic representation of $\nu_1$ and $\nu_2$}
Let $\bar\nu_j$ be the measure generated by the following sampling
procedure. We show that $\|\nu_j-\bar\nu_j\|_{\mathrm{TV}}=o_u(1)$
at fixed $r$, using the total mass norm for signed measures.
\begin{enumerate}
\item sample the environment $\mathcal E$ weighted by the nonnegative
factor $L_j$ (note $\nu_j$ has zero mass whenever $L_j=0$);
\item choose a retained pair $i$ with home $A_j$ with probability
$p_i(I_j)/(\alpha|I_j|L_j)$ proportional to $p_i(I_j)$;
\item sample the retained positions $U\sim\pi(\cdot\mid\mathcal E)$ from
\eqref{eq:pi} and \emph{delete} the selected coordinate $U_i$;
\item forget the pairing of free arms, assign the deleted distinguished
mark a uniformly random free mark name, and assign the remaining free
names uniformly to the remaining free positions (retained and unretained),
recovering the remainder configuration $\Xi$.
\end{enumerate}
Indeed, in the exact closed submeasure $\nu_j$, integrating $U_i$ over
$I_j$ and dividing by $\alpha|I_j|$ multiplies the marginal distribution
of $(\mathcal E,(U_k)_{k\ne i})$ by the exact conditional probability
factor
\[
 \frac{\Prob\{U_i\in I_j\mid\mathcal E,(U_k)_{k\ne i}\}}{\alpha|I_j|}.
\]
Replacing this conditional probability by $p_i(I_j)$ incurs a uniform
error of at most $C_r s_0^3=o_u(1)$ per pair, exactly as in the final
step of Lemma~\ref{le:end}, hence an error $o_u(1)$ in total variation
norm at fixed $r$.

\subsection{Moving the missing position along a good path}\label{sec:transport}
We now compare the two deletion laws $\nu_1$ and $\nu_2$ by restricting to
a common weight on $\mathcal E$ and transporting the missing particle
along a random path of good sites from $A_1$ to $A_2$.

Assign the environment $\mathcal E$ the common bounded weight
\[
 M_*=\min(e,L_1,L_2)\,\1_{\{\min(L_1,L_2)\ge\delta/2\}}\ \le\ \min(L_1,L_2).
\]
Let us verify that $e-M_*\le 2(|L_1-e|+|L_2-e|)$ pointwise: if
$\min(L_1,L_2)\ge\delta/2$, then
$e-M_*=\max(0,e-L_1,e-L_2)\le|L_1-e|+|L_2-e|$; if
$\min(L_1,L_2)<\delta/2$, then since $e\ge\delta$, we have
$\max(|L_1-e|,|L_2-e|)\ge e-\delta/2\ge e/2$, so
$2(|L_1-e|+|L_2-e|)\ge e=e-M_*$. Taking expectations and applying
Lemma~\ref{le:end} gives
\[
 \E[M_*]\ge e-C_\delta\big(\eta+e^{-c'/\sqrt{t_0}}\big)-o(1).
\]
Now invoke Lemma~\ref{le:path} to draw a randomized simple nearest-neighbor
path of good sites connecting $v_0=A_1$ to $v_m=A_2$, retaining only
accepted draws (which loses $o(1)$ in mass uniformly in $A_1,A_2$ and $S$).
Because $M_*\le\min(L_1,L_2)$, the two deletion laws weighted by
$M_*\1_{\mathrm{ac}}$ are submeasures of $\bar\nu_1$ and $\bar\nu_2$,
respectively, of equal mass.

\partproof{Label selection and telescoping edge-density transport}
Given an accepted simple path of good sites $v_0,v_1,\dots,v_m$
($v_0=A_1$, $v_m=A_2$, consecutive sites face-adjacent), independently
select one retained pair $i_k$ with home $v_k$ at each site $k=0,\dots,m$:
\begin{itemize}
\item at $v_0=A_1$, choose $i_0$ proportionally to $p_i(I_1)$;
\item at $v_m=A_2$, choose $i_m$ proportionally to $p_i(I_2)$;
\item at every interior site $v_k$ ($1\le k\le m-1$), choose $i_k$
uniformly among all retained pairs with home $v_k$.
\end{itemize}
Every single-site selection probability is at most $C_{t_0,\eta,\delta}/r$:
at the endpoints, \eqref{eq:density} gives $p_i(I_j)\le G_0|I_j|r^{-3}$
and $M_*>0$ guarantees $L_j\ge\delta/2$, so
$p_i(I_j)/(\alpha|I_j|L_j)\le 2G_0/(\delta\alpha r^3)\le C_{t_0,\eta,\delta}/r$;
at every interior good site, there are at least $a_{\mathrm m}\alpha r^3/2$
choices, and in both temperature regimes $\alpha r^3\ge c_{t_0,\eta}r$
for large $r$.

For each directed edge $e_k=(v_{k-1},v_k)$ ($k=1,\dots,m$), define a
common \emph{edge target density} $g_k$ to be the uniform probability
density on the fine site $v_{k-1}$ with all fixed $s_0$-exclusions of
\emph{both} incident labels $i_{k-1}$ and $i_k$ removed. Its allowed
volume is at least $r^3-C_r s_0^3$. Because $v_{k-1}$ is the home of
$i_{k-1}$ and is a face-adjacent neighbor of the home $v_k$ of $i_k$, the
uniform density bounds \eqref{eq:density} guarantee that there exists a
constant $G_2=G_2(t_0)\ge 1$ such that
\begin{equation}\label{eq:G2}
 g_k(u)\le G_2\,h_{i_{k-1}}(u)\qquad\text{and}\qquad
 g_k(u)\le G_2\,h_{i_k}(u)
\end{equation}
everywhere on $\Lambda_S$.

Now define two tilted resampling laws on the selected set
$S_1=\{i_0,i_1,\dots,i_m\}$, keeping the marginal law of all unselected
positions $(U_i)_{i\notin S_1}$ unchanged and resampling $(U_i)_{i\in S_1}$
conditionally on $(U_i)_{i\notin S_1}$ with the new individual densities
and all pairwise $s_0$-separations of \eqref{eq:pi} (see
Figure~\ref{fig:transport}):
\begin{itemize}
\item \textbf{Change~1 (anchored at $A_1$):} Keep the initial label $i_0$
at its original density $h_{i_0}$, and replace the density of every other
selected label $i_k$ ($1\le k\le m$) by the preceding edge's target
density $g_k$; afterward, \emph{delete} $U_{i_0}$.
\item \textbf{Change~2 (anchored at $A_2$):} Keep the final label $i_m$
at its original density $h_{i_m}$, and replace the density of every other
selected label $i_{k-1}$ ($1\le k\le m$) by the following edge's target
density $g_k$; afterward, \emph{delete} $U_{i_m}$.
\end{itemize}

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[font=\footnotesize,>=stealth,line cap=round]
  \begin{scope}[x=1.55cm,y=1.0cm]
    \node[left,text=black!75] at (-0.35,1.25) {\textbf{Good path:}};
    \foreach \k/\lbl in {0/{v_0=A_1},1/{v_1},2/{v_2},3/{},4/{v_{m-1}},5/{v_m=A_2}}{
      \ifnum\k=3
        \node at (\k,1.25) {$\cdots$};
      \else
        \filldraw[fill=tint,draw=motion,line width=.7pt] (\k,1.25) circle[radius=4pt];
        \node[above=7pt] at (\k,1.25) {$\lbl$};
        \node[below=5pt,font=\scriptsize,text=black!70] at (\k,1.25)
          {$i_{\ifnum\k=5 m\else\ifnum\k=4 m-1\else\k\fi\fi}$};
      \fi
    }
    \draw[motion!70,line width=.8pt] (0.18,1.25) -- (0.82,1.25) node[midway,above=1pt,font=\scriptsize] {$g_1$};
    \draw[motion!70,line width=.8pt] (1.18,1.25) -- (1.82,1.25) node[midway,above=1pt,font=\scriptsize] {$g_2$};
    \draw[motion!70,line width=.8pt] (2.18,1.25) -- (2.68,1.25);
    \draw[motion!70,line width=.8pt] (3.32,1.25) -- (3.82,1.25);
    \draw[motion!70,line width=.8pt] (4.18,1.25) -- (4.82,1.25) node[midway,above=1pt,font=\scriptsize] {$g_m$};

    \node[left,text=motion] at (-0.35,-0.15) {\textbf{Change 1:}};
    \draw[draw=black!65,dashed,fill=black!5,rounded corners=2pt] (-0.28,-0.45) rectangle (0.28,0.15);
    \node[font=\scriptsize] at (0,-0.15) {$h_{i_0}$};
    \node[below=10pt,font=\scriptsize,text=black!70] at (0,-0.15) {(deleted)};
    \foreach \k/\g in {1/g_1,2/g_2,4/g_{m-1},5/g_m}{
      \draw[draw=motion,fill=tint,rounded corners=2pt,line width=.7pt] (\k-0.28,-0.45) rectangle (\k+0.28,0.15);
      \node[text=motion,font=\scriptsize] at (\k,-0.15) {$\g$};
    }
    \node at (3,-0.15) {$\cdots$};

    \node[left,text=motion] at (-0.35,-1.45) {\textbf{Change 2:}};
    \foreach \k/\g in {0/g_1,1/g_2,2/g_3,4/g_m}{
      \draw[draw=motion,fill=tint,rounded corners=2pt,line width=.7pt] (\k-0.28,-1.75) rectangle (\k+0.28,-1.15);
      \node[text=motion,font=\scriptsize] at (\k,-1.45) {$\g$};
    }
    \node at (3,-1.45) {$\cdots$};
    \draw[draw=black!65,dashed,fill=black!5,rounded corners=2pt] (4.72,-1.75) rectangle (5.28,-1.15);
    \node[font=\scriptsize] at (5,-1.45) {$h_{i_m}$};
    \node[below=10pt,font=\scriptsize,text=black!70] at (5,-1.45) {(deleted)};

    \draw[->,draw=black!45,densely dotted,line width=.6pt] (1,-0.48) -- (0.1,-1.12);
    \draw[->,draw=black!45,densely dotted,line width=.6pt] (2,-0.48) -- (1.1,-1.12);
    \draw[->,draw=black!45,densely dotted,line width=.6pt] (5,-0.48) -- (4.1,-1.12);
  \end{scope}
\end{tikzpicture}
\caption{Telescoping edge-density transport along an accepted path of good
sites $v_0,v_1,\dots,v_m$. After deleting $U_{i_0}$ in Change~1 and
$U_{i_m}$ in Change~2, the remaining $m$ moved particles carry the
\emph{identical} tuple of edge target densities $(g_1,g_2,\dots,g_m)$.}
\label{fig:transport}
\end{figure}

Look at what happens after deleting the respective distinguished position
($U_{i_0}$ in Change~1, $U_{i_m}$ in Change~2): the remaining $m$ moved
positions carry the \emph{exact same} product of individual densities
$\prod_{k=1}^m g_k$, subject to the \emph{exact same} mutual $s_0$-exclusions
among themselves and against all unselected positions. The sole difference
between the two post-deletion conditional densities is the extra
single-variable integral over the deleted coordinate ($U_{i_0}$ with
density $h_{i_0}$ versus $U_{i_m}$ with density $h_{i_m}$), weighted by
its $s_0$-exclusions against the remaining particles. Because every
density $h_i$ and $g_k$ is bounded above by $C_{t_0}r^{-3}$ and every
particle can interact with at most $C_r$ neighbors, this extra
single-variable integral lies in $[1-C_r s_0^3,1]$ uniformly in all other
positions for \emph{both} constructions. Consequently, even after
re-normalizing, the post-deletion conditional laws of Change~1 and
Change~2 differ by at most $C_r s_0^3=o_u(1)$ in total variation norm,
\emph{completely independently of the path length $m$}. Assigning free
mark names uniformly after forgetting the pairing preserves this
total-variation bound.

\subsection{The second moment of the change of measure and proof of
\texorpdfstring{\eqref{eq:lower}}{the condensate lower bound}}\label{sec:secondmom}
It remains to prove that neither Change~1 nor Change~2, once averaged
over the random path and label selections, alters the original deletion
projection by more than $o(1)$ in total variation norm.

Consider Change~1 (Change~2 is identical by symmetry, conditioning on the
common final label $i_m$). Given $\mathcal E$, notice that the law of the
initial label $i_0$ depends only on $\mathcal E$ and is independent of
whether the path is accepted and of the chosen path itself. We may
therefore sample $i_0$ \emph{first} and condition on the \emph{same}
initial label $i_0$ across two independent path-and-label draws; this
permits us to delete the specific position $U_{i_0}$ \emph{after} bounding
the $L^2$ distance between the averaged likelihood and the constant
$p_{\mathrm{ac}}(\mathcal E)$.

For a fixed accepted draw with selected label set $S_1=\{i_0,\dots,i_m\}$
and tilted densities $h_i'$ (where $h'_{i_0}=h_{i_0}$ and $h'_{i_k}=g_k$
for $k\ge 1$), the Radon--Nikodym likelihood ratio of the Change~1 law
relative to the original Gibbs law $\pi$ of \eqref{eq:pi} is
\[
 R_1(U)=\frac{Z_{S_1}(h)}{Z_{S_1}(h')}
        \prod_{i\in S_1}\frac{h_i'(U_i)}{h_i(U_i)},
\]
where $Z_{S_1}(h)$ and $Z_{S_1}(h')$ are the conditional partition
integrals over $(U_i)_{i\in S_1}$ given the unselected positions
$(U_k)_{k\notin S_1}$, including all pairwise $s_0$-exclusions involving
$S_1$. By construction, $\int R_1(U)\,\pi(\dd U)=1$ for every accepted
draw.

Now take two independent accepted draws (sharing the same initial label
$i_0$) with selected label sets $S_1,S_2$. Let $k_*=|(S_1\cap S_2)\setminus\{i_0\}|$
count the coincident labels other than $i_0$, and let $I$ count the
fine-site encounters at $\ell^\infty$ distance $\le 30$ between the two
paths as in Lemma~\ref{le:path}. We claim that
\begin{equation}\label{eq:lik}
 \int R_1 R_2\,\dd\pi\ \le\ e^{C_r s_0^3 I}\,G_2^{k_*}.
\end{equation}

\begin{proof}[Proof of \eqref{eq:lik}]
Condition on all positions outside the union $S_1\cup S_2$. Partition
$S_1\cup S_2$ into three disjoint subsets: the exclusive sets
$S_1\setminus S_2$ and $S_2\setminus S_1$, and the intersection
$S_1\cap S_2$ (which contains $i_0$ and $k_*$ other common labels).
Remove all pairwise $s_0$-exclusion edges (indicators $\1_{\{|U_a-U_b|>s_0\}}$)
of two types:
\begin{enumerate}
\item edges between $S_1\setminus S_2$ and $S_2\setminus S_1$; and
\item all edges inside $S_1\cup S_2$ incident to any common label in
$S_1\cap S_2$.
\end{enumerate}
Because two retained pairs can interact only if their homes lie at
$\ell^\infty$ distance $\le 30$, every removed edge connects two homes
counted as an encounter in $I$; by simplicity of the two paths, each
encounter accounts for at most a bounded number of edges, so at most $CI$
edges are removed in total.

Whenever a single exclusion edge $\{a,b\}$ is deleted, the conditional
integral over the remaining variables in any of our partition integrals
($Z_{S_1}(h)$, $Z_{S_1}(h')$, $Z_{S_2}(h)$, $Z_{S_2}(h')$, or the
conditional density of $\pi$ on $S_1\cup S_2$) changes by a multiplicative
factor between $1$ and $(1-C_r s_0^3)^{-1}$: indeed, in the enlarged
(edge-deleted) law, fixing all coordinates except one endpoint $a$ and
integrating $U_a$ using the uniform single-site bound shows that the
deleted constraint $\{|U_a-U_b|\le s_0\}$ removes a fraction at most
$C_r s_0^3$ of the integral (and this holds equally when the other
endpoint $b$ is held fixed in either conditional likelihood $R_1$ or $R_2$).
Iterating over the at most $CI$ deleted edges shows that on the support of
$\pi$, the product of the original conditional density on $S_1\cup S_2$
with $R_1 R_2$ is bounded above by its enlarged (edge-deleted) counterpart
multiplied by $(1-C_r s_0^3)^{-C'I}\le e^{C''_r s_0^3 I}$.

Extend the enlarged integrand (which is nonnegative everywhere) to the
full enlarged support. Under the enlarged conditional law:
\begin{itemize}
\item the two exclusive sets $S_1\setminus S_2$ and $S_2\setminus S_1$
and all individual labels in $S_1\cap S_2$ are mutually \emph{independent};
\item each exclusive set integrates to mean likelihood $1$;
\item the common initial label $i_0$ has unchanged density ($h'_{i_0}=h_{i_0}$)
in both draws, so its enlarged likelihoods are identically $1$;
\item each of the $k_*$ other common labels $i\in(S_1\cap S_2)\setminus\{i_0\}$
retains only its exclusions against positions outside $S_1\cup S_2$, so
each of its two single-variable likelihoods $R_1^{(i)},R_2^{(i)}$ has
mean $1$ and is pointwise bounded by $G_2/(1-C_r s_0^3)$ by \eqref{eq:G2}
and the single-site normalization bound. Hence
$\E[R_1^{(i)}R_2^{(i)}]\le \frac{G_2}{1-C_r s_0^3}\E[R_1^{(i)}]=\frac{G_2}{1-C_r s_0^3}$.
\end{itemize}
Because $k_*\le I$ (every common label lies at a shared site, hence
contributes to $I$), the factors $(1-C_r s_0^3)^{-k_*}$ are absorbed into
$e^{C_r s_0^3 I}$, completing the proof of \eqref{eq:lik}.
\end{proof}

Let $p_{\mathrm{ac}}(\mathcal E)=\Prob(\text{path accepted}\mid\mathcal E)$
be the conditional acceptance probability. Because $\int R_1\,\dd\pi=1$
for every accepted draw, expanding the square of the path-and-label
averaged likelihood minus $p_{\mathrm{ac}}(\mathcal E)$ gives
\[
 \int\big|\E_{\mathrm{draw}}[\1_{\mathrm{ac}}R_1]-p_{\mathrm{ac}}(\mathcal E)\big|^2\dd\pi
 =\E_{\mathrm{draw}_1,\mathrm{draw}_2}\left[
    \1_{\mathrm{both\ accepted}}\left(\int R_1 R_2\,\dd\pi-1\right)\right].
\]
Conditional on $\mathcal E$, the common initial label $i_0$, and the two
accepted paths, label coincidences at distinct shared sites (other than
$v_0$) are independent across sites, and each site has coincidence
probability at most $C_{t_0,\eta,\delta}/r$. Since there are at most $I$
shared sites, averaging \eqref{eq:lik} over the independent label choices
yields
\[
 \E_{\mathrm{labels}}\big[G_2^{k_*}\mid\text{paths},i_0\big]
 \le\left(1+\frac{C_{t_0,\eta,\delta}(G_2-1)}{r}\right)^I
 \le\exp\!\left(\frac{C_{t_0,\eta,\delta}G_2}{r}I\right),
\]
and therefore
\begin{align*}
 &\int\big|\E_{\mathrm{draw}}[\1_{\mathrm{ac}}R_1]-p_{\mathrm{ac}}(\mathcal E)\big|^2\dd\pi \\
 &\qquad\le \E_{\mathrm{paths}}\left[\1_{\mathrm{both\ accepted}}
   \left(\exp\!\left\{\left(C_r s_0^3+\frac{C_{t_0,\eta,\delta}G_2}{r}\right)I\right\}-1\right)\right].
\end{align*}
Notice that the right-hand side is independent of the prescribed initial
label $i_0$. Put $z=C_r s_0^3+C_{t_0,\eta,\delta}G_2/r$; in the successive
limits \eqref{eq:orders} ($u\downarrow 0$ at fixed $r$, then $r\to\infty$),
we have $z\to 0$, so eventually $0\le z\le\kappa_0$ (the constant from
Lemma~\ref{le:path}). By convexity of $t\mapsto e^{tI}-1$, we have
$e^{zI}-1\le(z/\kappa_0)(e^{\kappa_0 I}-1)$ pointwise. Averaging over
$\mathcal E$ with weight $M_*\le 1$ and applying \eqref{eq:paths} of
Lemma~\ref{le:path} therefore gives
\[
 \E\left[M_*\int\big|\E_{\mathrm{draw}}[\1_{\mathrm{ac}}R_1]
                      -p_{\mathrm{ac}}(\mathcal E)\big|^2\dd\pi\right]
 \le \frac{z}{\kappa_0}\,\E\big[\1_{\mathrm{both\ accepted}}(e^{\kappa_0 I}-1)\big]
 \le C\frac{z}{\kappa_0}\longrightarrow 0.
\]
By Cauchy--Schwarz, the $L^1$ (total variation) distance between the
averaged Change~1 law and the original $M_*\1_{\mathrm{ac}}$-weighted law
tends to $0$ in \eqref{eq:orders}. Projecting both laws by deleting
$U_{i_0}$, forgetting pairings, and applying the uniform free relabelling
is a contraction in total variation norm. Repeating the exact same
argument for Change~2 (conditioning on the common final label $i_m$) shows
that Change~2 also alters its original projected submeasure by $o(1)$ in
total variation norm.

\partproof{Completing the lower bound \eqref{eq:lower}}
Combining Subsection~\ref{sec:transport} with the $L^2$ comparison just
proved, the projected submeasures $\tilde\nu_j\le\bar\nu_j$ weighted by
$M_*\1_{\mathrm{ac}}$ each have mass $\E[M_*]-o(1)$ and satisfy
$\|\tilde\nu_1-\tilde\nu_2\|_{\mathrm{TV}}=o(1)$.
Take densities with respect to a common dominating measure and denote
their pointwise minimum by $\wedge$. Their common part has mass
\[
 \|\tilde\nu_1\wedge\tilde\nu_2\|
 =\tfrac12\big(\|\tilde\nu_1\|+\|\tilde\nu_2\|
               -\|\tilde\nu_1-\tilde\nu_2\|_{\mathrm{TV}}\big)
 =\E[M_*]-o(1).
\]
Since the minimum is $1$-Lipschitz in each variable, we obtain
\[
 \int\sqrt{\dd\nu_1\,\dd\nu_2}
 \ge \|\nu_1\wedge\nu_2\|
 \ge \|\tilde\nu_1\wedge\tilde\nu_2\|
       -\sum_{j=1}^2\|\nu_j-\bar\nu_j\|_{\mathrm{TV}} .
\]
Using Subsection~\ref{sec:avg} and our lower bound on $\E[M_*]$ yields
\[
 \int\sqrt{\dd\nu_1\,\dd\nu_2}
 \ge e-C_\delta\big(\eta+e^{-c'/\sqrt{t_0}}\big)-o(1),
\]
uniformly over all pairs of terminal cubes $(I_1,I_2)$ belonging to
distinct fine sites $A_1\ne A_2$.

Now substitute this bound into \eqref{eq:aff} and average over all pairs
of terminal cubes $(I_1,I_2)$ in distinct fine sites across $\Lambda_S$.
Inside each fine site of side $r$, the terminal cubes tile the concentric
inner cube of side $(1-2w_0)r$, covering a volume fraction $(1-2w_0)^3$;
hence pairs of terminal cubes in distinct fine sites cover a fraction
$(1-2w_0)^6(1-r^3/V)$ of $\Lambda_S\times\Lambda_S$ (the omitted same-site
fraction $r^3/V$ vanishes in the thermodynamic limit $S\to\infty$). Using
nonnegativity of $\gamma_N(x,y)$ on the omitted margins and same-site
pairs in \eqref{eq:zero}, we obtain
\[
 \liminf_{u\downarrow 0}\left(\thinf\frac{n_0}{V}
   -\frac{(1-2w_0)^6}{1+\epsilon_2(t_0)}
     \big(1-b-C_\delta(\eta+e^{-c'/\sqrt{t_0}})\big)\right)\ge 0,
\]
where the left-hand occupation $\thinf n_0/V$ is independent of the
auxiliary parameters $r,\eta,t_0$. Recall that $w_0=t_0^{1/4}\to 0$ and
$\epsilon_2(t_0)\to 0$ as $t_0\downarrow 0$. Sending $\eta\downarrow 0$
and $t_0\downarrow 0$ (taking $t_0$ sufficiently small for each $\eta$)
drives the prefactor to $1$ and the error term to $0$, proving
\eqref{eq:lower}.

\section{The canonical occupation law}\label{sec:end}
We now assemble Proposition~\ref{pr:normal}, the free-energy asymptotics
of Section~\ref{sec:free}, and the condensate lower bound \eqref{eq:lower}
to prove Theorem~\ref{th:main} and Corollary~\ref{cor:temp}.

\begin{proof}[Proof of Theorem~\ref{th:main}]
By the sequential criterion for the outer limit and supremum in
\eqref{eq:main}, it suffices to take an arbitrary sequence of densities
$\rho\downarrow 0$ and positive temperatures $T>0$ (along which the
rescaled parameters $u=a\rho^{1/3}\downarrow 0$ and $\beta=4\pi\rho^{2/3}/T$
in \eqref{eq:units} have a limit $\beta\to\beta_\infty\in[0,\infty]$ and
$b\to b_\infty\in[0,\infty]$) and show that
\[
 \lim_{\rho\downarrow 0}\ \lim_{\kappa\downarrow 0}\ \thsup\
 \E_{\Gamma_{N,L,T}}\!\left[\sup_{0\le s\le\kappa}
   |Y_L(s)-F(T/\id)|^2\right]=0.
\]
At each fixed density $\rho$, the rescaled momentum cutoff is $\ell\kappa$,
which still tends to zero as $\kappa\downarrow 0$; we work in rescaled
momentum variables below (still writing $\kappa$ for the rescaled cutoff).

Set $f_0=F(T/\id)=[1-b]_+\in[0,1]$. Because $Y_L(s)$ is nondecreasing in
$s\ge 0$ and takes values in $[0,1]$, we have
$Y_L(0)\le Y_L(s)\le Y_L(\kappa)$ and $|Y_L(s)-f_0|\le 1$ for all
$0\le s\le\kappa$, whence
\begin{equation}\label{eq:bracket}
 \sup_{0\le s\le\kappa}|Y_L(s)-f_0|^2
 \le \sup_{0\le s\le\kappa}|Y_L(s)-f_0|
 \le (f_0-Y_L(0))_+ + (Y_L(\kappa)-f_0)_+ .
\end{equation}
We verify that the expectation of the right-hand side of \eqref{eq:bracket}
vanishes in the successive limits across all three temperature regimes:

\partproof{Case 1: Normal regime ($\lim b>1$, including $\lim b=\infty$)}
Here $f_0=0$ once $b>1$, so the first term of \eqref{eq:bracket} vanishes
identically. By Proposition~\ref{pr:normal}, for small $u$ and large $S$
we have $\gamma_N(x,y)\ge 0$ almost everywhere and $n_0=O(1)$. Consequently, the
expected occupation of every plane-wave mode $q\in(2\pi/S)\Z^3$ satisfies
\[
 \E[\nn_q]=\frac{1}{V}\iint_{\Lambda_S^2}e^{-iq\cdot(x-y)}\gamma_N(x,y)\dd x\dd y
 \le\frac{1}{V}\iint_{\Lambda_S^2}\gamma_N(x,y)\dd x\dd y=n_0=O(1).
\]
Because the rescaled ball $\{|q|\le\kappa\}\cap(2\pi/S)\Z^3$ contains at
most $C(1+V\kappa^3)$ lattice points, we obtain
\[
 \thsup\E[Y_L(\kappa)]
 =\thsup\frac{1}{N}\sum_{|q|\le\kappa}\E[\nn_q]
 \le\thsup\frac{C(1+V\kappa^3)}{N}\,n_0=O(\kappa^3),
\]
which tends to $0$ as $\kappa\downarrow 0$.

\partproof{Case 2: Zero-temperature limit ($\beta\to\infty$, so $b\to 0$)}
Here $f_0=1-b\to 1$. Since $Y_L(\kappa)\le 1$, we have
$(Y_L(\kappa)-f_0)_+\le b\to 0$, and $(f_0-Y_L(0))_+\le 1-Y_L(0)$, whose
expectation satisfies $\limsup_{u\downarrow 0}\thsup\E[1-Y_L(0)]
=1-\liminf_{u\downarrow 0}\thinf(n_0/V)\le 0$ directly by \eqref{eq:lower}.

\partproof{Case 3: Finite positive limiting inverse temperature with $\lim b\le 1$}
Viewing the canonical Gibbs state $\Gamma_N$ (extended by zero in the
hard-sphere case) as a density matrix on full bosonic Fock space, its
quantum relative entropy against the massive ideal reference state $\tau_m$
(with $m=u^{5/4}$) satisfies
\[
 \D(\Gamma_N\Vert\tau_m)
 =\beta\big(\langle\K+m\N\rangle_{\Gamma_N}-\beta^{-1}\mathcal S(\Gamma_N)+VP_m\big)
 \le\beta\big(F_N+mN+VP_m\big)=o(V)
\]
in the successive limits ($S\to\infty$, $N/V\to 1$, then $u\downarrow 0$),
where we dropped the nonnegative pair energy $\langle\U\rangle_{\Gamma_N}\ge 0$
and used \eqref{eq:heat}, \eqref{eq:slope}, and the critical-endpoint
asymptotic $F_N/V+p_\beta=o(1)$ from Subsection~\ref{sec:slope}.

Fix any small $\epsilon\in(0,1)$ and measure the total particle number
$M_\epsilon=\sum_{\epsilon\le|p|\le 1/\epsilon}\nn_p$ in the momentum
annulus $\epsilon\le|p|\le 1/\epsilon$. Under the ideal reference state
$\tau_m$, the mode occupations $\nn_p$ are independent geometric random
variables with parameters $e^{-\beta(c|p|^2+m)}$ bounded uniformly away
from $1$ on the annulus. Its ideal mean per unit volume differs by $o(1)$
from
\[
 b_\epsilon=\int_{\epsilon\le|p|\le 1/\epsilon}
            \frac{1}{e^{\beta c|p|^2}-1}\frac{\dd p}{(2\pi)^3}.
\]
Because the parameters are uniformly bounded away from $1$, for small
$|z|$ the centered log-moment generating function of $M_\epsilon$ under
$\tau_m$ satisfies $\log\E_{\tau_m}[e^{z(M_\epsilon-\E_{\tau_m}M_\epsilon)}]
\le C_\epsilon V z^2$. By exponential Markov's inequality, for every
fixed $0<t<\lim_{u\downarrow0}b_\epsilon$, the lower-tail event
$E_{\epsilon,t}=\{M_\epsilon\le V(b_\epsilon-t)\}$
has reference probability
\[
 q_{\epsilon,t}:=\tau_m(E_{\epsilon,t})\le e^{-c_{\epsilon,t}V}
\]
once $u$ is small and $S$ is sufficiently large.

To transfer this tail bound to $\Gamma_N$, recall the elementary binary
relative-entropy inequality: for any event $E$ with probabilities
$p=\Gamma_N(E)$ and $q=\tau_m(E)\in(0,1)$, monotonicity of relative
entropy under the binary measurement $\{\1_E,1-\1_E\}$
\cite[Theorem~1]{MR} gives
\[
 p\log\frac{p}{q}+(1-p)\log\frac{1-p}{1-q}\le\D(\Gamma_N\Vert\tau_m).
\]
Since $-(p\log p+(1-p)\log(1-p))\le\log 2$ and $(1-p)\log\frac{1}{1-q}\ge 0$,
this rearranges to
\[
 p\le\frac{\D(\Gamma_N\Vert\tau_m)+\log 2}{\log(1/q)}.
\]
Applying this to $E_{\epsilon,t}$ with $\D(\Gamma_N\Vert\tau_m)=o(V)$ and
$\log(1/q_{\epsilon,t})\ge c_{\epsilon,t}V$ shows that
$\Gamma_N(E_{\epsilon,t})=o(1)$ in the successive limits.

For any $\kappa<\epsilon$, the momentum ball $\{|p|\le\kappa\}$ is
disjoint from the annulus $\{\epsilon\le|p|\le 1/\epsilon\}$, so
$Y_L(\kappa)\le 1-M_\epsilon/N$. On the complement of $E_{\epsilon,t}$,
we therefore have $Y_L(\kappa)\le 1-(V/N)(b_\epsilon-t)$. Since
$0\le Y_L(\kappa)\le 1$ and $\Gamma_N(E_{\epsilon,t})=o(1)$, letting
$t\downarrow 0$ and then $\epsilon\downarrow 0$ (using $b_\epsilon\to b$
uniformly on compact intervals of $\beta\in(0,\infty)$) proves that
$\E[(Y_L(\kappa)-f_0)_+]\to 0$ in the stated limits.

Finally, for the first term of \eqref{eq:bracket}: if $\lim b=1$, then
$(f_0-Y_L(0))_+\le f_0\to 0$. If $\lim b<1$ (so $b\le 1-\delta$ eventually),
use the identity $x_+ = x + (-x)_+$ to write
\[
 \E\big[(f_0-Y_L(0))_+\big]
 =f_0-\E[Y_L(0)]+\E\big[(Y_L(0)-f_0)_+\big].
\]
By \eqref{eq:lower}, $\limsup_{u\downarrow 0}\thsup(f_0-\E[Y_L(0)])
\le 0$, while $(Y_L(0)-f_0)_+\le(Y_L(\kappa)-f_0)_+$ vanishes in mean by
the upper tail just proved. Thus \eqref{eq:bracket} vanishes along every
subsequence, completing the proof of Theorem~\ref{th:main}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:temp}]
Fix $0<\eps<1$. For $0<T\le(1-\eps)\id$, we have
$F(T/\id)\ge 1-(1-\eps)^{3/2}=:c_\eps>0$. By Cauchy--Schwarz,
\[
 \Big|\E_{\Gamma_{N,L,T}}[Y_L(0)]-F(T/\id)\Big|
 \le\left(\E_{\Gamma_{N,L,T}}\big[|Y_L(0)-F(T/\id)|^2\big]\right)^{1/2}.
\]
Applying Theorem~\ref{th:main} at $s=0$ shows that for all sufficiently
small fixed $\rho>0$ (depending on $\eps$ and the interaction),
$\thsup\E[|Y_L(0)-F(T/\id)|^2]<(c_\eps/2)^2$ uniformly over all
$0<T\le(1-\eps)\id$, whence $\rho_-/\rho=\thinf\E[Y_L(0)]\ge c_\eps/2>0$.

Conversely, for $T\ge(1+\eps)\id$, we have
$b=(T/\id)^{3/2}\ge(1+\eps)^{3/2}=1+\delta$ with
$\delta:=(1+\eps)^{3/2}-1>0$. By Proposition~\ref{pr:normal}, for all
sufficiently small fixed $\rho>0$, $n_0=O(1)$ uniformly in $L$, so
$\rho_+=\thsup n_0/L^3=0$.

Consequently, for all sufficiently small fixed $\rho>0$, both transition
endpoints satisfy
\[
 (1-\eps)\id\le T_-(\rho)\le T_+(\rho)\le (1+\eps)\id.
\]
Dividing by $\id$ and letting $\eps\downarrow 0$ completes the proof.
\end{proof}

\section*{AI acknowledgment}
GPT-6.2~Astra found the proof presented in this paper. GPT-6.2~Astra
and Gemini~4~Neon jointly prepared the manuscript.

The author takes full responsibility for the correctness and completeness
of the mathematical argument, the accuracy of the references, and any
errors or omissions in the manuscript.


\begin{thebibliography}{99}
\bibitem{BBCD} G. Basti, C. Boccato, S. Cenatiempo and A. Deuchert,
\href{https://arxiv.org/abs/2507.20877}{A new upper bound on the specific
free energy of dilute Bose gases}, arXiv:2507.20877 (2025).
\bibitem{BPP} I. Benjamini, R. Pemantle and Y. Peres,
\href{https://doi.org/10.1214/aop/1022855749}{Unpredictable paths and
percolation}, Ann. Probab. \textbf{26} (1998), 1198--1211.
\bibitem{LYbook} E. H. Lieb, R. Seiringer, J. P. Solovej and J. Yngvason,
\href{https://arxiv.org/abs/cond-mat/0610117}{The Mathematics of the Bose Gas and Its Condensation},
Oberwolfach Seminars \textbf{34}, Birkh\"auser (2005).
\bibitem{MR} A. M\"uller-Hermes and D. Reeb,
\href{https://arxiv.org/abs/1512.06117}{Monotonicity of the quantum relative
entropy under positive maps}, Ann. Henri Poincar\'e \textbf{18} (2017),
1777--1788.
\bibitem{NNSS} P. T. Nam, T. T. Nguyen, I. Stuhl and Y. Suhov,
\href{https://arxiv.org/abs/2611.21916}{A refined upper bound on the critical
temperature for dilute Bose gases}, arXiv:2611.21916 (2026).
\bibitem{Soft} OpenAI,
\href{https://raw.githubusercontent.com/openai/math/main/preprints/A-density-uniform-condensate-bound-for-dilute-Bose-gases-September-27-2026/paper.pdf}{A density-uniform condensate bound for dilute Bose gases},
preprint, 27 September 2026.
\bibitem{HS} OpenAI,
\href{https://raw.githubusercontent.com/openai/math/main/preprints/Bose-Einstein-condensation-at-positive-temperature-in-the-dilute-hard-sphere-gas-October-5-2026/positive-temperature-hard-spheres.pdf}{Bose--Einstein condensation at positive temperature in the dilute hard-sphere gas},
preprint, 5 October 2026.
\bibitem{Ruskai} M. B. Ruskai,
\href{https://arxiv.org/abs/quant-ph/0205064}{Inequalities for quantum entropy:
a review with conditions for equality}, J. Math. Phys. \textbf{43}
(2002), 4358--4375. Erratum, \textbf{46} (2005), 019901.
\bibitem{SeiringerF} R. Seiringer,
\href{https://arxiv.org/abs/math-ph/0608069}{Free energy of a dilute Bose gas:
lower bound}, Commun. Math. Phys. \textbf{279} (2008), 595--636.
\bibitem{SU} R. Seiringer and D. Ueltschi,
\href{https://arxiv.org/abs/0904.0050}{Rigorous upper bound on the critical
temperature of dilute Bose gases}, Phys. Rev. B \textbf{80}, 014502 (2009).
\bibitem{Ueltschi} D. Ueltschi,
\href{https://arxiv.org/abs/math-ph/0605002}{Feynman cycles in the Bose
gas}, J. Math. Phys. \textbf{47} (2006), 123303.
\bibitem{YinF} J. Yin,
\href{https://arxiv.org/abs/0906.1322}{Free energies of dilute Bose gases:
upper bound}, J. Stat. Phys. \textbf{141} (2010), 683--726.
\end{thebibliography}
\end{document}